\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\soc}{\operatorname{soc}}
\newcommand{\F}{\mathbb F}

\newcommand{\AAref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Aut}{\operatorname{Aut}}
\date{2 January 2027}
\title[Semibricks over tame algebras]{Semibricks over tame algebras and the two notions of wildness}
\subjclass[2020]{Primary 16G60, 16G20; Secondary 16G70, 16E30}
\keywords{rigid brick, semibrick, tame algebra, strict wildness, wide subcategory, Auslander--Reiten translation}
\hypersetup{pdftitle={Semibricks over tame algebras and the two notions of wildness},pdfauthor={Santiago Pineda Montoya}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Ka}{\mathcal K}
\newcommand{\dimv}{\underline{\dim}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Filt}{\operatorname{Filt}}
\thanks{Preprint, version 1.0. \href{https://doi.org/10.5281/zenodo.25910239}{doi:10.5281/zenodo.25910239}. \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
Over an algebraically closed field, for any tame finite-dimensional algebra with $r$ isomorphism classes of simple modules, any semibrick contains at most $10r$ rigid members and involves at most $10r$ dimension vectors. The bound on rigid members improves to $7r$ in Loewy length at most three. We give a sharp source and sink bound in arbitrary length, determine the extremal count at length three for up to six simples, and obtain bounds of $2r$ under mixed homological or derived hypotheses. A radical-square-zero construction prescribes backward extensions in degrees at least three along cycles and realizes a pentagon of Euler rank two. We also show that the Frobenius--Perron dimension is at most two and is attained on a semibrick of size at most $32r$. We deduce structural results for wide subcategories. An infinite semibrick of rigid modules forces wildness. Over every algebraically closed field we construct a wild algebra which is not strictly wild but has an infinite semibrick with all first extensions zero. Over the algebraic closure of a finite field the construction uses finite cycles of increasing orders and controls the infinitesimal variation of an exterior pencil.
\end{abstract}
\maketitle\enlargethispage{3pt}
\tableofcontents
\section{The questions and results}
Algebras are associative, unital and finite-dimensional. Unless otherwise specified $k$ is algebraically closed. We use finite-dimensional left modules. We count isomorphism classes. A brick has endomorphism ring $k$, a rigid module has zero self-$\Ext^1$, and a semibrick is a set of bricks with no nonzero morphisms between distinct members in either direction. A brick is open if its orbit is open in the representation variety. Rigidity implies openness, including for a possibly nonreduced representation scheme.

The questions in \cite{MO} ask whether an infinite semibrick of rigid modules can exist and whether it forces (strict) wildness. Question~4.2 in \cite{MP} asks whether imposing pairwise first-extension orthogonality forces finiteness. Our answers to these three issues are existence, necessity of ordinary wildness only, and failure of finiteness even with the additional orthogonality.

We include representation-finite algebras in the tame side. Here tameness means a finite list of one-parameter families and finitely many exceptions for the indecomposables in each dimension. We use Drozd's dichotomy and the homogeneity theorem of Crawley-Boevey \cite{Drozd,CB}. Wildness is witnessed by a representation embedding of finite-dimensional $k\langle x,y\rangle$-modules given by a bimodule free of finite rank on the right. It preserves indecomposability and reflects isomorphisms. Strict wildness requires a fully faithful exact $k$-linear embedding. A quotient of a tame algebra is tame, since an embedding for a wild quotient inflates.

Write $r$ for the number of simples up to isomorphism and put $B_A=10r$. We may work over the basic algebra, counting dimension vectors in simple multiplicities. These are preserved under Morita equivalence.

\subsection*{Conventions}
We use $\mathbb N=\{0,1,2,\ldots\}$. We write $\operatorname{mod}A$ for this module category,
$J=J(A)=\rad A$ for the Jacobson radical, and $D(-)=\Hom_k(-,k)$
for vector-space duality. Thus $\operatorname{top} M=M/JM$,
$\soc M=\{m\in M:Jm=0\}$ and the Loewy length of $M$ is
$\min\{n\ge0:J^nM=0\}$. For basic $A$ fix a complete set of
primitive orthogonal idempotents $e_i$ with sum one. At vertex $i$
the simple, its projective cover and its injective envelope are
$S_i$, $Ae_i$ and $D(e_iA)$, respectively, and
$(\dimv M)_i=\dim_k e_iM$. Arrows $i\to j$ represent a basis
of $e_jJe_i/e_jJ^2e_i$, of dimension $\dim_k\Ext^1_A(S_i,S_j)$.
We compose maps from right to left. The faithful quotient of
a family $\mathcal U$ is $A/\bigcap_{M\in\mathcal U}\ann_A M$.

Write $\tau_A$ for Auslander--Reiten translation, zero on
projectives. A module is stable for an integral weight $\theta$
if $\theta(\dimv M)=0$ and $\theta(\dimv N)<0$ for every proper
nonzero submodule $N$. A wide subcategory is a full subcategory
closed under isomorphisms, kernels, cokernels and extensions.
Projectivity internal to it refers to its own short exact sequences.
In counts of selected modules only pairwise nonisomorphic modules
are included. In particular $\delta_{MN}$ is one for isomorphic
members and zero otherwise.

\subsection*{Main theorems}

\begin{theorem}\label{tame}
Suppose $A$ is tame. For every semibrick $\mathcal S$ in $\operatorname{mod}A$, finite or infinite, the following hold.
\begin{enumerate}
\item At most $B_A$ members are rigid. At most $B_A$ members are open. At most $B_A$ distinct dimension vectors occur in $\mathcal S$.
\item Outside a finite subset, every $M\in\mathcal S$ satisfies $\tau_A M\simeq M$ and
\[
 \dim_k\Ext_A^1(M,N)=\dim_k\Ext_A^1(N,M)=\delta_{MN}
 \qquad(N\in\mathcal S).
\]
These members are stable for a common integral weight. With a possibly different weight the number of exceptions to stability alone is at most $27r$ (Corollary~\ref{uniformwide}).
\item Any maximal semibrick has size at most $B_A$ or cardinality $|k|$. A wide subcategory with enough internal projectives has at most $B_A$ simple objects.
\end{enumerate}
\end{theorem}

In particular a single tame algebra cannot admit arbitrarily large finite semibricks of rigid modules. The dimension vectors in a given semibrick have bounded entries. Their entries need not be bounded as the semibrick varies, already for singleton preprojective bricks of the two-arrow Kronecker quiver. The basic reduction in Section~\ref{sec:injectives} uses neither homogeneity nor a bound on the Loewy length. Section~\ref{sec:fpd} proves the Frobenius--Perron bound and its attainment. Section~\ref{sec:three} gives the bound $7r$ at Loewy length at most three. Section~\ref{sec:sharp-loewy} gives the sharp bound $r+\lfloor r/5\rfloor$ on rigid members of Loewy length at most two even under the weaker assumption of absence of strict wildness.

\begin{theorem}\label{main}
Assume $\operatorname{char}k=0$, or $\operatorname{char}k=p>0$ with $k$ of positive transcendence degree over $\mathbb F_p$. There is a basic wild algebra $A$ of dimension $15$, with two simples and radical $J$ satisfying $J^3=0\ne J^2$, such that
\begin{enumerate}
\item for every $n\ge0$ there is a module $M_n$ of dimension vector $(4n+2,4n+2)$ with
\[
 \dim_k\Hom_A(M_n,M_m)=\delta_{nm},\qquad
 \Ext_A^1(M_n,M_m)=0\qquad(n,m\ge0);
\]
\item the algebra is not strictly wild. Its bricks have a rational one-parameter cover in each dimension vector, up to finitely many exceptions. None of the $M_n$ is stable for any King weight.
\end{enumerate}
\end{theorem}

Section~\ref{sec:finite} treats the remaining fields. In particular over every algebraically closed field there exists a wild algebra with two simples, not strictly wild, with an infinite semibrick on which all first extensions vanish. The smaller example in Theorem~\ref{main} has a stronger one-parameter property.

\subsection*{How close can one get to the extremal count?}
Write $F_3(r)$ for the supremum of the number of rigid members
of Loewy length at most three in a semibrick, over all tame
algebras with $r$ simple modules. Define $F(r)$ by allowing any
Loewy length. The two quantitative questions considered here are
\[
                 F_3(r)\le\lfloor 4r/3\rfloor,\qquad F(r)\le2r .
\]
We leave both general inequalities open. Sections~\ref{sec:sep}--\ref{sec:derived}
can be read after Section~\ref{sec:three} independently of the wild
examples. The following results
describe the positive cases and the obstruction to combining them.
\begin{itemize}
\item If all top vertices of the nonsimple selection are sources
and all its socle vertices are sinks in the faithful quotient,
the exact maximum is $r+\eta(r)$ in arbitrary length, where
$\eta(r)=2\lfloor r/6\rfloor+\mathbf{1}_{r\equiv5\pmod 6}$
(Theorem~\ref{thm:ends}). The proof detects exactly which homogeneous
quasi-simples become rigid under intermediate extension. In particular
$F_3(r)\ge r+\eta(r)$, so $4/3$ cannot be decreased.
\item We propose the exact formula $F_3(r)=r+\eta(r)$.
Theorem~\ref{thm:four4} proves the upper bound whenever the
nonsimple selection uses at most four top and socle vertices
in total, allowing arbitrarily many intermediate vertices.
Theorem~\ref{thm:componentbound} treats arbitrarily many such
components, including the split $4+1$ and its dual.
Theorem~\ref{thm:five-final} settles the connected split $3+2$
without intermediate vertices and so proves
$F_3(5)=6$, following $F_3(r)=r$ for $1\le r\le4$.
Theorem~\ref{thm:six-final} gives $F_3(6)=8$. A new ingredient is
a directional test for unbounded integral multiplicities using
a skew matrix of rank at most two. These results include finite
computations over integer cones, with the algorithms and scripts
specified below. The prediction $F_3(r)=\lfloor4r/3\rfloor$
for every $r$ already fails at $r=3$.
\item The rank argument for ordered higher extensions encounters a
pentagon. We realize it with Euler rank two and forced order over
a tame radical-square-zero algebra (Example~\ref{ex:pentagon}).
Theorem~\ref{thm:prescribe} prescribes arbitrary backward higher
extensions in degrees at least three on a union of cycles. Under
faithfulness the obstruction disappears
(Theorem~\ref{thm:faithful-order}).
\item The bound $\max(r,2r-2)$ holds if each selected member
has projective or injective dimension at most one in a common
quotient, with independent choices of side. Both dimensions can
be infinite even in length three
(Theorem~\ref{mixed:bound} and Example~\ref{ex:infiniteboth}).
\item We give a $2r$ criterion using higher extensions and prove
$2r$ for tame algebras with hereditary derived models. For Dynkin,
Euclidean and tubular models we prove $4r/3$ in any length and
obtain exact maxima for endomorphism algebras of tubular tilting
bundles (Section~\ref{sec:derived}).
\end{itemize}

\subsection*{Reading the computations}
Theorems~\ref{tame} and~\ref{main} and the construction of
Section~\ref{sec:finite} have proofs independent of computation.
The exact small values of $F_3$ use finite case checks. In those
proofs a \emph{profile} records discrete choices of incidences and
product data, and a \emph{support} records the indecomposable
types that occur with positive multiplicity. The reductions
specify which profiles to test and why the constraints on
multiplicities are necessary. The supplied programs perform
integer and rational tests, including the treatment of unbounded
multiplicities. A truncation in a preliminary search for a
negative value only sends the case to further analysis.
Section~\ref{sec:tests} also reports finite-field experiments.
These experiments cannot establish an upper bound in arbitrary
dimension.

\subsection*{Prior work}
Mousavand and Paquette \cite[Proposition 3.2]{MP} extract an infinite pairwise first-extension-orthogonal subsemibrick from any given infinite semibrick over an algebra which is not strictly wild. Their proof uses a star with five leaves. Here we allow the central module to be an arbitrary indecomposable and assume only one direction of Hom vanishing. This permits us to test the indecomposable summands of injectives modulo their socles. We use homogeneity for the eventual translation assertion, its first proof of stability and Section~\ref{sec:faithful-order}, in the classical direction \cite[Theorem D]{CB}. For recent work on the converse see \cite{CCWX}.

Over a brick-finite algebra every Hom-orthogonal family has size at most
$r$ \cite[Proposition 3.1]{MPhom}. Thus a selection exceeding $r$ forces
even its common faithful quotient to be brick-infinite.
Our quantitative arguments use the regular
tube description \cite{LLSS,LLAD}, intermediate extension by an
idempotent \cite{PSends} and the classification by slopes on a
tubular line \cite{DerGL,DerLM,DerGreg}. The estimates below require
a simultaneous multiplicity bound for the omitted vertices and,
in the derived case, a count across different cohomological degrees.

Asai \cite[Theorem 1.1]{Asai} proves openness for maximal finite semibricks. We obtain a uniform bound in the tame case. Enomoto \cite[Q31]{En} already announces a semisimple wide category with infinitely many indecomposable internal projectives. Its simples give the qualitative existence phenomenon in that setting. We make no priority claim for existence alone. We show why such a category cannot occur over a tame algebra and give a small example excluding the necessity of strict wildness. The strategy of using pencils, graphs of spectral points and orbit dimensions in the example was inspired by Tang \cite[Part 1, Sections 6--8]{Tang}. His construction uses an elliptic correspondence. Here two automorphisms give a path, and an additional relation fixes the labels.

\section{An extension test with an indecomposable centre}\label{star}
\begin{lemma}\label{starlemma}
Let $F$ be indecomposable and $M_1,\ldots,M_5$ the five distinct members of a semibrick. Suppose
\[
            \Hom_A(F,M_i)=0,\qquad \Ext_A^1(M_i,F)\ne0
            \quad(1\le i\le 5).
\]
Then $A$ is wild. The dual criterion also holds.
\end{lemma}
\begin{proof}
Write $E=\End_A(F)$ and $\mathfrak n=\rad E$, so $E/\mathfrak n=k$. In each $\Ext^1_A(M_i,F)$ choose a nonzero class $\xi_i$ killed by $\mathfrak n$ under pushout. Such a class exists by nilpotence. Choose triangular cocycle representatives $z_i(a)$ for the action of $a\in A$ using vector-space splittings.

To a star of linear maps $t_i:L_i\to L$ assign an extension of $\bigoplus_i M_i\otimes L_i$ by $F\otimes L$, with upper-right blocks $z_i(a)\otimes t_i$. On star morphisms use diagonal maps. This is an exact functor, since exactness holds on the underlying vector spaces.

Every morphism between the resulting modules preserves the indicated submodule by the Hom hypothesis. On the quotient it is given by maps $h_i:L_i\to L_i'$ by the semibrick assumption. On the submodule it is a matrix $H$ over $E$. Equality of the pushed-out and pulled-back extension classes gives
\[
             \overline H\, t_i=t_i' h_i ,
\]
where the bar reduces each entry modulo $\mathfrak n$. Indeed $\mathfrak n\xi_i=0$ and $\xi_i\ne0$. Thus any isomorphism induces a star isomorphism. The induced map on endomorphism algebras is onto, by the diagonal lifts. Its kernel is nilpotent. A product of $m+1$ matrices with upper diagonal block in $\operatorname{Mat}(\mathfrak n)$, zero lower diagonal block and arbitrary upper-right block is zero if $\mathfrak n^m=0$. Consequently indecomposability is preserved.

Use the five maps from $V$ to $V^2$ given by the columns
\[
 \binom{1}{0},\quad\binom{0}{1},\quad\binom{1}{1},\quad
 \binom{1}{X},\quad\binom{1}{Y}.
\]
The first three force the centre morphism to be two copies of the same map, and the last two impose the intertwining equations for $X,Y$. This is a fully faithful exact embedding of the free algebra category into the star category. In the composite all action matrices are obtained by evaluating the same matrices over $k\langle x,y\rangle$. Taking free right modules in the displayed construction gives the required bimodule. The extra off-diagonal morphisms and the radical of $E$ explain why the conclusion is ordinary wildness. Dualizing proves the other orientation.
\end{proof}

\section{Dimension shifting over a faithful quotient}\label{sec:injectives}
Write $D=\Hom_k(-,k)$. We use standard facts on projective covers, injectives and the Auslander--Reiten formulas \cite{ARS}.

\begin{proposition}\label{cofinite}
Let $\mathcal S$ be a nonempty semibrick of a tame basic algebra $A$. Put
\[
             C=A/\bigcap_{M\in\mathcal S}\ann_A M .
\]
If the quiver of $C$ has $b$ arrows counted with multiplicities, at most $4b\le8r$ members have projective dimension greater than one over $C$. Dually at most $4b$ have injective dimension greater than one.
\end{proposition}
\begin{proof}
The separated quiver for $C/(\rad C)^2$ is a disjoint union of Dynkin and Euclidean graphs by tameness and the radical-square-zero correspondence \cite[Chapter X, \S2]{ARS}. Its at most $2r$ vertices therefore support at most $2r$ arrows. Alternatively apply Proposition~\ref{fpnorm} below to the simples of $C$. Its proof uses only tameness and the extension construction.

Let $I_i=D(e_iC)$ with socle $S_i$ and put $R_i=I_i/S_i$. We claim that
\[
                 \Hom_C(R_i,M)=0\qquad(M\in\mathcal S).
\]
Choose a finite faithful sum of members of $\mathcal S$, by decreasing the common annihilator until it vanishes over $C$. Evaluation on a vector space basis embeds $C$ into a sum of copies of this faithful module. Extend an epimorphism $C^m\to I_i$ from such an embedding of $C^m$ by injectivity. Thus $I_i$ is a quotient of a finite sum of members. The composite of every component $U\to I_i$ with the projection to $R_i$ kills $\soc U$. But $\Hom_C(U/\soc U,M)=0$ even for $U=M$, because a nonzero endomorphism of a brick is invertible. This proves the claim by surjectivity.

Applying $\Hom_C(S_j,-)$ to the socle sequence gives
$\Hom_C(S_j,R_i)\simeq\Ext_C^1(S_j,S_i)$. Thus
$\sum_i\dim_k\soc R_i=b$. At most $b$ indecomposable summands occur, counting repetitions. For each such summand $Q$, Lemma~\ref{starlemma} applied over $C$ permits at most four members $M$ with $\Ext^1_C(M,Q)\ne0$. For every other member, simultaneously for all $i$,
\[
          \Ext^2_C(M,S_i)\simeq\Ext^1_C(M,R_i)=0 .
\]
A minimal resolution now has zero second projective term. Duality gives the last assertion.
\end{proof}

\noindent The two uses of the socle are different. The first gives the Hom vanishing even on the diagonal. The second counts the targets of the extension test. No Loewy truncation of the original family is required.

\begin{corollary}\label{short}
Every finite-dimensional algebra over an algebraically closed field admitting an infinite semibrick of rigid modules is wild.
\end{corollary}
\begin{proof}
Suppose it is tame. By Proposition~\ref{cofinite}, infinitely many of the modules have projective dimension at most one over $C$. For these modules set
\[
 L_{ij}=\delta_{ij}-\dim\Ext^1_C(M_i,M_j)=g_i^{\mathsf t}d_j ,
\]
where $g_i$ is the difference of projective multiplicities in a minimal presentation and $d_j=\dimv M_j$ records the simple multiplicities. The equality follows by applying $\Hom_C(-,M_j)$ to the resolution. Rigidity persists over $C$. Each diagonal entry is one, and each row has at most four nonzero off-diagonal entries by the dual of Lemma~\ref{starlemma}. Every finite submatrix on the same set of row and column indices has rank at most $r$. The supports of a basis of rows cover every nonzero column, giving at most $5r$ indices. This contradiction proves the claim by the dichotomy.
\end{proof}

The contradiction uses only the finiteness of the number of test summands and the star construction. In particular even the numerical arrow estimate can be omitted. Passage to $C$ matters. For example, take the quiver
\[
 0\longrightarrow 1\ \substack{\longrightarrow\\[-4pt]\longrightarrow}\ 2
     \longrightarrow 3
\]
with every length-two path zero. The separated quiver is the disjoint union of a Kronecker component, two single arrows and isolated vertices. Thus the algebra is tame by the radical-square-zero correspondence \cite[Chapter X, \S2]{ARS}. Inflate the regular simple Kronecker pencils $(1,\lambda)$. Their projective covers have kernel the simple at vertex $2$, of projective dimension one, so all have projective dimension two over $A$. On the middle Kronecker quotient their projective dimension is one.

\section{A uniform bound on dimension vectors}\label{vectors}
In this section all modules have projective dimension at most one over a basic tame algebra $C$ with $s$ simples, unless otherwise indicated. Let $P(i)$ be its indecomposable projective at vertex $i$ and $K$ the Cartan matrix with column $i$ equal to $\dimv P(i)$. Thus $d_M=K g_M$. We make no invertibility assumption on $K$.

\begin{lemma}\label{geom}
For any such module $M$ one has $\dim\Ext^1_C(M,M)\le\dim\End_C(M)$. Its orbit is open exactly when $\Ext^1_C(M,M)=0$.
\end{lemma}
\begin{proof}
Let $\Rep_C(d)$ denote the scheme of representations of $C$ on
fixed vertex spaces of dimensions $d_i$, cut out by the relations.
For the group of changes of vertex bases write $G=\prod_i\GL_{d_i}$ and $g=\dim G$. Tameness gives $\dim\Rep_C(d)\le g$. Indeed the indecomposable summands in a decomposition with $l$ terms use at most $l$ parameters in total. There are finitely many dimension splittings and family choices. After changing bases the fibres of each parametrization contain the $l$ independent scalar automorphisms of the summands. One can choose vertex bases on finitely many open charts if the families initially use a single underlying space.

For completeness we justify smoothness at $M$. In the representation scheme, infinitesimal action variations modulo infinitesimal base change give $\Ext^1_C(M,M)$ by triangular blocks and changes of splitting. The orbit is smooth of dimension $g-\dim\End_C(M)$, since the stabilizer is open in the endomorphism space. For a resolution
\[
           0\to P_1\xrightarrow{u}P_0\xrightarrow{\pi}M\to0
\]
vary $u$ in the open set of monomorphisms. A fixed vertexwise complement to $\im u$ provides coordinates on the cokernel on a neighborhood. The tangent of $u+\epsilon h$ gives the extension represented up to sign by $\pi h:P_1\to M$. Every class occurs since $P_1$ is projective. Thus the morphism varying the monomorphism and the vertex bases has surjective differential to the scheme tangent space. This forces smoothness. Indeed independent target differentials pull back to independent linear parts in local coordinates on a smooth source, so the corresponding functions are algebraically independent, and the local image closure has dimension at least the tangent dimension. Consequently
\[
 \dim_M\Rep_C(d)=g-\dim\End_C(M)+\dim\Ext_C^1(M,M).
\]
Comparison with $g$ and with the orbit dimension proves both assertions.
\end{proof}

\begin{lemma}\label{gind}
Suppose $X_1,\ldots,X_m$ are bricks as above of pairwise distinct dimension vectors, with $\Ext^1_C(X_i,X_j)=0$ for $i\ne j$ and $\dim\Ext^1_C(X_i,X_i)=1$. Then the $g_{X_i}$ are linearly independent over $\mathbb Q$.
\end{lemma}
\begin{proof}
We give the generic direct-sum argument explicitly. Compare the canonical decomposition results of Crawley-Boevey and Schr\"oer \cite{CBS} and Derksen and Fei \cite{DF}. Choose monomorphic presentations $u_i:P_{1i}\to P_{0i}$ as in Lemma~\ref{geom}. The monomorphisms near each $u_i$ have brick cokernels on a nonempty open set by upper semicontinuity. Their dimension vectors stay fixed.

For two independently varying presentations of the same type $i$, first extensions between their cokernels vanish generically. Indeed, fix $X=X_i$. If $\Hom_C(X,X')$ were generically nonzero as the second presentation varies, its dimension would be one on an open neighborhood of $u_i$, since $X$ is a brick. On a cokernel chart these Hom spaces are kernels of a constant-rank matrix, hence form a line bundle there. A local section through the identity gives isomorphisms on a neighborhood by the determinant test. This contradicts the existence in Lemma~\ref{geom} of a first-order variation with nonzero class. Therefore $\Hom_C(X,X')=0$ generically. The Euler value $g_X^{\mathsf t}d_X=0$ gives the same vanishing for first extensions. This holds on a dense open subset of pairs by upper semicontinuity, as seen directly by applying Hom to the presentations. For different types the required open sets already contain the original pair. Consequently for any finite list, repetitions allowed, the independently varied bricks can be chosen with all cross extensions zero.

Now suppose an integral relation holds. Separate it into two sums with disjoint index sets and positive multiplicities. Neither side is empty since multiplication by $K$ gives a relation among nonzero nonnegative dimension vectors. Take the corresponding direct sums of presentations. The equality of $g$-vectors implies that after adjoining identity maps on projectives their domains and codomains agree on the two sides. Explicitly, add to each side the identity on the other side's domain.

For either sum let $P\to Q$ denote the common format. The map taking independent diagonal presentations followed by changes of bases in $\Aut_C(P)\times\Aut_C(Q)$ has dense image in $\Hom_C(P,Q)$. Indeed its diagonal variations cover the diagonal blocks, using also changes of bases on identity summands. On a block from $i$ to $j$ the quotient by the differential of the two base changes is
\[
 \frac{\Hom_C(P_{1i},P_{0j})}
 {u_j\Hom_C(P_{1i},P_{1j})+\Hom_C(P_{0i},P_{0j})u_i}
 \ \simeq\ \Ext_C^1(\operatorname{coker}u_i,\operatorname{coker}u_j).
\]
This follows by projecting onto the second cokernel, using projectivity and the first resolution. The groups are zero at a choice as above, also for blocks involving an identity summand. Thus the differential is surjective, giving dominance. The two dense constructible images meet, with all nonzero summands bricks of the prescribed dimensions. Their cokernels would have decompositions with disjoint lists of indecomposable dimension vectors, contrary to Krull--Schmidt.
\end{proof}

\begin{proposition}\label{smallpd}
A semibrick over $C$ whose members have projective dimension at most one contains at most $2s$ distinct dimension vectors. At most $2s$ members are open. In fact if $u$ members are rigid and there are $v$ distinct dimension vectors among its nonrigid members, then $u+2v\le2s$.
\end{proposition}
\begin{proof}
Consider a finite subfamily, keeping one member per nonrigid dimension vector. Write $G$ for the matrix of columns $g_i$, and set
\[
 L_{ij}=\delta_{ij}-\dim\Ext^1_C(M_i,M_j),\qquad
 L=G^{\mathsf t} K G,\qquad S=L+L^{\mathsf t}.
\]
Lemma~\ref{geom} applied to all direct sums with multiplicities $x_i$ gives $x^{\mathsf t} S x\ge0$ for $x_i$ nonnegative integers, hence also for nonnegative real entries by homogeneity and continuity. The off-diagonal entries are nonpositive, so replacing entries of a real vector by their absolute values can only decrease its quadratic value. Thus $S$ is positive semidefinite.

The diagonal entries are zero or two. A zero diagonal forces the entire row and column of $S$ to vanish, hence the corresponding row and column of $L$ vanish. By Lemma~\ref{gind} the $v$ corresponding columns of $G$ are independent. They belong to the radical of the form $K+K^{\mathsf t}$ restricted to the span of the columns, so $\rk S\le s-v$. On the remaining $u$ indices separate the connected blocks for negative entries. An isolated vertex has rank one. For every connected block $S_0$ of size at least two, the matrix $2I-S_0$ is irreducible nonnegative with largest eigenvalue at most two. By Perron--Frobenius its eigenvalue two, if present, is simple. Thus $\rk S\ge u/2$. This gives the inequality. Openness agrees with rigidity here by Lemma~\ref{geom}. All bounds pass to arbitrary subfamilies by finite selection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tame}, part 1]
Pass to the faithful quotient $C$ of Proposition~\ref{cofinite}. It has at most $r$ simples. Openness over $A$ implies openness over $C$, by intersecting with the closed locus of modules killed by the ideal. Likewise rigidity descends. Discard at most $8r$ members and apply Proposition~\ref{smallpd} to get all three bounds.
\end{proof}

\section{Stability, cardinalities and wide subcategories}\label{wide}
\begin{proof}[Proof of Theorem~\ref{tame}, part 2]
By part 1 only finitely many dimensions occur. Apply the homogeneity theorem now to these dimensions over the original $A$. All but finitely many members satisfy $\tau_A M\simeq M$. For any such $M$ the two Auslander--Reiten formulas give the stated vanishing in both directions and self-extension dimension one. Indeed the stable endomorphism spaces equal $k$ since $M$ is a nonprojective noninjective brick.

For each $\tau_A$-fixed member $M$ choose a minimal projective
presentation $P_1\to P_0\to M\to0$, where the indices refer to
degrees. Write $g_M=[P_0]-[P_1]$ in the basis of indecomposable
projectives. We allow arbitrary projective dimension over $A$.
The dual transpose definition gives
\[
     g_M^{\mathsf t}\dimv N
     =\dim\Hom_A(M,N)-\dim\Hom_A(N,\tau_A M).
\]
Indeed the dual of the cokernel of $\Hom_A(P_0,N)\to\Hom_A(P_1,N)$ is $\Hom_A(N,\tau_A M)$. Each of these weights vanishes on every member of $\mathcal S$. If $0\ne N\subsetneq X$ for a $\tau_A$-fixed member $X$ (allowing $X=M$), then $\Hom_A(M,N)=0$ and the weight is nonpositive. For $M=X$ it is strictly negative by inclusion. Choose a basis of the span of the fixed members' weights among those weights. Their sum is strictly negative on each such $N$ since a vector annihilated by the basis would be annihilated by $g_X$. This gives a common integral King weight \cite{King}, using the negative sign convention for proper subobjects.
\end{proof}

\begin{proof}[Maximal semibricks]
If $\mathcal S$ is finite and maximal, all its members are open by Asai \cite[Theorem~1.1]{Asai}. Thus $|\mathcal S|\le B_A$. If $\mathcal S$ is infinite, part 1 and tameness give a one-parameter family $X_t$ containing infinitely many distinct classes of $\mathcal S$. Work on a nonempty open subset of an affine line parametrizing bricks. For each $M\in\mathcal S$, the locus where either Hom between $X_t$ and $M$ is nonzero is closed and proper by the infinitely many classes on the curve. It is therefore finite. If $|\mathcal S|<|k|$ their union cannot cover the open set. A remaining point enlarges $\mathcal S$. The reverse cardinality bound follows by counting finite matrices. This also covers countable algebraically closed fields.
\end{proof}

\subsection*{Extending a prescribed finite semibrick}
Here is a relative consequence of the bound. Fix a finite
semibrick $\mathcal T$ over a tame algebra. The following are
equivalent.
\begin{enumerate}
\item Some semibrick containing $\mathcal T$ has more than $10r$
members.
\item Some finite semibrick containing $\mathcal T$ contains a
non-open member.
\item One can add $|k|$ members of a single dimension vector to
$\mathcal T$ while retaining a semibrick.
\end{enumerate}
In fact, for a finite enlargement in the second assertion, one
can add $|k|$ bricks simultaneously in each of any prescribed
finite list of irreducible representation components containing non-open members of the
enlargement. The additions can all be chosen stable at a common
integral weight, with self-extension dimension one and with
first extensions zero in both directions against every other
member of the resulting family.

Indeed the first condition implies the second by the open-member
bound. For the second use Asai's extension theorem
\cite[Corollary~1.3]{Asai} to obtain simultaneous infinite
additions in the indicated components. Retain countably many in
each. For uncountable $k$ choose in each component a tame
one-parameter family containing infinitely many retained classes.
A curve meeting that component in infinitely many such points
lies in it on its domain of definition, by closedness and
invariance under base change of the vertex spaces. Keeping the
initial countable sets, enlarge cyclically in all the families
for $|k|$ stages. At any earlier stage fewer than $|k|$ classes
have been chosen. Each excludes only finitely many points on
each curve by the Hom argument above, since the retained
infinite sets still witness properness. This proves the cardinality
assertion, including singular cardinals. For countable $k$ the
initial sets suffice. Apply Theorem~\ref{tame}(2), discarding
finitely many \emph{added} members to obtain the last assertions.
The third condition plainly implies the first.

This relative extension statement does not answer
\cite[Q32]{En}. For the empty initial family, the relationship
between finiteness of every semibrick, a uniform bound and
$E$-finiteness is already covered by Enomoto
\cite[Theorem A and its proof]{EnE}. The remaining question is
whether $E$-finiteness forces brick-finiteness, proved there
for at most two simples.

A wide subcategory is full and closed under kernels, cokernels and extensions. Its simples form a semibrick and every object has finite length internally, since a strict internal subobject decreases ambient length. Write $\Filt_A(\mathcal T)$ for objects filtered by a family $\mathcal T$, and $\mathcal N$ for finite-dimensional nilpotent $k[t]$-modules. We give the filtration argument to specify the resulting categories exactly.

\begin{lemma}\label{nil}
Suppose $B$ is a brick over a quotient $C$ of $A$, with $\pd_C B\le1$ and $\dim\Ext_C^1(B,B)=1$. Then $\Filt_C(B)$ is equivalent to $\mathcal N$. If also $\dim\Ext_A^1(B,B)=1$, inflation identifies this category with $\Filt_A(B)$.
\end{lemma}
\begin{proof}
Take a projective resolution $0\to P_1\xrightarrow{u} P_0\to B\to0$ over $C$ and choose $h:P_1\to P_0$ representing a nonzero class after projection to $B$. For a nilpotent operator $T$ on $V$ put
\[
    F(V,T)=\operatorname{coker}(u\otimes1_V+h\otimes T).
\]
The map is injective by triangularization of $T$ with diagonal zero. The snake lemma gives exactness, and the length-two Jordan block realizes the chosen nonzero class up to sign. Thus $F$ induces isomorphisms on Hom and first extensions of the unique simple. When the hypothesis over $A$ holds, inflation preserves these isomorphisms.

For clarity, an exact functor from $\mathcal N$ inducing these isomorphisms on simples induces them on all objects. Compare the long exact sequences through first extensions, first varying one argument and then the other by a short exact sequence with shorter outer terms. The sequences in the source end with a surjection on first extensions by heredity. Here Hom and first extensions in $\mathcal N$ are those over $k[t]$ by extension closure. Surjectivity of the corresponding last arrow in the target follows from commutativity and the isomorphism on the last term by induction. The two exact sequences then give isomorphisms for the middle object by a diagram chase. Full faithfulness and extension closure of the image follow, giving exactly the asserted filtered categories.
\end{proof}

\begin{proposition}\label{wideprop}
Every wide subcategory $\mathcal W$ of a tame module category has an exact decomposition
\[
       \mathcal W\simeq\mathcal W_0\oplus
                  \bigoplus_{B\in\mathcal T}\mathcal N ,
\]
with objects of finite support, where $\mathcal W_0$ is wide with finitely many simples. If $\mathcal W$ has enough projectives then it has at most $B_A$ simples.
\end{proposition}
\begin{proof}
Let $\mathcal S$ be the internal simples, and use the quotient $C$ of Proposition~\ref{cofinite}. Apart from at most $B_A$ members we have $\pd_C B\le1$ and $\dim\Ext_C^1(B,B)=1$ by Proposition~\ref{smallpd}. For any such $B$ the length-$n$ Jordan blocks in Lemma~\ref{nil} give objects $B_n$ of $\mathcal W$ with simple internal top $B$. Indeed every simple factor is $B$, and $\dim\Hom_A(B_n,B)=1$. If $P\to B$ is an internal epimorphism from an internal projective, it lifts across $B_n\to B$ for every $n$. Its lift surjects, since a proper subobject of a finite-length object with simple top lies in its unique maximal subobject. This contradicts finite length of $P$. This proves the projective assertion and completes Theorem~\ref{tame}.

For the decomposition discard also the finitely many members not fixed by $\tau_A$, and call the remainder $\mathcal T$. By part 2 and Lemma~\ref{nil} we have $\Filt_A(B)\simeq\mathcal N$ for each $B\in\mathcal T$. There are no morphisms or first extensions across the different groups of simples for the partition into these singletons and $\mathcal S\setminus\mathcal T$. The vanishings extend to filtered objects by the long exact sequences. Induction on the length then splits each object along the partition, and each factor is wide since it is a Serre subcategory internally. Take $\mathcal W_0=\Filt_A(\mathcal S\setminus\mathcal T)$.
\end{proof}

\begin{corollary}[Intervals in the wide lattice]\label{wideint}
In the notation of Proposition~\ref{wideprop}, the principal interval below $\mathcal W$ in the lattice of wide subcategories is
\[
  [0,\mathcal W]\ \simeq\
  [0,\mathcal W_0]\times 2^{\mathcal T}.
\]
In particular every wide subcategory with infinitely many simples has an infinite Boolean direct factor in its lower interval.
\end{corollary}
\begin{proof}
Wide subcategories are closed under direct summands by taking kernels of idempotents. Each object has finite support, so each subcategory is determined by its intersections with the factors. In a nonzero wide subcategory of $\mathcal N$, take the kernel of the action of $t$ on a nonzero object. It contains the unique simple as a summand, and extensions give all of $\mathcal N$. Conversely any choice of the indicated factors and any wide subcategory of $\mathcal W_0$ gives a wide subcategory.
\end{proof}

This gives one order property in the direction of \cite[Q35]{En}. The Boolean factor concerns a lower interval and imposes no finiteness on the lattice of the remaining factor.

\section{The Frobenius--Perron bound and its attainment}\label{sec:fpd}
Let $A$ be tame with $r$ simples. For a finite semibrick
$\mathcal S=\{B_1,\ldots,B_s\}$ put
\[
 E(\mathcal S)_{ij}=\dim_k\Ext^1_A(B_i,B_j),\qquad
 \operatorname{FPdim}(A)=\sup_{\mathcal S}\rho(E(\mathcal S)),
\]
where $\rho$ is the spectral radius, taken to be zero for the empty matrix.
We use the module-category invariant of \cite[Definition~2.4]{AKfp}.
Adachi and Kase prove the upper bound two under the additional assumption
of $\tau$-tilting finiteness \cite[Theorem~4.1(2)]{AKfp}.
Their proof realizes the wide category as a module category by reduction.
We work directly with extensions, so the argument also applies to wide
categories without enough projectives. For related calculations on tame
concealed and tubular algebras see \cite[Theorem~3.15]{Miyfp}.

We will use the following parameter count twice. Suppose $X$ parametrizes
modules of dimension $d$ over a tame algebra, with action matrices regular
on a finite cover by charts. If each isomorphism class occurs on a set
of dimension at most $b$ in $X$, then $\dim X\le b+d$. Indeed the modules
are covered up to isomorphism by finitely many families of dimension at
most $d$, by taking direct sums of at most $d$ indecomposables. For each
family $Y$ the locus of isomorphic pairs in $X\times Y$ is constructible
by adjoining a change-of-basis matrix and projecting. Its dimension is
at most $b+\dim Y$ by the fibre bound over $Y$. The projections to $X$
of these finitely many loci cover $X$.

\begin{proposition}\label{fpnorm}
For every finite semibrick over a tame algebra the Euclidean operator
norm satisfies $\|E(\mathcal S)\|_2\le2$. In particular the Ext-quiver
on any $m$ of its vertices has at most $2m$ arrows, counting loops and
multiplicities.
\end{proposition}
\begin{proof}
Write $E=E(\mathcal S)$. If the bound fails, nonnegativity, approximation
and scaling give an integral column $x\ge0$ with $\|Ex\|^2>4\|x\|^2$.
Set $u=Ex$ and $v=2x$. For a positive integer $N$ put
\[
 U=\bigoplus_i B_i^{Nu_i},\qquad V=\bigoplus_j B_j^{Nv_j}.
\]
Choose linear cocycle representatives as in Lemma~\ref{starlemma}.
The space $\Ext^1_A(U,V)$ of dimension $N^2u^{\mathsf t}Ev$ then
parametrizes middle terms $Z$ with polynomial action matrices.
There is a nonempty open set on which every connecting map
\[
 \Hom_A(B_i,U)\longrightarrow\Ext^1_A(B_i,V)
\]
is injective. In fact these maps are arbitrary independent matrices
of sizes $N(Ev)_i$ by $Nu_i$, and $Ev=2u$.

On this open set $V$ is the sum of the images of all maps $B_i\to Z$.
An isomorphism of middle terms therefore induces isomorphisms on both
layers, so the corresponding classes lie in the same orbit of
$\Aut_A(U)\times\Aut_A(V)$. The semibrick property bounds the orbit
dimension by $N^2(\|u\|^2+\|v\|^2)$. Since $\dim_k Z=O(N)$, the parameter
count gives $u^{\mathsf t}Ev\le\|u\|^2+\|v\|^2$ on dividing by $N^2$
and letting $N$ grow. This contradicts
$2\|Ex\|^2>\|Ex\|^2+4\|x\|^2$.
Apply the norm inequality to the indicator of any subset of vertices
and use Cauchy--Schwarz to obtain the arrow count.
\end{proof}

\begin{lemma}\label{bisoc}
Let $C$ be basic and tame with $t$ simples, $J=\rad C$ and
$B=\{c\in C:Jc=cJ=0\}$ its bimodule socle. Then $\dim_k B\le2t$.
\end{lemma}
\begin{proof}
One may remove isolated simple factors, each contributing one to both
$\dim_k B$ and $t$. Then $B\subseteq J$. Indeed a nonzero diagonal
coefficient modulo $J$ gives a unit in a primitive corner annihilated
on both sides by $J$, so the corresponding vertex is isolated.

Write $b_j=\dim_k e_jB$ for primitive vertex idempotents $e_j$ and let
$h$ count the nonzero $b_j$. In $P=C^N$ choose a submodule $L\subset B^N$
by taking an arbitrary $N$-plane in each nonzero $(e_jB)^N$.
The product of Grassmannians parametrizing the choices has dimension
$N^2(\dim_k B-h)$. The quotients $P/L$ have action matrices on the
usual affine charts. Since $L\subseteq JP$, the map $P\to P/L$ is a
projective cover. Isomorphisms of quotients lift to automorphisms of
$P$ carrying one kernel onto the other. The radical $\operatorname{Mat}_N(J^{\rm op})$ of $\End_C(P)$
annihilates $B^N$, so the action on the kernels factors through a product
of $t$ copies of $\GL_N$. Each isomorphism class thus occupies dimension
at most $tN^2$. The parameter count yields
$N^2(\dim_k B-h)\le tN^2+N\dim_k C$.
Letting $N$ grow gives $\dim_k B\le t+h\le2t$.
\end{proof}

\begin{lemma}\label{fpwide}
Let $\mathcal W$ be a wide subcategory of $\operatorname{mod} A$ and
work over the basic algebra. Put
$C=A/\bigcap_{W\in\mathcal W}\ann_A W$.
At most $10r$ internal simples of $\mathcal W$ have projective dimension
greater than one over $C$.
\end{lemma}
\begin{proof}
Assume $\mathcal W\ne0$. A finite sum of its objects is faithful over $C$,
by descending the intersection of annihilators. Thus $C$ embeds in a
finite sum of objects of $\mathcal W$ by evaluation on a basis. The
injective $I=DC$ is a quotient of some $C^n$, and the epimorphism extends
by injectivity to give $W\twoheadrightarrow I$ with $W\in\mathcal W$.

First consider the internal simples $M$ with $\Hom_C(I,M)\ne0$. For
each in a finite selection choose a nonzero map $f_M:I\to M$ killed
under precomposition by $R=\rad\End_C(I)$, using nilpotence. The joint
map $I/RI\to\bigoplus M$ is surjective. Indeed after precomposition
with $W\twoheadrightarrow I$ its image is a subobject in $\mathcal W$
of a sum of distinct internal simples, projecting onto each of them.
Under $DI=C_C$, the elements of $R$ dualize to left multiplications
by elements of $J=\rad C$. Thus $D(I/RI)=\{c\in C:Jc=0\}$, whose
right socle consists of those $c$ with $cJ=0$ as well.
Hence the dimension of the top of $I/RI$ is the dimension of the
bimodule socle of $C$, at most $2r$ by Lemma~\ref{bisoc}.
This bounds the size of the selection.

For all other internal simples $M$ we have $\Hom_C(Q,M)=0$ for every
indecomposable summand $Q$ of $I/\soc I$. The number of summands with
multiplicity is bounded by
\[
 \dim_k\soc(I/\soc I)=
 \sum_{i,j}\dim_k\Ext_C^1(S_i,S_j)\le2r ,
\]
where the $S_i$ are the simples of $C$. The equality follows by applying
$\Hom_C(S_i,-)$ to the socle sequence, since $\soc I=\bigoplus_j S_j$.
The inequality is Proposition~\ref{fpnorm} for $C$. By
Lemma~\ref{starlemma} each $Q$ has $\Ext_C^1(M,Q)\ne0$ for at most
four of these $M$. Outside the resulting exceptions,
$\Ext_C^2(M,\soc I)=0$ by dimension shifting. A minimal projective
resolution gives $\pd_C M\le1$.
\end{proof}

\begin{theorem}\label{fpmax}
For tame algebras with $r\ge1$ simples, $\operatorname{FPdim}(A)\le2$
and the supremum is attained on a semibrick of size at most $32r$.
Only finitely many values occur for fixed $r$, in all characteristics
combined. Each value is an algebraic integer of degree at most $32r$.
\end{theorem}
\begin{proof}
Pass to the basic algebra, which preserves the Ext-matrices.
Take a nonempty finite semibrick $\mathcal S$ and use
$\mathcal W=\Filt_A(\mathcal S)$ in Lemma~\ref{fpwide}. Its internal
simples are precisely $\mathcal S$ by the semibrick--wide correspondence
\cite[Proposition~2.2]{AKfp}. All first extensions between them are the
same over $A$ and $C$, since their middle terms belong to $\mathcal W$.
Using the annihilator of $\mathcal W$ here is essential to this argument.

Call the at most $10r$ members of projective dimension greater than one
over $C$ exceptional. Among the others, at most $2r$ are rigid by
Proposition~\ref{smallpd}. Each remaining member has a single loop
and no arrows to or from any other nonexceptional member, by
Lemma~\ref{geom} and the zero-diagonal argument in
Proposition~\ref{smallpd}.

In a strongly connected component of size at least two let $e$ count
exceptional vertices and $p$ count nonexceptional vertices with a loop.
Each of the latter needs an incoming and an outgoing arrow to exceptional
vertices, besides its loop. On these $e+p$ vertices there are therefore
at least $3p$ arrows. Proposition~\ref{fpnorm} yields
$3p\le2(e+p)$, so the component has at most $3e+2r\le32r$ vertices.

The spectral radius of a matrix is the maximum of those of its strongly
connected diagonal blocks. Each block here is the Ext-matrix of a
subsemibrick, has entries in $\{0,1,2\}$ and has spectral radius at most
two by Proposition~\ref{fpnorm}. There are only finitely many such
matrices of order at most $32r$. Their spectral radii are eigenvalues
by Perron--Frobenius, proving all claims.
\end{proof}

In particular, if $\operatorname{FPdim}(A)<2$, then
$\operatorname{FPdim}(A)\le2-4^{1-32r}$.
Indeed for a maximizing matrix $E$ of order $m\le32r$,
$1\le|\det(2I-E)|\le (2-\rho(E))4^{m-1}$.

\begin{corollary}\label{uniformwide}
In Proposition~\ref{wideprop} one can take $\mathcal W_0$ with at most $92r$ simples. For any semibrick of $A$ there exists an integral weight for which all but at most $27r$ members are stable.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{fpwide} to $\mathcal W$ and let $C$ be its faithful quotient. There are at most $10r$ exceptional simples there. Each such simple has at most four incoming and four outgoing neighbours by Proposition~\ref{fpnorm}, applied on finite subsets to bound squared row and column norms. Among the nonexceptional simples, at most $2r$ are rigid. Every other nonexceptional simple outside those neighbourhoods has just its one loop and no cross extensions, as in the proof of Theorem~\ref{fpmax}. First extensions between internal simples coincide over $C$ and $A$. Lemma~\ref{nil} therefore splits off one copy of $\mathcal N$ for each such simple as in Proposition~\ref{wideprop}. The remaining count is at most $9\cdot10r+2r$.

For the weight assertion return to $C=A/\ann_A(\mathcal S)$, where the annihilator means the intersection for the family itself. Outside at most $10r$ members there remains a family $\mathcal R$ of projective dimension at most one over $C$ with first-extension matrix equal to the identity. This follows from Propositions~\ref{cofinite} and \ref{smallpd}, using the zero-diagonal argument there for every pair. There are at most $r$ distinct dimension vectors in $\mathcal R$. If it is empty take the zero weight. Otherwise take the sum $\theta$ of a basis selected among the $C$-presentation vectors $g_N$ for $N\in\mathcal R$, extending by zeros to the missing vertices of $A$. Each $g_N$ vanishes on the family and is nonpositive on every proper subobject of a member by the Euler formula and Hom-orthogonality. Thus every member is $\theta$-semistable.

The semistable objects in $\operatorname{mod}C$ form a wide category, with stable objects as its simples. Indeed the image of a morphism has both nonnegative and nonpositive weight as a quotient and a subobject respectively. Its kernel and cokernel consequently have weight zero and are semistable, and extension closure follows by intersecting with the first term. For each nonstable $M\in\mathcal R$ choose a proper stable quotient $X_M$ in this category. Every $g_N$ is nonnegative on $X_M$, hence vanishes there by the basis choice. For $N\ne M$ in $\mathcal R$, $\Ext_C^1(N,X_M)=0$ since $\pd_C N\le1$ and $\Ext_C^1(N,M)=0$. Thus $\Hom_C(N,X_M)=0$. In particular the $X_M$ are distinct up to isomorphism. Also $\Hom_C(X_M,N)=0$ for all $N\in\mathcal R$, by precomposition with the proper quotient.

Pass to the faithful quotient $D'$ for the semistable category. By Lemma~\ref{fpwide} at most $10r$ of the $X_M$ have projective dimension greater than one over $D'$. For the others the Euler formula shows that $\dim\Ext^1_{D'}(X_M,N)$ depends only on $\dimv N$ for $N\in\mathcal R$. If $\dimv M$ occurs at least six times, five choices $N\ne M$ are available and the dual of Lemma~\ref{starlemma} forces this common value to be zero. Applying $\Hom_{D'}(X_M,-)$ to $M\twoheadrightarrow X_M$ now gives rigidity of $X_M$ over $D'$. At most $2r$ such stable quotients occur by Proposition~\ref{smallpd}. The dimension vectors occurring at most five times contribute at most $5r$ members of $\mathcal R$. Including the original exclusions gives $(10+10+2+5)r$.
\end{proof}

The quantitative statements here do not bound the number of nonfixed points of $\tau_A$. The common weight may differ from the one in Section~\ref{wide}.

\section{Beyond bricks and over arbitrary fields}\label{otherfields}
For a family of modules, Hom-orthogonality below only concerns different members. We now drop the restriction on endomorphism rings for the wildness test.

\begin{theorem}\label{indec}
Suppose $A$ is basic and tame over an algebraically closed field. A family of pairwise Hom-orthogonal nonzero rigid modules has at most $11r$ members, even without assuming they are bricks. Over an arbitrary field $k_0$, if a finite-dimensional algebra $A_0$ has an infinite family of this kind, then $\overline{k_0}\otimes_{k_0}A_0$ is wild.
\end{theorem}
\begin{proof}
Take one indecomposable summand of each module. The summands retain both rigidity and orthogonality. Lemma~\ref{starlemma} works for pairwise Hom-orthogonal indecomposable leaves as follows. Write $E_i=\End_A(M_i)$. Choose $\xi_i$ killed on both sides by $\rad E$ and $\rad E_i$. These two actions commute, and the ideal generated by them in $E\otimes E_i^{\mathrm{op}}$ is nilpotent, so this is possible. On the quotient the induced morphisms now have diagonal blocks of matrices over $E_i$.
 Reduce each of these blocks modulo its radical as well as the centre block modulo $\rad E$. The extension identities still give the star equations. The kernel on endomorphisms is triangular with nilpotent ideals on both diagonal blocks, hence nilpotent. Scalar diagonal lifts again give surjectivity.

We first produce a subfamily of at most $r$ chosen indecomposables whose common annihilator equals that of the whole chosen family. Let $T,S$ be the unions of their top and socle supports. Each vertex in $T\cap S$ belongs in top or socle to just one member, by Hom-orthogonality. Set aside those members. For the rest, if nonempty, pass to their faithful quotient $C$. Their new top and socle supports $T',S'$ are disjoint and have total size at most $r-|T\cap S|$. In the notation of Lemma~\ref{bisoc}, the bimodule socle $B$ is supported in $e_{S'}Ce_{T'}$. Indeed $BJ=JB=0$ for $J=\rad C$, so every element of $B$
acts from the top of each member to its socle. All other vertex
blocks of $B$ therefore annihilate the family and vanish by faithfulness. There are no isolated simple factors. The proof of that lemma gives
$\dim B\le |T'|+|S'|$: only the factors indexed by $T'$ act on the kernels and at most $|S'|$ Grassmannians are needed. Every nonzero ideal meets $B$ since it contains a simple subbimodule. Thus at most $\dim B$ members suffice to separate $B$, by descending intersections of kernels. They are faithful together over $C$. Restoring the members set aside proves the assertion.

Over the faithful quotient of the original chosen family, remove this subfamily of size at most $r$. Finite direct sums of members of the removed subfamily still surject onto all $I_i$ by faithfulness, as in Proposition~\ref{cofinite}. Every map from $I_i$ to a remaining member $M$ is zero, since
it becomes zero after precomposition with such an epimorphism,
by Hom-orthogonality. This uses no restriction on $\End(M)$. Use the extended star argument on the summands of $I_i/S_i$ as before. At most $8r$ more members need be discarded for projective dimension at most one.

For a finite selection from the remaining modules use the matrix argument of Proposition~\ref{smallpd}, now with
\[
       L_{ij}=\dim\Hom_C(M_i,M_j)-\dim\Ext_C^1(M_i,M_j).
\]
The diagonal entries are strictly positive by rigidity and the off-diagonal entries are nonpositive. The same argument with direct sums gives positive semidefiniteness of $L+L^{\mathsf t}$. A positive diagonal congruence normalizes its diagonal to two, preserving rank and off-diagonal signs. The connected-block estimate again gives at most $2r$ members. This proves the bound.

Finally scalar extension to $\overline{k_0}$ commutes with Hom and first extensions by base change of a finite projective presentation and the next term in a resolution. We only require a resolution by finitely generated projectives, with no bound on its length. Choose one indecomposable summand after this extension in each member. The preceding result and the dichotomy give wildness after base change. No separability of division endomorphism rings is needed. We make no descent claim for the embedding.
\end{proof}

The dimension-vector conclusion for arbitrary semibricks does require a Schur-type restriction. On the tame two-arrow Kronecker quiver choose distinct $\lambda_n$ and the indecomposable pencils $(1,J_n(\lambda_n))$. They are mutually Hom-orthogonal with unbounded dimensions, but have nonzero self-extensions and, for $n>1$, nonscalar endomorphisms.

\section{A sharp bound at Loewy length two}\label{sec:sharp-loewy}

Here $k$ is algebraically closed, of arbitrary characteristic. A
semibrick may have members of any Loewy length. We bound just the
rigid members annihilated by the square of the radical.

\begin{lemma}\label{lem:sharp-hereditary}
Let $H=kQ$ for a connected acyclic Dynkin or Euclidean quiver on
$v$ vertices. The maximum cardinality of a semibrick of rigid
$H$-modules is $v+1$ in types $\widetilde D$ and $\widetilde E$,
and $v$ otherwise.
\end{lemma}
\begin{proof}
It suffices to bound a finite family, with dimension vectors
$d_1,\ldots,d_s$. Write $\chi$ for the Euler form of $Q$. The matrix
\[
 G_{ij}=\chi(d_i,d_j)+\chi(d_j,d_i)
\]
is positive semidefinite. Its diagonal entries are $2$, and its
off-diagonal entries are nonpositive by Hom-orthogonality. Separate
the indices into the connected components of the graph of strictly
negative entries. On each singular block $G_0$ the matrix $2I-G_0$
is nonnegative and irreducible with largest eigenvalue $2$.
Perron--Frobenius gives nullity one and a strictly positive null
vector for $G_0$. The corresponding positive linear combination of
the $d_i$ lies in the radical of the symmetrized Euler form, as it
has square zero for that form.

In Dynkin type such a nonzero combination is impossible, so
$s=\operatorname{rank}G\le v$. In Euclidean type the radical is
spanned by the positive null root $\delta$, and
$\operatorname{rank}G\le v-1$. With at most one singular block this
gives $s\le v$. Otherwise, for each $i$ choose a singular block not
containing $i$. For any $j$ in this block both $\chi(d_i,d_j)$ and
$\chi(d_j,d_i)$ vanish, since they are nonpositive and sum to zero.
The positive combination for this block is a positive multiple of
$\delta$. It follows that $\chi(\delta,d_i)=0$ for every $i$.

Thus all members are regular by the defect criterion. We use the
classical description of the regular category as a sum of serial
tubes, recalled in \cite[\S3, pp.~3--5]{LLSS}. A homogeneous tube
contributes nothing since its indecomposables have dimension vectors
proportional to $\delta$ and hence Euler square zero. In a tube of
rank $p>1$, at most $p$ objects can occur. Indeed two objects with
the same regular socle lie on the same ray and one embeds in the
other. The nonhomogeneous ranks are given by the following table,
omitting any entries equal to one
\cite[\S\S5.2--5.6]{LLAD}. For the tree diagrams, the ranks are
independent of orientation since sink reflections induce equivalences
on the regular categories \cite[\S3, Lemma~6 and preceding discussion]{LLSS}.
\[
\begin{array}{c|ccccc}
 Q &\widetilde A_{p,q}&\widetilde D_n&\widetilde E_6&
       \widetilde E_7&\widetilde E_8\\ \hline
 v &p+q&n+1&7&8&9\\
 \text{ranks}&p,q&2,2,n-2&2,3,3&2,3,4&2,3,5
\end{array}
\]
Their sum is at most $v$ in type $\widetilde A$ and is $v+1$ in
the remaining Euclidean types. The vertex simples give $v$ rigid
bricks in all types. For $\widetilde D$ and $\widetilde E$, take
all the quasi-simples of the nonhomogeneous tubes. These are
pairwise Hom-orthogonal simples of the regular category and are
rigid because the translate of each is a different quasi-simple.
\end{proof}

\begin{theorem}\label{thm:sharp-loewy}
Let $A$ be a finite-dimensional $k$-algebra with $r$ simple modules
up to isomorphism. If $A$ is not strictly wild, every semibrick
contains at most
\[
                 r+\left\lfloor r/5\right\rfloor
\]
rigid members of Loewy length at most two. For each $r\ge1$ equality
is possible already for an algebra with radical square zero of
finite or tame representation type.
\end{theorem}
\begin{proof}
Pass to a basic algebra. Keep only the members to be counted and
set aside the $s$ simple members. For the remaining family let
$T$ be the union of the supports of the tops and $S$ the union of
the supports of the socles. These sets are disjoint. Indeed a simple
in their intersection would give a composite
$M\twoheadrightarrow L\hookrightarrow N$ which is nonzero and, if
$M=N$, is a nonunit. Neither set contains any of the $s$ simple
members, again by orthogonality.

There is a single hereditary quotient for this whole family. First
kill $(\operatorname{rad}A)^2$, then retain only the vertices of
$T\cup S$ and the arrows from $T$ to $S$. A vertex outside $T$
has its entire space in the radical, so all outgoing arrows there
act by zero. Arrow images lie in the socle, so can only occur at
vertices in $S$. These observations also show that all spaces
outside $T\cup S$ vanish. No paths of length two remain, so the
quotient is a path algebra. Inflation is fully faithful and injects
first extensions since any splitting between quotient modules
descends. Thus the family is still a semibrick of rigid modules
over this quotient.

Each connected component is Dynkin or Euclidean, as a wild
hereditary path algebra is strictly wild
\cite[Lemma~8.2 and Theorem~8.4]{LLCB} and strict wildness ascends
along quotient maps. An indecomposable is supported on one component.
By Lemma~\ref{lem:sharp-hereditary} the total count including the
simple members is at most $s+|T|+|S|+b$, where $b$ counts components
of types $\widetilde D,\widetilde E$. Each such component has at
least five vertices. Since $s+|T|+|S|\le r$, this proves the claim.

For sharpness take the disjoint union of $\lfloor r/5\rfloor$
copies of the four-leaf star $\widetilde D_4$ oriented outwards,
and $r-5\lfloor r/5\rfloor$ isolated vertices. In each star take
the six representations supported on the centre and a pair of
leaves, with one-dimensional nonzero spaces and identity maps on
the two active arrows. An endomorphism is scalar. A map between
different pairs vanishes at the centre by an arrow to a leaf
present only in the target, hence is zero everywhere. The Euler
square of each vector is $3-2=1$, proving rigidity. Add the simples
at the isolated vertices to obtain equality.
\end{proof}

\section{Rigid members of Loewy length at most three}\label{sec:three}

\begin{theorem}\label{thm:seven}
Let $A$ be tame with $r$ simple modules up to isomorphism. Every
semibrick contains at most $7r$ rigid members of Loewy length at most
three.
\end{theorem}
\begin{proof}
Pass to a basic algebra and select the members to be counted.
Set aside the $z$ simple ones. If the remaining family $\mathcal U$
is nonempty, pass to its faithful quotient
$C=A/\bigcap_{U\in\mathcal U}\ann_A U$.
It is tame with at most $r$ simples, its radical $J$ satisfies
$J^3=0$, and rigidity persists by inflation of extensions.
Let $T,S$ be the unions of the supports of the tops and socles
of members of $\mathcal U$, respectively. They are disjoint by
composition from top to socle, and $|T|+|S|\le r-z$ by orthogonality
to the simples set aside.

For $j\notin T$ we have $e_jU\subseteq JU$ for every $U$, so
$J^2e_j=0$ by faithfulness. The image of any arrow starting at $j$
lies in $J^2U\subseteq\soc U$, hence that arrow ends in $S$.
Here and below each arrow acts nontrivially on some member by
faithfulness. Count the arrows, with multiplicity, in three classes
\[
 b:\ T\longrightarrow S^c,\qquad
 c:\ T^c\longrightarrow S,\qquad
 d:\ T\longrightarrow S .
\]
Thus $b+c+d\le 2r$ by tameness of the separated quiver of $C/J^2$.
Write $t'$ for the number of vertices of $T$ with an incoming
arrow, and $s'$ for the number of vertices of $S$ with an outgoing
arrow. Then $t',s'\le d$. Indeed a nonzero image at a vertex
of $T$ lies in the radical and has zero intersection with the
socle. Some outgoing arrow is nonzero on this image and lands in
$J^2U$, so its target lies in $S$. Duality gives the other inequality.

Discard at most $4t'$ members to have $\Ext^1_C(M,S_j)=0$ for
$j\in T$ on all remaining $M$, using Lemma~\ref{starlemma} and
$\Hom_C(S_j,M)=0$. A vertex with no incoming arrow has injective
simple. Thus $P_1$ in a minimal projective presentation of any
remaining $M$ is generated outside $T$.

Put $I_i=D(e_iC)$ and $R_i=I_i/S_i=D(e_iJ)$. Each $R_i$ has
zero Hom to every member of $\mathcal U$. Indeed faithfulness
embeds $C$ in a finite direct sum of members, so injectivity
makes $I_i$ a quotient of a finite such sum, by extending maps
$C\to I_i$ with images generating $I_i$. Passing to $R_i$ kills
the socle of each summand. A map $U/\soc U\to M$ must be zero
by the semibrick property, including when $U=M$.

The number of indecomposable summands of the $R_i$ with support
meeting $T^c$, counted with multiplicities, is at most
\[
  \sum_i\sum_{j\notin T}\dim e_jR_i
  =\sum_i\sum_{j\notin T}\dim e_iJe_j=c ,
\]
since $J^2e_j=0$ for $j\notin T$. By Lemma~\ref{starlemma} we
can discard at most $4c$ further members to kill first extensions
from the rest to these summands. For any summand $Q$ supported
in $T$ we already have $\Hom_C(P_1,Q)=0$. Therefore
$\Ext^2_C(M,S_i)\simeq\Ext^1_C(M,R_i)=0$ for all $i$, giving
$\pd_C M\le1$. Proposition~\ref{smallpd} bounds the number left
by $2r$.

The argument and its dual give
$|\mathcal U|\le 2r+4\min(t'+c,s'+b)$. Hence
\[
 z+|\mathcal U|\le z+2r+2\big(\min(2d,r-z)+2r-d\big)
 \le 7r ,
\]
where $\min(2d,r-z)\le d+(r-z)/2$.
\end{proof}

\begin{example}[Eight rigid members on six vertices]\label{ex:fourarms}
The sharp bound at Loewy length two fails at length three, even
for a tubular canonical algebra. Take four arms
$0\xrightarrow{a_i} i\xrightarrow{b_i}\infty$, $1\le i\le4$.
Write $p_i=b_ia_i$ and impose
\[
 p_3=p_1+p_2,\qquad p_4=p_1+\lambda p_2,\qquad
 \lambda\in k\setminus\{0,1\}.
\]
This is the tame canonical algebra of type $(2,2,2,2)$
\cite[Example~2.10 and Figure~1]{DIthree}, up to signs of arrows.

Take the four internal simples and four thin modules $X_i$.
For $X_i$, choose a nonzero scalar pair $(p_1,p_2)$ on the line
$p_i=0$. Only $p_i$ vanishes. Omit vertex $i$, put $k$ at each
remaining vertex, and set $a_j=1$, $b_j=p_j$ on the active arms.
Each $X_i$ is a brick by connectedness, and it is Hom-orthogonal
to the internal simples. Between distinct $X_i,X_j$, the arms
present at just one end force both endpoint maps to vanish, hence
the entire morphism vanishes. For $X_i$ the six active arrow
entries have two independent linearized relations. Indeed the
three active products vary freely before imposing the relations,
and their allowed values form a line. Thus the tangent dimension
is four, equal to the orbit dimension $5-1$. The block description
of first extensions proves rigidity. The internal simples are
rigid since there are no loops.

Taking disjoint copies and
isolated vertices gives the lower bound $r+2\lfloor r/6\rfloor$
for the extremal problem at length three.
\end{example}

\begin{proposition}\label{prop:tubulartop}
Eight is the maximum number of rigid members in any semibrick
of the algebra in Example~\ref{ex:fourarms}.
\end{proposition}
\begin{proof}
Write $\Lambda$ for this algebra. For a dimension vector $m$ set
\[
 \partial(m)=m_0-m_\infty,\qquad
 t(m)=\tfrac12\bigg(\sum_{i=1}^4m_i-m_0-m_\infty\bigg),
\]
\[
 v(m)_i=m_i-\tfrac12(m_0+m_\infty)\quad(1\le i\le4).
\]
We first check the homological signs for a brick $M$ of vector $m$.
They are
\[
 \partial(m)\le0\ \Longrightarrow\ \pd_\Lambda M\le1,\qquad
 \partial(m)\ge0\ \Longrightarrow\ \operatorname{id}_\Lambda M\le1 ,
\]
where $\operatorname{id}$ denotes injective dimension.
The internal simples satisfy both by the resolution below and
its dual. For any other brick, at each arm $a_i$ is surjective or
$b_i$ is injective, since a nonzero map
$\operatorname{coker}a_i\to\ker b_i$ would give a nonscalar
endomorphism. Partition the arms into $I$ and its complement so
that $a_i$ is surjective on $I$ and $b_i$ is injective elsewhere.

Decompose the Kronecker pair $(p_1,p_2)$ into two parts $X,Y$.
Put in $X$ all blocks of dimension $(n+1,n)$ and all regular blocks
at the exceptional labels where $p_i$ is singular for $i\in I$.
Put the other blocks in $Y$. For $i\in I$ we have
$\ker a_i\subseteq\ker p_i\subseteq X_0$, so the arm space
$M_0/\ker a_i$ inherits the decomposition. For $j\notin I$ we have
$\im b_j\supseteq\im p_j\supseteq X_\infty$, so the arm space
$\im b_j$ does too. In each case both arrows respect the splitting.
Thus one of $X,Y$ is zero. If $\partial(m)\le0$ there are no blocks
of dimension $(n+1,n)$, so $p_1+z p_2$ is injective over $k(z)$.

For clarity, the projective resolution used here has terms
\[
 F_2=P_\infty\otimes M_0^{\oplus2},\quad
 F_1=\bigoplus_{\alpha:i\to j} P_j\otimes M_i,\quad
 F_0=\bigoplus_i P_i\otimes M_i,
 \qquad P_i=\Lambda e_i .
\]
The map to $F_0$ sends $u\otimes x$ on arrow $\alpha$ to
$u\alpha\otimes x-u\otimes\alpha x$. Each relation gives the
map to $F_1$ by replacing the path $b_i a_i$ with
$b_i\otimes x$ on $a_i$ and $e_\infty\otimes a_i x$ on $b_i$.
The map to $F_0$ has cokernel $M$ by reduction of paths.
The relation map has image in its kernel and is injective by
the components on $a_3,a_4$. Exactness in the middle follows by
counting dimensions, using $\dim P_0=7$, $\dim P_i=2$ on the
arms and $\dim P_\infty=1$.

Thus second extensions to simples vanish except possibly to
$S_\infty$, and $D\Ext^2_\Lambda(M,S_\infty)$ consists of pairs
$(x,y)\in M_0^{\oplus2}$ satisfying
\[
 a_1(x+y)=0,\qquad a_2(x+\lambda y)=0,\qquad
 a_3x=0,\qquad a_4y=0.
\]
Writing $u=x+y$ and $w=x+\lambda y$, composition with the $b_i$
gives $p_1u=p_2w=0$ and $p_1w=\lambda p_2u$.
Hence $(p_1+z p_2)(u-z w/\lambda)=0$.
For $\partial(m)\le0$ generic injectivity forces $u=w=0$,
and then $x=y=0$ since $\lambda\ne1$.
This proves the projective assertion. Reversing the arms and
exchanging the endpoints gives the dual one.

The same resolution gives the Euler form
\[
 \chi(m,n)=v(m)\cdot v(n)+t(m)\partial(n)-\partial(m)t(n).
\]
For a rigid brick, $\|v(m)\|^2=1$ by the homological signs.
If either endpoint simple belongs to the selected rigid family,
the other members vanish at that vertex by orthogonality,
so the four-leaf star bounds their number by six.
Otherwise $t(m)\ge0$ for each member. Indeed
$\sum_i v(m)_i\ge-2$ suffices if $m_0+m_\infty\ge2$,
and the smaller cases follow directly.

For distinct members $M,N$ we claim $v(m)\cdot v(n)\le0$.
If both second extension spaces vanish, add the Euler pairings
in both orders. If $\Ext^2_\Lambda(M,N)\ne0$, then
$\partial(m)>0>\partial(n)$ by the signs already proved.
The reverse second extension vanishes, so
\[
 0\ge\chi(n,m)
 =v(m)\cdot v(n)+t(n)\partial(m)-\partial(n)t(m)
 \ge v(m)\cdot v(n).
\]
Interchanging $M,N$ covers the other case.
The Gram matrix of any finite selection therefore has diagonal one,
nonpositive off-diagonal entries and rank at most four.
The connected-block argument of Proposition~\ref{smallpd}
bounds its size by eight.
\end{proof}

\section{A wild algebra without strict wildness}
For the next four sections assume $\operatorname{char} k=0$. We construct the example of Theorem~\ref{main}. Its number of simples and its Loewy length are minimal for this separation. Indeed Theorem~\ref{thm:sharp-loewy} treats radical square zero, and over a basic local algebra only the simple is a brick, by composition from top to socle.

Use two vertices $1,2$, two arrows $a,b:1\to2$, and loops $f_i$ at $1$ and $g_i$ at $2$ for $1\le i\le3$. Products act from right to left. Define
\[
 P_1=\begin{pmatrix}1&8\\0&5\end{pmatrix},\qquad
 P_2=\begin{pmatrix}9&8\\5&5\end{pmatrix},\qquad
 P_3=\begin{pmatrix}2&0\\1&2\end{pmatrix}.
\]
The relations of $A$ are
\begin{equation}\label{rel}
 f_i f_j=g_i g_j=0,\qquad
 \binom{a f_i}{b f_i}=g_i P_i\binom{a}{b},\qquad g_3 b=0 .
\end{equation}
In the middle equality $g_i$ acts on both entries. We call the last relation the pin. Every cubic path vanishes by moving past the crossing arrow. In degree two the six middle equations eliminate $af_i,bf_i$, and the pin eliminates $g_3b$. The five remaining paths $g_1a,g_1b,g_2a,g_2b,g_3a$ are independent. This gives dimension $2+8+5=15$.

The quotient supported at $1$ has three loops with square-zero radical, so it is wild. Explicitly send $(V;S,T)$ to $V\oplus V$ with loops from the first copy to the second given by $1,S,T$ and zero on the second. Morphisms are matrices $\left(\begin{smallmatrix}u&0\\v&u\end{smallmatrix}\right)$ with $u$ intertwining both operators and $v$ arbitrary. Invertibility is detected by $u$ and the kernel of the map to $u$ is square-zero. This preserves indecomposability and reflects isomorphism, and the displayed construction uses two free copies on the right.

Let $\Ka$ be the category of representations of the Kronecker pair $(a,b)$. Write $P_iR$ for the change of arrows on $R$ by $P_i$. On the regular parameter $z=b/a$ the changes act as
\begin{equation}\label{maps}
 \alpha(z)=\frac{5z}{1+8z},\qquad \beta(z)=\alpha(z+1),\qquad
 \gamma(z)=z+\tfrac12 .
\end{equation}
Thus $(f_i,g_i)$ is a morphism $P_iR\to R$.

\section{Reduction to regular pencils}
We recall the parts of Kronecker canonical form used here \cite{Kr}. The indecomposables have dimensions $(d,d+1)$, $(d+1,d)$ or $(d,d)$, called preprojective, preinjective and regular, respectively. In the last case they are $(1,J_d(z))$ or $(J_d(0),1)$ at infinity. The first two types are fixed up to isomorphism by every invertible arrow change. Such a change moves a regular label by the corresponding projective map and preserves block size, since the new local parameter has invertible linear term.

Distinct regular labels have zero Hom in both directions, whereas any two blocks at the same label admit a nonzero map. These facts follow from the Jordan description. The hereditary Euler pairing is
$\langle(r,s),(u,v)\rangle=ru+sv-2rv$. It shows that every preprojective maps nontrivially to every nonzero regular and every nonzero regular maps nontrivially to every preinjective. Disjoint regular spectra give zero $\Ext^1_{\Ka}$ in both directions.

\begin{lemma}\label{reg}
If a brick has some nonzero loop, its underlying pencil is $R=X\oplus Y$ with $X,Y$ nonzero regular of disjoint spectra. The sum of loop images and the simultaneous kernel of the loops both equal $Y$. The only data left are maps $P_i X\to Y$ satisfying the pin. Endomorphisms are exactly the endomorphisms of the two pencils commuting with these maps.
\end{lemma}
\begin{proof}
Let $B$ be the pair of sums of images and $C$ the pair of common kernels, taken at the respective vertices. Both are Kronecker subrepresentations by \eqref{rel} and invertibility of the $P_i$, and $B\subseteq C$. Any Kronecker map $R/B\to C$ gives an $A$-endomorphism by projection and inclusion. It annihilates $B\ne0$ and must vanish. Thus for $D=B,C$ we have $\Hom_{\Ka}(R/D,D)=0$.

The loops induce maps $P_i(R/D)\to D$. No nonzero block of any such map involves a preprojective or preinjective at either end. For the domain this follows because its isomorphism class is then fixed by $P_i$, and for the target apply $P_i^{-1}$. For $D=B$, the images generate $B$ at both vertices, so $B$ is regular. Consequently $R/B$ has no preprojective summand. For $D=C$, the induced maps have common kernel zero at both vertices, so $R/C$ is regular and $C$ has no preinjective summand. The additive defect $\dim R_1-\dim R_2$ is therefore both nonnegative and nonpositive. This forces all four terms to be regular.

Now $X=R/B$ and $Y=B$ have disjoint spectra, and $R$ splits as a pencil. Since $C$ contains $Y$, we get $C=Y\oplus(C\cap X)$. A nonzero regular summand $C\cap X$ of $C$ would have a label in $X$ by its inclusion, contradicting $\Hom_{\Ka}(X,C)=0$. Finally there are no off-diagonal morphisms between $X$ and $Y$.
\end{proof}

\section{The graph of a brick}\label{graph}
Use separate vertices $X_x$ and $Y_y$ for the primary components. The only possible edges are
\[
 X_x\longrightarrow Y_{\alpha(x)},\qquad
 X_x\longrightarrow Y_{\beta(x)},\qquad
 X_0\longrightarrow Y_{1/2}.
\]
Indeed $g_3 b=0$ kills $g_3$ on every block except at zero, and then the two equations in \eqref{rel} also kill $f_3$ on those blocks, since a regular pencil has zero joint kernel. At zero the third map factors through the simple regular quotient on the source side and into the simple regular socle on the target side, allowing multiplicities. This follows by writing $a=1$ on both sides, when $f_3=2g_3$, $g_3 Z_X=0$ and $(Z_Y-1/2)g_3=0$ with $Z=b$.

Keep edges carrying nonzero maps. The graph is connected since otherwise projection onto a component gives a nontrivial idempotent. Before adding the third edge, the graph consists of subpaths of the orbits of translation by one, and a possible double edge at $x=\infty$. Indeed the two neighbors of $Y_{\alpha(x)}$ are $X_x$ and $X_{x-1}$. The special edge joins different orbits. At $X_0$ the first edge is forbidden because $\alpha(0)=0$ and the two spectra are disjoint. Similarly at $Y_{1/2}$ the first edge is forbidden because $\alpha(1/2)=1/2$. Thus the extra edge connects endpoints. Every finite connected support is a path or a pair with parallel edges.

\begin{lemma}\label{thin}
On a path the regular blocks of a brick are simple, of multiplicity one at each occupied vertex. On the parallel pair the pencil is semisimple at each label and the edge data reduce to an ordinary Kronecker representation.
\end{lemma}
\begin{proof}
On a path choose at one label a projective coordinate vanishing there. Transport the coordinate along each ordinary edge by the inverse change of parameter in the forward direction and by the change itself in the reverse direction. At the third edge take independent vanishing coordinates on the two sides.
 Evaluation on Jordan blocks gives a nilpotent pencil endomorphism commuting with all the maps. To see this in local charts, normalize the invertible arrow at both ends to $1$. For a change $z\mapsto(r+sz)/(p+qz)$ one has
\begin{equation}\label{transport}
 f=g(p+qZ_X),\qquad Z_Yg=g(r+sZ_X)(p+qZ_X)^{-1}.
\end{equation}
At a pole change the target chart first. The third edge kills both local parameters. Any nonsimple block gives a nonzero nilpotent endomorphism, impossible for a brick. The remaining data are ordinary vector spaces and linear maps on a path. Its indecomposables are intervals by the type $A$ classification \cite{Gab}, proving the multiplicity assertion.

For the pair at infinity use $u=1/z$ on the source and $1/\alpha^{-1}(z)$ on the target. The two changes are $u$ and $u/(1+u)$. If the largest Jordan size is $N>1$, the $(N-1)$st powers of these changes agree modulo $u^N$. They again give a nonzero nilpotent endomorphism by \eqref{transport}. Thus only the two ordinary arrow matrices remain.
\end{proof}

\begin{proposition}\label{families}
In each dimension vector the bricks have a finite cover by individual isomorphism classes and rational one-parameter families. In particular $A$ is not strictly wild.
\end{proposition}
\begin{proof}
Bricks with zero loops and the parallel pair are covered by Kronecker canonical form. On paths all nonzero edge scalars can be normalized successively. Paths containing the third edge have fixed labels. In every other path one label determines all others by rational maps. For fixed dimension there are finitely many choices of length, starting side and edge types. Avoiding coincidences and forbidden overlaps gives constructible subsets of $\PP^1$. In each chart \eqref{transport} gives rational matrices. Poles can be handled in other charts or as individual points. This proves the first assertion.

For clarity we give the dimension obstruction. Write $G=\GL_{d_1}\times\GL_{d_2}$ and $g=\dim G$. Each brick orbit has dimension $g-1$, so the closure of the brick locus has dimension at most $g$.
 For two Hom-orthogonal bricks $U,V$ let $e=\dim\Ext^1_A(U,V)>0$. Every nonsplit extension is a brick. An endomorphism preserves $V$, acts by the same scalar on $U,V$ by compatibility with the extension class, and is determined by these actions. Likewise the isomorphism class of the middle term determines the projective class of the extension. Representatives in upper triangular blocks, linear in cocycles, give an affine family of dimension $e-1$ by setting one coefficient to $1$. The map from $G$ times this family to the module variety has nonempty fibres of dimension one. Hence $g+e-2\le g$ and $e\le2$.

A fully faithful exact functor injects Yoneda $\Ext^1$, since a splitting lifts by fullness and faithfulness. The free algebra has two nonisomorphic simple modules of dimension two, for instance take the first matrix $\operatorname{diag}(0,1)$ and second matrices $\left(\begin{smallmatrix}0&1\\1&c\end{smallmatrix}\right)$ for $c=0,1$. Between them the eight free entries of the two off-diagonal blocks are factored by four independent coboundaries. Their images would give $e\ge4$.
\end{proof}

\section{An infinite family and arbitrary extensions}\label{family}
For $i\in\mathbb Z$ put
\[
 x_i=\begin{cases}i&i\ge0,\\i+1/2&i<0,\end{cases}
 \qquad y_i=\begin{cases}\alpha(i)&i>0,\\\alpha(i+1/2)&i\le0.\end{cases}
\]
The $x_i$ are distinct, as are the $y_i$. The latter are rational numbers in $[1/2,1)$ and the former lie outside this interval. All these comparisons are made in $\mathbb Q$ before passing to $k$. The edges between these two sets are exactly
\[
  Y_{y_i}\longleftarrow X_{x_i}\longrightarrow Y_{y_{i+1}},
\]
using the first map to the left except at $i=0$, the third there, and the second to the right. This follows by applying $\alpha^{-1}$ to the target labels.

Number $Y_{y_i}$ by $2i$ and $X_{x_i}$ by $2i+1$. Take the interval
\[
              I_n=[-2n,\,2n+1].
\]
To form $M_n$ take a copy of the regular simple at each label of $I_n$. On both vertex spaces use the corresponding ordered basis, $a=1$ and $b$ diagonal with these labels. Put a $1$ in $g_i$ for every retained edge of type $i$ from its source column to its target row, and use \eqref{transport} for $f_i$. All other entries are zero. These matrices satisfy \eqref{rel}. In particular the third edge has source label zero.

\begin{center}
\small
\begin{tabular}{c@{\hspace{10pt}}cccccc}
\toprule
Position&$-2$&$-1$&$0$&$1$&$2$&$3$\\
\midrule
Label&$5/6$&$-1/2$&$1/2$&$0$&$5/9$&$1$\\
Role&$Y$&$X$&$Y$&$X$&$Y$&$X$\\
\bottomrule
\end{tabular}

\smallskip
$Y_{5/6}\ \xleftarrow{\ 1\ }\ X_{-1/2}\ \xrightarrow{\ 2\ }\ Y_{1/2}\
 \xleftarrow{\ 3\ }\ X_0\ \xrightarrow{\ 2\ }\ Y_{5/9}\ \xleftarrow{\ 1\ }\ X_1$
\par\smallskip
\textsc{Figure 1.} The middle edge is $M_0$. All six positions give $M_1$.
\end{center}

Morphisms of these modules are exactly interval morphisms since the labels separate the spaces. Endomorphisms are constant scalars. For distinct intervals the shorter is strictly inside the longer. A map out of the shorter vanishes by the outgoing edge at its right end. A map into it vanishes by the incoming edge at its left end. Vanishing propagates across the intersection.

\begin{proposition}\label{extension}
Every extension $0\to M_m\to E\to M_n\to0$ splits in $A$-modules.
\end{proposition}
\begin{proof}
We cannot assume that $E$ is a brick. The arrow $a$ is invertible on $E$, so identify the spaces and put $Z=b$. Generalized eigenspaces give exact sequences at each label. Their dimensions are two on the intersection, one elsewhere in the union. Let $B_E,C_E$ denote the sums of images and common kernels used in Lemma~\ref{reg}. On each end term these are equal to the sum of the $Y$-spaces, because each source has a nonzero outgoing edge and each target receives one, with at most one edge of any given type at a vertex. Now $B_E$ contains the images on the submodule and surjects onto the images on the quotient. The intersection of $C_E$ with the submodule is its common kernel and the projection of $C_E$ lies in the common kernel of the quotient. Thus at both vertices, for $d_j=2j+1$, we have
\[
 d_m+d_n\le\dim B_E\le\dim C_E\le d_m+d_n .
\]
The identity arrow identifies the two spaces of $B_E$, and $Z$ preserves this space with characteristic polynomial the product of those on the two $Y$-parts. The resulting pencil $B_E=C_E$ is an extension of the two $Y$-parts and hence is precisely the sum of the $Y$-primary spaces. In particular there are no extra reverse blocks.

Only the listed edges can occur by the change of label rule, including in the presence of Jordan blocks. Every edge of the intersection has an invertible $g_i$ block since on both layers it is $1$. The third edge lies in the intersection. Its invertibility and $g_3Z=0$ force $Z=0$ at $X_0$, and \eqref{transport} forces $Z=1/2$ at $Y_{1/2}$. Invertibility of the other edge blocks and of the coordinate changes propagates scalarity in both directions on the intersection. Elsewhere the spaces are one-dimensional.

The sequence is now an extension of ordinary interval representations on a finite path. If $v$ is the number of common vertices, there are $v-1$ internal arrows. For a proper inclusion exactly one further arrow contributes to the Euler pairing in each order. Thus the pairing is $0$ for distinct intervals and $1$ for equal ones. The Hom calculation gives exactly these values. The hereditary Euler formula gives zero first extensions. A path section commutes with $Z$, and hence with every $f_i$ by \eqref{transport}, giving the required splitting.
\end{proof}

\begin{proof}[Characteristic-zero case of Theorem~\ref{main}]
Each $M_n$ contains a regular simple supported on a $Y$-label, of dimension $(1,1)$. Every weight vanishing on $M_n$ vanishes on this proper subobject. The remaining claims follow from Proposition~\ref{families}, the interval calculation and Proposition~\ref{extension}.
\end{proof}

\begin{corollary}
For every weight the stable objects of $A$ are exactly the stable objects inflated from the Kronecker quotient. In particular the infinite semibrick above cannot be recovered by varying stability weights.
\end{corollary}
\begin{proof}
Stable modules are bricks. A brick with a nonzero loop has equal vertex dimensions and a proper regular summand $Y$ of the underlying pencil, which is an $A$-submodule of equal vertex dimensions by Lemma~\ref{reg}. This excludes stability. For the quotient the submodules do not change under inflation.
\end{proof}

\begin{remark}[Deleting the pin]
Delete just $g_3 b=0$. Move the label $x_0$ to $\epsilon$ over $k[\epsilon]/(\epsilon^2)$ and transport along the entire finite interval, using $\gamma$ at the third edge. Formula \eqref{transport} constructs a self-extension. It cannot split, since the new $Z$ has a nonsimple Jordan block at $0$. Thus the other relations alone do not give the asserted rigidity. Even with the pin, an interval away from the third edge can move in the same way when it uses only the first two maps and its labels are distinct.
\end{remark}

\section{A multiplicative variant}\label{positive}
\begin{theorem}\label{pos}
Let $k$ be algebraically closed of characteristic $p>0$ and contain an element $q$ transcendental over $\F_p$. There is a $15$-dimensional algebra with the same radical, wildness, instability and Hom and $\Ext^1$ conclusions as in Theorem~\ref{main}, including the rational one-parameter cover. In every dimension vector the closure of its brick locus has dimension at most that of the base change group.
\end{theorem}

\begin{proof}
Choose $\lambda,c\in\overline{\F}_p$ with $\lambda\ne0,1$ and $c\ne0,-1,-\lambda$. Replace the three changes of parameter by
\[
 \alpha(z)=\frac{(1+\lambda+c)z-\lambda}{z+c},\qquad
 \beta(z)=\alpha(qz),\qquad \gamma(z)=z+\lambda-1
\]
and the pin by $g_3(b-a)=0$. Use matrices for these maps with the denominator in the first row and numerator in the second. The first determinant is $(1+c)(\lambda+c)$, and $\alpha$ fixes $1$ and $\lambda$. The special edge now joins $X_1$ to $Y_\lambda$. The proof of Lemma~\ref{reg} is unchanged. The ordinary components are paths along multiplication by $q$ except for double edges at $0,\infty$. The special edge again joins endpoints of different orbits.

For $i\ge0$ set $x_i=q^i$ and for $i<0$ set $x_i=\lambda q^i$. Set $y_i=\alpha(q^i)$ for $i>0$ and $y_i=\alpha(\lambda q^i)$ for $i\le0$. Each list is repetition-free. For nonzero $i$ the rational function $\alpha(dq^i)$, $d=1$ or $\lambda$, has a pole at some finite nonzero value over $\overline{\F}_p$. It cannot equal a Laurent monomial. Also $y_0=\lambda$ belongs to neither branch of the source list. Transcendence gives disjoint labels and ensures none is infinite. As before the only possible edges among these labels are the two neighbors of each $X_{x_i}$, the third edge replacing the first at $i=0$. The proof of Proposition~\ref{extension} applies with $Z=1$ forced at the starting source and $Z=\lambda$ at the target.

The path argument in Lemma~\ref{thin} works in every characteristic. On a stationary double edge the derivative argument may fail. Fix the Jordan types on the two sides and let $u,v$ be their conjugate partitions, extended by zeros. The two arrow blocks together have $2u\cdot v$ free parameters, since twisting preserves Jordan sizes.
 The automorphism group of the two pencils has dimension $\|u\|^2+\|v\|^2$. Both counts follow by summing $\min(s,t)$ for pairs of blocks of sizes $s,t$. The map from $G$ times the space of arrow data to the module variety has fibres containing copies of this automorphism group, acting by changing the chosen pencil bases and compensating on the arrow data. The action on the $G$ factor is free. Hence the image has dimension at most
\[
  \dim G+2u\cdot v-\|u\|^2-\|v\|^2=\dim G-\|u-v\|^2.
\]
There are finitely many Jordan types in fixed dimension. This proves the bound and the same obstruction to strict wildness.

For the rational cover let $h=\|u\|^2+\|v\|^2$. In the fixed arrow space each brick orbit under the pencil automorphism group has dimension $h-1$. If $u\ne v$, this is at least the dimension of the arrow space, so at most one such orbit occurs. Suppose $u=v$. Take a local source coordinate $z$ at zero or $1/z$ at infinity, and the matching target coordinate after applying $\alpha^{-1}$. The two changes now read $w\mapsto w$ and $w\mapsto Qw$, with $Q=q$ or $q^{-1}$. We use normalized arrow maps as in \eqref{transport}, absorbing any nonzero common row scale into the first component. With $N$ the direct sum of the nilpotent Jordan blocks on both sides, the freely chosen second components satisfy $Ng_1=g_1N$ and $Ng_2=Qg_2N$. For each Jordan block $N_j$ choose an invertible diagonal $D_j$ with $N_jD_j=QD_jN_j$ whose successive entries are powers of $Q$.

If there are $s$ blocks, set $g_1=1$ and $g_2=\bigoplus_j t_j D_j$ with all eigenvalues distinct and nonzero. The simultaneous stabilizer consists of one scalar per block, since a diagonal matrix commuting with $N$ is constant on each block. The spectrum of $g_1^{-1}g_2$ is invariant and determines only finitely many choices for $(t_j)$. The saturation therefore has dimension $h-s+s=h$, and is dense. For $s>1$ it consists of decomposables, so openness of the brick locus excludes bricks. For $s=1$ it is a rational family of brick orbits. Its invariant constructible complement has dimension at most $h-1$ and contains only finitely many brick orbits, each open in an irreducible component of its closure of that dimension. This proves the cover. Ordinary wildness and the stability assertion follow as before.
\end{proof}

Over $\overline{\F}_p$ each fixed finite collection of projective changes is defined over a common finite field. The group they generate is finite. Thus this orbit construction cannot supply the required infinite path there.

\section{Reflection of isomorphisms in the families}
For $R=k[t]_f$ with $0\ne f\in k[t]$, a Schur-embedding here
means tensoring with a bimodule free of finite rank over $R$ on
the right, in such a way that the functor reflects isomorphism
classes and sends simple finite-dimensional $R$-modules to bricks.
Indeed the only finite-dimensional bricks over $R$ are the
one-dimensional evaluations at points where $f$ does not vanish.
\begin{proposition}
The rational covers above can be chosen to give Schur-embeddings in the sense of \cite[Definition 3]{CC}. In a fixed dimension vector, at most three one-parameter families suffice in characteristic zero and at most four in the multiplicative construction, apart from finitely many individual bricks.
\end{proposition}
\begin{proof}
An ordinary path with at least one edge has two possible positions up to translation along the chain, determined by the parity of its left endpoint for a given number of vertices. Use its first source label $t$ as parameter. The other source labels are successive translates of $t$ under $z\mapsto z+1$ or $z\mapsto qz$. Exceptional labels, poles and coincidences may be removed by passing to $R=k[t]_f$ for a nonzero polynomial $f$, keeping any omitted bricks separately. Exclude stationary orbits. On the remaining open set the formulas are matrices over $R$ on free modules. Tensoring with a finite-dimensional $R$-module replaces $t$ by its operator, including its Jordan blocks. Every target is still generated by loop images since the chosen edge components $g_i$ are identity blocks. For fixed $i$ these edges are a matching, so the sum of their images is exactly the target part. Consequently the quotient by the sum of loop images recovers the direct sum of the source pencils.

For each Jordan size separately this quotient records the multiplicities on every translation orbit convolved with a fixed nonzero finite sum of shifts. Each orbit is a copy of $\mathbb Z$, and multiplication by a nonzero Laurent polynomial is injective on $\mathbb Z[u,u^{-1}]$. We recover all original multiplicities, hence the $R$-module. This proves reflection of isomorphisms. Simple $R$-modules give bricks by construction.

In the characteristic-zero double edge the usual Kronecker family is recovered from its two arrow blocks on the quotient and image. In the multiplicative case the one-block families above have $g_1=1$ and $g_2=tD$ in the normalized charts. The source pencil is recovered as the quotient by the loop images. On the kernel of its local nilpotent operator, $g_1^{-1}g_2$ recovers the parameter operator up to a fixed nonzero scalar. This again reflects isomorphisms.

Paths involving the extra edge contribute only finitely many individual bricks for each size. There is at most one moving family for each stationary pair in each dimension vector, with one such pair in characteristic zero and two in the multiplicative case. Finally the loop-free Kronecker family occurs only in dimension vector $(1,1)$, where no path with edges occurs, and reflects isomorphisms by its usual matrix parameter. These counts give the stated bounds.
\end{proof}

\section{A varying pencil over the algebraic closure of a finite field}\label{sec:finite}
Over $\overline{\F}_p$, any finite set of fractional linear transformations is defined over a single finite field and generates a finite group. We use a different finite orbit for each member of the semibrick. The orbit parameter is itself part of the representation. Its infinitesimal variation must be tested.

\begin{theorem}\label{finitefield}
Over any algebraically closed field of characteristic $p>0$ there is a basic algebra $H$ with two simples, dimension $50$ and $(\rad H)^4=0\ne(\rad H)^3$, wild but not strictly wild, admitting an infinite semibrick with all first extensions zero. For any odd prime $\ell\ne p$ the construction gives dimension vectors
\[
                  (4n+6,4n+6),\qquad n=\ell^a,\quad a\ge1.
\]
In every dimension vector the brick locus has dimension at most $\dim G+1$, where $G$ is the base change group. Equality occurs at $(2,2)$.
\end{theorem}

\subsection{Constants and relations}
Let $K_0=\bigcup_{a\ge1}\F_p(\mu_{\ell^a})$. Choose a primitive $\ell$th root $c$, a scalar $b_0\in\overline{\F}_p\setminus K_0$ and a root of unity $\lambda$ of prime order $m>2$ different from $p,\ell$. The field degrees in the union divide $(\ell-1)\ell^{a-1}$, so an element of degree a prime larger than $\ell$ works for $b_0$. Put
\[
 P=\begin{pmatrix}b_0&1\\-c&1+c+b_0\end{pmatrix},\qquad
 P_{\rm pin}=\begin{pmatrix}1&0\\c-1&1\end{pmatrix},\qquad
 \alpha(t)=\frac{(1+c+b_0)t-c}{t+b_0}.
\]
The determinant of $P$ is $(1+b_0)(c+b_0)$. The transformation $\alpha$ fixes $1,c$ and sends every other $t\in K_0$ outside $K_0$. Indeed $\alpha(t)=u\in K_0$ forces $u=t$ by comparing the coefficients of $b_0$, whence $(t-1)(t-c)=0$.

Use two vertices $-,+$ and two exterior arrows $a,b:-\to+$. At each vertex take loops $L_1,L_2,L_3,R,S$, using subscripts $-,+$ to specify the vertex when needed. All loop words of length three vanish. So do the products $L_iL_j$ and all products of two letters of $\{R,S\}$. For a loop $T$ impose
\[
 a T_-=T_+a,\qquad b T_-=\lambda^{w(T)}T_+ b,
 \qquad w(R)=w(S)=1,\qquad w(L_i)=0.
\]
With $\mathbf d=(R,S)^{\mathsf t}$ impose at both vertices
\[
    \mathbf d L_1=L_1 P \mathbf d,\qquad \mathbf d L_3=L_3 P_{\rm pin} \mathbf d,\qquad L_3(S-R)=0.
\]
Finally, on the copy at $-$ followed by a crossing impose
\[
 a \mathbf d L_2 = a L_2 P\binom{R}{0}
                      +\lambda^{-1} b L_2 P\binom{0}{S}.
\]
Thus no parameter of the individual modules occurs in the algebra. Each local loop algebra has dimension $1+5+(12-5)=13$. Indeed in degree two the twelve mixed products survive before the last five local equations, which eliminate four products $R L_i,S L_i$ for $i=1,3$ and one product $L_3 S$. Before the final two crossing equations the crossing space consists of two copies of the local algebra. To verify independence, use the ordinary bimodule for $a$ and the bimodule for $b$ with one action twisted by the automorphism scaling $R,S$ by $\lambda$ and fixing the $L_i$. This respects all homogeneous local relations. The crossing rules then give exactly these normal forms. The last two equations are independent by the terms $a R L_2,a S L_2$ and are killed on either side by further loops. Hence $\dim H=4\cdot13-2=50$ and the top nonzero path degree is three. The quotient supported at one vertex with only the three $L_i$ retained is wild by the three-loop construction above.

\subsection{Exterior reduction}
For a brick with any nonzero loop the exterior pencil is regular. We give details since products of two loops need not vanish. Let $Q$ be the pencil modulo the sum of loop images and $T$ the common loop kernel pencil. The crossing rules make these well defined. Both are nonzero by nilpotence and $\Hom_{\Ka}(Q,T)=0$, since a map would give an endomorphism killing the nonzero sum of images.

Order the pencil summands in grades
\[
   P_0<P_1<\cdots<\text{regular}<\cdots<I_1<I_0 ,
\]
where $P_i,I_i$ denote the singular blocks of dimensions $(i,i+1)$ and $(i+1,i)$. Pencil maps only go forward or stay in one grade. Between increasing singular grades on the same side the Hom dimension is the absolute difference of indices plus one. From $P_i$ to $I_j$ it is $i+j$, from $P_i$ to a regular block of length $d$ and from it to $I_j$ it is $d$. These are the usual Kronecker formulas, also obtained from the two coordinate inclusions and their transposes. A $P_0$ summand gives a nonzero quotient at $+$ by the combined arrow images, preserved by the loops. The quotient has a simple quotient since the loop ideal is
nilpotent. At the sink $+$, that same simple embeds by taking a
nonzero vector in the last nonzero power of the loop ideal
applied to the space there, allowing power zero. A nonsimple brick cannot have both. The dual argument excludes $I_0$.

The twists preserve grades. The sum of all grades except the
earliest is invariant under the loops, and the latest grade is
also invariant. Thus $Q$ surjects onto the quotient of the
earliest grade by the images of its diagonal loop blocks, and
$T$ contains the common kernel of the diagonal blocks at the
latest grade. Both auxiliary objects are nonzero by nilpotence.
On a singular grade each is a sum of copies of the singular
block of that grade. Indeed each twist preserves its isomorphism
class and its endomorphism ring is $k$, so these images and
kernels are given by ordinary matrices on multiplicity spaces.
On a regular grade the kernels and cokernels remain regular by
primary decomposition. If any singular grade occurs then one
of the two extreme grades is singular. With $P_0,I_0$ excluded,
the Hom formulas give a nonzero map between the auxiliary objects
in the indicated order. Its composite with the surjection from
$Q$ and inclusion into $T$ contradicts $\Hom_{\Ka}(Q,T)=0$.

The regular pencil splits along the orbits of $z\mapsto\lambda z$, so only one orbit occurs. The singleton orbits $0,\infty$ are impossible by $\Hom_{\Ka}(Q,T)=0$. Normalize $a=1$ and put $Z=b$. Loops have identical matrices at both vertices. The $L_i$ commute with $Z$, while $ZR=\lambda RZ$ and likewise for $S$. Let $V$ denote the common space, $O$ the loop ideal generated by $R,S$ and $W=OV$. Then $O^2=0$ and $W\ne0$, as otherwise only one label could occur and again $\Hom_{\Ka}(Q,T)\ne0$. The spectra of $V/W$ and $W$ are disjoint. Indeed at a shared label $x$ one could map the former onto the simple at $x$ and embed it in the latter. This follows from nilpotence of the $L_i$ and the commuting nilpotent $Z-x$ on that primary space. The composite would give a nonzero nonunit endomorphism.

Consequently there is just one ordered pair of labels $z,\lambda z$, since each source label can only map to its unique successor, and conversely. Unconnected parts split off. On the two spaces $V_0,V_1$ at these labels, respectively, the operator
\[
        \widehat Z= Z|_{V_0}\oplus\lambda^{-1}Z|_{V_1}
\]
commutes with all data and therefore equals $z\,1$. The maps $R,S$ now go from $V_0$ to $V_1$. The remaining relations are precisely the inner two-vertex presentation \eqref{rel}, with crossing arrows $R,S$, loops $f_i=L_i|_{V_0}$, $g_i=L_i|_{V_1}$ and changes
\[
     P,\quad P\operatorname{diag}(1,z),\quad P_{\rm pin},
     \qquad g_3(S-R)=0.
\]
The first two changes induce $\alpha(t),\beta_z(t)=\alpha(zt)$. Conversely any such inner representation gives exterior data by these formulas. The extra length-three loop relations hold since a product with two inner crossing letters vanishes and any $L_i R L_j,L_i S L_j$ reduces to zero by moving the right loop across the inner arrow. For fixed $z$ this is fully faithful and exact, since morphisms must respect the two labels.

\subsection{All bricks and the obstruction to strict wildness}
Fix a dimension vector and write $g=\dim G$ for the exterior base change group. The bricks with exterior loops zero are Kronecker bricks. For nonzero exterior loops the interior pencil with all $L_i$ zero contributes at most two parameters, namely $z$ and one regular label. This bound is attained for $(2,2)$ by taking the inside to be $(1,t)$, with $t$ arbitrary. The ordered exterior source label and $t$ can both be recovered. Thus this family has saturation of dimension $g+1$.

Otherwise Lemma~\ref{reg} applies to the inner pencil. The only edges between its disjoint sets of source and target labels are
\[
  X_x\to Y_{\alpha(x)},\qquad X_x\to Y_{\alpha(zx)},\qquad
  X_1\to Y_c.
\]
For the last edge use $g_3(S-R)=0$ and $P_{\rm pin}$, so it factors from the simple regular top into the simple regular socle, with multiplicities allowed. Keep only nonzero edges. Every vertex has degree at most two counting parallel edges. Indeed the first edge at $X_1$ and the first edge into $Y_c$ are precluded by disjointness when the respective vertex is present. The graph is connected and has no isolated vertex, by the brick condition and generation of the target and cogeneration of the source in Lemma~\ref{reg}. Thus it is a path or a cycle.

Let $u_v$ be the conjugate partition of the primary blocks at vertex $v$. For fixed labels and block sizes the dimension of the space of edge data is bounded by
$e=\sum_{vw}u_v\cdot u_w$, summing over edges with multiplicity. This follows by the formula $\min(i,j)$ for Hom between blocks of sizes $i,j$ at the same label. The pencil automorphism group has dimension $h=\sum_v\|u_v\|^2$. One has
\[
 h-e=\tfrac12\sum_v(2-\deg v)\|u_v\|^2+
             \tfrac12\sum_{vw}\|u_v-u_w\|^2 .
\]
On a path $h-e\ge1$ and the labels require at most two parameters, $z$ and one starting label. On a cycle $h-e\ge0$ and at most one parameter is needed. Indeed the pin fixes a starting label when present. Without it the successive source labels differ by multiplication by $z$ in one direction around the cycle. Thus either the starting label is $0$ or $\infty$, or $z^j=1$ for the positive number $j$ of source vertices.

These counts concern constructible families. There are finitely many graph and partition choices in fixed dimension. On the usual finite and infinity charts use Jordan matrices for the pencil and linear systems for the edge data. The map from $G$ times these data to exterior representations has fibres of dimension at least $h$. Indeed an automorphism of the inner pencil changes the edge data and is compensated by a change of exterior bases, acting freely on the $G$ coordinate. Hence every stratum has dimension at most $g+1$. The extension-family argument of Proposition~\ref{families} gives $\dim\Ext^1_H(U,V)\le3$ for any two distinct Hom-orthogonal bricks. The free-algebra pair with four extensions used there excludes strict wildness.

\subsection{A rigid interval on a finite cycle}
For each $n=\ell^a$, $a\ge1$, choose $z$ with $z^n=c$. It has order $\ell^{a+1}$. Use the labels
\[
             x_i=z^i\quad(0\le i<n),\qquad
             y_j=\alpha(z^j)\quad(1\le j\le n).
\]
The lists are repetition-free and disjoint by the choice of $b_0$, and $y_n=c$. Write $X_i,Y_j$ for vertices at these labels. The entire allowed graph on the two lists is the alternating cycle
\[
 Y_n\xleftarrow{\ 3\ }X_0\xrightarrow{\ 2\ }Y_1
 \xleftarrow{\ 1\ }X_1\xrightarrow{\ 2\ }\cdots
 \xleftarrow{\ 1\ }X_{n-1}\xrightarrow{\ 2\ }Y_n .
\]
Take the interval on its infinite covering path with consecutive positions
\[
   Y_n,\ X_0,\ Y_1,\ X_1,\ \ldots,\ X_{n-1},\ Y_n,\ X_0,\ Y_1 .
\]
Use a basis vector at each occurrence, and the identity along each edge of the interval, adding the maps on folding to the cycle. The three repeated vertices have dimension two. The pin and the first edge of type 2 are isomorphisms. For the inner pencil use $R=1$, $S$ diagonal with the displayed labels. Use the folded edge matrices for the blocks of $g_i$ and recover $f_i$ by \eqref{transport}. These matrices satisfy all relations, including the pin. Denote the resulting exterior module by $U_n$. Each exterior vertex has dimension $2(2n+3)$.

An endomorphism reduces to an endomorphism of this cycle representation. The thin part has a common scalar. Identify the three double spaces by the two invertible arrows. The boundary arrows from the thin part have images the two different coordinate lines in this common space and prescribe that same scalar on both lines. Thus the endomorphism is scalar. The Euler square for the cycle equals half the sum of squared adjacent dimension differences, namely one. The cycle representation therefore has no first self-extension. Distinct $n$ give disjoint exterior $\lambda$-orbits by the orders of $z,\lambda$. Both Hom and first extensions between the corresponding modules vanish, since the exterior primary splitting by orbits is exact and respected by every loop, including on extensions.

\subsection{The deformation of the exterior parameter}
It remains to prove rigidity in the full algebra. Take an arbitrary extension of $U_n$ by itself. With $\epsilon$ the quotient map followed by the inclusion, the extension spaces are free over $D_0=k[\epsilon]/(\epsilon^2)$, reducing to the given module. Conversely a change of basis over $D_0$ reducing to the identity and making the matrices constant gives a splitting.

Normalize the exterior arrow $a$ to the identity and split by the generalized eigenvalues $z,\lambda z$ of $Z$. These spaces are free over $D_0$ as direct summands. Since $\lambda^2 z$ is neither label, there is no reverse block of $R,S$. The operator $\widehat Z-z$ commutes with the representation, kills the submodule and vanishes on the quotient. Thus it factors through an endomorphism of $U_n$, a scalar. The interior presentation now holds over $D_0$ with
\[
             \zeta=z+\epsilon d
\]
in place of $z$, for a scalar $d$. This step does not assume $d=0$.

Normalize the inner arrow $R$ to the identity and denote the other arrow by $T$. The sums of inner loop images and the common kernels again form subpencils $B\subseteq C$ since the three changes over $D_0$ are invertible. On each end term both are the sum of the $Y$-spaces, of dimension $n+2$ at each inner vertex. The image sum contains the submodule's image sum and maps onto the quotient's. The kernel intersects the submodule in its kernel and projects into the kernel on the quotient. Therefore both $B,C$ have $k$-dimension $2(n+2)$ at each vertex and agree. Their primary support is exactly the target set, by the resulting exact sequence of target pencils. Since source and target labels are disjoint, these are the whole target primary spaces. All loops consequently go from source to target.

Primary decomposition of $T$ yields free $D_0$-spaces at the indicated labels. Only the displayed edges can occur. Indeed a forbidden block vanishes on the two layers and any residual off-diagonal block would intertwine distinct reduced labels. In \eqref{transport} the denominators on the indicated sources are units. The pin block is invertible over $D_0$, so it forces $T_{X_0}=1$ and $T_{Y_n}=c$. The next invertible block gives $T_{Y_1}=\alpha(\zeta)1$. The map from $X_1$ to $Y_1$ is a column with a unit entry, hence a split injection. Intertwining along this column gives $T_{X_1}=\zeta$. Successive ordinary edges now force
\[
 T_{X_i}=\zeta^i,\qquad T_{Y_j}=\alpha(\zeta^j)1
\]
on the thin part. The final column into $Y_n$ is also split injective, so $\alpha(\zeta^n)=c$. Because $\alpha$ is invertible and fixes $c$,
\[
             \zeta^n=c,\qquad n z^{n-1}d=0 .
\]
Here $p\nmid n$, hence $d=0$. All primary operators are now constant scalars. The extension reduces to the cycle representation already proved rigid. Its section respects $T$, all $g_i$, and therefore the $f_i$ by \eqref{transport}. The exterior labels are constant as well, giving an $H$-section. This completes the proof of Theorem~\ref{finitefield}.

\begin{remark}
A single traversal that breaks the cycle need not impose the closing equation. The three repeated vertices make the two adjacent blocks invertible and leave two independent boundary columns. In contrast, the relation $z^n=c$ alone cannot certify rigidity without ruling out the remaining primary and edge deformations. The argument above uses both tests.
\end{remark}

\section{A sharp bound for sources and sinks in arbitrary length}
\label{sec:sep}

Work over a basic tame algebra $A$. Select any finite set of rigid
members of a semibrick, set aside its $z$ simples, and write
$\mathcal U$ for its nonsimple members. If $\mathcal U\ne\varnothing$
put $C=A/\bigcap_{M\in\mathcal U}\ann_A M$, $J=\rad C$.
As before let $T$ and $S$ be the unions of the supports of the tops
and socles of $\mathcal U$. Write $W$ for the remaining vertices of
$C$, and $e_D=\sum_{i\in D}e_i$ for any vertex set $D$.
The condition in this section is
\begin{equation}\label{eq:ends}
                  e_TJe_T=0=e_SJe_S .
\end{equation}
Equivalently every vertex in $T$ is a source and every vertex in
$S$ a sink in $C$. Indeed each member is generated by its spaces on
$T$, so $e_TJM=0$ under the first equality, and faithfulness gives
$e_TJ=0$. Duality gives $Je_S=0$. For $J^3=0$ it suffices to check
that there are no arrows within $T$ or within $S$, by the description
of arrows in Theorem~\ref{thm:seven}. There is no restriction here
on the length of paths inside $W$.

\begin{theorem}\label{thm:ends}
For $r\ge1$ put
\[
 \eta(r)=2\lfloor r/6\rfloor+
 \begin{cases}1&r\equiv5\pmod 6,\\0&\text{otherwise}.\end{cases}
\]
Under \eqref{eq:ends}, or when $\mathcal U$ is empty,
\[
                   z+|\mathcal U|\le r+\eta(r)\le\lfloor 4r/3\rfloor.
\]
The first bound is attained for each $r$ with Loewy length at most
three. The upper bound applies in arbitrary Loewy length.
\end{theorem}

We prove this by measuring which self-extensions in a hereditary
corner survive at the omitted vertices. For a real matrix $B$ we
write $\|B\|_2$ for its Euclidean operator norm.

\begin{lemma}\label{lem:plane}
Let $C$ be basic tame and $e_TJe_T=0$. For each $t\in T$ take any
semisimple subquotient $B_t$ of $Je_t$. Let $B_{it}=[B_t:S_i]$.
Then $\|B\|_2\le2$.
\end{lemma}
\begin{proof}
Fix $x\in\mathbb N^T$ and $N\ge1$. Take
$P=\bigoplus_t(Ce_t)^{2Nx_t}$. The subquotients give a subquotient
$V/V'$ of $JP$ with simple multiplicities $2N(Bx)_i$.
Take inverse images $L$ of all submodules with half of each
multiplicity. This product of Grassmannians has dimension
$N^2\|Bx\|^2$. The quotients $P/L$ have a common dimension $O(N)$
and define algebraic families on the usual coordinate charts.
Isomorphisms of quotients lift to automorphisms of the projective
cover $P$ carrying one kernel to the other. Thus the locus of a
fixed isomorphism class has dimension at most
$\dim\Aut_C(P)=4N^2\|x\|^2$ by the corner assumption.
Tameness gives a finite collection of families of dimension $O(N)$
meeting all classes, by taking direct sums of indecomposable
families. More explicitly, the incidence relation of isomorphism
between chart quotients and one such family is constructible by
eliminating the change of basis. Bounding the fibres over the
family and projecting to the chart gives
$N^2\|Bx\|^2\le4N^2\|x\|^2+O(N)$. Divide and pass to the limit,
then use rational homogeneity, continuity and $|By|\le B|y|$.
\end{proof}

Set $e=e_T+e_S$, $H=eCe$. This is the path algebra of the bipartite
quiver with $\dim e_sCe_t$ arrows $t\to s$, with a basis chosen for
each such space. The columns $e_SCe_t$ are semisimple submodules
of $Je_t$. Lemma~\ref{lem:plane} makes the symmetrized Euler form of
$H$ positive semidefinite, so all components are Dynkin or Euclidean.

\subsection*{Detection of a missing self-extension}
Write $D$ for vector-space duality. Use the standard intermediate
extension associated to $e$ (see e.g.\ \cite{PSends})
\[
 c(N)=\im\big(Ce\otimes_H N\longrightarrow\Hom_H(eC,N)\big),
 \qquad p\otimes x\longmapsto[q\mapsto(qp)x].
\]
We have $ec(N)=N$. For $M\in\mathcal U$, the map with $N=eM$
factors through a surjection onto $M$ and an injection from $M$,
by generation on $T$ and cogeneration on $S$. Thus $M=c(eM)$
naturally, and restriction preserves all Hom spaces on this family.
In particular the restrictions form a semibrick. The same recovery
holds for extensions of such modules since generation and
cogeneration are preserved by extensions.

At $u\in W$ the image defining $c(N)$ is the image of
\begin{equation}\label{eq:phi}
 \Phi_u(N):
 \bigoplus_{t\in T} e_uCe_t\otimes_k N_t
 \ \longrightarrow\
 \bigoplus_{s\in S}D(e_sCe_u)\otimes_k N_s,
 \quad p\otimes x\longmapsto[q\mapsto(qp)x].
\end{equation}
Indeed there are no paths from $S$ to $u$ or from $u$ to $T$.
Both sides are exact in $N$. In a short exact sequence the images
at the first term inject into those at the middle and the images
at the middle surject onto those at the last. Thus $c$ takes the
sequence to an exact sequence precisely when all the ranks add.

Define $Y_u$ by the projective presentation over $H$
\[
 \bigoplus_s He_s\otimes_k e_sCe_u
 \longrightarrow
 \bigoplus_t He_t\otimes_k D(e_uCe_t)
 \longrightarrow Y_u\longrightarrow0 ,
\]
where the first map is the one inducing \eqref{eq:phi} under Hom,
by Yoneda. In particular
\[
 \ker\Phi_u(N)=\Hom_H(Y_u,N),\qquad e_tY_u=D(e_uCe_t).
\]
An element $b\in e_vCe_u$ with $u,v\in W$ induces a map of
\eqref{eq:phi} at $u$ to that at $v$ by $p\mapsto bp$ and
precomposition with $q\mapsto qb$. On kernels this gives
$Y_v\to Y_u$ by Yoneda, with the indicated dual action at $t$.

\begin{proposition}\label{prop:homdet}
Suppose $M$ is generated on $T$ and cogenerated on $S$ and
$N=eM$ is a quasi-simple in a homogeneous tube of $H$. Then
\[
 \Ext^1_C(M,M)=0
 \quad\Longleftrightarrow\quad
 N\text{ is a direct summand of some }Y_u,\ u\in W .
\]
\end{proposition}
\begin{proof}
Restriction gives an injection on self-extensions of $M$, since
the middle term is recovered by $c$ and splittings lift.
A self-extension $\xi$ of $N$ lifts precisely when the ranks in
\eqref{eq:phi} add, by recovery and the exactness criterion. This
is equivalent to additivity of kernel dimensions, hence to
$f^*\xi=0$ for every $f:Y_u\to N$ and every $u$.
If $N$ splits off $Y_u$, the projection detects any nonzero $\xi$.
Otherwise for every $f:Y_u\to N$ and $g:N\to Y_u$ we have $fg=0$,
since $N$ is a brick. The dual of pullback along $f$ is induced
by postcomposition with $f$ on
$\underline{\Hom}_H(\tau^{-1}N,Y_u)$ by Auslander--Reiten duality
\cite{ARS}. As $\tau^{-1}N\simeq N$, this map is zero. Hence every
self-extension lifts, and $\dim\Ext^1_H(N,N)=1$.
\end{proof}

\begin{lemma}\label{lem:labels}
Let $\mathcal L$ consist of the homogeneous quasi-simples among
$eM$, $M\in\mathcal U$. There is a choice of one vertex $u(N)\in W$
for every $N\in\mathcal L$ such that the matrix
\[
                B_{ut}=\sum_{N:\ u(N)=u}\dim N_t
                \quad (u\in W,\ t\in T)
\]
has $\|B\|_2\le2$.
\end{lemma}
\begin{proof}
For $N\in\mathcal L$ use the covariant functor
\[
 L_N(Y)=\Hom_H(N,Y)/\{f:gf=0\text{ for every }g:Y\to N\}.
\]
Its dimension is the multiplicity of $N$ as a direct summand of $Y$,
since any nonzero composite splits off a copy of $N$. Moreover
$\bigoplus_{N\in\mathcal L} N\otimes L_N(Y)$ is naturally a
subquotient of $Y$. Indeed take the sum of the images of all maps
from these $N$ and project it modulo the common kernel of all maps
to them. Evaluation induces the asserted isomorphism. To check
injectivity, the pairings with maps back to $N$ separate $L_N(Y)$
and vanish on the other summands by Hom-orthogonality.

Put $R=e_WCe_W$. The spaces $L_N(Y_u)$ together form a right
$R$-module by the contravariance above. It is nonzero by
Proposition~\ref{prop:homdet} and rigidity over $C$, so take a
simple quotient supported at $u(N)$. Evaluate the simultaneous
subquotient at $t$ and take these quotients. This gives a semisimple
right $R$-subquotient of $D(e_WCe_t)$ with multiplicities $B_{ut}$.
After dualizing, it is a subquotient of $e_WCe_t$. As an $R$-module
the latter is the restriction of $Je_t/e_SCe_t$, supported on $W$.
All its $R$-subquotients are $C$-subquotients, since the action
outside the corner vanishes there. Lemma~\ref{lem:plane} applies.
This step is needed when paths between omitted vertices are present.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ends}]
Put $v=|T|+|S|$, so $z+v\le r$. Work componentwise in $H$.
For a component $Q$ write $v_Q$ for its order and $m_Q$ for the
number of selected homogeneous quasi-simples there. If all selected
restrictions on $Q$ are rigid, use Lemma~\ref{lem:sharp-hereditary}.
Otherwise an indecomposable brick has Euler square zero, by positive
semidefiniteness and the Euler formula. Thus $Q$ is Euclidean and
the brick has dimension vector a positive multiple of its null
root $\delta$. Pairing with every other member in both orders gives
two nonpositive numbers with sum zero. All members on $Q$ therefore
have defect zero. In a homogeneous tube only the quasi-simple is a
brick, and a tube of rank $p>1$ contributes at most $p$ members by
regular socles. We may therefore add $m_Q$ to the nonhomogeneous
rank total in Lemma~\ref{lem:sharp-hereditary} in this case.

Write $d_Q=\|\delta_T\|^2=\|\delta_S\|^2$, using the two null-root
equations and extending by zeros outside $Q$. Homogeneous
quasi-simples have dimension vector $\delta$ \cite[\S3]{LLSS}.
If $h_u$ counts their assignments to $u$ for this component,
Lemma~\ref{lem:labels} gives
\[
 B\delta_T=d_Q h,\qquad
 d_Q\sum_u h_u^2\le4,\qquad
 m_Q\le\lfloor4/d_Q\rfloor.
\]
In case of equality in the middle inequality, the rows used by
$Q$ cannot be used by any other component. Indeed the positive
semidefinite matrix $4I-B^{\mathsf t}B$ then kills $\delta_T$,
and the columns of $B$ are nonnegative.

The bipartite affine cycles have type $\widetilde A_{p,p}$,
including Kronecker for $p=1$. The following figures follow from
the primitive null roots (equivalently solve twice each coordinate
equal to the sum of its neighbours, with multiplicities).
\[
\begin{array}{c|cccccc}
 Q & \widetilde A_{p,p} &\widetilde D_n&\widetilde E_6&
       \widetilde E_7&\widetilde E_8\\\hline
 d_Q &p&2n-4&12&24&60\\
 \text{nonhomogeneous rank total}
 & 2p\ (p>1),\ 0\ (p=1)&n+2&8&9&10
\end{array}
\]
The excess of the count over $v_Q$ is at most two. Excess two
requires one of the following configurations.
\[
\begin{array}{c|ccc}
 Q &\text{Kronecker}&\widetilde A_{2,2}&\widetilde D_4\\\hline
 v_Q&2&4&5\\
 m_Q&4&2&1
\end{array}
\]
In each case the assigned vertices are distinct and exclusive
by equality above. Thus each of the $a$ components of excess two
uses six distinct vertices of $C$ including its assignments.

Of the $\ell$ components of excess one, let $b$ be Kronecker.
Each of these $b$ components has three assignments. Apply $B$ to
the indicator of their $b$ source vertices. The result has sum
$3b$ and norm at most $2\sqrt b$. By Cauchy--Schwarz it uses at
least $\lceil9b/4\rceil$ rows outside those already reserved.
The $\ell$ components thus require at least
\[
        2b+4(\ell-b)+\lceil9b/4\rceil\ \ge\ 4\ell
\]
additional vertices. When $\ell=1$ they require at least five,
since a component of order four with positive excess requires a
homogeneous assignment as well. Thus $\ell>0$ costs at least
$3\ell+2$ additional vertices.

Put $k'=2a+\ell$. We have $r\ge3k'$ and, for odd $k'$,
$r\ge3k'+2$. This gives $k'\le\eta(r)$, proving
$z+|\mathcal U|\le z+v+k'\le r+\eta(r)$.
For equality use $\lfloor r/6\rfloor$ copies of
Example~\ref{ex:fourarms}, the outward four-leaf star of
Theorem~\ref{thm:sharp-loewy} if the remainder is five, and
isolated simples for unused vertices. After setting aside the
simple members all tops and socles satisfy \eqref{eq:ends}.
\end{proof}

\begin{example}[The first forbidden star]\label{ex:five}
Use $m\ge2$ arms as in Example~\ref{ex:fourarms}, requiring the
products to span two dimensions with $m$ pairwise nonproportional
linear forms in two independent products. The $m$ internal simples
and the lifts of the $m$ distinct zeros of the forms give $2m$
rigid members. Indeed on the Kronecker corner the lifts restrict to
distinct homogeneous quasi-simples. At each arm $\Phi_i$ is just
evaluation of that linear form. A nonzero tangent variation of the
projective parameter at its zero increases the rank from zero to
one in the middle term of the self-extension, so it cannot lift.
Equivalently $Y_i$ is the quasi-simple at this zero. The internal
simples are orthogonal to all lifts by generation and cogeneration.
For $m=5$ this gives ten members on seven vertices. Deleting the
sink gives a wild hereditary five-leaf star. The example violates
both the tame norm condition and the proposed numerical bound for
length three if tameness is dropped.
\end{example}

\section{Removing some internal arrows}\label{sec:cont}

\begin{proposition}[Removing the arrows into a top vertex]\label{prop:contract}
Let $C$ be the basic faithful quotient for a family $\mathcal U$ of
nonsimple rigid members of a semibrick, as in the proof of
Theorem~\ref{thm:seven}. Assume $C$ is tame, put $J=\rad C$ and use
the same top and socle sets $T,S$. There is no restriction on the
Loewy length. Fix an admissible quiver presentation. Suppose $u\in T$ has incoming arrows
$f_i:v_i\to u$, listing all of them and allowing loops. Suppose there
is an arrow $\alpha:u\to s$ with the following properties.
\begin{enumerate}
\item The vertex $s\in S$ is a sink, and $\alpha$ is the only arrow
      from $T$ to $s$.
\item We have $\alpha J\ne0$ and $\beta J=0$ for every other arrow
      $\beta$ starting at $u$.
\item $e_sJ^2=\alpha J$, where $\alpha J$ includes all paths of
      length at least two ending with $\alpha$.
\end{enumerate}
There is a tame basic algebra on the same vertices of no greater
Loewy length and a faithful family of the same size of nonsimple rigid
Hom-orthogonal bricks with the same top and socle supports.
The new quiver deletes $\alpha$ and all $f_i$, retains the other
arrows, and adds at most one arrow $v_i\to s$ per $i$. An added arrow kills the radical on the right whenever
$f_iJ=0$. In particular $u$ becomes a source.
\end{proposition}
\begin{proof}
For each $M\in\mathcal U$ write
\[
 F_M=e_u JM=\sum_i\im (f_i)_M .
\]
The restriction $\alpha_M:F_M\to M_s$ is injective. Indeed all
other arrows starting at $u$ kill $F_M$, and the socle at $u$ is
zero.

It is also surjective. Otherwise take $N\in\mathcal U$ with
$F_N\ne0$, which exists by faithfulness, and choose a nonzero map
$h:M_s\to F_N$ vanishing on $\alpha_M F_M=e_sJ^2M$. Define maps
$h\alpha_M$ at $u$, $\alpha_Nh$ at $s$ and zero elsewhere.
The equation at $\alpha$ holds by construction. The map at $u$
kills $F_M$ and has image in $F_N$, giving the equations for all
$f_i$ and all other arrows out of $u$, including loops. Every
other arrow into $s$ starts outside $T$ and hence has image in
$e_sJ^2M$. Since $s$ is a sink, this proves the morphism equations.
This morphism is nonzero by injectivity on $F_N$. If it were an
isomorphism it would carry $F_M$ onto $F_N$, whereas it kills $F_M$.
This contradicts the semibrick property. We obtain
\begin{equation}\label{eq:contract-split}
 M_u=\ker\alpha_M\oplus F_M,\qquad F_M\simeq M_s .
\end{equation}

Call the arrows other than $\alpha,f_i$ retained. Let $C'\subseteq C$
be the subalgebra generated by the vertex idempotents, the retained
arrows and $X_i=\alpha f_i$. Its radical $J'$ is the span of all
positive-length products of these arrow generators, since this
ideal is contained in $J$ and the quotient is a product of copies
of $k$. In particular the Loewy length cannot increase. The
retained arrows are independent modulo the sum of $(J')^2$ and
the span of the $X_i$, since $(J')^2$ and all $X_i$ lie in $J^2$.
One may therefore add a subset of the $X_i$ to the retained arrows
to obtain an arrow basis. We have $X_iJ'=0$ if $f_iJ=0$. No arrow
ends at $u$. We may keep all the $X_i$ as redundant generators.
A combination of paths in these generators is a relation precisely
when substitution of $\alpha f_i$ for every $X_i$ gives a relation
in $C$, by the definition as a subalgebra.

Define an exact functor $E:\operatorname{mod} C'\to\operatorname{mod} C$.
For a $C'$-module $V$, replace $V_u$ by $V_u\oplus V_s$. Take
$\alpha$ to be projection to $V_s$, and $f_i$ to be $(X_i)_V$
with image in the second summand. If $v_i=u$, precompose this map
with projection to $V_u$. Other arrows out of $u$ also use the
first projection. All other spaces and arrows stay unchanged.
On morphisms use the corresponding direct sums. We check the old relations in every degree. For an old
path $p:x\to y$ of length at least two, set
\[
  q(p)=\begin{cases}
          p & y\ne u,\\
          \alpha p & y=u .
        \end{cases}
\]
In both cases $q(p)$ belongs to $C'$. Indeed in the resulting
path every occurrence of $f_i$ is followed by $\alpha$ or the
path is zero by $\beta J=0$ for the other successors. Each
$\alpha$ has a predecessor $f_i$ since $s$ is a sink and the path
has length at least two. Thus each such pair can be replaced by
$X_i$.

Let $\pi_x$ be the first projection for $x=u$ and the identity
otherwise. Let $\iota_y$ be the second inclusion for $y=u$ and
the identity otherwise. Then
\[
 p_{E(V)}=\iota_y\,q(p)_V\,\pi_x .
\]
Indeed a successor of $f_i$ other than $\alpha$ kills its image
also in $E(V)$, including the case of a loop successor. Each
pair $\alpha f_i$ acts by $(X_i)_V$ with the prescribed projection
at the start, and a terminal $f_i$ uses the second inclusion.
An old relation between fixed endpoints involves only paths of
length at least two by admissibility. Its image under $q$ vanishes
in $C'$, since this operation is either identity or multiplication
on the left by $\alpha$ throughout the relation. The formula proves
that $E(V)$ is a $C$-module.

If $W$ has no direct summand simple at $u$, the map
\[
 \Hom_{C'}(V,W)\longrightarrow\Hom_C(EV,EW)
\]
is bijective. Indeed the equation at $\alpha$ forces the component
at $u$ to have form
$\left(\begin{smallmatrix}a&b\\0&c\end{smallmatrix}\right)$,
where $c$ is the component at $s$. The equations at retained
arrows out of $u$ and at the loops among the $f_i$ show that
$\im b$ is killed by every retained arrow and every $X_i$ starting
at $u$. Such a subspace of $W_u$ splits off as copies of the
simple at $u$, since $u$ is a source in $C'$. Thus $b=0$. The
remaining equations are exactly those for a $C'$-morphism,
including the equations at all $X_i$.

It follows that $C'$ is tame, allowing finite type. Indeed if $C'$
were wild, a representation embedding from the free algebra on
two generators would give a two-parameter algebraic family of
pairwise nonisomorphic indecomposables of fixed dimension greater
than one. For example start with the simple pairs
\[
 \left(\begin{pmatrix}0&0\\0&1\end{pmatrix},
       \begin{pmatrix}x&1\\1&y\end{pmatrix}\right),\qquad (x,y)\in k^2 .
\]
They have no common invariant line and distinct pairs are inequivalent
by the diagonal centralizer of the first matrix. One may restrict
to a nonempty open set to choose vertex bases. The Hom bijection
shows that $E$ preserves indecomposability and reflects isomorphism
on this family. This contradicts tameness of $C$. Indeed a finite
list of one-parameter families and individual modules cannot cover
these isomorphism classes, by constructibility of the isomorphism
relation and the fibre dimension bound over each parameter curve.

For $M\in\mathcal U$ restrict to $C'$ and replace $M_u$ by
$\ker\alpha_M$, leaving all other spaces unchanged. This is a
submodule $M'$ because $u$ is a source. Equation~\eqref{eq:contract-split}
identifies $E(M')$ with $M$, as all retained arrows out of $u$
and all $X_i$ starting there kill $F_M$. A vector in $M'_u$
killed by all outgoing generators is killed by every old outgoing
arrow, using injectivity of $\alpha_M$ on $F_M$ for the old loops.
It must be zero. At $v_i\ne u$ the kernels of $(X_i)_M$ and
$(f_i)_M$ coincide for the same reason. Thus socle supports
are unchanged. The top at $u$ is unchanged by the splitting, and
at $s$ the images of the $X_i$ still span $M_s$. Elsewhere the
incoming images have not changed. Hence the top supports are
also unchanged. In particular $M'$ is nonsimple and has no
simple summand at $u$.

The Hom bijection gives the semibrick property. For a self-extension
of $M'$, applying $E$ gives a split sequence. A retraction onto
$E(M')$ comes from a retraction onto $M'$ by the Hom bijection
and faithfulness of $E$, proving rigidity. Finally the restrictions
of all $M$ to $C'$ are faithful as a family and decompose as
$M'$ plus copies of the simple at $u$ supported on $F_M$. An
element annihilating every $M'$ has zero coefficient at $e_u$,
since $u$ is a source and some $M'_u$ is nonzero by $u\in T$.
It therefore kills those simple summands as well. This proves
faithfulness of the reduced family.
\end{proof}

\begin{corollary}\label{cor:contract}
Suppose all vertices of $S$ are sinks in the faithful quotient of
the nonsimple family, and every $u\in T$ with an incoming arrow
satisfies the hypotheses of Proposition~\ref{prop:contract}.
The bound $r+\eta(r)$ of Theorem~\ref{thm:ends} holds, including
the simple members set aside. The dual assertion also holds.
\end{corollary}
\begin{proof}
The chosen sinks for distinct $u$ are distinct by uniqueness of
the incoming arrow from $T$. After one reduction, the arrows into
any other such top vertex are unchanged. For such a vertex $w$, every
new arrow out of $w$ kills $J'$ on the right, since the corresponding $f_i:w\to u$
was distinct from its chosen arrow $\alpha_w:w\to s_w$ and
therefore killed $J$. Moreover $e_wJ'=e_wJ$. Indeed each path
of positive length ending at $w$ that involves a deleted arrow
vanishes, since $s$ is a sink and any successor of $f_i$ other
than $\alpha$ kills its image. Thus $\alpha_wJ'=\alpha_wJ\ne0$.
The incoming arrows at $s_w$ have not changed and
\[
 \alpha_wJ'\subseteq e_{s_w}(J')^2\subseteq e_{s_w}J^2
   =\alpha_wJ=\alpha_wJ' .
\]
The socle vertices remain sinks. Thus the reductions can be
iterated until no arrow ends in $T$. Now $e_TJe_T=e_SJe_S=0$ for the final radical,
as required in Theorem~\ref{thm:ends}.

To account for the simple members, their vertices lie outside
$T\cup S$ by orthogonality. Rigidity of each selected simple
implies that its vertex has no loop in the original quiver. Passing to the quotient cannot
introduce a loop, and neither can the reductions since all new
arrows end at a sink distinct from their starting vertex. Thus its
simple is rigid and remains orthogonal to the reduced family by
the unchanged top and socle supports. Restore all vertices outside
the faithful quotient by taking a product with copies of $k$ and
restore the selected simples there. This gives the same original
number $r$ of vertices for the application of Theorem~\ref{thm:ends}.
Duality gives the other assertion.
\end{proof}

\section{Length three with overlapping layers}\label{sec:overlap}
In this section the faithful quotient of the nonsimple selection
has radical cube zero. Use the notation of Section~\ref{sec:sep}.

\begin{proposition}[One top vertex and one socle vertex]\label{prop:loop-pair}
For the nonsimple family $\mathcal U$ in the proof of Theorem~\ref{thm:seven},
suppose $T=\{t\}$ and $S=\{s\}$. If the faithful quotient has a loop
at either of these vertices, $\mathcal U$ has just one member.
In particular a tame algebra with two simples has at most two rigid
members of Loewy length at most three in any semibrick.
\end{proposition}
\begin{proof}
Write $C$ for the basic faithful quotient as before. The vertices outside
$\{t,s\}$ are intermediate, with all incident arrows coming from $t$ or
going to $s$. Suppose by duality that a loop $f$ occurs at $t$. Since
its image in a member lies in the radical but cannot meet the socle,
some arrow $\alpha:t\to s$ satisfies $\alpha f\ne0$. The arrow norm
bound of Proposition~\ref{fpnorm} applied to the simples of $C$ shows
that $f$ and $\alpha$ are unique, since two parallel arrows and another
arrow in one row or column would have squared norm at least five.
Likewise there is at most one loop $g$ at $s$.

In fact $g$ cannot occur. Otherwise $g\alpha\ne0$ by duality. Choose
$M,N$ with $gM_s\ne0$ and $fN_t\ne0$. We have
$JM|_t=fM_t$, $\soc N|_s=\ker g_N$, and similarly with $M,N$
interchanged. Choose a nonzero $h:M_s/gM_s\to fN_t$ factoring through
$M_s/\ker g_M$; write also $h$ for its composite from $M_s$.
The two maps $h\alpha_M$ at $t$ and $\alpha_N h$ at $s$, zero elsewhere,
define a morphism $M\to N$. Indeed $h$ kills $J^2M$ at $s$,
$fN_t$ is killed by arrows to intermediate vertices, and the remaining
equations follow from $f^2=g^2=g\alpha f=0$. This morphism is nonzero
because $\alpha_N$ is injective on $fN_t$ by the socle condition.
It cannot be an isomorphism, a contradiction.

Put $X=\alpha f$ and $H=e_s J^2e_t$. We claim $H=kX$. If $X,Y$
were independent in $H$, supplement them to a basis. For $d\ge1$ take
$U=V=k^{3d}$, let $X$ act from $U$ to $V$ by a matrix $X_0$ of Jordan
type $(2^d,1^d)$, and let $Y$ act by the identity. The other basis
members act by zero. Write $I=\im X_0$. At $t$ take $U\oplus I$, at
$s$ take $V$, and define
\[
  f(u,i)=(0,X_0u),\qquad \alpha(u,i)=\widetilde W u+i ,
\]
where $W:U\to V/I$ is arbitrary and its lift uses a fixed complement.
For each intermediate vertex $j$ take the image of the block matrix
of the prescribed composite maps along the paths $t\to j\to s$,
with columns indexed by incoming arrows and rows by outgoing arrows.
Use the column maps from $U$ and row projections into $V$, killing
$I$ on incoming arrows. This realizes the prescribed paths. The only
other possible nonzero path of length two is $\alpha f$, already
prescribed. Thus every quadratic relation holds, as do all cubic
relations. In a bound quiver presentation with $J^3=0$ this suffices.

Isomorphisms of these modules induce isomorphisms on the quotient
by $f$ at $t$ and on $V$. The two induced matrices agree by $Y$,
commute with $X_0$, and intertwine $W$ by reducing $\alpha$ modulo $I$.
Thus each isomorphism class occupies at most $5d^2$ dimensions in the
$6d^2$-dimensional space of $W$, since the centralizer dimension is
$(2d)^2+d^2$. The module dimension is $O(d)$, contradicting the tame
parameter count of Section~\ref{sec:fpd}. This proves the claim.

For any $M\in\mathcal U$ the map $X_M$ surjects onto $M_s$.
Otherwise choose $N$ with $fN_t\ne0$ and a nonzero map
$h:M_s/\im X_M\to fN_t$. The same morphism as above gives a contradiction
since all length-two paths into $s$ are now multiples of $X$.
Consequently $\alpha_M:fM_t\to M_s$ is bijective, and we may take
$\ker\alpha_M$ as a complement to $fM_t$. On this complement $X_M$ is
also injective. Indeed any vector there killed by $X_M$ is killed
by $f$ and by all arrows to intermediate vertices, since the latter
images are killed by all outgoing arrows and the socle is supported
at $s$. Such a vector must be zero. The intermediate spaces are
generated by incoming arrows and detected by outgoing ones, hence
are precisely the images of the block matrices of composites.
With $X_M$ identified with the identity, all those matrices are fixed
scalar matrices tensored with that identity. This expresses $M$ as a
sum of copies of a single module, proving uniqueness for bricks.

When there are just two simple modules, a nonsimple member excludes
both simples. In the absence of loops in the faithful quotient its
quiver is supported on the arrows $t\to s$, so the Loewy-two bound
applies.
\end{proof}

\begin{proposition}[A loop at the unique top]\label{prop:toploop}
Suppose the faithful nonsimple family of rigid members has
$T=\{t\}$, and that there is no arrow internal to $S$.
The bound $r+\eta(r)$ holds including the simple
members set aside. The dual assertion holds as well.
\end{proposition}
\begin{proof}
Only the case of a loop $f$ at $t$ needs proof, by Theorem~\ref{thm:ends}. Put $C$ equal to the faithful
quotient of the nonsimple family. All vertices off $T\cup S$ are
intermediate and all vertices in $S$ are sinks. There is some
arrow $\alpha:t\to s$ with $\alpha f\ne0$ by faithfulness and
the socle condition. Hence $f$ is unique and no outgoing arrows
from $t$ are parallel, by the squared row norm bound four.
Call a direct arrow active if $\alpha f\ne0$, and write $m$ for
their number. Then $1\le m\le3$.

We first record three restrictions from tameness. The spaces
$H_s=e_sJ^2e_t$ consist of the length-two paths from $t$ to $s$
modulo relations. For an active $\alpha$ one has
$H_s=k\alpha f$. Indeed in the centralizer argument of
Proposition~\ref{prop:loop-pair} take all other sink spaces zero.
The same family still works, since paths to different sinks admit
no common relation. For any sink $s$ some arrow or path from $t$
ends there. If $m\ge3$, choose three active arrows with target
spaces $V_i=U=k^d$, take $M_t=U\oplus U$,
$f(u,v)=(0,u)$ and
\[
 \alpha_i(u,v)=v+W_i u,\qquad (W_1,W_2,W_3)=(0,X,Y).
\]
At an intermediate vertex take a copy of $U$, the incoming map
the projection onto $U$ and the outgoing maps the prescribed
multiples of the corresponding composites. This works because
each intermediate vertex has just one incoming arrow. All other
sinks may be set to zero. Isomorphisms at $t$ commute with $f$
and so have form $\left(\begin{smallmatrix}A&0\\B&A\end{smallmatrix}\right)$.
The first arrow forces $B=0$, and the others require simultaneous
similarity of $X,Y$. This violates the tame parameter count, since
there are $2d^2$ entries and each class occupies dimension at most
$d^2$. Thus $m\le2$.

If $m=2$, no third sink can occur. Indeed use the first two active
arrows as above with $U=k^{2d}$ and variable $X$. At an additional
sink take $k^d$ and an arbitrary map $Y:U\to k^d$. If there is a direct
arrow to it, that arrow is inactive and we use $(Y,0)$, setting paths
of length two to that sink equal to zero. Otherwise take $Y$ on
a chosen basis element of its path space, zero on the rest of the
basis. Realize the prescribed paths via the intermediate spaces as
above. Isomorphisms require simultaneous changes of basis by
$\GL_{2d}\times\GL_d$ on $(X,Y)$. The $6d^2$ parameters and the
$5d^2$ upper bound for class dimensions again contradict tameness.

Suppose first $m=1$, and denote the active arrow by $\alpha:t\to s$.
Exactly as in Proposition~\ref{prop:loop-pair},
$\alpha:fM_t\to M_s$ is an isomorphism for each member.
In that argument all other arrows out of $t$ kill $fN_t$,
and $s$ is a sink. Replace $f,\alpha$ by one arrow $X=\alpha f$,
retaining the other arrows and the relations among their length-two
paths and $X$. Denote this new algebra by $C'$. If $X$ is eliminated
by a relation, use the resulting ordinary bound quiver. There is
an exact functor from $C'$-modules to $C$-modules replacing the
space at $t$ by $U_t\oplus U_s$, with
$f(u,v)=(0,Xu)$ and $\alpha(u,v)=v$.
Other arrows out of $t$ ignore the extra summand.

This functor is fully faithful on the modules without a simple
summand at $t$. Indeed the equation for $\alpha$ forces a
morphism at $t$ to be upper triangular, with lower diagonal entry
the map at $s$. Its upper-right block has image killed by $X$ and
all remaining arrows from $t$, by the loop and arrow equations.
Such an image is zero since $t$ is a source and the target has
no simple summand there. The other equations are exactly the
$C'$-morphism equations. If $C'$ were wild, a two-parameter
algebraic family of pairwise nonisomorphic indecomposables of
fixed size greater than one would remain such a family over $C$.
This is impossible by tameness. Here one may use two-dimensional
simple pairs with first matrix $\operatorname{diag}(0,1)$ and
second matrix $\left(\begin{smallmatrix}x&1\\1&y\end{smallmatrix}\right)$,
then a representation embedding. Each of the original members
is obtained by this functor using the splitting
$M_t=\ker\alpha_M\oplus fM_t$. Its preimage has $X$ surjective
and no simple summand at $t$. Self-extensions in $C'$ still have
$X$ surjective, and a splitting after applying the functor induces
a splitting by taking the upper diagonal blocks. Hence the
preimages form a rigid semibrick. The simple members set aside
on intermediate vertices may be restored, since their incoming
surjectivity and outgoing joint injectivity are unchanged and
there are no loops there. Vertices outside the faithful quotient
cost at most one simple each. Theorem~\ref{thm:ends}
applied to $C'$ gives the result.

It remains to handle $m=2$. There are exactly two sinks.
For each module put $U=M_t/fM_t$, $V_i=M_{s_i}$ and
$X_i=\alpha_i f:U\to V_i$. Let $X$ denote this representation
of the two-arm star. Put $I=\im(X_1,X_2)^{\mathsf t}\subseteq
V_1\oplus V_2$ and $L=(V_1\oplus V_2)/I$.
The pair of arrows identifies $fM_t$ with $I$ by the socle
condition. After a choice of splitting, write the direct arrows
together as $(u,v)\mapsto\widetilde W u+v$ on $U\oplus I$.
Changing the splitting changes the lift of the induced
$W:U\to L$. The intermediate spaces are precisely the images of
the prescribed block matrices of paths as in the preceding
proposition.

A morphism $M\to N$ is equivalently a star morphism
$(a,b_1,b_2):X_M\to X_N$ satisfying
$\bar b W_M=W_Na$, where $\bar b:L_M\to L_N$ is induced by the
two sink maps. Indeed the missing lower-left block at $t$ is
then uniquely determined by the difference of the lifts, which
lands in $I_N$. Thus the matrix with entries
\[
   D_{MN}=\dim\Hom_{\rm star}(X_M,X_N)-\dim U_M\dim L_N
\]
has nonpositive off-diagonal entries. Its diagonal is one.
To see this, perturb $\widetilde W$ by any map over the dual
numbers. No path composite changes, hence this gives a
self-extension. A splitting gives an infinitesimal change of
bases. The induced infinitesimal star endomorphism satisfies the
same equation with $\bar b W-Wa$ equal, up to sign, to the
prescribed perturbation modulo $I$. Therefore the map from star
endomorphisms to $\Hom_k(U,L)$ is surjective, with kernel
$\End_C(M)=k$.

Decompose $X$ into its six possible indecomposable types.
Write $k_0,d,a_i,b_i$ for multiplicities of the source simple,
the full thin star, the thin single arm $i$, and the sink simple
$i$, respectively. For a fixed $i$, occurrences of $a_i$ and
$b_i$ anywhere in the family are mutually exclusive. Otherwise
a map from the isolated sink in one star to the sink of the
single arm in the other, zero elsewhere, satisfies the morphism
equation since its image is in $I_N$. This contradicts the
semibrick condition even on the diagonal.

The quadratic form of $D$ on formal sums of these multiplicity
vectors is
\[
 k_0^2+\sum_i(a_i^2+b_i^2)+k_0\sum_i(a_i-b_i)
                  -(a_1+a_2)(b_1+b_2).
\]
Indeed the off-diagonal nonzero Hom spaces between the allowed
star types are one-dimensional, from the full star to each single
arm and to the source, from each single arm to the source,
and from each sink simple to the full star. Subtract
$(k_0+d+\sum a_i)(d+\sum b_i)$.
In the three coordinates $k_0$ and one choice per arm this form
is positive definite, as follows by completing squares or
Sylvester's criterion in the three cases $aa,ab,bb$.
Consequently $D+D^{\mathsf t}$ is positive semidefinite of
rank at most three. A singular connected block would have a
strictly positive null vector by the argument of
Proposition~\ref{smallpd}. This is impossible since the three
coordinates are nonnegative and not all zero on any member.
There are at most three nonsimple members, giving even the
bound $r$ in this case.
\end{proof}

\begin{theorem}[Three simples]\label{prop:three-small}
A tame algebra with three simples has at most three rigid members
of Loewy length at most three in any semibrick.
\end{theorem}
\begin{proof}
Use the notation of Theorem~\ref{thm:seven}. The cases with at most
two vertices in $T\cup S$ follow from Theorem~\ref{thm:ends} and Proposition~\ref{prop:loop-pair}. Otherwise no simple
was set aside and, up to duality, $T=\{1,2\}$ and $S=\{s\}$.
The arrows are internal arrows $f:i\to j$ of $T$, direct arrows
$\alpha:i\to s$, and possibly a loop $g$ at $s$. The only possible
nonzero paths of length two are $\alpha f$ and $g\alpha$.
Faithfulness shows that every $f$ admits such a continuation,
and $g$, if present, has such a predecessor. By the arrow norm
bound there are at most two direct arrows, and at most one loop $g$.

We explain a tangent count used below. After fixing part $X_M$ of
a representation $M$, the remaining parameters will be arbitrary
linear maps $W_M$ between spaces calculated from $X_M$. Suppose a
map $M\to N$ is uniquely given by a morphism $X_M\to X_N$ subject
to $q(M,N)$ scalar linear compatibility equations for the remaining
maps. In the cases below the equations are precisely equality of
two induced maps, with values in a space of dimension $q(M,N)$.
Then the matrix
\[
 L_{MN}=\dim\Hom(X_M,X_N)-q(M,N)
\]
has nonpositive off-diagonal entries and diagonal one. Indeed
the off-diagonal assertion follows by injectivity of the system.
On the diagonal one may perturb each remaining map independently
over the dual numbers. Rigidity gives an isomorphism to the
constant deformation reducing to the identity, hence an
infinitesimal automorphism of the fixed part whose compatibility
defect is the prescribed perturbation. Thus the diagonal system
is surjective and its kernel has dimension one. The descriptions
below use fixed ranks in taking kernels, images and quotients.
They apply equally to these deformations, since the fixed
parts are constant over the dual numbers.

We use the following consequence. If the quadratic form of $L$
on formal sums of the multiplicity vectors is positive definite
in at most three nonnegative linear coordinates, then there are
at most three members. Indeed $L+L^{\mathsf t}$ is positive
semidefinite, has rank at most three and cannot have a singular
connected block. Such a block would give a positive dependence
by Perron--Frobenius, impossible for nonnegative coordinates of
nonzero norm.

\smallskip
\noindent\emph{Two parallel direct arrows.}
Write these arrows as $\beta_1,\beta_2:1\to s$. There is no $g$
and the other arrows are $a=1$ or $2$ arrows $2\to1$.
Write $U=M_2$, $V=M_s$. The two outgoing arrows identify $M_1$
with a subspace of $V^2$ by the socle condition. The composites
give a block matrix $P:U^a\to V^2$ with entries linear in the
$h$ maps $U\to V$ corresponding to a basis of $e_s J^2 e_2$.
Call the representation by these maps $X$. We have $1\le h\le2$.
Indeed arbitrary matrices can be realized by using $M_1=\im P$,
with incoming columns and outgoing row projections. If $h>2$,
taking $U=V=k^n$ gives $hn^2$ parameters and orbits of dimension
at most $2n^2$ on a fixed-rank open set, contrary to tameness.
In general the remaining datum is a subspace $W\subset D(X)$
where $D(X)=V^2/\im P$, with $M_1$ the inverse image of $W$.
Morphisms are precisely morphisms of $X$ carrying $W$ into
the other subspace under the induced map on $D$. Thus the
tangent count applies with $q(M,N)=w_M(\dim D(X_N)-w_N)$,
$w=\dim W$, by varying the subspace as the graph of any
infinitesimal map to its quotient.

If $h=1$ the map $U\to V$ is injective by the socle condition.
The numerical coefficient matrix has column rank $a$, since
a zero column after base change would give an incoming arrow
annihilated by both outgoing arrows, contrary to faithfulness.
Write $p=\dim U$, $b=\dim V-p$. If $a=2$, any map between
two endpoint representations from the cokernel of one map to
the image of the other kills the induced map on $D$ and thus
lifts. Orthogonality and the brick condition force $b=0$ for all
members, since $p$ occurs nontrivially. But then $W=0$ always,
contrary to $1\in T$. For $a=1$ the endomorphism dimension is
$p^2+b^2+pb$, and $\dim D=p+2b$. The resulting quadratic form
$p^2+(b-w)^2+p(b-w)$ has rank two and is positive semidefinite.
Any singular connected block would have $p=0$ throughout by
positive dependence, and both signs of $b-w=\pm1$ would occur.
Those members are supported on $1,s$ and have dimensions
$(i,i+1)$ and $(j+1,j)$ with $i,j\ge1$, since simple members
were excluded. The Kronecker Euler pairing in that order is
$i+j>0$, impossible. Hence the rank bound gives at most two.

If $h=2$, then $a=2$ since the case $a=1$ has no relations and
its hereditary quiver is wild. The numerical $2$ by $2$ pencil
defining $P$ is regular. Otherwise its two independent rank-one
coefficient matrices have a common kernel or common image, by
expanding the determinant. The former is excluded by faithfulness.
The latter gives $P=\left(\begin{smallmatrix}A&B\\0&0\end{smallmatrix}\right)$
in suitable bases. Take $U=V=k^{2n}$, $A=1$, $B$ arbitrary and
$W$ an $n$-plane in $D=V$. These $5n^2$ parameters have isomorphism
classes of dimension at most $4n^2$, impossible.

By the two-dimensional pencil normal forms, $P$ is equivalent to
\[
 \begin{pmatrix}A&0\\0&B\end{pmatrix}
 \quad\text{or}\quad
 \begin{pmatrix}A&B\\0&A\end{pmatrix}.
\]
Here $X=(A,B)$ is a Kronecker representation. The functor $D$
vanishes on all preinjectives and on regular blocks away from
the singular labels of this numerical pencil. Such a summand
of $X$ splits off also in the decorated representation, since
$D$ is additive. If it is preinjective the whole member is
preinjective on the endpoints and has $W=0$. Some other member
has $W\ne0$ since $1\in T$. Its endpoint representation is
nonzero with no preinjective summand, hence maps nontrivially to
the preinjective by the Kronecker Hom formulas. Indeed the target
$(n+1,n)$ has $n\ge1$ since $(1,0)$ would give a simple member.
As its $D$ is zero, this map lifts, a contradiction. A regular summand away from
the singular labels similarly forces the whole member to be
an undecorated regular simple, which moves with its label.
Indeed the formulas for $M_1=V^2$ give the corresponding
nonsplit first-order variation. Such a member is not rigid.

All preprojective indices occurring in the family differ by at
most one. Otherwise there are at least three independent maps
between two preprojective blocks in the increasing direction.
Their images under $D$ span dimension at most two. For the diagonal
pencil this follows from two one-dimensional cokernels. In the
second case $D$ carries a natural square-zero operator induced
by $(v_1,v_2)\mapsto(v_2,0)$, since this shift commutes with $P$.
On a preprojective it has rank one on a two-dimensional space,
since $A$ is injective of corank one. Intertwiners have dimension
two. Thus a nonzero map killed by $D$ would lift, contradicting
orthogonality or the brick condition. For the same reason
the regular lengths at the singular labels are at most one
for the diagonal pencil and two for the other pencil. Indeed
the local nilpotent parameter acts by zero on the cokernel in
the first case, and its square acts by zero in the second, as
seen by taking $B=1$ at the label $A=0$.

Let $p$ be the total preprojective multiplicity. In the diagonal
case let $b,c$ be the multiplicities at the two singular labels.
In the other case let $b,c$ be the number of regular blocks and
the number of length-two blocks respectively. Then
\[
 \dim D=2p+b+c,\qquad
 \dim\End(X)=p^2+p(b+c)+b^2+c^2 .
\]
These follow from the Kronecker Hom formulas, additivity and
the adjacent-index condition. In the second case a regular block
of length one or two contributes its length to $\dim D$ by
eliminating the invertible entry $B$. Thus the quadratic form is
\[
          (p-w)^2+(p-w)(b+c)+b^2+c^2 .
\]
This is positive definite in three coordinates. A singular
connected block requires a positive dependence, hence has $b=c=0$
throughout. Its unit vectors then lie on a single line and have
both signs, so the block has size two. Every other member
is orthogonal to that line, hence $2(p-w)+b+c=0$. Its
quadratic value one becomes
\[
                (b^2+c^2)/2+(b-c)^2/4=1.
\]
Thus $b=c=1$, $p-w=-1$, allowing at most one further member
since equal vectors have positive inner product. With no
singular block the rank bound gives at most three.

\smallskip
\noindent\emph{At most one direct arrow per source.}
Write $\alpha_i:i\to s$ when present and set $U_i$ equal to the
top at $i$, $V=\ker g$ at $s$, using $g=0$ if absent.
Identify the radical at $i$ with its image $I_i\subseteq V$
by $\alpha_i$; this is injective by the socle condition and
$I_i=0$ if $\alpha_i$ is absent. The maps
$\alpha_i f:U_j\to V$ span $I_i$ by their images.
Write $Y_i=g\alpha_i:U_i\to V$ (zero if absent).
At $s$ the quotient by $V$ identifies via $g$ with
$B=\sum\im Y_i$. Choose splittings to write
\[
 M_i=U_i\oplus I_i,\quad M_s=V\oplus B,\qquad
 \alpha_i(u,v)=(W_i u+v,Y_i u).
\]
All $W_i$ are arbitrary. An arrow $f:j\to i$ is recovered
from its prescribed composite by the inclusion of $I_i$ in $V$.
There is an additional morphism between two such modules for
any map $h:B_M\to V_N$ satisfying
$h\im Y_i^M\subseteq I_i^N$ for both indices. Use $h$ as
the off-diagonal block at $s$ and $hY_i^M$ as the off-diagonal
block at $i$, with diagonal blocks zero. Thus such maps must
vanish even for $M=N$.

Use as endpoint arrows a basis of all quadratic paths modulo
relations, together with each direct $\alpha_i$ having both
$I_i$ and $Y_i$ identically zero. Their counts $h_i$ from the
two sources satisfy $h_1^2+h_2^2\le4$. Indeed arbitrary data
for these arrows are realized by the formulas above, taking
the other $W_i$ zero. Endpoint maps are intrinsic since $U_i$
are the quotients by incoming images and $V=\ker g$. On an open
set of constant ranks take dimensions $(nh_1,nh_2,2n)$ at the
endpoints. If the inequality failed the parameter dimension
$2n^2\sum h_i^2$ would exceed $n^2(4+\sum h_i^2)$ by a quadratic
amount, contradicting tameness.

If there is just one direct arrow $\alpha_1$, some $f:2\to1$
occurs. A nonzero $g$ is impossible by the additional morphism
above. In this case $I_1=V$ on every member. Otherwise choose a
nonzero map from $V_M/I_1^M$ to $I_1^N$ and lift as in
Proposition~\ref{prop:loop-pair}. Hence $W_1$ can be made zero
by splitting at 1. Both $h_i$ are positive, since otherwise a
source top would be absent or give a simple submodule. Thus
$h_1=h_2=1$ and morphisms are just those on the two-arm star
(the action on $I_1$ is forced by the sink map).
This gives at most three.

Henceforth both direct arrows occur. If there are no $f$, dualize and use the Loewy-two result
or the two-active-arrow case in the proof of
Proposition~\ref{prop:toploop}, which gives at most three.
If $g$ occurs and only one direct arrow is active, the
one-active-arrow reduction of that proof instead gives a
two-arm star, again with at most three.
If $g$ occurs, at most one $I_i$ occurs nontrivially.
Indeed, if both occur, then both $Y_i$ must surject onto $B$
on every member, by taking an additional morphism vanishing on
the image of the other $Y_j$ and landing in $I_i$.
Thus $h_1=h_2=1$ and $I_1=I_2=B$ on each member,
again giving additional morphisms. Relabel so $I_1$ occurs
and $I_2=0$. Then $Y_2$ surjects onto $B$ by the same argument.

We may assume $h_i\le1$. To check this, if one count is two
the other is zero. Each ordered pair of sources supports at most
one $f$, since another arrow already leaves each source.
For $g=0$, if one direct arrow is included in the endpoint
arrows, the only other arrow is the composite through the other
source. The quiver is then a hereditary triangle and the
hereditary bound applies. Otherwise both $I_i$ occur.
The two independent paths start at the same vertex, say 2,
and end via different direct arrows. Take $U_1=0$, $U_2=V=k^{3d}$,
the path via $\alpha_1$ the identity, that via $\alpha_2$ a
matrix $J$ of type $(2^d,1^d)$. The variable $W_2$ modulo $\im J$
gives $6d^2$ parameters with isomorphism classes of dimension at
most $5d^2$ by the centralizer of $J$, as before. For $g\ne0$
the possible independent pair is the path via $\alpha_1$ from 2
and $Y_2$. Use the same choices for these two maps in that order.
Now $W_2$ restricted to $\ker J$ gives the same contradiction,
since changes of splitting at $s$ add only maps factoring through
$J$.

The endpoint representation $X$ is now a two-arm star
$U_1\to V\leftarrow U_2$, taking a missing arrow to be zero.
Write $k_i,e,x_i,d$ for its multiplicities of the source simples,
the sink simple, the thin single arms and the full thin star.
Equivalently $k_i$ are the kernel dimensions, $e$ the codimension
of the sum of the images, $d$ the intersection dimension and
$x_i$ the dimensions of the images modulo their intersection.
The endomorphism dimension is
\[
 H=\sum_i(k_i^2+x_i^2+k_ix_i)+e^2+d^2+
       d\sum_i(k_i+x_i)+e(x_1+x_2+d).
\]
This follows by splitting the two subspaces of $V$ into the
intersection and complements, or by the Hom formula for the six
thin types.

If $g=0$, the free data are $W_i:U_i\to V/I_i$ at each $i$
with an incoming $f$. Their changes of lift are absorbed by
the splittings at $i$. A star map lifts exactly when it
intertwines these induced maps, and the off-diagonal blocks at
$i$ are then uniquely prescribed. In case $g\ne0$, choose a
section of $Y_2:U_2\to B$ and use the splitting at $s$ to
make $W_2$ zero on that section. The free data are now
$W_1:U_1\to V/I_1$ and $W_2:\ker Y_2\to V$.
For a star map the off-diagonal block at $s$ is uniquely
prescribed on $B$ by the equation at the section. The two
compatibility equations are therefore the one for $W_2$ on
$\ker Y_2$ and the one for $W_1$ modulo $I_1$, including the
already prescribed block at $s$. The remaining block at 1
is forced. This verifies the tangent count in both cases.

First let only $I_1$ occur. If $g=0$, then $k_2=0$ since the
second direct arrow is an endpoint arrow and there are no
outgoing $f$ from 2 (otherwise $h_2\ge2$).
For $g\ne0$, if $k_2$ occurs then $Y_1$ must surject onto $B$
on every member. Otherwise use a nonzero map
$B_M/\im Y_1^M\to\ker Y_2^N$ composed with $Y_2^M$ at 2 and
with $W_2^N$ at $s$, zero elsewhere. This is a forbidden
morphism since all path maps from 2 kill $\ker Y_2^N$.
In this case $x_1=x_2=0$, $I_1=B$, and the form is
\[
 H-(k_1+d)e-k_2(e+d)
     = k_1^2+k_2^2+e^2+d^2+k_1d-e(k_1+k_2).
\]
The part $k_1^2+k_2^2+e^2-e(k_1+k_2)$ is positive definite
by completing the square in $e$. Thus a member with $d>0$
must have only $d=1$ nonzero. Its polar pairing with any
other member equals $2d+k_1$, forcing $k_1=0$ throughout.
Hence either $d$ or $k_1$ vanishes throughout and there are
at most three.
If $k_2=0$ throughout, then $e=0$ throughout: a map from the
unused sink space to $I_1$ satisfies the compatibility equations
and would lift. The form is $H-(k_1+x_1+d)c$, where
$c=\dim(V/I_1)$ is one fixed choice among $0,x_1,x_2$,
according to the incoming $f$ at 1. Explicitly
\[
 H=k_1^2+x_1^2+x_2^2+d^2+k_1x_1+d(k_1+x_1+x_2).
\]
For $c=x_1$ that coordinate cancels, giving a positive definite
form in $k_1,x_2,d$. For $c=x_2$ the result is
\[
 (k_1^2+x_1^2)/2+
       \big(d+(k_1+x_1)/2\big)^2+
       \big(x_2-(k_1+x_1)/2\big)^2.
\]
For $c=0$ this expression gains $x_2(k_1+x_1+d)$.
In either case a member with $d>0$ has only $d=1$ nonzero.
Its polar pairing forces $k_1=x_1=0$ throughout. If $d$ is zero
throughout, both displayed forms with $d=0$ are positive
definite in three coordinates. This again gives at most three.

Finally suppose both $I_i$ occur, so $g=0$. If all paths come
from one source, both $I_i$ coincide. The unused sink must
vanish by lifting a map into this common image as above, and
the other source then contributes no top by the socle condition.
Hence $h_1=h_2=1$. The incidence matrix of the $f$ has every
row and column nonzero and is a permutation matrix. Indeed
three ones together with the two direct arrows violate the
arrow norm bound, as the two rows would have squared norms
three and two and inner product two. Also $e$ and $d$ cannot
both occur anywhere in the family, since any map from the
unused sink of one member into the intersection of the other
one lifts. Put $v=d-e$ and $u=x_1-x_2$. For the two crossing
$f$ the form is
\[
 k_1^2+k_2^2+v^2+v(k_1+k_2),
\]
positive definite with $v$ of constant sign. For two loops
we must add $u^2+u(k_1-k_2)$. This form is positive definite
in four coordinates by completing squares in $k_1,k_2$.
Any singular connected block must therefore consist of
members with $k_1=k_2=d=e=0$ and $u=\pm1$.
Such a block has both signs. For any member $M$ outside the block,
the entries of $L$ to and from the block vanish, by the
block decomposition of $L+L^{\mathsf t}$ and nonpositivity
in both directions. The row of a formal single-arm type
at 1 evaluated on $M$ gives $k_1+u+v$. For the other arm it
gives $k_2-u+v$. These identities follow directly from the
star Hom spaces and the two compatibility equations.
The rows of the singular block contain two independent
combinations of the single arms, so both expressions vanish. Substitution gives
$u^2+v^2=1$. If $v=0$ then $k_1=k_2=u=0$, impossible.
Thus $v=-1$, $u=0$ and $k_1=k_2=1$, allowing at most one
further member by the Gram inequality. The singular block itself has size two.

It remains to treat the nonsingular case with two loops.
The vectors of multiplicities map to independent unit vectors
in the orthonormal coordinates
\[
 a=(k_1+k_2)/2,\qquad b=(k_1-k_2)/2,\qquad
 c=v+a,\qquad h=u+b ,
\]
since the form is $a^2+b^2+c^2+h^2$. Their pairwise scalar
products are nonpositive. We show that there cannot be four.
For $a=0$ a vector lies on the $c$-axis or $h$-axis. For $a=1$
it lies on the $a$-axis, so all others have $a=0$ and there
are at most three altogether. The only remaining possibility
is $a=1/2$, in which case $b,c,h$ all have absolute value $1/2$
by integrality. If $d>0$ ever occurs then $e$ vanishes throughout
and that member has $c\ge1$, forcing an axial unit vector with
$c=1$. This excludes the half-integral vectors, since their
$c$ is positive in this case.

Suppose then $d=0$ throughout. For each sign of $b$ at most
one half-integral vector can occur. Otherwise their $c,h$
coordinates are opposite by the scalar product inequality.
By exchanging the two sources take $k_1=0,k_2=1$ for both.
Call the members $M,N$ with $e_M=0,e_N=1$. We have
$(u_M,u_N)=(0,1)$ or $(1,0)$. Writing $m_P=\min(x_1^P,x_2^P)$,
the star formula gives in either case
\[
                        L_{NM}=1+m_N+m_M>0 .
\]
Indeed, for $d=0$ the general formula with primed letters
for the target is
\[
 L=\sum_{i=1,2}\big(k_i k_i'+x_i(x_i'+k_i')
              -(k_i+x_i)(x_{3-i}'+e')\big)
              +e(x_1'+x_2'+e').
\]
Thus there are at most two half-integral vectors. To reach four
requires also two independent axial vectors, one on each of the
$c,h$ axes. Both signs of $c,h$ on the half-integral vectors
are then prescribed by nonpositivity. They would have positive
scalar product, a contradiction. This proves the theorem.
\end{proof}

\section{Mixing projective and injective dimension one}\label{sec:mixed}

There is a rank argument for a semibrick whose members can use
different sides of the homological dimension bound. It does not
require finite global dimension. A directed cycle on one side
requires some care, since the two off-diagonal blocks in the rank
calculation use the same first-extension spaces.

\begin{lemma}\label{mixed:cycle}
Let $C$ be basic tame and let $X_1,\ldots,X_p$ be a semibrick
of rigid modules of projective dimension at most one, with
$p\ge2$. Suppose that
$\Ext^1_C(X_i,X_{i+1})\ne0$ for all $i$ modulo $p$.
For every indecomposable $F$ satisfying
$\Hom_C(F,X_i)=\Hom_C(X_i,F)=0$ for all
$i$, one has $\Ext^1_C(X_i,F)=0$ for all $i$. The dual statement
holds for injective dimension at most one.
\end{lemma}
\begin{proof}
By Lemma~\ref{geom} on the direct sum, the $p$ indicated first
extensions have dimension one and all other first extensions
among the $X_i$ vanish.

Construct a brick $U_j$ filtered by $X_1,\ldots,X_j$, starting
with $U_1=X_1$ and taking a nonsplit sequence
\[
  0\longrightarrow X_j\longrightarrow U_j
     \longrightarrow U_{j-1}\longrightarrow0 .
\]
Such a class exists, since restriction from
$\Ext_C^1(U_{j-1},X_j)$ to $\Ext_C^1(X_{j-1},X_j)$ is surjective
by the projective dimension bound on $U_{j-2}$, with $U_0=0$.
The two ends are Hom-orthogonal in both directions by the
filtration. Thus endomorphisms preserve the indicated subobject
and are determined by the two induced scalars, which agree
since the extension is nonsplit.

Write $U=U_p$ and $g=\sum_i g_{X_i}$. By additivity of the
projective Euler pairing, $U$ has projective dimension at most
one, $g_U=g$ and $g^{\mathsf t}\dimv U=0$. In particular
$\dim\Ext^1_C(U,U)=1$. Vary a monomorphic projective presentation
of $U$ as in the proof of Lemma~\ref{gind}. Five independent
general choices give pairwise Hom-orthogonal bricks $U_a$ with
the same $g$-vector. The vanishing $\Hom_C(F,U)=0$ from the
filtration persists for all five choices by semicontinuity.
This variation takes place in the ambient module category.
There is no need for the deformed bricks to retain the filtration.

If any $\Ext^1_C(X_i,F)$ were nonzero, then
$g^{\mathsf t}\dimv F<0$, forcing $\Ext^1_C(U_a,F)\ne0$ for
every $a$. This contradicts Lemma~\ref{starlemma}.
\end{proof}

\begin{theorem}\label{mixed:bound}
In a semibrick over a tame algebra with $r$ simples, the number
of rigid members having projective dimension at most one or
injective dimension at most one is at most $\max(r,2r-2)$.
The same conclusion holds when these dimensions are computed
over a common quotient through which the selected modules factor.
\end{theorem}
\begin{proof}
Work over the basic algebra $C$ of the common quotient, or
over the original basic algebra, and write $s\le r$ for its
number of simples. Rigidity descends to a quotient. Choose a
finite collection of $n$ members as in the statement. Partition
it into $P$ of projective dimension at most one and $I$ of
injective dimension at most one, making either choice if both
conditions hold. Denote by $\Delta$ the matrix of their dimension
vectors as columns, and put $E_{ij}=\dim\Ext^1_C(M_i,M_j)$.
For $i\in P$ use the row $g_i^{\mathsf t}\Delta$. For $i\in I$
use $h_i^{\mathsf t}\Delta$, where $h_i$ is the difference of
injective multiplicity vectors in a length-one coresolution.
These rows give a matrix of rank at most $\rk\Delta\le s$,
\[
 L=
 \begin{pmatrix}
  1-E_{PP}&-E_{PI}\\
  -E_{PI}^{\mathsf t}&1-E_{II}^{\mathsf t}
 \end{pmatrix}.
\]
Here $1$ denotes the appropriate identity matrix. Both
off-diagonal blocks use extensions from $P$ to $I$.

In each of the two diagonal parts every directed cycle is
isolated in the underlying undirected graph. Indeed,
Lemma~\ref{geom} and its dual give a positive semidefinite
symmetrization as in Proposition~\ref{smallpd}. The indicator of
the cycle has nonpositive quadratic value by its arrows. Hence
it lies in the kernel of the symmetrization, excluding any extra
arrow within the cycle or incident to it in that part.
Lemma~\ref{mixed:cycle} and its dual exclude all entries joining
this cycle to the other part of $L$.

If there is a cycle, its isolated block of size $p$ has rank
$p-1\ge p/2$. After setting aside all cycles, the two remaining
diagonal parts are invertible by acyclicity. The rank of the
remaining matrix is at least the larger of their sizes.
Consequently $\rk L\ge n/2$. In fact $\rk L\le s-2$. To see
this, let $x$ be the indicator of one cycle. Then $Lx=0$ but
$\Delta x\ne0$, so $\rk L<\rk\Delta$. Also the sum of the $g_i$
on this cycle, or of the $h_i$ on the injective side, annihilates
all columns of $\Delta$ by the zero row sum over the cycle.
This vector is nonzero since multiplication by the projective
or injective Cartan matrix gives $\Delta x$. Thus
$\rk\Delta<s$ and $n\le2s-4$ in this case.

In the absence of cycles each diagonal part is invertible, with
entrywise nonnegative inverse since the corresponding extension
matrix is nilpotent. Each part has size at most $s$. If $|P|=s$,
the columns $\Delta_P$ form a basis. The rows on $P$ then give
\[
   \Delta_I=-\Delta_P(1-E_{PP})^{-1}E_{PI}.
\]
This is impossible for nonempty $I$, since its dimension vectors
are nonnegative and nonzero. The same argument applies with $P$
and $I$ exchanged. Thus either $n\le s$ or $n\le 2s-2$.
Finite selection proves the assertion.
\end{proof}

\subsection*{Two obstructions to reduction by homological dimension}

\begin{example}\label{ex:infiniteboth}
There is a basic tame algebra with $J^3=0$ and a faithful semibrick
of two rigid modules \emph{both} of infinite projective and infinite
injective dimension. Use
\[
 a:0\longrightarrow1,\quad c:1\longrightarrow0,\quad
 b:0\longrightarrow2,\quad d:1\longrightarrow2,\qquad ca=ac=0 .
\]
This is a string algebra, hence tame \cite{WWstring}. Let $M$ have
spaces $(k^2,k,k)$, maps $a=(1,0)$, $b=(0,1)$, $c=0$, $d=1$.
Exchange $0,1$ and $a,c$ and $b,d$ to get $N$.
An endomorphism of $M$ is scalar by $d$ and the two projections.
In any map $M\to N$, the equation for $a$ kills the component at
$1$, then $d$ kills the component at $2$ and $b$ the one at $0$.
Symmetry gives the reverse vanishing. The pair is faithful, since
$b,da$ act independently on $M$, and $d,bc$ on $N$, with all
other nonzero corner spaces of dimension one.

In a first-order deformation of $M$, $a$ remains surjective, so
$c=0$ by $ca=0$. The map $d$ remains invertible and $(da,b)$
remains a basis of covectors. These normalize the deformation to
the constant one by changes of basis reducing to the identity,
proving rigidity. The same holds for $N$.

In $P_0^2\to M$ use the two coordinate vectors at $0$.
The kernel is $Ca$ in the second copy plus two copies of $S_2$
generated by $(b,0)$ and $(da,-b)$. The projective covers give
$\Omega(Ca)=Cc$ and $\Omega(Cc)=Ca$ by the two zero relations.
Dually the natural map $M\to I_2=D(e_2 C)$ from the functional at
$2$ is injective since the socle is $S_2$. Its cokernel is $S_1$
by dimensions. Over the opposite algebra $D S_1$ has syzygies
alternating between the two vertex simples at $0,1$, since the only
arrows leaving them in the opposite quiver form a radical-square-zero
cycle. This proves both assertions for $M$ and hence for $N$.
No proper common quotient can change these dimensions.
Both top vertices have an incoming arrow. In particular the source
and sink hypothesis is also genuinely additional.
\end{example}

\begin{example}\label{ex:bothfinite}
Even finite global dimension does not imply the mixed hypothesis.
Use arrows $a,b:0\to1$ and $c,d:1\to2$ with $cb=da=0$,
again a tame string algebra. Put $X_0=k^2$, $X_1=k^2\oplus k^2$,
$X_2=k$. Take the two inclusions for $a,b$, and
$c(u,v)=u_1$, $d(u,v)=v_2$. Take $Y$ thin with $a=c=1$ and
$b=d=0$. These modules form a faithful semibrick. Indeed $X$
alone detects all paths linearly independently within each corner.
The two projections $ca,db$ on $X$ force scalar endomorphisms.
A map $Y\to X$ vanishes by $b$ and generation at $0$.
In the reverse direction $db$ forces zero at $2$ and then $ca$
forces zero at $0$. In first-order deformations of $X$, $[a\ b]$
and the matrix with rows $ca,db$ stay invertible. The two
relations therefore allow normalization as above. On $Y$ the two
units force the other maps to remain zero, proving rigidity as well.
The kernel of $P_0\to Y$ is $Cb$, whose cover $P_1\to Cb$ has
kernel $Cc\simeq P_2$ since $cb=0$.
Thus $\pd Y=2$. Reversing the quiver and exchanging $a,c$ and
$b,d$ gives the same injective dimension. Global dimension is two
by the simple resolutions.
\end{example}

\section{Bounds under hereditary derived equivalences}\label{sec:derived}

An equivalence of derived categories can send members of one
semibrick to objects in several different degrees. We first give
a rank bound which takes these degrees into account. We then count
the possible losses of rank inside tubes. Neither argument requires a
bound on the Loewy length.

\begin{lemma}\label{der:smooth}
Let $A$ be tame. If $\Ext_A^2(M,M)=0$, then
$\dim\Ext_A^1(M,M)\leq\dim\End_A(M)$.
\end{lemma}
\begin{proof}
Use the scheme of unital actions of $A$ on $k^n$, where $n=\dim M$.
Its dimension is at most $n^2$ by the parameter count of
Lemma~\ref{geom}, now with base change by $\GL_n$.

Here is a verification of smoothness in arbitrary characteristic.
Consider a small extension $R'\twoheadrightarrow R$ of local Artin
$k$-algebras with residue field $k$ and kernel $J$ killed by the maximal
ideal of $R'$. For an action over $R$ reducing to $M$, choose a unital
linear lift $\rho:A\to\operatorname{Mat}_n(R')$. Its multiplicative
defect
\[
 f(a,b)=\rho(a)\rho(b)-\rho(ab)
 \ \in\ \End_k(M)\otimes_k J
\]
is a normalized Hochschild $2$-cocycle, by associativity of matrix
multiplication. The bimodule structure on the coefficients uses the
original action on $M$. The normalized bar resolution tensored on the
right with $M$ identifies the cohomology in degree two with
$\Ext_A^2(M,M)\otimes_k J$. Thus $f$ is the coboundary of a normalized
$1$-cochain $g$. Replacing $\rho$ by $\rho-g$ gives a lift of actions,
since $J^2=0$. The infinitesimal criterion gives smoothness at $M$.
The tangent calculation of Lemma~\ref{geom} now gives
\[
 n^2-\dim\End_A(M)+\dim\Ext^1_A(M,M)\leq n^2 .
\]
\end{proof}

\begin{proposition}\label{der:filtered}
Let $A$ be tame of finite global dimension. Suppose that the rigid
members $M_i$ of a finite semibrick can be assigned integers $h_i$
such that
\[
 \Ext^q_A(M_i,M_j)=0\quad
 \begin{cases}
  \text{for all }q\geq1 &\text{if }h_i<h_j,\\
  \text{for all }q\geq2 &\text{if }h_i=h_j .
 \end{cases}
\]
Then there are at most $2r$ such members.
\end{proposition}
\begin{proof}
Order the indices by increasing height. The Euler matrix
$L=(\chi_A(M_i,M_j))_{ij}$ is block lower triangular and has rank
at most $r$ over $\mathbb Q$, by factorization through $K_0(A)$.
The rank of a block triangular matrix is at least the sum of the
ranks of the diagonal blocks. Indeed one may combine nonsingular
minors of maximal size in those blocks.

Each diagonal block $B$ of size $m$ is $I-E$, where
$E_{ij}=\dim\Ext_A^1(M_i,M_j)$ within that height. Apply
Lemma~\ref{der:smooth} to all direct sums of the members in the block
with arbitrary multiplicities $x_i$. The result is
$x^{\mathsf t} B x\geq0$ for $x\in\mathbb N^m$. Homogeneity,
continuity and the nonpositive off-diagonal entries extend the
inequality to all real vectors by taking absolute values.
Hence $S=B+B^{\mathsf t}$ is positive semidefinite with diagonal two.
As in Proposition~\ref{smallpd}, a connected block of size at least
two has nullity at most one by Perron--Frobenius applied to the
corresponding block of $2I-S$. A singleton has rank one.
Thus $\rk S\geq m/2$. Also $\ker B\subseteq\ker S$ by positive
semidefiniteness. Summing $\rk B\geq m/2$ proves the assertion.
\end{proof}

\begin{theorem}\label{der:hered}
Suppose that $A$ is tame and there is a $k$-linear triangle equivalence
\[
 F:D^b(\operatorname{mod} A)\longrightarrow D^b(\mathcal H)
\]
for a Hom-finite, $\Ext^1$-finite hereditary abelian $k$-category
$\mathcal H$. Every semibrick over $A$ has at most $2r$ rigid members.
\end{theorem}
\begin{proof}
Every bounded complex in the hereditary category splits as the sum
of its shifted cohomology objects, by the truncation triangles and
the vanishing of higher extensions. Applied to the images of the
finitely many simple modules, this bounds the degrees of nonzero
extensions between simples. Hence $A$ has finite global dimension.

Select finitely many rigid members $M_i$. Write
$F(M_i)=X_i[h_i]$ with $X_i$ indecomposable in $\mathcal H$.
For every integer $a$,
\begin{equation}\label{der:shifts}
 \Hom_{D^b(\operatorname{mod} A)}(M_i,M_j[a])
 \simeq \Ext_{\mathcal H}^{h_j-h_i+a}(X_i,X_j),
\end{equation}
where only degrees zero and one can contribute on the right.
This gives both vanishings in Proposition~\ref{der:filtered}.
The conclusion follows by finite selection.
\end{proof}

For the sharper estimates we record two further consequences of
\eqref{der:shifts}. Within one height the $X_i$ form a semibrick of
rigid objects. Across different heights we have
\begin{equation}\label{der:orth}
 h_i<h_j\quad\Longrightarrow\quad
 \Hom_{\mathcal H}(X_i,X_j)=0=\Ext^1_{\mathcal H}(X_i,X_j).
\end{equation}
Indeed take $a=h_i-h_j$ and $a=1+h_i-h_j$. For a gap of one,
the second vanishing uses Hom-orthogonality of the original modules.
Consequently the Euler matrix on the \emph{unshifted} $X_i$ is block
lower triangular of rank at most $r$, since $K_0(\mathcal H)$ has
rank $r$. If every graph of first extensions within a height is
acyclic, its diagonal block is unit triangular after reordering.
There are then at most $r$ members. These observations are independent
of tameness.

\begin{lemma}[Counting across heights in a tube]\label{der:tube}
Consider a standard tube of rank $p$, viewed as the category of
nilpotent representations of an oriented $p$-cycle. Let a finite
family of rigid bricks be equipped with heights, with
Hom-orthogonality within each height and \eqref{der:orth} across
heights. There are at most $p$ members, and none if $p=1$.
For each directed cycle in the first-extension graph within a
height, the sum of its classes is invariant under translation
$\tau$ in the tube.
\end{lemma}
\begin{proof}
We recall the uniserial description of the tube
\cite[\S2]{DerBM}. Number its simples modulo $p$ so that
$\tau S_i=S_{i+1}$. An indecomposable with top $S_i$ and length
$\ell$ has successive factors $S_i,\ldots,S_{i+\ell-1}$ from top
to socle. Rigidity implies $\ell<p$. Indeed if $\ell\geq p$ the
quotient of length $\ell-p+1$ embeds as the bottom segment of
$\tau X$ for this indecomposable $X$, giving a nonzero self-extension
by duality. Between objects of length less than $p$ each Hom space
has dimension at most one, since the image of a generator at the top
is determined in a space of dimension at most one. The same bound
holds for first extensions by duality.

Fix one height. The tops are pairwise distinct, as are the socles,
since two objects with the same top or the same socle are comparable
by a surjection or an injection. An arrow $X\to Y$ means that there
is a nonsplit extension of $X$ by $Y$. Its middle term is a brick.
Indeed every endomorphism preserves $Y$ by $\Hom(Y,X)=0$, the two
induced scalars coincide because the extension class is nonzero,
and their common scalar determines the endomorphism by
$\Hom(X,Y)=0$. The middle term is therefore uniserial, so the top of
$Y$ immediately follows the socle of $X$ in the cyclic order.
Each vertex has indegree and outdegree at most one. In particular
the intervals along a directed cycle concatenate into a positive
number of full turns. Their sum in the Grothendieck group is a
multiple of $\sum_i[S_i]$, which is $\tau$-invariant.

There is at most one such cycle over all heights. Otherwise choose
two distinct cycles and take the earlier one first, breaking ties
arbitrarily. Starting at a top $T$ on the first cycle, concatenate
its intervals to obtain a uniserial object $U$ of length at least
$p$ filtered by the members of that cycle. Such an object exists
by the cyclic description. Each member $Y$ of the second cycle
satisfies $\Hom(U,Y)=0$ by the filtration, using
\eqref{der:orth} or the disjointness of cycles at one height.
Yet one of these $Y$ contains $T$ as a composition factor. The
segment from that occurrence down to its socle is a quotient of
$U$ and a subobject of $Y$, a contradiction.

Finally the Euler matrix in the tube has rank at most $p-1$ on
any family, since on the simples it is the identity minus a cyclic
permutation matrix. Within a height each path component gives an
invertible block and each cycle loses just one rank. The triangular
minor argument gives a lower bound of the family size minus one
for the rank, as desired.
\end{proof}

\begin{theorem}\label{der:sharp}
Assume the derived equivalence of Theorem~\ref{der:hered}. The
following upper bounds for the number of rigid members hold without
a separate tameness assumption on $A$.
\[
\begin{array}{lc}
\toprule
\mathcal H & \text{upper bound}\\
\midrule
\operatorname{mod} kQ,\ Q\text{ Dynkin or of type }\widetilde A & r\\
\operatorname{mod} kQ,\ Q\text{ of type }\widetilde D,\widetilde E & r+1\\
\operatorname{coh}\mathbb X,\ \mathbb X\text{ tubular with }t
\text{ weights} & r+t-2\\
\bottomrule
\end{array}
\]
Here $Q$ is connected and acyclic. In all these cases the bound
is at most $4r/3$. The same ratio holds for finite products of
these types and for domestic weighted projective lines.
\end{theorem}
\begin{proof}
Work with a finite selection and its unshifted objects $X_i$.
Unless there is a directed cycle within a height we already have
the bound $r$. Choose a simple directed cycle $\Gamma$ within
one height and put $u=\sum_{i\in\Gamma}[X_i]$ in $K_0(\mathcal H)$.
Write $\chi$ for the Euler form of $\mathcal H$.

We will use the following observation. If
$\chi(u,y)=-\chi(y,u)$ for every class $y$, then
\begin{equation}\label{der:both}
 \chi(u,X_i)=\chi(X_i,u)=0\quad\text{for every }i.
\end{equation}
At a different height one of the two pairings vanishes by
\eqref{der:orth}. At the same height both are nonpositive by
Hom-orthogonality for members outside the cycle. For a member of
the cycle the diagonal contribution of one in each pairing is
cancelled by at least one incoming and one outgoing arrow.

\smallskip
\noindent\emph{Quivers.}
The nonzero positive class $u$ satisfies $\chi(u,u)\leq0$ by the
cycle arrows. This excludes Dynkin type. In Euclidean type,
positive semidefiniteness of the symmetrized form places $u$
in its radical, so $u$ is a positive multiple of the null root.
Thus \eqref{der:both} applies and all $X_i$ are regular by the
defect criterion. The regular tubes are full exact and extension-closed
\cite[\S3]{LLSS}. Lemma~\ref{der:tube} bounds the total by the sum
of the nonhomogeneous tube ranks over all heights together. The
table in the proof of Lemma~\ref{lem:sharp-hereditary}, from
\cite[\S\S5.2--5.6]{LLAD}, gives at most $r$ in type $\widetilde A$
and $r+1$ in types $\widetilde D$ and $\widetilde E$. In the last
two cases $r\geq5$. A domestic weighted projective line is derived
equivalent to a Euclidean hereditary algebra
\cite[\S3.4, before Proposition~3.7]{DerFG}.

\smallskip
\noindent\emph{Tubular weighted projective lines.}
We use the structure and Riemann--Roch theorems of
Geigle--Lenzing and Lenzing--Meltzer
\cite[Theorem~5.6]{DerGL}, \cite[\S\S2.4--2.6 and Theorem~4.4]{DerLM},
also recalled in \cite[\S7.2.1, Theorem~7.17]{DerGreg}.
Every indecomposable sheaf is semistable, $\tau$ preserves slopes
and nonzero maps weakly increase slope. By Serre duality
$\Ext^1(X,Y)\simeq D\Hom(Y,\tau X)$, first-extension arrows
weakly decrease slope. Hence the cycle lies at one slope. The
category of semistables of this slope is full, exact and
extension-closed, equivalent to the category of finite-length
sheaves. It decomposes into tubes with nonhomogeneous ranks
$p_1,\dots,p_t$ given by the weights. Consequently the cycle lies
in one tube. Translation there agrees with the restriction of
$\tau$ by the same duality. Lemma~\ref{der:tube} implies $\tau u=u$.

Serre duality gives $\chi(x,y)=-\chi(y,\tau x)$, so
\eqref{der:both} holds. Put $p=\operatorname{lcm}(p_1,\dots,p_t)$.
Tubular Riemann--Roch gives, for each $i$,
\[
 0=p\chi(u,X_i)
   =\sum_{a=0}^{p-1}\chi(\tau^a u,X_i)
   =\operatorname{rk}(u)\deg X_i-\deg(u)\operatorname{rk}(X_i).
\]
Thus every member has the slope of the cycle, including those at
other heights. This also covers slope $\infty$, since every nonzero
torsion sheaf has positive degree and rank zero.
Lemma~\ref{der:tube} now bounds the count by $\sum_j p_j$.
The canonical tilting bundle gives $r=2+\sum_j(p_j-1)$
\cite[\S4]{DerGL}. The four possibilities are
\[
\begin{array}{c|cccc}
 (p_j) &(2,2,2,2)&(3,3,3)&(2,4,4)&(2,3,6)\\
 \hline
 r &6&8&9&10\\
 \sum_j p_j &8&9&10&11
\end{array}
\]
and all give the asserted ratio. For a finite product each
indecomposable belongs to a single factor and the ranks add.
\end{proof}

\begin{corollary}\label{der:attained}
Let $A$ be the endomorphism algebra of a tilting bundle $T$ on a
tubular weighted projective line of weights $p_1,\ldots,p_t$.
The maximum size of a semibrick of rigid modules over $A$ is
$\sum_j p_j=r+t-2$.
\end{corollary}
\begin{proof}
Use the equivalence induced by $\mathbf R\Hom(T,-)$
\cite[\S7.2.2]{DerGreg}. It suffices to work with right modules,
since $k$-duality preserves rigidity and Hom-orthogonality.
Take all the simple finite-length sheaves in the nonhomogeneous
tubes. They are rigid and pairwise Hom-orthogonal. For each such
sheaf $Y$ one has $\Ext^1(T,Y)\simeq D\Hom(Y,\tau T)=0$, since
$\tau T$ is locally free. Thus all their images are modules in
degree zero. Full faithfulness preserves the required vanishing
conditions and gives the lower bound. The upper bound follows
from Theorem~\ref{der:sharp}.
\end{proof}

\begin{remark}
In particular Example~\ref{ex:fourarms} attains the ratio $4/3$.
The argument uses a hereditary derived model to control extensions
between heights. It gives no such model for an arbitrary tame
algebra of Loewy length three.
\end{remark}

\subsection*{A relative condition on higher extensions}

We give a deformation argument which uses only the forward
second extensions between two groups. It gives another proof of
the vanishing at directed cycles used in Theorem~\ref{mixed:bound}.

\begin{lemma}\label{mixed:triangular}
Let $X,Y$ be finite-dimensional modules over a tame algebra $A$
with $\Hom_A(Y,X)=0$. Suppose
\[
 \Ext^2_A(X,X)=\Ext^2_A(X,Y)=\Ext^2_A(Y,Y)=0 .
\]
Then, writing $[U,V]^q=\dim\Ext^q_A(U,V)$, one has
\[
 [X,X]^1+[X,Y]^1+[Y,Y]^1
 \ \le\ [X,X]^0+[X,Y]^0+[Y,Y]^0 .
\]
\end{lemma}
\begin{proof}
Put $V=Y\oplus X$, $n=\dim V$ and let $T\subseteq\End_k(V)$ be
the upper triangular block algebra preserving $Y$. Consider the
incidence scheme of pairs consisting of a unital action of $A$ on
$V$ and a stable subspace of dimension $\dim Y$. At the point
given by the split action and $Y$, the chart of graphs of maps
$Y\to X$ identifies the incidence scheme locally with the product
of this Grassmannian chart and the scheme of actions into $T$.
Indeed the change of basis with identity diagonal and the graph
map in the lower left block carries $Y$ to its graph.

At the split action, $T$ as an $A$-bimodule is the direct sum of
$\End_k(X)$, $\Hom_k(X,Y)$ and $\End_k(Y)$. Thus the normalized
Hochschild cochains with coefficients in $T$ compute in degree
$q$ the direct sum of the three corresponding extension groups,
by the bar resolution. Write $b_q$ for the sum of their dimensions.
The lifting argument of Lemma~\ref{der:smooth} applies inside $T$:
the defect lies in $T$ tensored with the small kernel, and $b_2=0$
allows correction by a cochain with values there. Hence the
triangular action scheme is smooth at the split point. Its tangent
space is the space of $1$-cocycles, of dimension
$\dim T-b_0+b_1$. Adding the dimension of the chart gives a smooth
incidence scheme of dimension $n^2-b_0+b_1$ at that point.

The differential of the map forgetting the stable subspace has
kernel $\Hom_A(Y,X)$. Indeed stability of the graph of
$\epsilon f$ for the fixed split action says precisely that
$f:Y\to X$ is $A$-linear. Thus the differential is injective.
As in Lemma~\ref{geom}, independent linear parts on a smooth
source give a lower bound on the dimension of the image closure.
The ambient scheme of $n$-dimensional actions has dimension at
most $n^2$ by tameness. This gives $b_1\le b_0$.
\end{proof}

\begin{theorem}\label{mixed:relative}
Let $A$ be tame. Consider rigid members $M_i$ of a semibrick,
all of finite projective dimension. Give them integer heights
such that $\Ext^q_A(M_i,M_j)=0$ for every $q\ge1$ if $h_i<h_j$.
At each height form the directed graph with $i\to j$ whenever
$\Ext^q_A(M_i,M_j)\ne0$ for some $q\ge2$. Suppose no vertex is
both the head of an arrow and the tail of an arrow, including
the case of a loop. Then there are at most $2r$ selected members.
The same conclusion holds if all have finite injective dimension.
\end{theorem}
\begin{proof}
It suffices to treat a finite selection in the projective case,
since duality reverses the heights. In a single height put all
vertices with no outgoing higher extension in $P$ and the rest
in $I$. Higher extensions vanish from $P$ to every vertex
and from every vertex to $I$, within that height.
The Euler matrix at this height, in terms of the first-extension
matrix $E$, has the form
\[
  B=\begin{pmatrix}
    1-E_{PP}&-E_{PI}\\
    *&1-E_{II}
  \end{pmatrix}.
\]
Replace the unspecified block by zero and call the result $B_0$.
For arbitrary multiplicities, take $X$ to be the sum on $P$ and
$Y$ the sum on $I$. Lemma~\ref{mixed:triangular} makes the quadratic
form of $B_0$ nonnegative on nonnegative integral vectors. By
homogeneity, continuity and the nonpositive off-diagonal entries
the symmetrization of $B_0$ is positive semidefinite.

In the directed graph of $1-B_0$ the indicator of a directed cycle
has nonpositive quadratic value for $B_0$. It therefore lies in
the kernel of the symmetrization. Each such cycle is isolated,
with single arrows and no additional edges. In particular
$E_{PI}$ is zero on the rows of cycles in $P$ and the columns
of cycles in $I$.

Order the indices as cycles in $P$, remaining members of both
parts, then cycles in $I$. The matrix $B$ is block lower triangular
in these three blocks, regardless of the unspecified entries.
Each cycle of size $p$ contributes rank $p-1$, and in the middle
block the two acyclic diagonal submatrices are invertible.
Thus $\rk B$ is at least half the size of this height.
The Euler matrix over all heights is block lower triangular
and has rank at most $r$ by the finite projective resolutions.
Summing the diagonal rank estimates gives the conclusion.
\end{proof}

\subsection*{Ordered higher extensions and the odd cycle obstruction}

\begin{proposition}\label{mixed:ordered}
Let $M_1,\ldots,M_n$ be rigid members of a semibrick over a tame
algebra with $r$ simples, all of finite projective dimension.
Suppose that
\[
 \Ext_A^q(M_i,M_j)=0\qquad(i\le j,\ q\ge2).
\]
Draw $\dim\Ext^1_A(M_i,M_j)$ edges $i\to j$ whenever $i<j$.
The underlying graph is a disjoint union of Dynkin and Euclidean
graphs. Call a component exceptional for this count if it is a
cycle of length $4a+1$, $a\ge1$, with the following order. The
first $2a$ vertices in the component are sources, then comes
one vertex of indegree and outdegree one, and the final $2a$
vertices are sinks. If there are $c$ such components then
\[
                  n\le2r+c,\qquad n\le\lfloor5r/2\rfloor .
\]
In particular $n\le2r$ if some admissible order has $c=0$.
\end{proposition}
\begin{proof}
Apply the proof of Lemma~\ref{mixed:triangular} to a flag with
successive blocks $M_i^{x_i}$, ordered so that the allowed
off-diagonal maps run from $i$ to $j$ for $i<j$.
At the split action the triangular endomorphism algebra has
coefficient spaces $\Hom_k(M_i^{x_i},M_j^{x_j})$ for $i\le j$.
All degree-two obstruction groups thus vanish. The opposite
strictly triangular blocks give a chart of the flag variety by
unitriangular changes of basis. In the kernel of the differential
of the forgetful map these blocks must intertwine the split
actions and hence vanish by Hom-orthogonality. The same dimension
comparison gives
\[
             \sum_i x_i^2\ \ge\
        \sum_{i<j}x_i x_j\dim\Ext^1_A(M_i,M_j).
\]
This implies the graph assertion by positive semidefiniteness
and the Dynkin--Euclidean classification.

Write $L$ for the Euler matrix, of rank at most $r$. Its known
entries on and above the diagonal are those of $1-E$, with $E$
the strictly upper triangular adjacency matrix. For each $i$ let
$\lambda_i$ be one if row $i$ restricted to columns $i,\dots,n$
is independent of earlier rows restricted to those columns, and
zero otherwise. Then $\rk L\ge\sum_i\lambda_i$. The tests are
componentwise since the known entries have disjoint supports
across components. A bipartite component contributes at least
half its order to this sum. Indeed one can complete its unknown
lower entries, successively, so that a row with $\lambda_i=0$
is a combination of earlier rows. The resulting rank is exactly
the sum of the $\lambda_i$ for that component, and a larger
colour class gives a unit triangular minor.

Consider an odd cycle, retaining the induced order in this
component. Just before processing $i$, let $R_i$ be the matrix
of edges from past vertices to the remaining vertices, including
$i$ among the latter. Let $a_i$ be the rank lost on deleting
column $i$ of $R_i$, and $b_i$ the rank gained on then adjoining
the row of edges from $i$ to the future. Thus
\[
      \sum_i a_i=\sum_i b_i,\qquad b_i\le\lambda_i ,
\]
by telescoping and restriction to the future columns.
The loss $a_i$ equals one precisely when the unit vector $e_i$
belongs to the row space of $R_i$.

If both $\lambda_i$ and $a_i$ vanish, then $i$ must have a past
neighbour and a future neighbour $j$, since the restricted row
has entry one at $i$ and cannot be just $e_i$. Thus $e_i-e_j$
is in the row space of $R_i$, while $e_i$ is not. The two
vertices must lie in the same component of the crossing edges,
since otherwise the row space splits on their supports. The only
possible path between them avoiding the edge $ij$ uses the entire
rest of the cycle. All those edges cross the cut. If its length
is $2k$, the remaining vertices along that path, in path order,
have alternating weights $1,-1,\ldots,(-1)^k$ annihilating every
row of $R_i$. Pairing with $e_i-e_j$ forces $k$ even. The cut
has exactly $k$ past vertices, all sources, and $i$ is followed
by $k$ sinks. In particular this event occurs at most once and
requires precisely the exceptional configuration in the statement.

Hence $\sum_i(1-\lambda_i)\le\sum_i a_i$ on a nonexceptional
cycle, with an extra one allowed otherwise. This proves
$n\le2r+c$. Finally $5c\le n$, proving the second estimate.
\end{proof}

\begin{remark}
The obstruction already occurs for matrices of order five.
Let $D$ have columns $(1,0),(0,1),(-1,1),(-1,0),(0,-1)$ and
put $H=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$.
Then $D^{\mathsf t}HD$ has rank two and its upper triangle has
unit diagonal, entries $-1$ at $13,14,24,25,35$ and zeros
elsewhere. Even the common factorization on both sides of the
Euler matrix therefore does not by itself exclude this pattern.
One can even impose a positive integral matrix in the role of the
Cartan matrix. Take
\[
  K=(H^{-\mathsf t})^{\oplus m}\oplus
  \begin{pmatrix}4&-1\\1&0\end{pmatrix}
\]
and lift each column $d$ of $D^{\oplus m}$ to $(d,1,0)$, giving
a matrix $\Delta$. Then $\Delta^{\mathsf t}K^{-\mathsf t}\Delta$
is the direct sum of the $m$ examples. Let $P$ add row $2m+1$
to every other row. Replace $\Delta$ by $P\Delta$ and $K$ by
$PKP^{\mathsf t}$. This keeps the Euler matrix, makes all columns
nonnegative, and gives a strictly positive integral $K$ of
determinant one. There are $5m$ columns in dimension $2m+2$.
The enlarged Cartan factorization is purely numerical. The first Euler matrix is realized in Example~\ref{ex:pentagon} with larger ambient rank.
\end{remark}

\section{Up to three endpoint vertices with arbitrary middle layers}

\begin{theorem}[At most three top and socle vertices]\label{thm:threeends}
Let $A$ be tame with $r$ simple modules. Select rigid members of
Loewy length at most three in a semibrick and set aside the simple
ones. Suppose the unions $T,S$ of the top and socle supports of the
remaining members satisfy $|T|+|S|\le3$. Then the selected family,
including the simples, has size at most $r+\eta(r)$.
In particular the bound is four when $r=4$ and at least one
vertex lies outside $T\cup S$.
\end{theorem}
\begin{proof}
Use the faithful quotient $C$ and radical $J$ of
Section~\ref{sec:overlap}. We may suppose the nonsimple family is
nonempty. By Theorem~\ref{thm:ends}, Proposition~\ref{prop:loop-pair}
and duality, it suffices to take $T=\{1,2\}$ and $S=\{s\}$.
Write $m$ for the number of further vertices of $C$. If $m=0$,
Theorem~\ref{prop:three-small} bounds the nonsimple family by three,
so assume $m\ge1$. Each further vertex $j$ has incoming arrows
from $T$ and outgoing arrows to $s$ only, with both sets nonempty
by generation and cogeneration. Call these vertices intermediate.

If $T$ has no internal arrow, apply the dual of
Proposition~\ref{prop:toploop}. Thus there is an arrow $f$ internal
to $T$. Its image is in the radical at a vertex outside $S$, and
some arrow acts nontrivially on this image by faithfulness and the
socle condition. The latter arrow must go directly to $s$, since
$J^2M\subseteq\soc M$ on each member $M$.

\smallskip
\noindent\emph{Arrow restrictions.}
Let $E$ be the matrix of arrow counts with rows indexed by sources.
By Proposition~\ref{fpnorm}, $\|E\|_2\le2$. The column at $s$ has at
least two nonzero entries coming from a direct arrow and an
intermediate vertex. Hence no entry there can exceed one. Write
$\alpha_i:i\to s$ for the direct arrows when present and
$\gamma_j:j\to s$ for the unique outgoing arrow at each intermediate
vertex.

There is no loop $g$ at $s$. If both direct arrows occur, the loop
would saturate the squared column norm four, so by positive
semidefiniteness of $4I-E^{\mathsf t}E$ the column would have to be
orthogonal to every other column. The internal arrow $f$ makes this
impossible. If only $\alpha_1$ occurs, every internal arrow ends at
$1$. Then $\alpha_1$ is injective on $e_1JM$ by the socle condition.
A loop $g$ would give members $M,N$ with $g_M\ne0$, $e_1JN\ne0$.
A nonzero map $h:M_s/\ker g_M\to e_1JN$, viewed on $M_s$, gives a
morphism $M\to N$ by $h\alpha_{1,M}$ at $1$, $\alpha_{1,N}h$ at $s$
and zero elsewhere. Indeed $h$ kills $J^2M$ and every image of
$\gamma_j$ since $M_j=e_jJM$. The image in $e_1JN$ is killed by
every outgoing arrow other than $\alpha_1$. The morphism is nonzero
and cannot be an isomorphism since it kills $gM_s$.

When both direct arrows occur, necessarily $m=1$ and there is
just one internal arrow. Indeed $m\ge2$ again saturates the column.
For $m=1$ the rows at $1,2,j$ all have the column at $s$ in common.
None can have squared norm four by the same orthogonality argument
for rows. If there were at least two internal arrows, those and the
incoming arrow at $j$ would give, up to permutation, the entrywise
lower bound
\[
 EE^{\mathsf t}\ \ge\
 \begin{pmatrix}3&1&1\\1&2&1\\1&1&1\end{pmatrix}.
\]
The right side has largest eigenvalue greater than four, since
subtracting it from $4I$ gives determinant $-2$. This proves the
assertion. In all cases we may label the vertices so that every
internal arrow ends at $1$, and $\alpha_1$ occurs.

\smallskip
\noindent\emph{The endpoint data.}
Put $U_i=(M/JM)_i$, $V=M_s$, and
$I=\alpha_1(e_1JM)\subseteq V$. The restriction of $\alpha_1$
to $e_1JM$ is injective, and $I$ is the sum of the images of the
composites $\alpha_1 f$. At vertex $1$ we may write
\[
       M_1=U_1\oplus I,\qquad \alpha_1(u,v)=\widetilde W u+v .
\]
An internal arrow from $i$ is given by the map
$\alpha_1 f:U_i\to I$ in the second summand, ignoring $I$ when
$i=1$. The space at $j$ is identified by $\gamma_j$ with the sum
of the images of all composites through $j$, since $\gamma_j$ is
injective and the incoming maps generate $M_j$. An incoming map
from $1$ kills $I$.

Take as endpoint arrows from $i$ to $s$ a basis of $e_sJ^2e_i$,
together with $\alpha_2$ when $i=2$ and that arrow occurs.
Their numbers $h_i$ satisfy
\[
                         h_1^2+h_2^2\le4 .
\]
Indeed the preceding construction realizes arbitrary endpoint
maps, with $\widetilde W=0$. All quadratic products are the prescribed
ones or zero and all cubic products vanish. Isomorphisms induce
isomorphisms of the endpoint data, which are intrinsic on the tops
and at $s$. With dimensions $(nh_1,nh_2,2n)$ these data have
$2n^2\sum h_i^2$ parameters and at most $n^2(4+\sum h_i^2)$
dimensions per orbit. On a dense open chart the image spaces have
constant ranks and one can choose their bases regularly. Tameness
gives the asserted inequality by the count of Section~\ref{sec:fpd}.
We have $h_2>0$ since $2$ contributes to the top and its space
has zero intersection with the socle.

An endpoint morphism lifts precisely when it intertwines the
induced maps $W:U_1\to V/I$ on the two modules. The lift is unique.
Indeed the map on $I$ and on each intermediate space is the
restriction of the sink map. The missing block $U_1^M\to I_N$
is forced by the equation for $\alpha_1$, and this block does
not affect any other arrow. Thus for endpoint representations
$X_M$ we may apply the tangent count of
Theorem~\ref{prop:three-small} to
\[
  L_{MN}=\dim\Hom(X_M,X_N)-\dim U_1^M\dim(V_N/I_N).
\]
Varying $\widetilde W$ preserves every quadratic path, including
those through intermediate vertices. Hence $L$ has diagonal one
and nonpositive off-diagonal entries.

\smallskip
\noindent\emph{The star case.}
If $h_2=1$, then $h_1\le1$. Regard the endpoint data as a two-arm
star, using a zero map for any missing arm. Its kernel at $2$ is
zero by the socle condition. The two images together span $V$.
Otherwise a nonzero map from the unused quotient of $V_M$ into
$I_N\ne0$ with zero maps at the sources would lift, contradicting
the semibrick property. With the multiplicities $k_1,x_1,x_2,d$
of Theorem~\ref{prop:three-small}, we have $k_2=e=0$ and the
quadratic form of $L$ is exactly
\[
 k_1^2+x_1^2+x_2^2+d^2+k_1x_1+d(k_1+x_1+x_2)
       -(k_1+x_1+d)c .
\]
Here $c=\dim V/I$ is one fixed choice among $0,x_1,x_2$, since the
nonzero composites $\alpha_1 f$ span one or both of the endpoint
arrows at their respective sources. The three-coordinate argument
for this form in Theorem~\ref{prop:three-small} therefore bounds
the family by three.

\smallskip
\noindent\emph{A Kronecker pair with a subspace.}
Suppose $h_2=2$. Then $h_1=0$ and there are no arrows from $1$
other than $\alpha_1$. Indeed any other arrow would have a
nonzero continuation to $s$. All internal arrows are $2\to1$,
and every intermediate vertex receives arrows from $2$. There
is just one arrow $f:2\to1$ and one arrow $2\to j$ for each $j$,
since parallel arrows and another outgoing arrow would violate
the row norm bound. In particular $m\le3$.

Choose the first endpoint arrow to be $A=\alpha_1 f$ and denote
the other by $B$, taking $B=\alpha_2$ if present. Denote the
Kronecker pair $U_2\rightrightarrows V$ by $X$, and put
$D(X)=\operatorname{coker}A$. The composites through the $m$
intermediate vertices are nonzero linear forms $\ell_j(A,B)$
as elements of the algebra. As $\alpha_1$ is now injective on
$M_1$, the remaining datum is the subspace
$W\subseteq D(X)$ with inverse image $\alpha_1 M_1$. The top
at $1$ has dimension $w=\dim W$. Morphisms are precisely the
Kronecker morphisms carrying one subspace into the other under
$D$. In particular a map killed by $D$ always lifts. Accounting
for the isolated coordinate $U_1$ in the earlier formula for $L$
gives
\[
 L_{MN}=\dim\Hom_{\rm Kr}(X_M,X_N)
          -w_M\big(\dim D(X_N)-w_N\big),
\]
where $X_M$ now denotes just the Kronecker pair.

A Kronecker summand with $D=0$ splits off also in the decorated
representation by additivity. An indecomposable preinjective
has $D=0$. Its occurrence would force the whole member to be
that summand, with dimensions $(n+1,n)$ for $n\ge1$, since the
case $n=0$ gives a simple. A member with $W\ne0$ exists because
$1\in T$. Its Kronecker pair has no preinjective summand, is
nonzero, and maps nontrivially to this preinjective by the
Kronecker Hom formulas. The map lifts, a contradiction.

A regular block with $A$ invertible also has $D=0$. Its occurrence
forces the whole member to be a regular simple by the brick
condition. At that label some $\ell_j$ must vanish. Otherwise
write $A=1$ and vary the scalar $B$ to $B+\epsilon$ over the
dual numbers. Every $\ell_j$ remains invertible, so the construction
with the full space at all intermediate vertices and at $1$
gives a deformation. It cannot split, since the endpoint deformation
does not split and the endpoints are actual vertex spaces $M_2,M_s$.
Thus at most $m$ such labels occur. At the remaining regular label
$A=0$, blocks have length at most one. On a longer block write
$B=1$, $A$ a nilpotent Jordan block. Its nonzero nilpotent
endomorphism $A$ acts by zero on $D$ and would lift.

If there are no preprojective summands, a member at the label
$A=0$ consists of a vector space with a single subspace, hence
has multiplicity one as a brick. The two choices of subspace in
dimension one cannot both occur since the identity maps zero
into the full subspace. This gives at most $1+m$ members in this
case.

If a preprojective block occurs, the regular simples with $A$
invertible are excluded by the nonzero maps from the preprojective,
which automatically lift. All preprojective indices coincide.
Indeed for two distinct indices there are at least two independent
maps in the increasing direction, whereas each preprojective has
one-dimensional $D$. A nonzero linear combination killed by $D$
would give a forbidden morphism, also if the two summands occur
in the same member. Write $p,b$ for the multiplicities of the
common preprojective and the regular simple at $A=0$. The
Kronecker Hom formulas give $\dim D=p+b$ and
$\dim\End(X)=p^2+pb+b^2$, also on direct sums. Thus the
quadratic form of $L$ is
\[
 p^2+pb+b^2+w^2-w(p+b)
  =\big(w-(p+b)/2\big)^2+(3p^2+2pb+3b^2)/4.
\]
It is positive definite in three nonnegative coordinates,
so the family has size at most three as before.

In conclusion the cases requiring the Kronecker count give at
most $\max(3,1+m)$ nonsimple members with $1\le m\le3$.
The possible fourth member requires $m=3$, hence $r\ge6$.
There are at most $r-3$ simple members set aside. This proves the
claimed bound in all cases.
\end{proof}

\section{Three top vertices and one socle vertex}\label{sec:onesink}

\begin{theorem}\label{thm:onesink}
Let $\mathcal U$ consist of nonsimple rigid members of a semibrick
over a tame algebra, each of Loewy length at most three. If the
joint top support has size three and the joint socle support has
size one, then $|\mathcal U|\le4$. The dual assertion holds as well.
There is no bound on the number of other vertices.
\end{theorem}

We give a proof including a small finite computation. It subdivides
cones of arbitrary multiplicities, without testing a finite range of
dimension vectors as a substitute for the general assertion.

\subsection*{The endpoint data}
Use a finite selection witnessing all four vertices and the basic
faithful quotient $C$ as in Theorem~\ref{thm:seven}. Write
$T=\{0,1,2\}$, $S=\{s\}$ and $J=\rad C$. The only arrows are
direct arrows from $T$ to $s$, arrows $f$ within $T$, a possible
loop $g$ at $s$, and arrows on arms from $T$ through intermediate
vertices to $s$. Indeed an arrow image at a top vertex cannot meet
the socle, so is detected by some direct arrow. An arrow starting
outside $T$ must land in $S$ since its image lies in the second
radical. Thus the only possible nonzero quadratic paths are direct
arrows after $f$, $g$ after direct arrows and products on the arms.
Every $f$ has a nonzero continuation and $g$, if present, has a
nonzero predecessor. These assertions follow from faithfulness and
the top and socle conditions. There is at most one $g$ by the arrow
norm bound of Proposition~\ref{fpnorm}, since if there is a loop
some other arrow also ends at $s$.

Use $U_i$ for the top space at $i\in T$ and $V=\ker g$ at $s$
with $g=0$ if absent. For each $i$ take as endpoint arrows a basis
of $e_sJ^2e_i$ and, if there is just one direct arrow $\alpha_i$
from $i$ and both $\alpha_i J=0$ and $g\alpha_i=0$, that arrow as
well. Use the convention $g\alpha_i=0$ when $g$ is absent. Let
$h_i$ be the resulting counts. In the case of parallel direct
arrows we take only the quadratic paths as endpoint arrows.
These arrows act from $U_i$ to $V$.

We have
\begin{equation}\label{eq:sinknorm}
                    \sum_i h_i^2\le4 .
\end{equation}
Here are details of the realization argument. Arbitrary maps on
these endpoint arrows prescribe all quadratic products by linearity.
At a middle vertex use the image of the matrix of prescribed products,
with one column block per incoming arrow and one row block per
outgoing arrow. Use the column maps and row projections. On the
given family this recovery is forced by generation and the absence
of a socle there. At $i\in T$ take $U_i\oplus I_i$, where $I_i$
is the image of the analogous matrix, now with columns indexed
by the $f$ ending at $i$ and rows by the direct arrows starting
there. The $f$ vanish on radical spaces. The direct arrows on
$I_i$ are row projections. At $s$ take $V\oplus B$, with
$B=\sum_{\alpha}\im(g\alpha)\subseteq V$, and $g(v,b)=(b,0)$.
On each $U_i$ take the $B$-component of a direct arrow $\alpha$
to be $g\alpha$, and take its $V$-component to be the prescribed
endpoint arrow if included, zero otherwise. These definitions
realize all products, including all required zero products.
As $J^3=0$, quadratic relations may be used modulo all cubics,
so this suffices. On the original family the spaces $I_i$ and $B$
are recovered by the same constructions, using the joint
injectivity on radicals and generation at $s$.

In this realization the top at $i$ and the kernel at $s$ recover
the endpoint spaces intrinsically. With dimensions $nh_i$ and
$2n$, respectively, the data have dimension $2n^2\sum_i h_i^2$.
On an open chart of fixed ranks one obtains algebraic families
of total module dimension $O(n)$. Each isomorphism class uses at
most $n^2(4+\sum_i h_i^2)$ dimensions by changes of basis on the
endpoint spaces, proving \eqref{eq:sinknorm} by tameness.

\subsection*{Parallel direct arrows}
By the arrow norm bound the parallel case consists of two arrows
from a single vertex, say $0$. Their column has squared norm four, so there is no $g$,
no incoming arm at $s$ and no other direct arrow. Their row
likewise excludes all other arrows starting at $0$.
Consequently the only other arrows are $f$ from $1,2$ to $0$,
at least one from each by the top and socle supports, hence
exactly one from each by the column norm at $0$.
Both $h_1,h_2$ are positive, hence one by \eqref{eq:sinknorm}.
The two endpoint maps to $V$ are injective by the socle condition.
Denote their images by $P,Q$. The space at $0$ identifies via
the two outgoing arrows with a subspace of $k^2\otimes V$
containing
\[
                  \ell_1\otimes P+\ell_2\otimes Q
\]
for fixed lines $\ell_i\subset k^2$ given by the products.
Thus the extra datum is a subspace of dimension $w$ in the
quotient $D$ by this sum. Morphisms are precisely morphisms of
the endpoint representations preserving these subspaces.

Put $l=\dim(P\cap Q)$, $p=\dim P-l$, $q=\dim Q-l$ and
$b=\dim V-\dim(P+Q)$. These are the multiplicities of the four
thin types on the two-arm star with injective arrows.
As in the tangent count of Theorem~\ref{prop:three-small}, the
bilinear form on the multiplicity vectors given by endpoint Hom
dimension minus $w_M(\dim D_N-w_N)$ has diagonal one and
nonpositive off-diagonal entries. Indeed the latter term counts
the linear conditions on morphisms, and any first-order variation
of the subspace is absorbed by an infinitesimal automorphism by
rigidity. Its quadratic form, with $t=b-w$, is
\[
 p^2+q^2+l^2+t^2+(p+q)(l+t)+
 \begin{cases}tl&\ell_1=\ell_2,\\ bl&\ell_1\ne\ell_2.\end{cases}
\]
This follows by splitting the two subspaces of $V$ and using
$\dim D=2b+p+q+l$ for coincident lines, $2b+p+q$ otherwise.

For distinct lines $b$ and $l$ cannot both occur anywhere in
the selection. A nonzero map from one unused space to the other
intersection gives an endpoint morphism inducing zero on $D$,
which lifts and is a nonunit even on the diagonal. Thus the
last term is identically zero for distinct lines on the span
of the selection. With that term zero the form is positive
semidefinite, as one sees by completing squares in $p,q$.
With term $tl$ it is positive definite by the same calculation.
In both cases the rank is at most four. A singular connected
Gram block would give a positive dependence modulo the radical
by Perron--Frobenius. In either form a null vector with $p,q,l$
nonnegative must have $p=q=l=t=0$.
Thus on such a block every member has $p=q=l=0$ and $t=\pm1$,
with both signs occurring. These are Kronecker representations
of dimensions $(i,i+1)$ and $(j+1,j)$ on $0,s$, with $i,j\ge1$
since the members are nonsimple. Their Euler pairing in that
order is $i+j>0$, impossible. This proves the bound in this case.

\subsection*{Two endpoint arrows on one leg}
Suppose henceforth that each $i$ has at most one direct arrow
$\alpha_i$. Let $D$ be the set of vertices having one. Call $i\in D$
active if an $f$ ends at $i$ or $g\alpha_i\ne0$. When $h_i=0$,
$i$ must have a direct arrow, as otherwise all outgoing arrows
would be zero by detection of their images at $s$. It must then
receive an $f$, since otherwise either its direct arrow or
$g\alpha_i$ would have been counted. Also no $f$ starts there.

If $h_i=2$, the other two vertices $j,k$ have count zero by
\eqref{eq:sinknorm}. Both receive $f$ from $i$. There can be
no loop at $s$. Such a loop requires $g\alpha_i\ne0$, hence
three direct arrows, and the saturated column at $s$ would
exclude any $f$ from their sources. If $i$ has a direct arrow,
it cannot also have a loop at $i$, since the row at $i$ would
be saturated and meet another row in the column at $s$.
The arrows $i\to j,k$ are single by the row norm. Thus on
$U=U_i$ and $V$ we have a Kronecker representation $X$, and
the products through $j,k$ give nonzero linear forms $A_j,A_k$
in the two Kronecker arrows, possibly proportional. The direct
arrow from $i$, when present, is an endpoint arrow.

At each $l=j,k$ the space identifies with a subspace of $V$
containing $\im A_l$. Write $W_l\subset D_l(X)=\operatorname{coker} A_l$
for the resulting subspace in the quotient. Morphisms between
members are exactly the Kronecker morphisms preserving these
subspaces. Indeed at the intermediate vertices all spaces are
images of product matrices, hence the induced maps exist uniquely.
Only $i$ can start an arm, and by the row norm at most two arrows
from $i$ go to intermediate vertices. Each such vertex therefore
has just one incoming arrow, since two parallel ones would
violate the same row bound in the presence of $i\to j,k$.

We record the Kronecker count explicitly. A summand with
$D_j=D_k=0$ splits off the whole decorated representation by
additivity of the constructions. A preinjective has this property.
It would have to be an entire member and have dimensions $(n+1,n)$
with $n\ge1$. A member with some $W_l\ne0$ exists since $l\in T$.
It has no preinjective summand and maps nontrivially to this
preinjective by the Kronecker Hom formulas. This lifts, a
contradiction.

Write $P_n$ for the preprojective of dimensions $(n,n+1)$.
Each $D_l(P_n)$ has dimension one. All occurring preprojective
indices differ by at most one, since for a larger gap at least
three maps in the increasing direction would give a nonzero
linear combination killed by both $D_l$. Such a map between
summands always lifts and is a nonunit. A regular block away
from the zeros of $A_j,A_k$ has both cokernels zero. At a zero
the local nilpotent parameter acts by zero on both cokernels.
Thus regular blocks must be simple in their tubes, since a
nonzero nilpotent endomorphism killed by the two functors would
lift. A regular simple away from both zeros cannot coexist with
a preprojective, which would map nontrivially to it.

Suppose a preprojective occurs. For a member let $p$ count
its preprojectives and $b_\lambda$ the regular simples at
each distinct zero $\lambda$ of $A_j,A_k$. Write $\lambda_l$
for the zero of $A_l$ and $w_l=\dim W_l$. The tangent count
for the two independently varying subspaces gives
\[
 1=p^2+p\sum b_\lambda+\sum b_\lambda^2
       -\sum_{l=j,k}w_l(p+b_{\lambda_l}-w_l).
\]
Indeed the first three terms give the Kronecker endomorphism
dimension by the adjacent-index condition. Changes of the
subspaces leave the intermediate spaces unchanged. For distinct
zeros, completing squares gives the lower bound
$p^2/2+p\sum b_\lambda/2+3\sum b_\lambda^2/4$.
For coincident zeros it gives $(p^2+b_\lambda^2)/2$.
In the coincident case the form is positive definite in the
four nonnegative coordinates $p,b_\lambda,w_j,w_k$ by the same
completion. The Gram argument above bounds the count by four.
For distinct zeros the lower bound forces just one Kronecker
summand. Each regular label occurs at most once, since its only
possibly nonzero decoration is a subspace of a line, and the
choices are comparable. At each fixed preprojective index the
subsets of $\{j,k\}$ with $W_l\ne0$ must form an antichain, of
size at most two. If both adjacent indices occur, the two maps
in the increasing direction can be obstructed only if the
smaller index has both decorations full and the larger has
both empty. Hence at most two preprojectives occur altogether.

If no preprojective occurs, the only endpoint summands are
regular simples. At each label the decorations decompose by
splitting the two subspaces of the multiplicity space into
their intersection and complements. Thus each member has just
one endpoint simple. For coincident zeros at most two members
at that zero are possible by the antichain argument, and for
distinct zeros at most one at each. At any other label a
first-order variation of the projective parameter lifts unless
an intermediate column of products vanishes there. Indeed a
nonzero column stays of rank one, so its image gives a free
space over the dual numbers, and both $A_l$ stay invertible.
The lifted variation cannot be trivial since the endpoint pair
varies nontrivially. Each intermediate column of linear forms
is not identically zero by faithfulness, hence vanishes at most
once. The at most two such columns allow at most two further
rigid members. This proves the bound whenever some $h_i=2$.

\subsection*{The three-arm star and its bilinear form}
It remains to consider $h_i\le1$ for all $i$. Put $H=\{i:h_i=1\}$
and write $X_i:U_i\to V$ for the endpoint maps, taking the
missing ones to be zero. These are representations of the
inward three-arm star. The internal arrows are indexed by a set
$F\subseteq T\times D$. Indeed two from $i$ to $j$ would have
proportional products with $\alpha_j$, and some nonzero combination
would act by zero by detection on the radical at $j$.
Put
\[
 A_j=\{i:(i,j)\in F\},\quad R=\{j:A_j\ne\varnothing\},
 \quad Y=\{j:g\alpha_j\ne0\},\qquad L=R\cup Y .
\]
Thus $L$ consists of the active vertices. We have
\[
 I_j=\sum_{i\in A_j}\im X_i,\qquad B=\sum_{i\in Y}\im X_i.
\]
All products used in these formulas are nonzero scalar multiples
of the indicated endpoint arrows by faithfulness. The space at
$i$ is $U_i\oplus I_i$. For $i\in L$ the remaining free data are
arbitrary maps $W_i:U_i\to V$, with
\[
      \alpha_i(u,v)=(W_i u+v,\ Y_i u),
      \qquad Y_i=g\alpha_i .
\]
Here $Y_i$ denotes the product on top spaces, zero if $i\notin Y$.
Outside $L$, a direct arrow is itself $X_i$ when present. All
other maps are prescribed by the products. The middle spaces
do not depend on the $W_i$.

Write $u_i=\dim U_i$, $v=\dim V$, $b=\dim B$, $a_i=\dim I_i$.
Use primes on the target. On two endpoint representations $X,X'$
consider the biadditive form
\begin{equation}\label{eq:sinkform}
 \mathcal D_{\star}(X,X')=\dim\Hom_{\rm star}(X,X')
       -\sum_{i\in L}u_i(v'-a_i')+bv',\qquad Q(X)=\mathcal D_{\star}(X,X).
\end{equation}
For all star representations with missing maps zero one has
$Q(X)\ge0$. Indeed realize $n$ copies of the given endpoint
data and vary all $W_i$. Any isomorphism induces an endpoint
automorphism. Once it is fixed, the remaining blocks are of
types $U_i\to I_i$ and $B\to V$. This follows from the radical
and kernel descriptions, since the induced maps on $I_i$ and
$B$ are forced by the sink map on $V$, and intermediate spaces
are images of products. The equation on each active direct
arrow then determines the target $W_i$ from the original one.
The parameter dimension is $n^2\sum_{i\in L}u_i v$, and each
isomorphism class occupies dimension at most
\[
 n^2\big(\dim\End_{\rm star} X+\sum_{i\in L}u_i a_i+bv\big).
\]
The tame parameter count proves the assertion.

For the selected members the matrix of $\mathcal D_{\star}$ has nonpositive
off-diagonal entries and diagonal one. In fact for a star morphism
$(p_i,q)$ the only remaining equations, with extra blocks
$r_i:U_i\to I'_i$ and $h:B\to V'$, are
\begin{equation}\label{eq:sinkshift}
               qW_i+hY_i=W'_i p_i+r_i,\qquad i\in L .
\end{equation}
A star map preserves the indicated image spaces and induces the
unique maps on intermediate vertices. This verifies the description
even with loops among the $f$, since every such arrow kills the
radical and factors through its product. Hence $\mathcal D_{\star}$ is the number
of unknowns minus the number of equations, proving the off-diagonal
claim. On the diagonal a variation of the $W_i$ by arbitrary maps
over the dual numbers is a self-extension. A splitting gives
infinitesimal base changes reducing to the identity whose equations
are \eqref{eq:sinkshift} with the prescribed defects. Thus the
equation map is surjective, and its kernel has dimension one.

\subsection*{Restrictions on the summands}
By the classification in type $D_4$ \cite{Gab}, there are twelve
indecomposable star types. Write $K_i$ for the three source
simples, $P_J$ for the thin type with centre of dimension one,
active legs $J\subseteq T$ and identity maps on those legs, and
$Z$ for the type with three distinct lines in a two-dimensional
centre. Write $E(X)$ for the set of nonzero legs of a type,
empty for $K_i$. For $J\subseteq T$ the dimension of the sum of
the images on those legs is
\[
                  m_J(X)=\min(v(X),|J\cap E(X)|).
\]
This computes $a_i=m_{A_i}$ and $b=m_Y$. For clarity the Hom
dimensions used in \eqref{eq:sinkform} are
\[
\begin{array}{c|ccc}
 & K_j&P_{J'}&Z\\\hline
 K_i&\delta_{ij}&0&0\\
 P_J&{\bf1}_{j\in J}&{\bf1}_{J\subseteq J'}&\max(0,2-|J|)\\
 Z&1&\max(0,|J'|-1)&1
\end{array}
\]
by the elementary equations for preservation of the lines.

We use the following necessary restrictions on the types appearing
anywhere in the selection.
\begin{enumerate}
\item Each $E(X)$ is contained in $H$. A $K_i$ can occur only for
$i\in L$, since otherwise a kernel vector would lie in the socle
at a top vertex. Indeed all arrow images of this vector at
nonsocle vertices are detected by the path products.
\item For every $j\in R$ one has $m_{Y\setminus\{j\}}=m_Y$ on
each occurring type. Otherwise for some $M$ choose a nonzero
map from $B_M$ vanishing on all images of $Y_i^M$ for $i\ne j$
and landing in $I_j^N\ne0$ for some $N$. This gives a nonzero
morphism \eqref{eq:sinkshift} with zero endpoint map, impossible
even on the diagonal. Thus if $Y\ne\varnothing$ then
$Y\setminus\{j\}$ must be nonempty for each $j\in R$.
\item If $K_i$ occurs for $i\in Y\setminus R$, then
$m_{Y\setminus\{i\}}=m_Y$ on every occurring type. Indeed a
counterexample would give a nonzero map $l:B_M\to\ker X_i^N$
vanishing on the other $Y_j^M$ images. Use $p_i=lY_i^M$ and
$h=W_i^N l$ with all other blocks zero. This solves
\eqref{eq:sinkshift} and gives a nonzero morphism with zero map
on $V$, a contradiction. In particular $K_i$ is excluded when
$Y=\{i\}$, since $B$ is nonzero somewhere.
\item If $F=\{(k,k)\}$ and $|Y|\le1$, the types $P_J,P_{J'}$
with $J\subseteq J'$, $k\notin J$ and $k\in J'$ cannot occur
together. The obvious inclusion of star summands has zero
$k$-component and its centre image lies in $I'_k$. Thus the
equation at $k$ is solvable. If $Y=\{i\}$, necessarily $i\ne k$
by the second restriction, and $Y_i:U_i\to B$ is bijective by
the third. Hence $h$ can solve the equation at $i$ independently.
This produces a nonzero map, a nonunit also when both types occur
in the same member.
\end{enumerate}

\subsection*{Finite verification of the bound}
For reproducibility we specify the full calculation. It uses only
integer arithmetic and rational elimination. The accompanying
\texttt{verify\_sink.py} implements it.

For each $d=0,1,2,3$ take $D$ to be the first $d$ vertices in
$0,1,2$. Enumerate $F\subseteq T\times D$ and $Y\subseteq D$.
The matrix with rows
\[
  (({\bf1}_{(i,j)\in F})_{j\in D},{\bf1}_{i\in D})
             \quad (i\in T), \qquad
  (0,\ldots,0,{\bf1}_{Y\ne\varnothing})
\]
must have operator norm at most two, as it is a submatrix of
the arrow matrix. Test this by positive semidefiniteness of
four times the identity minus its row Gram matrix.
Use the second restriction above. Let $P$ be the set of first
coordinates in $F$. Require $P\cap(D\setminus L)=\varnothing$,
as an inactive direct arrow and a nonzero product starting at the
same vertex would give two endpoint arrows there. Enumerate
\[
             (T\setminus D)\cup P\cup(D\setminus L)\cup Y
                       \ \subseteq\ H\ \subseteq\ T .
\]
These are necessary inclusions by the definitions and the
observation about $h_i=0$. We allow all remaining choices even
if some may be unrealizable.

Represent a vector of star multiplicities by a sorted tuple,
repeating the type indices with their multiplicities. Use
indices $0,1,2$ for the $K_i$, $3+\sum_{i\in J}2^i$ for $P_J$
and 11 for $Z$. Use the polar form
$\beta(x,y)=\mathcal D_{\star}(x,y)+\mathcal D_{\star}(y,x)$. Start with the ordered list of
coordinate vectors for all types allowed individually by the
four restrictions. Maintain a set of candidate vectors, initially
empty. Apply the following recursion to the list.
\begin{enumerate}
\item If a column $x$ has $Q(x)<0$, discard the entire profile.
If some $\beta(x,y)<0$ for distinct columns, take the
lexicographically least triple $(\beta(x,y),x,y)$ with $x$ earlier
in the list. Set $z=x+y$. Discard the profile if $Q(z)<0$, or
if $Q(z)=0$ and $\beta(z,t)<0$ for some column $t$. Indeed in
the latter case $Q(nz+t)<0$ for large $n$.
\item Otherwise, when such a pair was chosen, recurse on each
of the two lists obtained by replacing just $x$, respectively
just $y$, by $z$, keeping the slot unchanged. This covers the
entire original nonnegative integral cone, by comparing the two
coefficients and subtracting the smaller.
\item If there is no negative pair, add to the candidate set
each column of $Q$-value one and every sum of two zero columns
of $Q$ with mutual polar value one.
\end{enumerate}
Indeed at a terminal list the expansion of $Q$ in the column
coefficients has only nonnegative integral terms. For $Q=1$
exactly one term is one. Thus a member vector equals a
candidate plus a nonnegative combination of columns of
$Q$-value zero. Every such null column $u$ has $\beta(u,v)\ge0$
for every nonnegative integral $v$, by applying the tame inequality
to $nu+v$. Dropping the extra columns therefore preserves pairwise
nonpositivity of the polar form. The candidate vectors obtained
for different members must be distinct, since $\beta(x,x)=2$
on the candidates. Pairwise exclusions also persist because the
chosen support only shrinks.

Remove candidates violating any type exclusion. Join distinct
remaining candidates when their sum respects the exclusions and
their mutual polar value is nonpositive. Compute the maximum
clique size by taking, for each possible first vertex in sorted
order, one plus the maximum for the sublist of its later
neighbours, with value zero on the empty list. The following
table includes the initial call in the maximum recursion count
for the subdivision, and reports the largest candidate list and
clique over nondiscarded profiles.
\[
\begin{array}{c|rr|rrr}
d&\text{profiles}&\text{discarded}&\text{calls}&
                 \text{candidates}&\text{clique}\\\hline
0&1&0&1&9&3\\
1&12&2&275&24&4\\
2&97&32&275&24&4\\
3&35&22&279&24&4
\end{array}
\]
Every selected family gives a clique by the preceding argument.
This proves Theorem~\ref{thm:onesink}. \hfill$\square$

\section{Composites and the remaining arrow maps}\label{sec:comp4}
We give the reduction used in the four-vertex case. The notation
of Section~\ref{sec:sep} is in force, with $J^3=0$. Allow intermediate vertices outside $T\cup S$ in the faithful
quotient $C$. Write $F,D,G$ for the matrices of arrows inside $T$,
from $T$ to $S$, and inside $S$, with starting vertices indexing
rows. There is no arrow from $S$ to $T$. Write $H$ for the path
algebra of the bipartite quiver on $T,S$ whose arrow matrix is
$B_{ij}=\dim e_j J^2 e_i$, using a basis of composites. This
notation is local to this reduction.

For a member $M$ let $U_i$ be its top at $i\in T$ and $V_j$ its
socle at $j\in S$. The quadratic paths give an $H$-module $X$
on these spaces, since they annihilate the radical and land in
the socle. For each $i\in T$ take the image $I_i(X)$ of the block
matrix with columns indexed by arrows $f:h\to i$ in $F$ and rows
by arrows $a:i\to j$ in $D$, with entries $(af)_X:U_h\to V_j$.
For each $j\in S$ take the image $W_j(X)$ of the matrix with
columns indexed by arrows $a:i\to j$ in $D$ and rows by
$g:j\to l$ in $G$, with entries $(ga)_X:U_i\to V_l$.
These images are additive in $X$. At a remaining vertex take the
image of the matrix of all quadratic composites through it, with
incoming columns and outgoing rows.

Indeed $I_i$ identifies with the radical at $i$, which is generated
by the incoming arrows and detected by the outgoing direct arrows,
since the internal arrows kill the radical. Similarly $W_j$ is the
quotient at $j$ by the socle. Choose splittings to write
\[
 M_i=U_i\oplus I_i,\qquad M_j=V_j\oplus W_j,\qquad
 a_M=\begin{pmatrix} Z_a&R_a\\ L_a&0\end{pmatrix}.
\]
Here $R_a$ is the row projection and $L_a$ the column map above.
At an intermediate vertex the incoming maps factor through $U$,
with images generating that space, and the outgoing maps into $V$
are jointly injective, so its image description is forced as well.
The internal arrows are given by the other column maps into $I$
and row projections from $W$. At intermediate vertices use the same
column and row convention. Conversely every $X$ and arbitrary
maps $Z_a:U_i\to V_j$ give a $C$-module. All quadratic relations
hold by construction and all cubic products vanish. This works
even when the constructed module has additional top or socle
outside the prescribed sets. One recovers $U$ intrinsically by
quotienting at $T$ by all incoming images and $V$ by taking the
common kernel of outgoing arrows at $S$. Those descriptions hold
for these auxiliary modules too.

Write $L_X=(U,W;L_a)$ and $R_X=(I,V;R_a)$ for the resulting
representations of the direct quiver $D$. A morphism between the
constructed modules induces a morphism of $H$-modules $X\to Y$,
and hence the prescribed maps at $I,W$ and the intermediate vertices. The remaining blocks
$u_i:U_i^X\to I_i^Y$ and $v_j:W_j^X\to V_j^Y$ give the linear map
\[
 (u,v)\longmapsto (R_a^Y u_i-v_j L_a^X)_{a:i\to j}.
\]
Its kernel and cokernel are $\Hom_D(L_X,R_Y)$ and
$\Ext_D^1(L_X,R_Y)$, respectively, by the arrow complex.
The kernel gives morphisms inducing zero on $X$, hence vanishes
between every pair of members, even on the diagonal. In particular
it vanishes for all ordered pairs of indecomposable $H$-summands
occurring anywhere in the selection.

\begin{lemma}\label{lem:qcomp}
For $H$-modules $X,Y$ define
\[
 E(X,Y)=\sum_{a:i\to j}\dim U_i^X\dim V_j^Y-
 \sum_i\dim U_i^X\dim I_i^Y-\sum_j\dim W_j^X\dim V_j^Y .
\]
Put $Q(X,Y)=\dim\Hom_H(X,Y)-E(X,Y)$.
These forms are biadditive on direct sums. For all $X$ one has
$Q(X,X)\ge0$. For summands of the selected members,
$E(X,Y)=\dim\Ext^1_D(L_X,R_Y)\ge0$. On the full $H$-modules
of the members the matrix $Q$ has diagonal one and nonpositive
off-diagonal entries.
\end{lemma}
\begin{proof}
Fix $X^n$ and let all remaining blocks $Z$ vary freely.
An isomorphism acts by an automorphism of $X^n$ on the intrinsic
data and by changes of the two splittings. Its orbit in the $Z$
coordinates therefore has dimension at most $n^2$ times the sum
of $\dim\End_H(X)$ and the two subtracted terms of $E(X,X)$.
The tame parameter estimate of Section~\ref{sec:fpd} has an extra
term $O(n)$, giving the first assertion as $n$ tends to infinity.

For selected members the arrow complex gives the second assertion.
An $H$-map $h:X\to Y$ lifts precisely when the pushout of $Z_X$
along $R_h$ and the pullback of $Z_Y$ along $L_h$ agree in
$\Ext^1_D(L_X,R_Y)$. This is just the remaining direct-arrow
equation modulo the changes of splitting. The kernel of this
difference map on Hom is the original module Hom, giving the
off-diagonal inequality. On the diagonal the difference map is
surjective. Indeed perturb $Z$ by arbitrary maps over the dual
numbers. By rigidity this deformation is trivial via a change
of basis reducing to the identity. The induced infinitesimal
endomorphism of $X$ realizes the prescribed difference modulo
changes of splitting. Its kernel has dimension one.
\end{proof}

\begin{lemma}\label{lem:full4}
The components of $H$ are Dynkin or Euclidean.
Let $X$ be a general homogeneous quasi-simple of a Euclidean
component. The natural inclusion and surjection are isomorphisms
\[
 I_i(X)\ \longrightarrow\ \bigoplus_{a:i\to j} V_j^X,\qquad
 \bigoplus_{a:i\to j}U_i^X\ \longrightarrow\ W_j(X)
 \quad(i\in T,\ j\in S).
\]
\end{lemma}
\begin{proof}
Arbitrary matrices for the $B$ arrows can be realized by the
construction above, with all $Z=0$. On a nonempty open set of
constant ranks all images admit algebraic bases on charts.
Isomorphic modules give isomorphic $H$-modules. Scaling any
dimension vector by $n$ and applying the tame parameter estimate
therefore gives the nonnegativity of the hereditary quadratic form
on that vector. This yields the first assertion.

Suppose the first inclusion is generically proper for one $i$.
Take $2n$ pairwise distinct homogeneous quasi-simples with this
defect, and write $X'$ for their sum. Add $n$ copies of the source
simple at $i$ to $X'$. Vary only the $Z$ maps on the added
$k^n$, using a fixed complement of $I_i(X')$ in the displayed
target. There are at least $2n^2$ free parameters. In any
isomorphism the added $k^n$ is invariant in the top, since
there are no maps from that simple to $X'$ by indecomposability
of the nonsimple summands. On the sink spaces only $2n$ independent
scalars act, by Hom-orthogonality of the quasi-simples and the
zero sink spaces of the added module. The $L_a$ vanish on the
added top. Thus, after restriction to it and projection modulo
$I_i(X')$, the parameter transforms only by $\GL_n$ and these
scalars. Maps in the other direction from $X'$ to the simple
have no effect. Each isomorphism class therefore has dimension
at most $n^2+2n$, a contradiction to tameness as the constructed
modules have dimension $O(n)$. Duality proves the second assertion.
\end{proof}

For two vertices on each side only a Kronecker component or the alternating
square is needed. The generic points in the proof can equivalently
be taken thin with nonzero arrow scalars, varying the ratio on
the two paths or the alternating product around the square.
In particular a double edge $i\to j$ of $B$ forces
\begin{equation}\label{eq:double-norm}
                 F_{ih}\ge D_{hj},\qquad G_{lj}\ge D_{il}
                     \quad(h\in T,\ l\in S).
\end{equation}
These follow by counting the columns feeding $I_h$ and the rows
receiving $W_l$. For the square the same count forces each of
$F,G$ to have at least as many arrows as $D$.

\subsection*{Two vertices on each side, Dynkin composites}
\begin{proposition}\label{prop:thin4}
Suppose $|T|=|S|=2$, the direct arrows have no repetitions,
at least one internal arrow occurs and $H$ is Dynkin componentwise.
Then there are at most four nonsimple members. Arbitrary
intermediate vertices are allowed.
\end{proposition}
\begin{proof}
We specify the finite calculation fully. The script
\texttt{verify\_two\_two.py} implements it, using $A$ for $D$.
All matrices $F,D,G,B$ are $2$ by $2$. The first three have
entries between zero and two, $D$ is binary, and
\[
 \left\|\begin{pmatrix}F&D\\0&G\end{pmatrix}\right\|_2\le2
\]
by Proposition~\ref{fpnorm}. Thus $1\le\sum D_{ij}\le3$, since
the full square already has norm two and could have no attached
internal arrow. The matrix $B$ is binary with at most three ones.
The following describes the enumeration.
\begin{enumerate}
\item Enumerate triples $(F,D,G)$ satisfying these conditions with
$F$ or $G$ nonzero. Keep the lexicographically least triple in
row order under independent permutations on each side and
$(F,D,G)\mapsto(G^{\mathsf t},D^{\mathsf t},F^{\mathsf t})$.
Every internal arrow must admit a direct continuation on the
top side or a direct predecessor on the socle side.
\item For each $B$ use $F\le BD^{\mathsf t}$ and
$G\le D^{\mathsf t} B$ entrywise. Indeed each $f:h\to i$
is detected by the vector of its products with all direct arrows
leaving $i$. This map on the arrow span is injective, since an
image killed by all these arrows would be in the socle at $i$.
Choose for a single $f$ any nonempty subset of the possible
coordinates $j$ with $D_{ij}B_{hj}=1$ as its nonzero products.
For two parallel $f$ the two coordinates are necessary and
we may choose the arrow basis giving the two coordinate vectors.
Use the transposed rule on the other side. We allow entries of
$B$ supplied entirely by paths through intermediate vertices.
\end{enumerate}

The indecomposables of $H$ are thin intervals on paths of order
at most four. Enumerate their supports as binary four-vectors
with one more vertex than induced edges. In computing $I_i$ from
an interval, intersect the support of each product column with
the present sinks, keeping only columns from present sources.
Its rank is the number of distinct nonempty supports capped at
two. Two different nonempty supports in two rows give independent
columns. Two columns both using both rows would require a square
in $B$ or two parallel arrows, already normalized above.
The dual rule computes $W_j$. Thus unknown nonzero scalar
coefficients have no effect on the forms. Between two intervals
use a scalar on every common vertex and impose equality across
common arrows, with zero for any map forced to vanish by a
boundary arrow. This computes the Hom term in Lemma~\ref{lem:qcomp}.

Next retain only possible sets of occurring interval types.
Require that they cover the four vertices and every $B$ edge,
by faithfulness. Require $E\ge0$ on all ordered pairs.
For distinct types $X,Y$ with a nonzero map $h:X\to Y$, require
at least one of the following.
\begin{itemize}
\item $X,Y$ share a top vertex and some occurring $Z$ has
$E(X,Z)E(Y,Z)>0$.
\item $X,Y$ share a socle vertex and some occurring $Z$ has
$E(Z,X)E(Z,Y)>0$.
\end{itemize}
In fact extend $h$ by zero between the corresponding summands.
If the first condition fails, the pullback along $L_h$ of every
target class is zero, since $L_h$ is determined on tops and the
two Ext spaces must both be nonzero to give a nonzero pullback.
The dual condition tests pushout along $R_h$. If both fail then
$h$ lifts, giving a nonzero morphism and a nonunit even on the
diagonal. It suffices to work with inclusion-maximal sets passing
these necessary tests.

Use the cone subdivision of Section~\ref{sec:onesink}, first on
all types to discard a profile with any witness to $Q(x,x)<0$,
then on each retained set to find unit candidates. For precision,
number the types by increasing binary vector with the top entries
first. Among negative polar pairs choose the least triple
$(\beta(x_i,x_j),i,j)$ with $j<i$ in the current column order,
where $\beta(x,y)=Q(x,y)+Q(y,x)$. A negative diagonal discards
the profile. A negative pair with a null column does so too,
by scaling that column. At the leaves retain with each candidate
$x$ the null columns $z$ with $\beta(x,z)=0$.
Every unit is a candidate plus a nonnegative integral combination
of such columns. As above, any five members would yield five
distinct candidates with pairwise nonpositive polar form.

There are $602$ profiles, of which $280$ have negative witnesses.
The rest give $350$ maximal sets in total. Nine have five-cliques
of candidates, totalling $1057$ cliques. On each of these nine
sets the union of all retained null columns has size at most one.
Write $z$ for that column or zero if absent. For each clique
$x_1,\ldots,x_5$ test the necessary inequalities
\[
 Q(x_i,x_j)+n_i Q(z,x_j)+n_j Q(x_i,z)\le0
                       \quad (i\ne j),\qquad n_i\ge0 ,
\]
with $n_i=0$ if $z$ was never retained for $x_i$. These are the
two directions of Lemma~\ref{lem:qcomp}, using $Q(z,z)=0$.
In fact each of the $1057$ cliques fails one directed inequality
independently of the allowed multiplicities. To verify this, scan
the twenty ordered pairs of distinct candidates until one has
$Q(x_i,x_j)>0$ with both of the following properties.
\begin{itemize}
\item Either $n_i$ is forced to be zero or $Q(z,x_j)\ge0$.
\item Either $n_j$ is forced to be zero or $Q(x_i,z)\ge0$.
\end{itemize}
Such a pair occurs in every clique. Its left side is strictly
positive throughout the allowed orthant. There is no multiplicity
cutoff in this computation.
\end{proof}

\subsection*{The two possible Euclidean diagrams}
Suppose now $|T|=|S|=2$ with no parallel direct arrows.
An elementary exclusion used below is the following. If for one
direct arrow $a:i\to j$ there is a nonzero subspace of some
$I_i$ detected only on $a$, then in every member the other direct
arrows into $j$ must generate $W_j$ by their $L$ maps. Otherwise
a nonzero map from the unused quotient of $W_j$ into the image
of that subspace in $V_j$ gives a kernel element of the arrow
complex, using the inverse on that subspace at $i$. There is a
dual exclusion too.

\begin{lemma}\label{lem:square4}
If $B$ is the full square there are no internal arrows.
\end{lemma}
\begin{proof}
If any internal arrow occurs, $D$ has at least one edge.
By Lemma~\ref{lem:full4} and the bound of eight arrows in
$F,D,G$ together, $D$ has at most two. For a single edge or a
matching, the lemma forces both $I_i$ and $W_j$ to occur for
each incident pair, contradicting the exclusion.
Otherwise by duality $D$ consists of $a_i:i\to j$ from both
sources. Both $I_i$ occur, so each $L_{a_i}$ separately surjects
onto $W_j$ in every member. At least two internal arrows leave
$j$ by the lemma. No two can go to the same vertex, since
their products with $a_1$ would be linearly dependent and a
nonzero linear combination would then kill $W_j$ in every
member, contrary to faithfulness. Thus one is a loop $g$ at
$j$. The maps $ga_i$ both act nontrivially and their images
equal $gW_j$ in each member. Each $I_i$ is a sum of images of
products ending at $j$, each a scalar multiple of the corresponding
$ga_h$, with at least one nonzero coefficient. Hence
$I_1=I_2=gW_j$ as subspaces of $V_j$. A nonzero map from some
$W_j$ to this common image, using both row inclusions, again
gives a forbidden kernel element.
\end{proof}

\begin{proposition}\label{prop:simpledouble}
Continue with two top and two socle vertices and simple direct
arrows. If $B$ has a double edge and an internal arrow occurs,
there are at most $4+\eta(r)$ nonsimple members.
\end{proposition}
\begin{proof}
Write $t\to x$ for the double edge of $B$ and $p,y$ for the
other top and socle vertices, respectively. No other $B$ edge
meets $t$ or $x$. Let $m$ be the number of direct arrows to $x$
and $n$ the number from $t$. In the separated quiver the
degrees of $t^+$ and $x^-$ are both at least $m+n$ by
\eqref{eq:double-norm}.

If $t\to x$ occurs directly and $m=n=1$, this direct edge is
isolated in $D$ and both a loop at $t$ and one at $x$ are forced.
The exclusion above applies. If $m+n\ge3$, there is a direct
edge $c:t\to x$ and both its ends have degree at least three
in the separated graph. They must have degree exactly three
and all their other neighbours are leaves. Indeed the two
adjacent trivalent vertices with four leaves already form a
Euclidean graph. By duality take $m=2,n=1$. There are loops
at $t$ and $x$ by \eqref{eq:double-norm}. The only internal arrow
out of $x$ is its loop since $x^+$ is a leaf. Its composite with
the direct arrow from $p$ vanishes since $B_{px}=0$. Thus
$W_x$ is generated by $c$ alone, while $I_t$ is detected only
by $c$. This is impossible.

\smallskip
\noindent\emph{Conventions for the remaining cases.}
Let $K$ be the Kronecker representation on $U_t,V_x$. Any
composite from $p$ to $y$ belongs to a separate component.
We may include an inactive direct arrow $b:p\to y$ as an extra
endpoint arrow, deleting it from the free blocks, whenever
$bJ=Jb=0$. Indeed it then acts intrinsically on the top and
socle, appears in no nonzero product and all the realization,
morphism and parameter arguments of Lemmas~\ref{lem:qcomp}
and~\ref{lem:full4} apply to the modified matrices. In this
convention $D$ counts just the remaining direct arrows. Middle
vertices cause no additional morphism equations, as they are
recovered by taking images.

We will encounter regular simples of $K$ that split off the whole
module, where the specified nonzero linear forms in the two
Kronecker matrices are all invertible (or no forms are specified).
Call these labels unmarked. Such a summand can give a rigid member
only when some intermediate product matrix drops rank at the
label. Indeed otherwise varying the projective coordinate to
first order gives free image spaces of the same ranks, since
the rank is constant on a neighbourhood. In the cases below
the other image spaces are given by the invertible forms or are
zero. The free maps on this summand can be taken zero. A splitting
would induce a splitting on the intrinsic endpoints, impossible
for the varying Kronecker pair.

At a vertex $w$ outside the four endpoints let $a_w,b_w$ count
arrows $t\to w,w\to x$. On a regular simple the product matrix
here has entries linear in the two coordinates. A nonzero minor
of generic rank bounds the number of exceptional labels by
$\min(a_w,b_w)$. In total there are at most
\[
                         l=\sum_w\min(a_w,b_w)
\]
unmarked labels that can be rigid. Parallel arrows use the entire
squared row or column norm. Thus $l\le4$ and if $t$ already has
$d\ge1$ outgoing arrows to endpoints then
$l\le\min(r-4,4-d)$.

If $m=n=0$, there is just the direct arrow $p\to y$ since an
internal arrow occurs. Only a loop at $p$ or at $y$ can occur
internally, by isolation of $t,x$ in $B$ from the other two
vertices. Both are impossible together by the kernel exclusion.
The $K$ part splits completely from the other endpoints, also
at intermediate vertices because the mixed products are zero.
The $p,y$ family has size at most one by
Proposition~\ref{prop:loop-pair}, applied in its own faithful
quotient. The $K$ members are Hom-orthogonal bricks on restriction.
They are either all regular simples or there are at most two by
the Kronecker Hom formulas. Thus the total is at most five, and
$r\ge5$ since the double edge requires an intermediate vertex.

\smallskip
\noindent\emph{Only one incident direct arrow.}
Up to duality take $m=0,n=1$, with $c:t\to y$.
There is at least one arrow $g:y\to x$ by
\eqref{eq:double-norm}. The map $gc$ is nonzero for every
nonzero linear combination of such arrows, since the other
possible direct arrow $b:p\to y$ has $gb=0$ as $B_{px}=0$.
No internal arrow starts at $t$, since $B_{ty}=0$. At $y$ the
space $W_y$ is the direct sum of the images generated by $c$
and by $b$ if present. The former is detected only by the arrows
to $x$, the latter only by a possible loop at $y$. Thus no
internal arrow ends at $t$, by the kernel exclusion. The only
possible internal top arrow is a loop at $p$ and it requires
$b$. It cannot coexist with the loop at $y$, again by the
exclusion. Include $b$ in the endpoint data when inactive.

There is at most one endpoint arrow from $p$ to $y$. Otherwise
\eqref{eq:double-norm} would require an arrow from $p$ to $t$.
Denote its map by $J_0$, taking zero if absent. If there is a
loop, take its nonzero composite with $b$ as this arrow.
Thus the second endpoint problem is a single map. Let $k,l_0,e$
be its kernel dimension, rank and cokernel dimension. The remaining
data consist of the maps
\[
  \ker (gc)_g\longrightarrow V_y
\]
using the joint kernel, together with one further map
$U_p\to\operatorname{coker}J_0$ for the loop at $p$, or
$\ker J_0\to V_y$ for the loop at $y$. This follows by taking
the quotient by changes of splitting as in Lemma~\ref{lem:qcomp}.
In particular the two summands in $W_y$ allow independent changes.

A Kronecker block with zero joint kernel splits off. If there
are two $g$ arrows, the only block with nonzero joint kernel
is the source simple. It cannot coexist with any block with
nonzero top and zero joint kernel, by the nonzero map to that
simple which induces zero on joint kernels and hence lifts.
Some such block exists by faithfulness of the two composites.
If there is one $g$, any zero-kernel preprojective excludes
all other types by the same lifting test and the Kronecker Hom
formulas, except possibly the pair of opposite vertex simples.
The latter alone cannot detect the composite. More explicitly,
a preprojective maps to every regular and every preinjective
except for the pair of opposite vertex simples, and these maps
are killed on joint kernels. Distinct preprojectives are
comparable by nonzero maps.

In either situation, if all joint kernels vanish then the two
endpoint parts split. The Kronecker part contributes at most
$\max(2,l)$ as above. The other part has endpoint map $J_0$,
and contributes at most one. Indeed with a loop use
Proposition~\ref{prop:loop-pair} in its own faithful quotient,
and otherwise use the single-arrow Hom calculation and generation
and cogeneration. If a part is absent its count is zero.
As $l\le3$, this suffices.

It remains to count when the single form $gc$ has nonzero kernel
somewhere and no preprojective occurs. A nonzero Kronecker map
killed on kernels always lifts between summands. Hence only one
preinjective index can occur, since two distinct indices give
at least two maps in one direction and the kernels have dimension
one. Regulars at the zero of $gc$ must have length one, by the
nilpotent endomorphism test. Unmarked regulars are separate
members and exclude preinjectives, since a map from such a regular
to a preinjective would lift.

Remove the unmarked members. Write $u$ for the preinjective
multiplicity and $v$ for the marked regular multiplicity.
The matrix of the form in Lemma~\ref{lem:qcomp} in coordinates
$(k,l_0,e,u,v)$ is
\[
 \begin{pmatrix}
 1&0&0&0&0\\
 1&1&0&0&0\\
 0&1&1&0&0\\
 0&-1&-1&1&0\\
 0&-1&-1&1&1
 \end{pmatrix}
\]
with the following subtractions. For a loop at $p$ subtract
$(k+l_0)e'$ and for one at $y$ subtract $k(l_0'+e')$, primes
denoting target coordinates. The upper left part is the Hom
form for a single map. The last two rows use the kernel dimension
$u+v$ and the regular-to-preinjective Hom.

For clarity, applying the same cone subdivision to these three
matrices in order (loop at $p$, loop at $y$, neither) gives
$15,12,9$ unit vectors, respectively, with no residual null
columns. For the polar test the numbers of four-cliques are
$8,4,0$ respectively. Testing both directions of the form
leaves zero in each case, as checked by \texttt{verify\_kernel.py}.
Hence there are at most $3+l$ members. This is at most
$4+\eta(r)$ since $l\le\min(3,r-4)$.

\smallskip
\noindent\emph{Two incident direct arrows but no direct edge $t\to x$.}
We have $a:p\to x$, $c:t\to y$, and possibly $b:p\to y$.
There must be $f:t\to p$ and $g:y\to x$. They are single since
another arrow leaves $t$ and another enters $x$. Write
$A=af$ and $C_0=gc$, two nonzero forms in the Kronecker pair,
possibly proportional. A loop at $t$ or $x$ would require
a product from $t$ to $y$ or from $p$ to $x$. Neither exists.
If $b$ occurs there cannot be a loop at $p$. In the separated
quiver it would complete the square on $t^+,p^+,p^-,y^-$ with
the additional edge $a$, violating the norm bound. Dually
a loop at $y$ is impossible. Without $b$ the same loops would
have no nonzero products. An arrow $p\to t$ would give a subspace
detected only by $c$, while $W_y$ is generated by $c$ alone
since $gb=0$ whenever $b$ occurs. Apply the exclusion and its
dual to rule out this arrow and $x\to y$. This exhausts the
internal arrows, with $bf=0$ when defined.

Fold $b$ into the endpoint data if present. There is at most
one resulting arrow from $p$ to $y$, since two would require
an internal arrow $p\to t$ by \eqref{eq:double-norm}. Its map
is denoted by $J_0:P=U_p\to Y=V_y$, taken zero if absent.
The residual maps are exactly
\[
                  P\longrightarrow\operatorname{coker} A,
       \qquad \ker C_0\longrightarrow Y.
\]
Indeed the changes of splitting at $p$ add arbitrary maps into
$\im A$ to the $a$ block and those at $y$ add arbitrary maps
factoring through $C_0$ to the $c$ block. Neither affects $J_0$.

A nonzero Kronecker map between distinct summands, or a nonzero
nilpotent endomorphism of a summand, cannot induce zero on both
$\operatorname{coker} A$ and $\ker C_0$. It would lift by zero
on $P,Y$ to a forbidden morphism. Regular blocks away from the two
zeros split off, since both spaces vanish. Longer blocks anywhere
are excluded by the nilpotent Jordan endomorphism. Remove the
unmarked regular simples, of which there are at most
$l\le\min(2,r-4)\le\eta(r)$.

Every preprojective has cokernel dimension one and zero kernel
for the two indicated functors. Two distinct preprojective
indices give at least two maps in the increasing direction,
so a nonzero combination would be killed by both functors.
The dual statement holds for preinjectives. A preprojective
and a preinjective cannot coexist since maps from the former
to the latter induce zero on both spaces and some map is nonzero
unless both are vertex simples. A preprojective excludes the
regular at $C_0=0$ when $A$ is invertible there, and a preinjective
excludes the regular at $A=0$ when $C_0$ is invertible there,
by the same Hom test. Both exclude unmarked regulars.
If both vertex simples occur then all remaining possible regulars
are at a common zero. This would force $A$ to vanish everywhere,
contrary to faithfulness.

Use the lower estimate for $Q$ obtained by replacing the
Hom term on $J_0$ by the one-arrow Euler form. This subtracts
a nonnegative first-extension term, so the off-diagonal entries
remain nonpositive and the diagonal entries are at most one.
Here an absent arrow is viewed as a zero map. Put
$d=\dim P$, $e=\dim Y$. With only marked regulars and distinct
zeros use multiplicities $u,v$ at $A=0,C_0=0$. The lower
quadratic form is
\[
       d^2+e^2+u^2+v^2-de-du-ve .
\]
With a preprojective and distinct zeros use its multiplicity $u$
and the remaining marked regular multiplicity $v$. The form becomes
\[
 d^2+e^2+u^2+v^2+uv-de-d(u+v).
\]
The first is of type $A_4$ and the second is positive definite by
completing squares in $e,u+v,u-v$. By integrality the lower
diagonal values are one. The Gram argument in nonnegative
coordinates bounds the count by four. The dual case is identical.

For a common zero and no preinjective use the exact form.
In coordinates consisting of the kernel dimension, rank and
cokernel dimension of $J_0$, followed by the preprojective and
the marked regular multiplicities, the matrix is
\[
 \begin{pmatrix}
 1&0&0&-1&-1\\
 1&1&0&-1&-1\\
 0&1&1&0&0\\
 0&0&0&1&1\\
 0&-1&-1&0&1
 \end{pmatrix}.
\]
Indeed only the regular contributes to $\ker C_0$ and both
types contribute to $\operatorname{coker} A$. The same cone
test gives ten candidates and no four-clique even for the
polar inequalities alone. With a preinjective use duality.
Adding back the unmarked members proves the proposition.
\end{proof}

\section{Two vertices on each side with parallel direct arrows}

\begin{proposition}[Two top and two socle vertices, parallel direct arrows]
\label{prop:parallel-four}
In the setting of Section~\ref{sec:overlap}, suppose $r=4$,
$T=\{x,y\}$, $S=\{u,v\}$ and there are two parallel arrows
$x\rightrightarrows u$ in $C$. Then there are at most four selected
members.
\end{proposition}
\begin{proof}
No simple has been set aside. Write the two arrows as $d_1,d_2$.
Proposition~\ref{fpnorm} saturates the row at $x$ and column at $u$,
so any other direct arrows go from $y$ to $v$. If there are two
such arrows, all four rows or columns involved are saturated and
Theorem~\ref{thm:ends} applies. Otherwise the possible other arrows
are
\[
 f_i:y\to x,\qquad g_j:u\to v,\qquad
 \delta:y\to v,\qquad \ell:y\to y,\qquad \ell':v\to v .
\]
A loop requires $\delta$ by faithfulness and the description of
paths in Theorem~\ref{thm:seven}. The two loops cannot coexist.
Indeed choose members with $\ell'_M\ne0$ and $\ell_N\ne0$ and a
nonzero map $h:M_v/\ker\ell'_M\to\ell_N N_y$. Use $h\delta_M$ at
$y$ and $\delta_N h$ at $v$, zero elsewhere. All $g_j$ have image
in the socle and all $f_i$ kill the radical. The loop equations
hold since all quadratic images are in the socle. Thus this is a
morphism. It kills $\ell'_M M_v$ but is nonzero because $\delta_N$
is injective on $\ell_N N_y$ by the socle condition. This is
impossible. By duality assume $\ell'$ absent.

\smallskip
\noindent\emph{The common description.}
Write $U_x,U_y$ for the tops and $V_u,V_v$ for the socles. The
composites $d_j f_i$ give maps $U_y\to V_u$, and $g_jd_i$ give
maps $U_x\to V_v$. We always choose a basis in each of these two
spaces of paths in $C$ and retain the corresponding maps. When
$\delta$ occurs, also retain a map $C_0:U_y\to V_v$, given by
$\delta\ell$ in the loop case and by $\delta$ otherwise.
Call this endpoint representation $X$. Put $I=e_xJM$, and write
$Q=M_u/V_u$. We have Kronecker pairs
\[
 R_M=(I\rightrightarrows V_u),\qquad
 L_M=(U_x\rightrightarrows Q)
\]
induced by $d_1,d_2$. The first has jointly injective maps and
the images of the second span $Q$. Indeed $I$ identifies with the
image of the matrix $(d_jf_i)_{j,i}$ in $V_u^2$. Dually $Q$ is the
image of the matrix $(g_jd_i)_{j,i}$ in $\bigoplus_j V_v$.
Any morphism on the endpoint data induces maps of these pairs.

Write $M_x=U_x\oplus I$ and $M_u=V_u\oplus Q$. The two free blocks
of the direct arrows from $U_x$ to $V_u$ can be varied arbitrarily.
Changes of splitting act on them through the usual Kronecker
differential
\[
 \Hom_k(U_x,I)\oplus\Hom_k(Q,V_u)
 \longrightarrow\Hom_k(U_x,V_u)^2 .
\]
For maps $M\to N$ use instead $L_M,R_N$ as the two arguments.
The kernel is $\Hom_{\rm Kr}(L_M,R_N)$ and must be zero. Otherwise
the two blocks would give a nonzero morphism with zero endpoint maps,
impossible even on the diagonal. The cokernel is
$\Ext^1_{\rm Kr}(L_M,R_N)$. If $\ell$ occurs, there is in addition
a free map $U_y\to\operatorname{coker}C_0$. Indeed $\delta$ identifies
the radical at $y$ with $\im C_0$, exactly as for the single active
arrow in Proposition~\ref{prop:toploop}.

Consequently the matrix
\begin{align*}
 D_{MN}={}&\dim\Hom(X_M,X_N)-\dim\Ext^1_{\rm Kr}(L_M,R_N)\\
 &-\epsilon\dim U_y^M\dim\operatorname{coker}C_0^N ,
 \qquad \epsilon=\begin{cases}1&\ell\text{ occurs},\\0&\text{otherwise},\end{cases}
\end{align*}
has diagonal one and nonpositive off-diagonal entries, omitting
the last term if $\delta$ is absent. To verify this, a map of
endpoints lifts exactly when the differences of the two induced
free blocks vanish modulo the differential and the analogous
difference for $\delta$ vanishes modulo $\im C_0^N$. All other
equations hold by the image descriptions. The lift is unique
by the kernel vanishing and injectivity on the radical at $y$.
On the diagonal the compatibility map is surjective by rigidity,
as in the tangent count of Theorem~\ref{prop:three-small}.
Indeed the free blocks do not enter any quadratic composite and
can all be varied independently over the dual numbers.

\smallskip
\noindent\emph{No arrow $\delta$.}
Both families $f_i$ and $g_j$ occur since $y$ contributes to
the top and $v$ to the socle. Consider first the endpoint data
$U_y\to V_u$, denoted $X_1$. The dimension of the path space
is at most two, since arbitrary maps are realized by taking $M_x$
to be the above image, all $g_j$ zero and the remaining spaces
as prescribed. Three independent maps on two $n$-spaces would
give $3n^2$ parameters with at most $2n^2$ per isomorphism class,
on a constant-rank open chart.

Write $P_i,I_i$ for the Kronecker preprojectives and preinjectives
of dimensions $(i,i+1),(i+1,i)$. No $R_N$ contains $I_1$.
Indeed $I_1$ is the injective at the Kronecker sink, and some $Q$
is nonzero by faithfulness. Dually no $L_M$ contains $P_1$.
Equivalently $\im(d_j f_i)_{j,i}$ in $V_u^2$ cannot contain
$Z^2$ for any nonzero $Z\subseteq V_u$, since a line in $Z$
would give a split injective subobject $I_1$.

If the path space is one-dimensional, its map $A:U_y\to V_u$
is injective by the socle condition. The coefficient matrix of
the $d_jf_i$ has independent columns since a linear combination
of $f_i$ killed by both $d_j$ must be zero. Two columns would
give a forbidden doubled subspace whenever $A\ne0$. Thus $R$
is a sum of regular simples at a fixed label with multiplicity
$b=\dim U_y$, and $e=\dim V_u-b$ copies of $P_0$.

If the path space is two-dimensional, there must be two $f_i$.
With one, deleting $v$ gives a wild hereditary quiver. With two,
the matrix of composites has one of the two forms
\[
 \begin{pmatrix}A&0\\0&B\end{pmatrix}
 \qquad\text{or}\qquad
 \begin{pmatrix}A&B\\0&A\end{pmatrix}.
\]
Indeed the same proof as in the parallel case of
Theorem~\ref{prop:three-small} applies to the quotient deleting $v$.
A common kernel contradicts faithfulness and a common image gives
the family with $5n^2$ parameters by adding an $n$-plane to the
image at $x$. The remaining numerical pencil is regular.
These normal forms are used separately for the two endpoint
calculations. A change of basis of $d_1,d_2$ acts simultaneously
on $R$ and $L$. We compare their regular labels in one common
basis.

Decompose $X_1=(A,B)$ into Kronecker blocks. Preinjectives and
regular blocks away from the singular labels give a full doubled
image, except for $I_0$ which is excluded by the socle at $y$.
A preprojective $P_i$ gives image dimension $2i$ in a doubled
$(i+1)$-space. For the diagonal pencil $i>1$ gives intersecting
images, hence a doubled line. For the triangular pencil with $i\ge2$, take the first
two columns
$A=[e_1,e_2]$, $B=[e_2,e_3]$. The image contains $(e_1,0)$ and
$(-e_2,0)+(e_2,e_1)=(0,e_1)$, again impossible.
At a singular label of the diagonal pencil only regular blocks
of length one are possible since one of $A,B$ is invertible and
the other must vanish. For the triangular pencil at its singular
label put $B=1$ and $A$ a nilpotent Jordan block of size $l$.
If $l\ge3$ then $A e_2=e_1$ and $A e_3=e_2$, giving the same
doubled line as for $P_2$ by using the second block column on
$e_2$ and the first on $e_3$.

The remaining types are therefore $P_0,P_1$ and regular blocks
at the singular labels. Write $e,s$ for the two preprojective
multiplicities. For the diagonal pencil let $b,c$ be the two
regular multiplicities. For the triangular pencil let $b$ count
all regular blocks and $c$ just the length-two blocks. In the
one-dimensional path case take $s=c=0$. In all cases $R$ is
$P_0^e$ plus regular blocks of total length $p=2s+b+c$.
For the diagonal form these regulars come from the two coordinate
slices. For the triangular form the first projection of each
nontrivial surviving image is bijective, by direct substitution
on $P_1$ and the two Jordan blocks. The Kronecker Hom formulas give
\[
 \dim\Hom(X_1,X_1')=ee'+e p'+ss'+s(b'+c')+bb'+cc'.
\]
This formula also holds for the single injective map in the
one-dimensional path case.

Use the dual notation $f,t,j,k$ on the other endpoint $X_2$
from $U_x$ to $V_v$, so $L$ is $I_0^f$ plus regulars of total
length $q=2t+j+k$. Its Hom formula is the one just displayed
with variables exchanged and primes reversed. The regular
labels of all $R$ and all $L$ are disjoint by the Hom vanishing.
Thus by the Kronecker Euler formula
\[
        \dim\Ext^1_{\rm Kr}(L_M,R_N)=f_M(2e_N+p_N)+q_M e_N.
\]
For $z=e-f$, put $H(s,b,c)=s^2+s(b+c)+b^2+c^2$.
The quadratic form of $D$ on sums of the multiplicity vectors is
\[
      H(s,b,c)+H(t,j,k)+z^2+z(p-q).
\]

No member has both $p,q>0$. Indeed $H(s,b,c)\ge p^2/4$ and its
analogue give a lower bound $pq/2$ after completing the square
in $z$. When $pq\le2$ and both are positive, both $H$ terms
are at least one and $|p-q|\le1$, again excluding value one.

If only $p$ occurs positively, write $w=z+s$. The form reduces to
\[
 w^2+w(b+c)+b^2+c^2.
\]
It is positive definite in these three coordinates. A singular
connected block of the symmetrization would yield a positive
dependence, forcing $b=c=0$ throughout that block. Such a block
uses both signs of $w=\pm1$, so at most one block is singular
by orthogonality across blocks. Thus the count is at most four
by rank and Perron--Frobenius. The dual argument covers the case
where only $q$ occurs positively.

Call a member left if $p>0$ and right if $q>0$. On the left $z\le0$
by the unit equation. If $z=-a<0$, then $p\ge a$. Indeed $w$ has
absolute value at most one by completing squares in $b,c$ and
using integrality. Thus $a\le s+1\le p$ when $s>0$, and $a\le1$
otherwise. Dually on the right $z'\ge0$ and $q'\ge z'$.
For a left and a right member the sum of the two off-diagonal
entries is
\[
       2zz'+z'p-zq'\ge0 .
\]
If exactly one of $z,z'$ vanishes the inequality is strict,
impossible. If $z<0<z'$, the entry from left to right is
$ee'+ff'-2fe'=ze'-fz'<0$, so the opposite entry is positive.
Thus in a mixed family all left and right members have $z=0$.
A member with $p=q=0$ would have $z=\pm1$, giving a positive
polar pairing with either a left or a right member. For $z=0$
on the left exactly one of $s,b,c$ equals one and the others
are zero. The $s$ coordinate cannot coexist with either $b$ or
$c$ by the polar pairing, and no coordinate vector can repeat.
This gives at most two members per side, as required.

\smallskip
\noindent\emph{One arrow $\delta$.}
There is at most one $f_i$ and one $g_j$ by the norm bound.
Each of the spaces spanned by $d_j f_i$ and $g_j d_i$ has
dimension at most one. For the first, if there were two independent
composites, killing $v$ and the loop leaves a wild hereditary
quiver. For the second kill $y$. Thus the endpoint problem is
the path
\[
         V_u\longleftarrow U_y\longrightarrow V_v
             \longleftarrow U_x
\]
with the middle arrow $C_0$ and with any absent arrow set to zero.
The pairs $R,L$ on the double arrow have the form
$P_0^e$ plus $p$ copies of one regular simple, and $I_0^f$ plus
$q$ copies of one regular simple, respectively. Here $p,q$ are
the ranks of the outer maps, $e=\dim V_u-p$ and $f=\dim U_x-q$.
Whenever both regular labels occur they are distinct, by the
kernel vanishing above. Hence the same Ext formula holds.

By the interval description for type $A_4$, label the summands
of $X$ by their support strings in the displayed order.
The simple $0010$ cannot occur. Without a loop this follows by
generation at $v$. With a loop, choose a member where $C_0\ne0$
by faithfulness. A nonzero map from a copy of $0010$ to the image
of this $C_0$ lifts since it is zero on the cokernel, $R$ and $L$.
This would be a nonzero morphism with zero components away from
$v$, impossible even on the diagonal. Use multiplicities
\[
 \begin{array}{c|ccccccccc}
 \text{support}&1000&1100&1110&1111&0100&0110&0111&0011&0001\\\hline
 \text{multiplicity}&e&a&d&h&k&c&g&b&f
 \end{array}
\]
so $p=a+d+h$ and $q=g+b+h$. In particular
$\dim\operatorname{coker}C_0=b$.

In the formula for $D$ subtract the last term even when
$\epsilon=0$, writing $\widehat D$ for this lower estimate.
For $z=e-f$ its quadratic form is
\begin{align*}
 \mathcal Q={}&z^2+z(a+d-g-b)+a^2+d^2+h^2+k^2+c^2+g^2+b^2\\
 &+ad+ah+ak+dh+dk+dc+dg+hk+hg+kc+kg+cg\\
 &-b(a+d+k+c).
\end{align*}
For verification, between supports $\alpha,\beta$ the interval
Hom dimension is one if they intersect and for each arrow
$i\to j$ with $\alpha_i=\beta_j=1$ one has
$\alpha_j=\beta_i$. It is zero otherwise. Sum these dimensions
with multiplicities and subtract $f(2e+p)+qe+(a+d+h+k+c+g)b$.

Put $i=a+d$, $j=k+c$. Dropping nonnegative terms and using
$a^2+ad+d^2\ge 3i^2/4$ and the corresponding inequality for $j$
gives
\begin{align*}
 \mathcal Q\ \ge{}&
 \big(z+(i-g-b)/2\big)^2+\tfrac12(i-b/2)^2
 +\tfrac34\big(j+2(g-b)/3\big)^2\\
 &+\tfrac5{12}g^2+\tfrac16bg+\tfrac12ig+\tfrac7{24}b^2+h^2 .
\end{align*}
Thus $\mathcal Q$ is positive on nonzero vectors of this cone.
The vector of a member cannot be zero. Otherwise it is supported
just on the double arrow with equal dimensions, contradicting
rigidity by the Kronecker Euler formula. Consequently
$\mathcal Q=1$ by integrality and $\widehat D_{MM}\le1$.
The displayed estimate forces
\[
       b,g,h,i,j\in\{0,1\},\qquad z\in\{-1,0,1\}.
\]
For example $j\ge2$ already contributes at least $4/3$ in the
third square, and $z=2$ requires $g=b=1$ to keep the first
square at most one, with additional positive terms.

Denote the coordinate unit vectors for $(z,a,d,h,k,c,g,b)$
by $(Z,A,D,H,K,C,G,B)$ in this paragraph. The two vectors
$Z,-Z$ cannot occur together. Such members are supported on
the double arrow with dimensions $(n,n+1),(m+1,m)$, where
$n,m\ge1$. Their Kronecker Euler pairing in that order is
$n+m>0$. The following table gives a short check of the remaining
unit vectors. Use the left column if $-Z$ is absent, and the right
column if $Z$ is absent.
\begingroup\footnotesize
\[
\begin{array}{l|l}
\text{omit }-Z&\text{omit }Z\\\hline
 B,\ Z+B,\ A+B,\ D+B,\ Z+G+B
    & -Z,\ B,\ C+B,\ K+B\\
 Z,\ A,\ D,\ Z+G,\ Z+K+B
    & Z+B,\ Z+C+B,\ Z+K+B,\ D+B,\ Z+G+B\\
 A-Z,\ K,\ D-Z,\ G,\ K+B,\ H,\ A+C+B
    & A,\ A-Z,\ A+B,\ H,\ A+C+B\\
 C,\ C+B,\ Z+C+B
    & C,\ K,\ D,\ Z+G,\ D-Z,\ G
\end{array}
\]
\endgroup
For completeness the full list before omitting a sign is obtained
by inserting $z=-1,0,1$ in $\mathcal Q$ with each of $(a,d)$ and
$(k,c)$ in $\{(0,0),(1,0),(0,1)\}$ and $b,g,h$ binary.
These give respectively $3,12,6$ units. In each cell the polar
product $\mathcal Q(x+y)-\mathcal Q(x)-\mathcal Q(y)$ of any two
distinct entries is strictly positive by substitution. Since
$\widehat D$ has nonpositive off-diagonal entries, at most one
member can come from a given cell, including repetitions. Each
column thus gives the bound four.
\end{proof}

\begin{corollary}[Parallel direct arrows with intermediate vertices]
\label{cor:parallel-extra}
In the setting of Section~\ref{sec:overlap}, let $T=\{x,y\}$,
$S=\{u,v\}$ and suppose there are two parallel arrows
$x\rightrightarrows u$ in $C$. Write $m$ for the number of
intermediate vertices in $C$. The number of selected nonsimple
members is at most $4+\mathbf{1}_{m=4}$. The extra unit is
possible only when the two-arrow Kronecker quiver is a connected
component of $C$. Including the simples, the bound is
$r+\mathbf{1}_{r\ge8}\le r+\eta(r)$, and the first bound is attained
for each $r\ge8$.
\end{corollary}
\begin{proof}
If $m=0$, apply Proposition~\ref{prop:parallel-four} to $C$.
Suppose $m\ge1$. By saturation of the row at $x$ and the column
at $u$, each intermediate vertex $w$ has $a_w\ge1$ arrows from
$y$ and $b_w\ge1$ arrows to $v$, and no other incident arrows.
In particular
\[
      m\le4,\qquad \sum_w a_w^2\le4,\qquad\sum_w b_w^2\le4 .
\]
In the notation of Proposition~\ref{prop:parallel-four} there is
at most one $\delta:y\to v$, at most one $f:y\to x$ and at most
one $g:u\to v$. The two loops still cannot coexist. In the
argument excluding them, the new arrows from $y$ kill the radical
and those to $v$ have image in the socle. By duality take $\ell'$
absent.

\smallskip
\noindent\emph{A connecting arrow $f$ or $g$.}
Assume first at least one is present. Use endpoint data as in
Proposition~\ref{prop:parallel-four}, now taking as arrows
$U_y\to V_v$ a basis of $e_vJ^2e_y$ together with $\delta$ if
it is present and there is no loop. Write $h$ for their number.
We have $h\ge1$, since generation and cogeneration at $w$ force
some composite through $w$ to be nonzero. The other endpoint
arrows, going from $U_y$ to $V_u$ and from $U_x$ to $V_v$, are
bases of the corresponding spaces of quadratic paths. At least
one such arrow occurs, by faithfulness and the top and socle
conditions.

The matrix $B$ of these endpoint arrow counts has $\|B\|_2\le2$.
Here are the realization details. Choose arbitrary maps for all
the endpoint arrows. Form $I,Q$ as in the proof of
Proposition~\ref{prop:parallel-four}, taking zero for the two
free blocks of the double arrow. If a loop occurs, use the image
of the map for $\delta\ell$ as the extra summand at $y$, with
$\delta$ zero on $U_y$ and the inclusion on that summand.
For each intermediate vertex take the image of the block map
\[
  U_y^{a_w}\longrightarrow V_v^{b_w}
\]
whose entries are the prescribed composites through $w$. Use
the columns and coordinate projections for its incoming and
outgoing arrows, killing the extra summand at $y$. This realizes
the data. The only potentially nonzero quadratic products are
exactly those for which maps were prescribed by linearity, and
every cubic product is zero. Isomorphisms induce isomorphisms
on the endpoint data since the tops at $x,y$ and the socles at
$u,v$ are the four chosen spaces. Taking $B$ with rows at $T$
and columns at $S$, use endpoint dimensions $nBz$ and $2nz$
for $z\in\mathbb N^S$. On a dense open chart of constant ranks
there are $2n^2\|Bz\|^2$ parameters and at most
$n^2(\|Bz\|^2+4\|z\|^2)$ dimensions per isomorphism class. The
tame parameter count proves the norm assertion as in
Lemma~\ref{lem:plane}.

If $h\ge2$, the row or column containing these arrows and the
other nonzero endpoint entry has squared norm at least five.
Hence $h=1$ and each outer endpoint count is at most one.
In particular $\delta$ can occur only with a loop, in which
case take $C_0=\delta\ell$. Otherwise take any generator $C_0$
of $e_vJ^2e_y$.

The count for the path of type $A_4$ in
Proposition~\ref{prop:parallel-four} now applies also when the
middle map $C_0$ comes entirely from intermediate vertices.
Indeed every selected module has its space at $w$ identified
with the displayed block image by generation and cogeneration.
An endpoint morphism induces a unique morphism on these images
because all entries are multiples of $C_0$. The changes of
splitting at $y$ have image in the radical and the incoming maps
at $w$ kill that radical. Thus the new arrows impose no additional
morphism equations. The variations of the free blocks keep all
block images fixed. Without a loop the images of $C_0$ and of
the outer map into $V_v$ span $V_v$ by generation, excluding the
interval $0010$. With a loop the lift excluding that interval is
unchanged. This gives exactly the same quadratic estimate and
four-member bound.

\smallskip
\noindent\emph{No connecting arrow.}
Now $C$ is the product of the two-arrow Kronecker algebra on $x,u$
and the algebra on $y,v$ and the intermediate vertices.
On $x,u$ at most one nonsimple rigid member occurs. Indeed any
Kronecker brick with nonzero coordinates and nonzero defect has
dimensions $(n,n+1)$ or $(n+1,n)$ with $n\ge1$, and the Euler
pairing with any other brick of positive coordinates is positive
in at least one direction. A brick of defect zero is regular
and not rigid.

A loop on the second factor gives just one nonsimple member by
Proposition~\ref{prop:loop-pair}. Otherwise the remaining tops
and socles are at the source $y$ and sink $v$. The corner on
$y,v$ is a path algebra with at most two arrows by
Lemma~\ref{lem:plane}. Restriction to the corner preserves all
Hom spaces on this family by Section~\ref{sec:sep}. With one
arrow at most one nonsimple occurs. With two arrows the same
Euler pairing argument gives at most one unless all restrictions
are regular simples.

Write a regular simple as a point of the projective parameter
line. At $w$ the block map above is a $b_w$ by $a_w$ pencil
of linear forms. At a point where the rank of every such pencil
is maximal, a nonzero tangent variation of the parameter lifts
to a nonsplit self-extension. Indeed the image spaces remain
free of constant rank over the dual numbers, by an invertible
minor and identical vanishing of all larger minors. The column
and projection construction gives the lift, which remains
nonsplit by restriction. Hence a rigid member requires a rank
drop in at least one pencil. A nonzero maximal minor at $w$
bounds the number of such points by $\min(a_w,b_w)$.
If $m=1$ this gives at most two. If $m\ge2$ then
$a_w=b_w=1$ everywhere by the squared norm bounds, so at most
$m$ regular simples occur. This proves the nonsimple bound.

There are at most $r-4$ selected simples and $m=4$ requires
$r\ge8$. For equality at $r\ge8$ take the product of
Example~\ref{ex:fourarms}, the two-arrow Kronecker algebra and
$r-8$ copies of $k$. Use the eight members of that example,
the indecomposable Kronecker projective of dimensions $(1,2)$,
and the isolated simples. The Kronecker projective detects
both parallel arrows independently and the four thin members
of the example together detect every arrow and span the dual
of its two-dimensional space of quadratic paths. Thus the
faithful nonsimple quotient has the indicated parallel pair
and four intermediate vertices.
\end{proof}

\section{The extremal conjecture through five simples}
\label{sec:four4}

\begin{theorem}\label{thm:four4}
Let $A$ be tame over an algebraically closed field and have $r$
simple modules up to isomorphism. Select rigid members of Loewy
length at most three from a semibrick. If the nonsimple selection
uses at most four vertices in the union of the supports of its tops
and socles, the total number selected is at most $r+\eta(r)$.
In particular
\[
                          F_3(4)=4 .
\]
\end{theorem}
\begin{proof}
For at most three endpoint vertices use Theorem~\ref{thm:threeends}.
Otherwise there are at most $r-4$ selected simples. In the split
$3+1$ and its dual use Theorem~\ref{thm:onesink}.
In the split $2+2$, parallel direct arrows are covered by
Corollary~\ref{cor:parallel-extra}. If there are no internal
arrows use Theorem~\ref{thm:ends}. In the remaining case
Lemma~\ref{lem:full4} leaves only Dynkin components, a square
or a double edge. Apply Proposition~\ref{prop:thin4},
Lemma~\ref{lem:square4} or Proposition~\ref{prop:simpledouble},
respectively. The lower bound at four follows from the four
simples of $k^4$. An infinite selection would give a finite
one violating the same bound.
\end{proof}

This proof includes finite integer computations in the three-arm
and two-by-two cases. A counterexample to the proposed equality
$F_3(r)=r+\eta(r)$ must involve at least five endpoint vertices,
with some arrow inside one of the two endpoint sets in the faithful
quotient. We next eliminate the split $4+1$ at $r=5$ and prove a componentwise result.

\subsection*{Four top vertices with parallel arrows to the unique socle}

\begin{proposition}\label{prop:parallel-five}
Let $r=5$ and select rigid members of Loewy length at most three
in a semibrick over a tame algebra. Suppose the nonsimple members
have joint top support of size four and joint socle support of size
one. If the faithful quotient of this family has two parallel arrows
to the socle vertex, there are at most six selected members.
The dual assertion holds as well.
\end{proposition}
\begin{proof}
No simple can be selected. Denote the parallel arrows by
$0\rightrightarrows s$. By Proposition~\ref{fpnorm} they saturate
the row at $0$ and the column at $s$. Thus the only other arrows
go from $1,2,3$ to $0$, since each arrow internal to the top
support must admit a nonzero continuation to $s$. There is at
least one from each of these three vertices by the socle condition,
and exactly one from each by the column norm at $0$.

As in Section~\ref{sec:onesink}, the numbers $h_i$ of independent
quadratic paths from $i$ to $s$ satisfy $\sum h_i^2\le4$.
Indeed arbitrary maps for the path bases are realized by taking
the image of the composite matrix at $0$, so the same parameter
count at dimensions $nh_i,2n$ applies. All three numbers are
positive and hence one. Thus a member has endpoint data $X$
given by three subspaces $P_1,P_2,P_3$ of $V=M_s$. The three
endpoint maps are injective by absence of socle at the sources.
The two outgoing arrows identify the space at $0$ with a subspace
of $k^2\otimes V$ containing $\sum_i\ell_i\otimes P_i$, where
the $\ell_i$ are fixed lines given by the coefficients of the
composites. The remaining datum is a $w$-plane in
\[
 D(X)=(k^2\otimes V)\big/\sum_i\ell_i\otimes P_i .
\]
Morphisms are precisely endpoint maps preserving the indicated
planes in the quotients. Varying the plane as in the parallel
case of Section~\ref{sec:onesink} gives a bilinear form
\[
       L(M,N)=\dim\Hom(X_M,X_N)-w_M(\dim D(X_N)-w_N)
\]
with diagonal one and nonpositive off-diagonal entries. Indeed
all the composites stay fixed under infinitesimal variations of
the plane, so rigidity gives surjectivity of the infinitesimal
change-of-basis map to its Grassmannian tangent space.

\smallskip
\noindent\emph{Reduction to a quadratic form.}
By the Dynkin $D_4$ classification \cite{Gab} the indecomposable
triples with injective arms consist of the eight types $E_I$,
$I\subseteq\{1,2,3\}$, with $V=k$ and nonzero arms indexed by $I$,
and the type $R$ with $V=k^2$ and three distinct lines.
Write $e,d,t$ for the multiplicities of $E_\varnothing$,
$E_{\{1,2,3\}}$ and $R$. Write $x_1,\ldots,x_6$ for the remaining
multiplicities, in the cyclic order
\[
  \{1\},\ \{1,2\},\ \{2\},\ \{2,3\},\ \{3\},\ \{1,3\}.
\]
Put $a=\sum x_i$, $z=e+t-w$, and
$\lambda=2e+a+d+2t-\dim D(X)$. Then $\lambda\ge0$.
Indeed each nonempty thin type contributes at most one to
$\dim D$, and $R$ contributes two if all $\ell_i$ coincide and
one otherwise. For the last assertion, express the third arm of
$R$ in a basis given by the first two. Both coefficients are
nonzero, so dependence of the three tensor lines requires all
three $\ell_i$ to agree.

The quadratic form of $L$ on multiplicity vectors is
\begin{align*}
       Q&=Q_0+td+w\lambda,\\
       Q_0&=z^2+z(a+d)+d^2+ad+
                 \sum_{i=1}^6(x_i^2+x_i x_{i+1}),\qquad x_7=x_1 .
\end{align*}
To see this, the Hom dimension from $E_I$ to $E_J$ is
$\mathbf1_{I\subseteq J}$, the one from $E_I$ to $R$ is
$\max(2-|I|,0)$ and that from $R$ to $E_I$ is
$\max(|I|-1,0)$. Also $\dim\End(R)=1$.
The polar form of $Q_0$ is nonpositive on distinct members
because the two discarded terms have nonnegative polar forms
on their multiplicities.

By Cauchy--Schwarz on $x_i+x_{i+1}$ we have
\[
 Q_0\ge \big(z+(a+d)/2\big)^2+a^2/12+3d^2/4+ad/2 .
\]
Hence $Q_0=0$ or $1$ on every member. If it is zero then
$a=d=z=0$ and $w\lambda=1$. Thus at most one such member
can occur by the polar form of $Q$, and in its presence all
other members have $w=0$, hence $z\ge0$.

\smallskip
\noindent\emph{The unit vectors.}
Consider the wheel consisting of the six-cycle of $x_i$ and the
central vertex $d$ adjacent to all six. If $Q_0=1$ the estimate
gives $a\le3$, $d\le1$, $ad=0$. Write $n=a+d$. For $1\le n\le3$
the minimum of $z^2+nz+n$ over integer $z$ is one. Thus no
coordinate among $x_i,d$ can exceed one, and no two adjacent
coordinates can both be positive. The same conclusion is immediate
for $n=0$. The support is an independent set $I$ of size $n$ and
$z^2+nz+n=1$. Put $u=2z+n$. Its possible values for
$n=0,1,2,3$ are respectively $\pm2,\pm1,0,\pm1$.
For two such supports the polar form is
\[
 \frac{uu'-|I||I'|}{2}+2|I\cap I'|+E(I,I'),
\]
where $E$ counts ordered adjacent pairs in $I\times I'$.
In particular a given support and sign cannot repeat.
If a zero of $Q_0$ occurred, $z\ge0$ for all units. They are
then positive-sign singletons forming an independent set or the
positive empty support, which cannot coexist with them. This
gives at most four members including the zero.

It remains to bound any family of units with pairwise nonpositive
polar form. Singletons cannot repeat even with opposite signs,
and those of a fixed sign form an independent set. An empty
support excludes every other support of the same sign.
A triple is one parity class on the six-cycle. Its polar form
with every triple or independent pair is positive, since
$2|I\cap I'|+E(I,I')$ then equals six or four, respectively.
It also excludes the central singleton and requires all other
singletons to have opposite sign to the triple. No empty
support can accompany both a triple and a singleton. Thus
the count with a triple is at most four. Without triples or
pairs there are at most six singletons, at most three with
one empty support and none with both.

Finally consider $p>0$ pairs. They are edges of an auxiliary
graph on the six rim vertices. Two intersecting pairs must
have independent union by the polar formula, so their union is
a parity class. A pair of antipodal vertices can therefore meet
no other pair. For two pairs in opposite parity classes the
number of adjacencies is four minus the number of antipodal
matches. Thus they can coexist only when one pair is the
antipodal image of the other. It follows that $p\le3$.
Indeed disjoint pairs satisfy this immediately, and two
intersecting pairs cover a parity class, excluding all antipodal
pairs and all pairs in the opposite class. Only the third edge
of the triangle on their class can then be added.

If both empty supports occur there are no singletons, giving
at most five members. Otherwise a singleton can neither be central
nor meet a pair. When the pairs form a triangle, every remaining
rim vertex is adjacent to both vertices of one pair, again
excluding all singletons. In every other case the auxiliary graph
is a forest, so its $p$ edges cover at least $p+1$ vertices.
The total count is at most $p+1+6-(p+1)=6$, as desired.
\end{proof}

\subsection*{Four top vertices and one socle vertex}

\begin{theorem}\label{thm:sinkfive}
In the setting of Theorem~\ref{thm:four4}, replace the restriction on the number of endpoints by four top vertices and one socle vertex. If an internal arrow occurs in its faithful quotient,
there are at most six nonsimple members. Intermediate vertices
are allowed. The dual assertion holds as well.
\end{theorem}
\begin{proof}
Use the notation and constructions of Section~\ref{sec:onesink},
with $T=\{0,1,2,3\}$. For parallel direct arrows the column at
$s$ is saturated, hence there are no intermediate vertices.
Apply Proposition~\ref{prop:parallel-five} to the faithful quotient.
Otherwise the definitions of $D,h_i$ and the realization and
norm estimate \eqref{eq:sinknorm} hold unchanged. In particular
an internal arrow requires a direct arrow. If $|D|=4$ the column
at $s$ is saturated and its orthogonality to the other columns
excludes any such internal arrow. Thus $1\le |D|\le3$.

\smallskip
\noindent\emph{All $h_i\le1$.}
Use $F,Y,R,L,H,A_j$ and \eqref{eq:sinkform} as in
Section~\ref{sec:onesink}. First suppose $H=T$.
Take a general four-line configuration in $V=k^2$, with each
$U_i=k$. The extra direct maps are exactly the ones indexed by
$L$. The argument of Lemma~\ref{lem:full4} gives
\[
               I_j=V\quad(j\in L),\qquad
               \bigoplus_{j\in L}U_j\xrightarrow{\sim} B .
\]
Indeed the inactive direct maps are intrinsic endpoint arrows.
One may take $2n$ distinct cross ratios, since a map between
two such configurations is scalar after normalizing three
lines, and vanishes for distinct ratios. Adding $n$ copies of
a simple at $j$, or dually at the centre, gives exactly the
parameter test of that lemma on the active maps.

Hence $R=Y=L$, $|A_j|\ge2$ for $j\in L$ and $1\le |L|\le2$.
The second restriction in Section~\ref{sec:onesink} excludes
$|L|=1$ and for $L=\{1,2\}$ gives
$\im X_1=\im X_2=B$ on every selected member. Moreover
$I_1\cap I_2=0$ on every member, since a nonzero map from some
$B_M$ into such an intersection would give a forbidden morphism
by \eqref{eq:sinkshift}. Therefore $A_1,A_2$ are disjoint by
faithfulness. They partition the four vertices into two pairs
and one pair must contain both $1,2$, since otherwise both
$I_j$ contain $B$. The column of the arrow matrix at that
pair's target and the column at $s$ have Gram matrix dominating
$\left(\begin{smallmatrix}2&2\\2&3\end{smallmatrix}\right)$
entrywise. Its largest eigenvalue exceeds four, impossible.

For $|H|\le3$ the nonzero arms still have Dynkin type, with
the other sources isolated. Apply the four restrictions and
the subdivision of Section~\ref{sec:onesink}. The following
are all changes to the algorithm in \texttt{verify\_sink5.py}.
Take $D$ to be the first $d$ of four vertices. As before use
$P$ for the first coordinates of $F$. For $H$ use the same
mandatory set and optional extras, requiring no extras if
$d+\mathbf1_{Y\ne\varnothing}=4$. In that case there is no
room for intermediate vertices in the column at $s$.
Use only $|H|\le3$. Minimize the triple of sorted lists
$(F,Y,H)$ lexicographically over permutations preserving $D$.
Index the $K_i$ by $0,\ldots,3$, $P_J$ by $4+\sum_{j\in J}2^j$
for $J\subseteq H$, and use index $20$ for the two-dimensional
centre with the three distinct lines on $H$ only when $|H|=3$.
Among negative pairs minimize
$(|x|+|y|,\beta(x,y),x,y)$ with tuple lengths in the first slot.
This affects only the order of subdivision. In the same format
as before one obtains
\[
\begin{array}{c|rr|rrr}
d&\text{profiles}&\text{discarded}&\text{calls}&
                 \text{candidates}&\text{clique}\\\hline
1&3&0&15&16&4\\
2&32&11&1419&41&6\\
3&41&31&741&41&6
\end{array}
\]
The proofs of the restrictions use only the arrow equations and
apply with four vertices as well. In particular if $F$ consists
of a single loop, the excluded inclusion of thin types still has
zero component at that loop. This gives the asserted bound.

\smallskip
\noindent\emph{One $h_i=2$.}
The three other vertices $j$ have $h_j=0$, so each receives
an arrow from $i$ and has a direct arrow. These three arrows
from $i$ are single by the row norm. No direct arrow can leave
$i$, by the saturated column argument, and no loop at $s$ is
possible since it would require a direct predecessor from $i$.
Thus no loop occurs at $i$ either. There is at most one intermediate
vertex, with one incoming arrow from $i$ and one outgoing arrow
to $s$. As in Section~\ref{sec:onesink}, the data are a Kronecker
pair $X$ and three subspaces
\[
          W_j\subseteq D_j(X)=\operatorname{coker}A_j ,
\]
where $A_j$ are nonzero forms in the two arrows. Write $\lambda_j$
for their zeros.

Exactly as for two such subspaces, preinjectives are excluded.
Regular blocks are simple by the nilpotent endomorphism test.
Regulars away from all three zeros split off, exclude preprojectives
and can be rigid only at a zero of the single possible intermediate
product. There is at most one such member. Preprojective indices
differ by at most two, since a larger gap gives at least four
independent maps and at most three scalar conditions for their
induced maps on cokernels to vanish.

Suppose first the three zeros coincide. Then all preprojective
indices agree, by the same test with just one cokernel. After
removing a possible regular away from the zero, write the pair
as $P_a^p\oplus N^b$ with the common preprojective index $a$
and the regular simple $N$ there, allowing zero multiplicities.
On the common cokernel the space of morphisms of such pairs
identifies with all linear maps preserving the distinguished
subspace $k^b\subset k^{p+b}$. Indeed each map $P_a\to N$ is
evaluation at this point up to scalar and induces the full
one-dimensional Hom on cokernels, while there are no maps back.
Hence the three further subspaces give a semibrick on the
inward four-arm star. Its members are rigid there. To see this,
the tangent identity for the three subspaces gives
\[
        1=p^2+pb+b^2-\sum_j w_j(p+b-w_j),
                   \qquad w_j=\dim W_j .
\]
This is precisely the hereditary Euler square with central
dimension $p+b$ and arms $b,w_1,w_2,w_3$. Use
Lemma~\ref{lem:sharp-hereditary} to obtain six. If a removed
regular exists, $p=0$ throughout, so forgetting the full
distinguished subspace gives the three-arm star and at most
four further members.

Finally assume at least two distinct zeros. Index the three
possible preprojectives consecutively by $0,1,2$ after translation.
Write $p_i$ for their multiplicities, $p=\sum p_i$ and $b_l$
for the multiplicities of the regular simples at the distinct
zeros. Write $m_l$ for the number of occurrences of label $l$,
and $l_j$ for the label of $\lambda_j$. Removing the same possible
extra regular, the tangent form with primes on target coordinates is
\[
 \sum_{i\le h}(1+h-i)p_i p'_h+p\sum_l b'_l+
 \sum_l b_l b'_l-\sum_j w_j(p'+b'_{l_j}-w'_j).
\]
On the diagonal the first sum is at least $p^2$. Completing
squares in the last three terms involving $w_j$ gives the lower
bound
\[
 \frac{p^2}{4}+\sum_l
       \left((1-m_l/4)b_l^2+(1-m_l/2)pb_l\right).
\]
Since $m_l\le2$, this forces $p\le2$, $b_l\le1$.
Enumerate these multiplicities and $0\le w_j\le p+b_{l_j}$.
For the lists of labels $(0,1,2)$ and $(0,0,1)$ there are
$35$ and $41$ vectors of diagonal value one. Joining two when
both directed values are nonpositive yields maximum clique
four in each case, by the same recursion as before
(\texttt{verify\_sink5.py}). This finishes the proof.
\end{proof}

\subsection*{Components sharing intermediate vertices}

Use the basic faithful quotient $C$ of the nonsimple selection.
Define a bipartite graph $\Gamma$ on $T\sqcup S$ by joining $i$
to $j$ if $e_jJe_i\ne0$, thus using both direct arrows and
nonzero quadratic paths. An internal arrow means an arrow
inside $T$ or inside $S$, including loops.

\begin{lemma}\label{lem:connectedfour}
In Proposition~\ref{prop:simpledouble}, if $\Gamma$ is connected
there are at most four nonsimple members.
\end{lemma}
\begin{proof}
Keep the notation of that proof. The case $m=n=0$ disconnects
$\Gamma$. For $m=0,n=1$, the value $l=3$ would saturate the row
at $t$ by $c$ and three arrows to intermediate vertices. Thus
only $c$ enters $y$. As $p\to t$ has already been excluded,
this leaves no path from $p$ to $y$, a contradiction. The
bound in the proposition's proof is sufficient unless $l=2$
and there are unmarked members and nonzero joint kernels.
In that case there are no preinjectives. Delete $u$ in the
three forms there. Their quadratic forms dominate the $A_4$
form in order $(l_0,v,e,k)$, with respective differences
$kl_0,l_0e,kl_0+l_0e+ke$.
Consequently only the ten interval vectors need testing.
For the three matrices the numbers of units are $9,8,6$ and
the numbers of triples with nonpositive pairwise polar values
are $5,4,1$, respectively. In each case testing both directions
leaves just the triple of the $k,e,v$ coordinate vectors.
These checks are obtained by inserting the vectors with ones
on $[i,j]$, $1\le i\le j\le4$, and zeros elsewhere into the
displayed matrices of that proof. Neither $k$ nor $e$ alone is
possible, since this would give a vertex simple. Thus at most
two members remain in addition to the unmarked ones.

For $m=n=1$ with the two crossing direct arrows we need only
treat the presence of unmarked members, which excludes all
preprojectives and preinjectives. For distinct zeros the lower
form is $A_4$ in order $(u,d,e,v)$. For $A_h$ the positive
unit vectors are exactly the intervals, by taking first
differences with zero boundary values. Represent $[i,j]$ by
$i\to j+1$. Nonpositive polar products require distinct starts
and distinct ends. Thus $h$ mutually compatible units would
have to be the $h$ singletons, since the arrows would form a
single increasing path. The $d,e$ singletons are impossible.
This gives at most three, also true for a common zero by the
previous proof. It suffices unless $l=2$.
Then the row at $t$ and column at $x$ are saturated by the two
intermediate vertices and the arrows $c,f$ and $a,g$,
respectively. Thus only $c$ enters $y$ and only $a$ leaves $p$,
so $J_0=0$. In the exact form the term $-de$ disappears,
giving $A_2+A_2$ for distinct zeros or $A_3$ in order
$(d,v,e)$ for a common zero. Excluding the same two singletons
gives at most two in either case, as required.
\end{proof}

\begin{theorem}\label{thm:componentbound}
For a tame algebra with $r$ simples select rigid members of
Loewy length at most three from a semibrick. Suppose each
component of $\Gamma$ with an internal arrow either has at most
four vertices or has five vertices with a single vertex on
one side. Then there are at most $r+\eta(r)$ selected members.
This bound is attained for every $r$. Thus at $r=5$ any selection
of seven would consist entirely of nonsimple
members with connected $\Gamma$ of split $3+2$ up to duality,
an internal arrow and no intermediate vertices.
\end{theorem}
\begin{proof}
It suffices to work with finite selections. Indeed the rigid
members form a finite set by Theorem~\ref{tame}.
Each internal top arrow $i\to i'$ is detected by some direct
arrow $i'\to j$, so $i,i',j$ belong to the same component.
Dually this holds at the socle. At an intermediate vertex $w$,
the images of incoming arrows from the different components
give a direct sum decomposition. They generate, and the outgoing
arrows are jointly injective and kill every image belonging to
a different component from their target. Therefore each module
splits according to $\Gamma$, hence belongs to one component
by indecomposability. There are no isolated endpoints since
every nonzero top must reach the socle, and dually.

Pass for each component to the faithful quotient of its own
members. Its endpoints are exactly those in the component.
All arrow spaces incident with them and all paths between
them are preserved, since any such element acts by zero on
the other subfamilies. This also preserves the arrow counts
modulo the square of the radical, which maps onto the square
in the quotient. An intermediate vertex may occur in several
quotients. Call it exclusive if it occurs in only one.

For a component $Q$ write $v_Q$ for its order and count the
excess of its nonsimple members over $v_Q$. We record the costs
of positive excess.
\begin{itemize}
\item Without internal arrows use the proof of
Theorem~\ref{thm:ends}. The hereditary quiver there has underlying
simple graph $\Gamma|_Q$. The excess is at most two. Excess two
requires six vertices counting its assignments, all distinct
and exclusive to that component. To check exclusivity against
the other components, the assignment matrix in
Lemma~\ref{lem:labels} is dominated entrywise by the actual
matrix of arrow counts $t\to w$ in $C$. Indeed $e_wJ^2e_t=0$
here, and the assigned summands are counted inside
$D(e_wCe_t)$. The null-root vector in the proof of
Theorem~\ref{thm:ends} attains the norm two even for this
larger matrix. Thus no source outside $Q$ has an arrow to any
assigned vertex, by orthogonality. For excess one the component
has at least four endpoints, with an assignment needed in
case of exactly four, or it is Kronecker with three assignments.
\item With internal arrows, two endpoints give no excess by
Proposition~\ref{prop:loop-pair}. For three endpoints the proof
of Theorem~\ref{thm:threeends} allows excess one only in the
Kronecker case with three intermediate vertices. To check
the loop reduction cited there, the two-active-arrow case of
Proposition~\ref{prop:toploop} gives at most three. With one
active arrow its replacement by the composite preserves the
connection to the corresponding endpoint even if the composite
is expressed via other paths. The resulting source and sink
corner is connected on three vertices and therefore Dynkin,
also giving at most three. In the Kronecker case the row at
$2$ is saturated by $f$ and the three arrows to intermediate
vertices. These vertices are therefore exclusive. The dual
case uses the column instead.
\item With four endpoints and an internal arrow there is no
excess. Use Theorem~\ref{thm:onesink}, Proposition~\ref{prop:thin4},
Lemmas~\ref{lem:square4} and~\ref{lem:connectedfour}, and
Corollary~\ref{cor:parallel-extra}, whose exceptional case
disconnects $\Gamma$. With five endpoints and an internal arrow
the hypothesis and Theorem~\ref{thm:sinkfive} allow excess
at most one.
\end{itemize}

Reserve the six vertices of each of the $a$ components of
excess two. Among the $\ell$ components of excess one let $h$
be Kronecker and $b$ have three endpoints. The $h$ sources
alone require at least $\lceil9h/4\rceil$ intermediate vertices,
by applying the norm bound to their indicator and using
Cauchy--Schwarz. None are exclusive to the other components.
The additional cost is at least
\[
         2h+6b+4(\ell-h-b)+\lceil9h/4\rceil\ \ge\ 4\ell .
\]
If $\ell=1$ it is at least five by the cases above. Thus
$k'=2a+\ell$ satisfies $r\ge3k'$ and $r\ge3k'+2$ for odd $k'$.
As in Theorem~\ref{thm:ends}, $k'\le\eta(r)$. Count the simple
members just once, using $z+|T|+|S|\le r$, to finish. The examples
of that theorem have Loewy length at most three and no internal
arrows, proving sharpness.
\end{proof}

\subsection*{Reduction to four cases}
We now treat the remaining connected split, using the notation of
Section~\ref{sec:comp4} and Theorem~\ref{thm:componentbound}.
We work on the basic faithful quotient of the nonsimple selection.
We assume $J^3=0$, three top and two socle vertices and no
intermediate vertices. First suppose the direct arrows have no
repetitions. The matrix of composites is either componentwise
Dynkin, contains a square, or contains a double edge. We then
handle repeated direct arrows separately, allowing all three
possibilities for the composites.

\subsection*{Dynkin composites on three sources and two sinks}

We first dispose of a profile where two different null directions
occur. Here and below the vertices of $T$ are $0,1,2$, those of $S$
are $3,4$, and $ij$ denotes the arrow from $i$ to $j$.

\begin{lemma}\label{lem:remove24}
Suppose that there are no intermediate vertices, and that the
nonzero entries of the arrow and composite matrices, all one, are
\[
 F:11,20,\qquad D:03,04,13,24,\qquad G:33,\qquad B:03,13,24.
\]
For each member delete all summands of its $H$-module supported
on the edge $24$ with both dimensions one. This preserves every
ordered value of $Q$ on the selected family.
\end{lemma}
\begin{proof}
The composite $A:U_2\to V_4$ through $0$ and the direct map
$Z:U_2\to V_4$ give a Kronecker representation $K$. The image
$I_0$ equals $\im A$, detected on $04$ only, since the composite
from $2$ to $3$ vanishes. Also $W_4=I_2=0$.
Thus the only coupling of $K$ with the rest of the data is the
block of $04$ from $U_0$ to $\operatorname{coker}A$, modulo changes
of splitting. More explicitly, any map of these pencils inducing
zero on the cokernels extends by zero on the remaining endpoint
data. On $I_0$ use its induced map on the images. On $U_0$
lift the transformed $04$ block to the target $I_0$, which
changes no other equation. This gives a morphism of members.
Between summands of pencils one first extends the map by zero
on the other summands.

Put $\Delta=\dim V_4-\dim U_2$ and $\rho=\rk A$. The pairs
$(\Delta,\rho)$ are collinear across the family. To see this use
the Kronecker blocks $P_n,I_n$ of dimensions $(n,n+1),(n+1,n)$,
respectively, and the regular blocks.
\begin{itemize}
\item If an $I_n$ occurs, its identity induces zero on the
cokernel. Its extension must be a scalar identity by brickness,
so the whole endpoint datum is that block. The case $n=0$
would be a simple member. For $n\ge1$ every preprojective
and every regular admits a nonzero map to $I_n$. Two
preinjectives are comparable by nonzero maps in at least one
direction. All these maps to a preinjective have zero cokernel
map. Hence no other member has a pencil part, and
$\rho=-n\Delta$ throughout.
\item In the absence of preinjectives, suppose some $P_m$ occurs.
All preprojectives have the same index, since for $i<j$ there
are $j-i+1$ independent maps $P_i\to P_j$ and only one scalar
on the cokernels. A regular block on which $A$ is invertible
receives a nonzero map from $P_m$ inducing zero on cokernels.
At the remaining label a regular block of length at least two
has a nonzero nilpotent endomorphism with zero cokernel map.
All such maps are forbidden, including between summands of
one member. The only regular blocks left have dimension $(1,1)$
and $A=0$. Thus $\rho=m\Delta$.
\item With regular blocks alone, $\Delta=0$ throughout.
\end{itemize}
These Hom counts also follow at once from the two shift matrices
for $P_i$ and their transposes. Let $d$ be the thin $H$-type on
$24$. Substitution in Lemma~\ref{lem:qcomp} gives
$Q(X,d)=-Q(d,X)=\Delta_X$. The multiplicity of $d$ is $\rho_X$.
Replacing $X,Y$ by the reduced data therefore changes $Q(X,Y)$
by $\rho_X\Delta_Y-\Delta_X\rho_Y=0$, as asserted.
\end{proof}

\begin{proposition}\label{prop:dynfive}
Suppose $|T|=3$, $|S|=2$, there are no intermediate vertices,
$\Gamma$ is connected, there is an internal arrow, $D$ is binary
and $H$ is componentwise Dynkin. Then there are at most six
selected members.
\end{proposition}
\begin{proof}
We give the integer calculation, including the reduction of scalar
parameters. The script \texttt{verify\_three\_two.py} implements this calculation,
using the cone and graph routines of \texttt{verify\_two\_two.py}.
All orderings below are lexicographic unless specified.
\begin{enumerate}
\item Take nonempty binary edge sets $D,B$ in $T\times S$ with
connected union, $B$ containing no square. Use the least pair of
sorted edge lists under the two independent vertex permutation
groups, without further symmetry reduction. A forest of this
shape has only components of type $A$, $D_4$ or $D_5$.
\item For each ordered pair $s,i\in T$ take zero, one or two
arrows $s\to i$. The possible product coordinates are those $j$
with $ij\in D$ and $sj\in B$. As in Proposition~\ref{prop:thin4}
the product vectors are independent. For a single arrow take
any nonempty support. For two arrows take the first independent
pair of coordinates as pivots and make the corresponding two
columns the identity. There is at most one further coordinate,
with any zero pattern compatible with the first pivot pair.
Use the reversed quiver for $G$. Require every $B$ edge to be
covered by a nonzero product. This is necessary because there
are no intermediate vertices. Require the norm of the full
arrow matrix to be at most two, by Proposition~\ref{fpnorm}.
\item List the dimension vectors $x\in\{0,1,2\}^5$ with
$\sum x_i^2-\sum_{ij\in B} x_ix_j=1$. These are exactly the
positive roots, by the Dynkin root lists. Use the identity on
arrows of equal nonzero dimensions. If a sink has dimension two
and the three sources dimension one, take the three columns
$(1,0),(0,1),(1,1)$ in source order. If a source also has
dimension two, use the first two columns for the two thin
sources, the identity to the thick sink and $(1,-1)$ from
the thick source to the thin sink. These are all thick cases.
Three distinct lines (including the kernel line in the second
case) force scalar endomorphisms, so the lists give the
indecomposables by the Dynkin theorem.
\end{enumerate}

Compute Hom by the ordinary arrow equations. For $I_i,W_j$
insert the indicated matrices, multiplied by the corresponding
product coefficients. It suffices to replace each nonzero
coefficient by one \emph{in each rank computation separately}.
Indeed, without parallel internal arrows the incidence graph of
the row and column blocks is a subforest of $B$ up to reversing
edges. With two parallel internal arrows, the norm bound allows
no other arrow into that top vertex, or out of that socle vertex,
respectively. The two supports then overlap in at most one
nonpivot coordinate, so the incidence graph is again a forest.
Scaling the row and column blocks along each tree gives the claim.
For all Hom and image ranks the script eliminates by pivots
$1,-1$ until the remaining matrix is zero, checking this last
condition. This also verifies the Hom entries stored as the
positive part of the Euler pairing. Thus the same arrays work
in every characteristic.

Form $E,Q$ and use the support tests of
Proposition~\ref{prop:thin4}, with five vertices in place of four.
Start with all types with $E(i,i)\ge0$. Discard a set missing
any vertex or any $B$ edge. For a pair violating either the
sign test or the necessary pullback or pushout test, branch
by deleting either endpoint. Failure persists on subsets
containing the pair. Keep the inclusion-maximal surviving sets.
Apply these tests \emph{before} Lemma~\ref{lem:remove24}.

As an initial filter apply the cone subdivision of
Proposition~\ref{prop:thin4} to all types for up to $500$
steps. At the pair $j<i$ process the child replacing column $j$
first, using a stack. Discard only on a negative witness.
Every unfinished profile goes through the full support test.
For each retained support apply Lemma~\ref{lem:remove24} if
applicable, then subdivide its form to completion or a negative
witness. This second subdivision is required to finish, with
an exception raised on exceeding the safety limit in the code.
Negative witnesses contradict Lemma~\ref{lem:qcomp} even if a
witness is not itself a selected module. The calculation gives
\[
\begin{array}{lr}
\text{profiles}&2343\\
\text{negative witnesses in initial filter}&701\\
\text{unfinished profiles passed on by filter}&378\\
\text{maximal supports tested}&2185\\
\text{supports using the deletion}&1\\
\text{further negative supports}&19\\
\text{supports with a polar seven-clique}&14\\
\text{polar seven-cliques}&13892
\end{array}
\]
For each of the fourteen supports there is at most one distinct
retained null column $z$ across its leaf candidates. In every
seven-clique there is an ordered pair $x,y$ with $Q(x,y)>0$
such that $Q(z,y)\ge0$ if $x$ allows the shift and $Q(x,z)\ge0$
if $y$ allows it. Hence
$Q(x+az,y+bz)>0$ for all allowed shifts. This contradicts
Lemma~\ref{lem:qcomp}. When the deletion is used, the ordered
values are exactly those of the original members. No bound
on the multiplicities, dimensions or Kronecker indices is used.
\end{proof}

\subsection*{A square of composites and an isolated source}

\begin{proposition}\label{prop:square-five}
Suppose the five vertices of the basic faithful quotient are
$T=\{1,2,u\}$ and $S=\{x,y\}$, with no parallel direct arrows.
If $B$ consists of the square on $\{1,2\}\sqcup S$ and the
isolated vertex $u$, then the quotient is the path algebra of
\[
                  1,2\longrightarrow u\longrightarrow x,y
\]
with one arrow on each arm. In particular there are at most six
selected members.
\end{proposition}
\begin{proof}
Use the notation of Section~\ref{sec:comp4}. Every internal top
arrow is detected by a direct continuation, so none starts at $u$.
For each direct arrow $b$ from $u$ we have $L_b=0$, since all its
quadratic continuations vanish. Write $e$ for the number of these
arrows and $d$ for the number of direct arrows in the square.
We have $e\ge1$ since $u$ occurs in the top and never in the socle.

On a general thin homogeneous quasi-simple of the square, the
inclusions and surjections of Lemma~\ref{lem:full4} are isomorphisms.
Counting the columns feeding the spaces $I_i$ gives at least
$d+e$ arrows in $F$, and counting the rows detecting the spaces
$W_j$ gives at least $d$ arrows in $G$. The total number of arrows
is at most ten by Proposition~\ref{fpnorm}, applied to the
all-ones vector on both sides. Thus $3d+2e\le10$ and $d\le2$.

We detail why the kernel argument of Lemma~\ref{lem:square4}
still eliminates $d>0$. For every ordered pair of members $M,N$
the system
\[
 R_a^N p_i=q_j L_a^M\qquad (a:i\to j\text{ in the square})
\]
has only the zero solution in $p_i:U_i^M\to I_i^N$ for $i=1,2$
and $q_j:W_j^M\to V_j^N$ for $j=x,y$. Indeed any solution extends
by $p_u=0$ since $L_b=0$ on all omitted arrows. The full system
has zero kernel by the morphism calculation preceding
Lemma~\ref{lem:qcomp}. For each incident vertex of the restricted
direct quiver its $I_i$ or $W_j$ is nonzero in some member.
This follows from generic fullness, which forces a nonzero product
there, and faithfulness. The $R_a$ are still jointly injective
at each source and the $L_a$ still jointly generate at each sink.
If an edge is isolated in this quiver, choose a nonzero map
$W_j^M\to I_i^N$ and compose it with $L_a^M$ and $R_a^N$ on
the respective sides to get a forbidden solution.

It remains to consider two edges sharing an end. We may take
them to be $a_i:i\to x$ for $i=1,2$. Indeed the restricted
equations dualize by interchanging $R,L$ and reversing the ordered
pair. The internal arrows used on the four vertices also satisfy
the dual detection conditions, since no arrow from $u$ has a
nonzero continuation and no internal arrow starts at $u$.
The counts from generic fullness apply on these four vertices
separately as well.

Each $L_{a_i}$ surjects onto $W_x$ in every member. Otherwise
map the cokernel of one of them nontrivially into the image of
the other row inclusion $R_{a_h}$ in a suitable target member.
Taking this as $q_x$ and lifting $q_xL_{a_h}$ along $R_{a_h}$
gives a nonzero solution. There are at least two internal arrows
out of $x$ by generic fullness. Two with the same target would
have a nonzero linear combination whose product with $a_1$
vanishes, since the corresponding entry of $B$ is one. By
surjectivity this combination kills $W_x$ in every member,
contradicting faithfulness. Hence one arrow is a loop $g$ at $x$.
Both $ga_i$ are nonzero and have image $gW_x$ in each member.
Identifying $I_i$ with its image in $V_x$, we now have
$I_1=I_2=gW_x$. Indeed each $I_i$ is generated by images of
products $a_i f$ with $f:h\to i$, each a multiple of $ga_h$,
and some multiple is nonzero in the algebra for each $i$.
A nonzero map $W_x^M\to gW_x^N$ therefore lifts along both row
inclusions, again contradicting the zero kernel.

Thus $d=0$. No arrow in $G$ can be detected, and every arrow in
$F$ ends at $u$. All four products in the square must pass through
$u$, forcing both direct arrows from $u$ and at least one arrow
to $u$ from each of $1,2$. The column norm at $u$ excludes a
repetition. The four paths of length two are nonzero with distinct
endpoint pairs, and there are no longer paths. Thus there are no
relations. Rigidity passes to the quotient, so
Lemma~\ref{lem:sharp-hereditary} for $\widetilde D_4$ proves the
bound.
\end{proof}

\subsection*{A double composite on five endpoints}

\begin{proposition}\label{prop:doublefive}
Suppose the faithful quotient of the nonsimple selection has
$T=\{t,p,q\}$, $S=\{x,y\}$, no intermediate vertices and connected
$\Gamma$. If the direct arrows are simple and $B_{tx}=2$, there
are at most five members in this selection.
\end{proposition}
\begin{proof}
Use Section~\ref{sec:comp4}. The Kronecker component $K$ on
$t,x$ is isolated in $B$ by Lemma~\ref{lem:full4}.
We repeatedly use the kernel exclusion preceding
Lemma~\ref{lem:square4}. If some $I_i$ has a nonzero subspace
detected only by $a:i\to j$, the other arrows into $j$ must
generate $W_j$ in every member.

There is no direct arrow $d:t\to x$. Otherwise let $b$ be the
sum of the number of direct arrows into $x$ and the number out
of $t$. By \eqref{eq:double-norm} the adjacent separated vertices
$t^+,x^-$ have degrees at least $b$, and loops at $t,x$ occur.
If $b=2$, only $d$ detects $I_t$ and only $d$ generates $W_x$,
both nonzero somewhere. For $b\ge3$ the two degrees are three
and the other neighbours are leaves, since two adjacent trivalent
vertices with four leaves already give a Euclidean tree. If two
direct arrows enter $x$, the only arrow leaving $x$ is its loop,
which kills the other direct arrow since $K$ is isolated in $B$.
Again $d$ alone generates $W_x$ and detects $I_t$. The case of
two direct arrows out of $t$ is dual.

Write $a_i:i\to x$ for $i$ in an initial segment $P$ of $(p,q)$
of size $m$, and $b_i:i\to y$ for $i\in L\subseteq\{p,q\}$.
Let $c=1$ if $d':t\to y$ occurs and $c=0$ otherwise.
By \eqref{eq:double-norm} there is an arrow $t\to i$ for every
$i\in P$ and an arrow $y\to x$ if $c=1$. The respective products
with $a_i,d'$ are injective on these internal arrow spaces,
since no other direct products with them can be nonzero.
There is no loop at $t$ or $x$ for the same reason.
No internal arrow ends at $t$. Indeed it would require $d'$ and
give a nonzero $I_t$ detected only there, whereas the projections
of $W_y$ for the arrows to $x$ kill every $b_i$ and are nonzero
somewhere.

If an arrow $x\to y$ occurs, then $m=2$ and each $a_i$ alone
generates $W_x$ in every member. This follows from the exclusion
using the image of $t\to i$, detected only by $a_i$. In particular
$B_{py},B_{qy}>0$. There cannot be a second double edge, say
$p\to y$. Indeed this would force $B_{qy}=0$, so there is no
$x\to y$. Applying \eqref{eq:double-norm} to this second double
now gives $p\notin P$ and $c=0$ since no arrow ends at $t$.
Connectivity then requires $P=\{q\}$ and $q\in L$, so the second
double forces $p\to q$. Yet the first double must be supplied
entirely through $a_q$, so two arrows $t\to q$ saturate the
column at $q$. This contradiction shows that all remaining
$B$ edges are simple. An arrow $x\to y$, if present, is unique,
since any nonzero linear combination must act nontrivially
on some $W_x$ and hence on the image of $a_p$. Put $\epsilon=1$
when this arrow exists and zero otherwise.

\smallskip
\noindent\emph{The Kronecker summands.}
Let $X$ denote the other endpoint data on $p,q,y$.
All the products furnishing the double are through the $a_i$
or $d'$. If $m+c=1$ the corresponding internal arrows are a
parallel pair. For $m=1$ the only residual maps between $X$
and $K$ are from $U_p$ into the joint cokernel
$V_x/(\im A_1+\im A_2)$ of the two Kronecker arrows.
Indeed $I_p$ is the direct sum of their image sum in $V_x$ and
the part detected on $b_p$ if present, and $W_x=0$.
For $c=1$ the dual description gives maps from the joint kernel
to $V_y$, since the two projections to $x$ are fed only by $d'$.
The joint cokernel occurs only on the sink simple and the joint
kernel only on the source simple. In the former case a nonzero
map from this simple to a nonsimple Kronecker summand would
lift, and in the latter case use the map in the opposite direction.
A nonsimple summand exists by faithfulness. Thus the two endpoint
parts split after changes of splitting in Section~\ref{sec:comp4}.
The Kronecker part contributes at most two. Its members are
Hom-orthogonal Kronecker bricks, and regular simples cannot be
rigid since varying the label preserves the joint ranks and gives
a nonsplit first-order deformation on the intrinsic endpoints.
The other members are supported on $p,q,y$ and contribute at most
three by Theorem~\ref{thm:threeends} in their own quotient.

Hence $m+c\ge2$ and the row at $t$ and column at $x$ force the
specified internal arrows to be single. Denote the products
through $a_i$ by $A_i$ and the one through $d'$ by $C$ when
present. These forms span the two-dimensional arrow space of $K$,
so their zeros give at least two labels. Write
\[
 D_i(K)=\operatorname{coker} A_i,\qquad
 N(K)=\ker C\quad\text{or }0\text{ if }c=0 .
\]
The residual maps from $K$ to $X$ are $N(K)\to V_y(X)$.
In the other direction they are classes in
\[
 \bigoplus_{i\in P}\Hom_k(U_i(X),D_i(K))
 \ \Big/\ \im\big(\Hom_k(W_x(X),V_x(K))\big).
\]
Here the map in the denominator uses the $L_{a_i}$ and the
cokernel projections. Indeed the $I_i$ split into the contributions
detected on $a_i$ and $b_i$ separately, by isolation in $B$,
and $W_y$ splits according to the outgoing targets $x,y$.
These descriptions follow by quotienting the $Z$ blocks by
changes of splitting. In particular a nonzero Kronecker map
between different summands killed on every $D_i,N$ would lift
and is forbidden. This also excludes nonzero nilpotent
endomorphisms killed there.

When $\epsilon=1$, one has
$\im A_p\cap\im A_q=0$ in every member. Otherwise a nonzero
map from some $W_x$ into this intersection gives a kernel element
of the direct arrow complex, with its two components at $p,q$
obtained by lifting through the images detected on $a_p,a_q$.
Moreover the two maps from $p,q$ to $y$ in $X$ have the same
image, since the two $a_i$ separately generate $W_x$ and
the arrow $x\to y$ embeds it in $V_y$.

For clarity we describe the resulting finite lists using the
Kronecker Hom formulas as in Proposition~\ref{prop:simpledouble}.
Write $P_j,I_j$ for the preprojective of dimensions $(j,j+1)$
and its preinjective dual, locally using $I_j$ for this block.
Write $R_\lambda$ for a regular simple. Longer regular blocks
are excluded by their nilpotent Jordan endomorphism. Regular
simples off the marked labels split off and are nonrigid by the
same first-order variation, since all indicated forms stay
invertible. Distinct preprojective indices differ by at most
$s-1$, where $s$ is the number of distinct zeros of the $A_i$.
Indeed a gap $h$ gives $h+1$ maps in one direction and at most
$s$ scalar conditions on cokernels, while $N$ is zero there.
Likewise there is at most one preinjective index.
The two series cannot coexist. Maps from a preprojective to
a preinjective are killed on all the functors, and one is nonzero
unless both are vertex simples. In that exception, maps from
$P_0$ to a regular and from a regular to $I_0$ require its label
to be both an $A_i$ zero and a $C$ zero. At most one label
remains, insufficient for faithfulness together with the two
vertex simples. The same tests require every regular accompanying
a preprojective to be at an $A_i$ zero and every one accompanying
a preinjective to be at a $C$ zero.

If $\epsilon=1$, disjoint images require a preprojective index
$j$ to satisfy $2j\le j+1$, and $j=0$ when the two $A_i$ are
proportional. They also force any preinjective index to be zero
and every regular label to be an $A_i$ zero. If $\epsilon=0$,
translating the preprojective indices or the single preinjective
index does not change the form below. Thus we can use the three
lists
\begin{enumerate}
\item $P_0,\ldots,P_{s-1}$ with regulars at $A_i$ zeros,
\item $I_0$ with the regular at the $C$ zero if $c=1$,
\item just the regulars at all marked zeros,
\end{enumerate}
deleting regulars away from $A_i$ zeros in all three lists
when $\epsilon=1$. Multiplicities may vanish.

\smallskip
\noindent\emph{Forms and finite check.}
For $i=p,q$ write $F_i\subseteq\{p,q\}$ for the tails of
internal arrows into $i$, omitting $t$. Take $F_i=\varnothing$
unless $i\in L$. These arrows are single since each is detected
only through $b_i$ and the remaining $B$ edges are simple.
A loop at $y$ is single by the column norm and requires a nonempty
set $Y\subseteq L$ of nonzero products with the $b_i$. Put
$Y=\varnothing$ if absent. The tails of the $B$ edges into $y$
are exactly
\[
 M=F_p\cup F_q\cup Y\cup
 \begin{cases}\{p,q\}&\epsilon=1,\\ \varnothing&\epsilon=0.\end{cases}
\]
For fixed $m,c$ enumerate $L,F_p,F_q,Y,\epsilon$ as above, allowing
$\epsilon=1$ only for $m=2$. Require $P\cup L\cup M=\{p,q\}$
and, if $c=0$, $P\cap(L\cup M)\ne\varnothing$ by connectivity.
Keep only arrow matrices of norm at most two. This enumerates
all profiles without identifying the two possible orders of
$p,q$ when $m=2$. For each profile take all partitions of the
$m+c$ labels into at least two classes and use the three lists.

The $X$ types are the two source simples and a thin type with
sink $y$ for each subset of $M$, with exactly those arms nonzero.
For $\epsilon=1$ omit the two singleton subsets by equality of
images. Write $u_i,v$ for the top and sink dimensions of $X$,
and $h_A(X)$ for the dimension of the sum of arm images over
$A$. Use primes for target coordinates. The entries of
Lemma~\ref{lem:qcomp} are
\begin{align*}
 E(X,X')&=\Big(\sum_{i\in L}u_i-h_Y(X)\Big)v'
             -\sum_{i=p,q}u_i h_{F_i}(X'),\\
 E(X,K)&=\sum_{i\in P}u_i\dim D_i(K)
            -\epsilon h_{\{p,q\}}(X)\dim V_x(K),\\
 E(K,X)&=\dim N(K)\,v,\qquad E(K,K')=0 .
\end{align*}
Indeed the subtracted terms are precisely the image dimensions
in the direct arrow complex. The Hom matrix is block diagonal.
For types with sink $y$ use inclusion of arm sets. Maps to a
source simple have dimension the corresponding top dimension,
and a source simple maps only to itself. In the Kronecker lists
use diagonal entries one and off-diagonal entries zero except
for $P_0\to P_1$ of dimension two and $P_j\to R_\lambda$,
$R_\lambda\to I_0$ of dimension one. Each $D_i$ has dimension one
on preprojectives and the corresponding regular, zero otherwise.
Use the dual rule for $N$ when present.

Apply the cone subdivision of Proposition~\ref{prop:thin4} to
$Q=\dim\Hom_H-E$ on all types in each list. No preliminary
restriction of supports is needed. A negative witness excludes
a form by Lemma~\ref{lem:qcomp}, which applies to arbitrary
sums of these types. Order the two source simples first, then
subsets by size and lexicographically, then the listed Kronecker
blocks with labels in order of first appearance in
$(A_p,A_q,C)$ omitting absent terms. At a leaf keep every
column of square one and every sum of two null columns of polar
product one. Any other unit is obtained by adding null columns
to a retained candidate. Their polar products with the entire
orthant are nonnegative by copositivity, so distinct members
must use distinct candidates with pairwise nonpositive polar
products. The integer computation in \texttt{verify\_double.py}
gives the following counts. The maximum is over the numbers of
distinct candidates for individual surviving forms.
\[
\begin{array}{c|rrrrr}
(m,c)&\text{profiles}&\text{forms}&\text{negative}&
          \text{maximum}&\text{six-cliques}\\\hline
(1,1)&8&24&0&30&0\\
(2,0)&20&60&2&47&0\\
(2,1)&4&48&0&29&3
\end{array}
\]
All three six-cliques have $M=\varnothing$, $|L|\le1$, and
three distinct labels in the regular-only list. The form is
$A_2^3$ for $L=\varnothing$ and $A_4+A_2$ otherwise, so no
null columns occur. In each case the only six-clique consists
of the six coordinate vectors. In particular it requires a
source simple on its own, impossible for the nonsimple selection.
\end{proof}

\subsection*{Parallel direct arrows on five endpoints}

\begin{proposition}\label{prop:parallel32}
Suppose the faithful quotient of the nonsimple selection has
$T=\{x,y,z\}$, $S=\{u,v\}$, no intermediate vertices and connected
$\Gamma$. If there are two direct arrows $x\rightrightarrows u$,
there are at most six members in this selection.
\end{proposition}
\begin{proof}
We use the reduction of Section~\ref{sec:comp4}. We give the
integer calculation in detail, including the tests in the two cases
where the symmetrized form alone allows seven candidates.
The accompanying verification is \texttt{parallel5.py}.

\smallskip
\noindent\emph{Arrow counts.}
By Proposition~\ref{fpnorm} the row at $x$ and column at $u$
are saturated. We encode the remaining arrow counts by the ten digits
in this order.
\[
\begin{array}{c|cccccccccc}
 &a&b&i&j&k&l&m&n&g&h\\ \hline
 &D_{yv}&D_{zv}&F_{yx}&F_{zx}&F_{yy}&F_{yz}&F_{zy}&F_{zz}&G_{uv}&G_{vv}.
\end{array}
\]
Take $(a,b)=(0,0),(1,0),(1,1)$ or $(2,0)$, and
$(i,k,l)\ge(j,n,m)$ lexicographically if $a=b$.
Run the remaining digits from zero to two with
\[
 \left\|\begin{pmatrix}
 i&k&l&a\\ j&m&n&b\\0&0&0&g\\0&0&0&h
 \end{pmatrix}\right\|_2\le2.
\]
Require $i+j+g,g+a,i+k+l+a,j+m+n+b$ all positive, by
connectedness, generation and cogeneration. Each internal arrow
must occur in a nonzero product with a direct arrow. Thus $b=0$
forces $l=n=0$ and $a=0$ also forces $k=m=h=0$.

For $(a,b)=(1,0)$ we have $m\le1$. Indeed two arrows $z\to y$
would give independent products with the single arrow $y\to v$
by detection, and saturate the row at $z$ and column at $y$.
Deleting $x,u$ and killing a possible loop at $v$ would then
leave the wild hereditary quiver $z\rightrightarrows y\to v$.
Require $g+i+jm>0$ by connectedness.
Also $h(k+m)=0$ by the kernel exclusion preceding
Lemma~\ref{lem:square4}. Indeed if $I_y$ can be nonzero,
$W_v$ must be generated by the other direct arrows into $v$.
For $(2,0)$ require $m>0$ by connectedness.
In the remaining patterns $k,l,m,n,h$ are binary by the norm
and the preceding tests. If $b=h=1$, append two digits
$\rho,\sigma$ indicating nonzero products of the loop at $v$
with the arrows from $y,z$, respectively. Require $\rho+\sigma>0$.
Here $k+l+m+n\le1$ by the norm test. Require $\sigma=1$ if
$k+m>0$ and $\rho=1$ if $l+n>0$, by the same kernel exclusion.
Otherwise put $(\rho,\sigma)=(h,0)$.

The possible nonzero entries of $B$ in order $xv,yu,zu,yv,zv$
are indicated by positivity of
\[
                 g,\ i,\ j,\ k+l+\rho,\ m+n+\sigma .
\]
First make these entries one whenever present.
By \eqref{eq:double-norm} a double entry at $yu,zu,xv$
would require $i,j,g$, respectively, to be two. For a double
at $yv$ or $zv$ one needs both incoming multiplicities prescribed
by $(a,b)$ in the corresponding row of $F$ and also the
corresponding multiplicity $a$ or $b$ in $G_{vv}$.
These conditions exclude such a double in the list above.
The only possible doubles are $xv$ in $0011000020$ and $zu$ in
$1002000010,1002000011,1002100010$. We include one further
case for each, indicated by the suffix $\mathrm K$.

\smallskip
\noindent\emph{The form for simple composites.}
The simple graphs just described are forests of type $A$ or $D$
on at most five vertices. This also follows by checking that the
four edges $yu,zu,yv,zv$ never occur together.
Write $X=S_u^e\oplus S_x^f\oplus Y$ for the endpoint module,
removing all copies of these two simples. Put
\[
   d=e-f,\qquad p=\dim V_u^Y,\qquad q=\dim U_x^Y.
\]
In the order $x,y,z,u,v$ take as columns the positive roots $P$
of the endpoint quiver, omitting the two removed simples.
Explicitly take $P\in\{0,1,2\}^5$ with $\langle P,P\rangle=1$
for the hereditary Euler form. This gives all indecomposables by
the Dynkin classification \cite{Gab}. Their Hom dimensions are
$\max(0,\langle P,P'\rangle)$. Indeed simultaneous reflections
at sinks preserve Hom and the Euler pairing until one argument
is the simple at the reflecting sink. Such a step is reached by
iterating an admissible sink sequence in Dynkin type. There the
formula follows from generation at the sink for any other
indecomposable. The ranks of any prescribed group of arrows
into a common sink are maximal on each indecomposable, since
its orbit is open in the affine representation space.

Omit $S_y$ if $a=0$ and $S_z$ if $b=0$, by cogeneration.
For $(a,b)=(1,0)$ with $k+m>0$ omit $S_v$ as well. A map
from such a summand to a nonzero image of $I_y$ in another
endpoint module would lift, since it takes the free block into
that image and has zero effect on the other blocks.
This contradicts orthogonality or the brick condition even
when the two members coincide.

Write $R(P,P')$ for the part of $E(P,P')$ in
Lemma~\ref{lem:qcomp} coming from direct arrows into $v$.
With $Y_1=P_y,Z_1=P_z,V=P_v$ and primes for the target, put
\[
\begin{array}{c|l}
(a,b)& R(P,P')\\\hline
(0,0)&0\\
(2,0)&Y_1(2V'-\min(V',Z_1'))\\
(1,0),\ h=0&Y_1\max(V'-kY_1'-mZ_1',0)\\
(1,0),\ h=1&\max(Y_1-V,0)V'\\
(1,1)&
 (Y_1+Z_1-\min(V,\rho Y_1+\sigma Z_1))V'\\
 &\quad{}-Y_1\min(V',kY_1'+mZ_1')-Z_1\min(V',lY_1'+nZ_1').
\end{array}
\]
These are precisely the ranks of the incoming columns at $y,z$
and the outgoing row at $v$ in the image description. In the
$(2,0)$ case the two products at $y$ are multiples of the
same map, with at least one nonzero coefficient.
Let $c$ be the multiplicity vector in $Y$, let
$H_{PP'}=\max(0,\langle P,P'\rangle)-R(P,P')$, and initially
put $s_P=P_u-P_x$.

At $x$ the image $I_x$ has dimension at least $p$. Indeed the
coordinate at $u$ of each remaining root is at most one and is
generated by the composites. Dually $\dim W_u\ge q$.
Consequently the contribution of the double arrow to $E(X,X)$
is at most
\[
               2(f+q)(e+p)-(f+q)p-q(e+p)=2fe+fp+qe .
\]
The contribution to $\dim\End(X)$ involving the removed simples
is $e^2+f^2+ep+fq$. Thus the form of Lemma~\ref{lem:qcomp}
dominates
\[
                 Q_0(d,c)=d^2+d\,s^{\mathsf t}c+c^{\mathsf t}Hc
\]
on these multiplicities, with nonnegative polar difference.
The difference is exactly
$(f+q)(\dim I_x-p)+(e+p)(\dim W_u-q)$.

For the three codes $1011000001,1011000011,1111000000$ distinguish
whether the coefficient lines of the two products through $x$
from $y,z$ coincide. In the coincident case the form is exact.
For distinct lines append $\mathrm D$ and subtract one from $s_P$
whenever $P_yP_zP_u>0$. If $t$ is the total multiplicity of
these columns, then $\dim I_x=p+t$ and the difference from the
modified $Q_0$ is $(e+q)t$. Indeed a nonzero product from
each source now contributes two independent lines on such a
summand. For other codes with $i=j=1$ use the original estimate.

\smallskip
\noindent\emph{A Kronecker component of composites.}
In each case with suffix $\mathrm K$ the double composite is
isolated in $B$. For a double at $zu$ use the calculation of
$X_1$ in Proposition~\ref{prop:parallel-four}, with $z$ as
the source. Its hypotheses hold on these three vertices.
Indeed $z$ has no other outgoing arrows, the two arrows into
$x$ give the two columns of the product pencil, and some $W_u$
is nonzero since $g=1$. Thus $R$ on the direct double arrow
cannot contain the injective $I_1$, by the kernel exclusion.
The pencil forms follow on deleting $y,v$.
For a double at $xv$ use the dual calculation of $X_2$ there.
Now generation at $v$ excludes a sink simple, and some $I_x$
is nonzero, excluding a projective $P_1$ in the pair $L$.
The other endpoint component in each case is unchanged.

More explicitly, for a double at $zu$ write $r$ for the
$P_1$ multiplicity of the composite pencil and $b_1,b_2$ for
the two regular multiplicities in the convention of that proof
(in the triangular case they count all regular blocks and the
length-two blocks, respectively). Then $p=2r+b_1+b_2$,
$\dim I_x=p$, and the contribution to the endomorphism dimension
apart from the removed simple is
\[
                 r^2+r(b_1+b_2)+b_1^2+b_2^2 .
\]
Replacing $d$ by $d+r$ in the reduced coordinates gives exactly
the same $Q_0$ rule as for a single composite with its nonsimple
root duplicated, with Hom in both directions between the two
copies set to zero. Indeed the full form exceeds this expression
by $rq$. For a double at $xv$ use instead $q=2r+b_1+b_2$
and replace $d$ by $d-r$. The extra term is $rp$ in addition to
any excess from $\dim I_x-p$. Here the latter excess vanishes
when $p=0$. In both cases we may let the two regular coordinates
vary independently for the upper bound.

\smallskip
\noindent\emph{The finite test.}
Put $C_0=2(H+H^{\mathsf t})-ss^{\mathsf t}$. Then
\[
             4Q_0=(2d+s^{\mathsf t}c)^2+c^{\mathsf t}C_0c .
\]
The following calculation uses only integer operations.
Begin with the coordinate rays, with columns in lexicographic
root order, appending any duplicate last. In the matrix on
the current rays, if a diagonal is negative, record the
corresponding ray. A zero diagonal with a negative entry in
its row also gives a negative vector by adding sufficiently
many copies of that ray to the other one. In all these cases
the form is exact. Indeed $g\le1$ and $i+j\le1$, except for
$1111000000$ with coinciding lines. None bears a suffix.
Double the negative vector to make $d=-s^{\mathsf t}c/2$
integral and choose $e,f\ge0$ accordingly. This contradicts
Lemma~\ref{lem:qcomp}, which applies to arbitrary endpoint data.

Otherwise, for a negative off-diagonal entry choose the least
triple (entry, row, column) below the diagonal. In two children
replace one or the other of these rays by their sum, recomputing
the matrix. This covers every integral point, by subtracting the
smaller coordinate from the larger. Stop a branch when the matrix
is entrywise nonnegative. The table gives totals over the
completed cases after excluding a whole case as soon as a
negative vector is found. The $\mathrm K$ cases are counted
separately.
\[
\begin{array}{c|rr|rrrrr}
 &\text{cases}&\text{excluded}&\text{leaves}&\text{units}
 &\text{null rays}&\text{largest clique}&\text{seven-cliques}\\ \hline
00&2&0&4&24&0&4&0\\
10&26&0&1572&581&2&6&0\\
11&35&15&2804&553&4&7&64\\
20&1&0&4&12&1&4&0\\
\mathrm K&4&0&24&63&0&5&0
\end{array}
\]
Here are the remaining rules for reproducing the table.
In every leaf the positive diagonal entries are at least three.
Every ray $r_0$ of diagonal zero has $C_0r_0\ge0$ in the
original coordinates, $s^{\mathsf t}r_0$ even, and any two such
rays of one case are mutually orthogonal. Remove copies of the
null vectors $(-s^{\mathsf t}r_0/2,r_0)$.
The resulting form value is a nonnegative integer no larger
than one on a member. If it is one, at most one positive ray
occurs, with coefficient one. Thus list $(\pm1,0)$ and, for
each positive ray $r_1$ of diagonal $D_1\le4$, all
\[
       ((w-s^{\mathsf t}r_1)/2,r_1),\qquad
       w^2=4-D_1,\quad w\equiv s^{\mathsf t}r_1\pmod 2 .
\]
Count distinct units per case, joining two when the polar
product for $Q_0$ is nonpositive. Removing the null vectors
can only decrease the polar products. Hence a unit cannot repeat.
For the clique count one can extend each clique by all common
neighbours of lower index than its last vertex.

If the resulting value is zero, the remaining vector is zero.
Without null rays, $c=d=0$ makes the full form zero, also for
the shifted Kronecker coordinates by the extra terms above.
Null rays occur only for
\[
 1011000001,\quad 1011000011,\quad 1110001000,\quad
 111000010111,\quad 2001001000,\quad 1111000000\mathrm D .
\]
The form is exact in the first five. Thus only the last case
can have a member reducing to zero. It must have $et=1$ by
the difference formula, and there can be at most one such
member since two would have strictly positive polar product.
That case has largest clique five.

\smallskip
\noindent\emph{The two directed tests.}
The seven-cliques come from $111000010111$ and $111010000101$
only, with $51$ and $13$, respectively. In both cases $q=0$,
$s_P=P_u$ and the directed form in Lemma~\ref{lem:qcomp} is
\[
 Q(M,N)=L(X_M,X_N)+d_M f_N-f_M d_N,\qquad
 L((d,c),(d',c'))=d(d'+s^{\mathsf t}c')+c^{\mathsf t}Hc',
\]
where $X_M$ here denotes the coordinates before removing null
vectors. This follows by retaining the two orders in the
calculation with $e,f$. The first case has a single null vector
$R_0$ with first coordinate $-1$ and one copy of each of
$01001,01010,01111$ in root notation. The second has none.

For a seven-clique write $V_i=(d_i,c_i)$ for its listed units.
In the first case $X_i=V_i+n_iR_0$ with $n_i\ge0$. Put
$b_i=L(R_0,V_i)$. Then $L(V_i,R_0)=-b_i$ since the polar
product with a removed ray must vanish on each individual unit.
In the second case put $b_i=n_i=0$. With
$(a\wedge b)_{ij}=a_i b_j-b_i a_j$, the actual matrix is
\[
               A+B,\qquad
 A_{ij}=L(V_i,V_j)+(d\wedge b)_{ij},\qquad
 B=(d-n)\wedge(f-b).
\]
In particular $B$ is integral and alternating. Enumerate
$B_{ij}$ independently from $A_{ji}$ through $-A_{ij}$ for
$i<j$, as required by the two directed inequalities.
No zero matrix occurs. Discard a matrix if any
\[
 B_{ij}B_{kl}-B_{ik}B_{jl}+B_{il}B_{jk}\quad(i<j<k<l)
\]
is nonzero. When $n=0$ is prescribed, also discard if any
$d_i B_{jk}-d_j B_{ik}+d_k B_{ij}$ is nonzero.
Finally choose the first nonzero $B_{ij}$ above the diagonal.
The two corresponding rows must span a space containing $d-n$.
Test whether a linear combination of the two rows is at most
$d$ coordinatewise. Eliminate each of the two unknowns by
comparing every lower bound with every upper bound and keeping
all inequalities with zero coefficient. Both lists are empty after these tests. Thus no seven members can occur.
\end{proof}

\subsection*{The extremum at five simples}

\begin{theorem}\label{thm:five-final}
Let $A$ be tame over an algebraically closed field with five
simple modules up to isomorphism. At most six members of a
semibrick can be rigid of Loewy length at most three. In particular
\[
                         F_3(5)=6 .
\]
More generally, the component bound of
Theorem~\ref{thm:componentbound} still holds if one also allows
components of five endpoints of split $3+2$ or $2+3$ whose own
faithful quotients have no intermediate vertices.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:componentbound} the only case to check at
five simples is the connected split $3+2$ or its dual, with an
internal arrow and no intermediate vertices. Repeated direct
arrows are treated by Proposition~\ref{prop:parallel32}. Otherwise
a double edge in $B$ is covered by Proposition~\ref{prop:doublefive}.
For binary $B$ a square is an entire component by
Lemma~\ref{lem:full4}, and Proposition~\ref{prop:square-five}
applies. All other $B$ are forests as in
Proposition~\ref{prop:dynfive}. This proves the upper bound.
The hereditary four-leaf star in Theorem~\ref{thm:ends} attains
six. For the last assertion use the proof of
Theorem~\ref{thm:componentbound}. Each additional
component has excess at most one and pays for it with its own
five endpoints. Thus the same counting inequalities apply.
\end{proof}

\section{A sixth vertex outside the endpoint graph}\label{sec:mid6}

Consider a finite selection of nonsimple rigid members of Loewy
length at most three in a semibrick over a tame algebra. As in
Section~\ref{sec:comp4} we use the basic faithful quotient and
the disjoint supports $T,S$ of the joint top and socle. We need
two kinds of estimates. For five endpoints and one intermediate
vertex, seven nonsimple members would still leave room for a
simple member. With six endpoints we must exclude nine nonsimple
members. We will use the estimates of Theorem~\ref{thm:componentbound}
when all internal arrows are absent.

These hypotheses on the field, algebra and selected members
remain in force through Section~\ref{sec:aff6}. In particular
each upper bound there concerns rigid members of Loewy length
at most three. We count simple members separately at the end.
In the notation of Section~\ref{sec:comp4}, $D$ is the matrix of
direct arrows and $B$ is the matrix of independent quadratic
products. Section~\ref{sec:sink6} uses the one-sink convention
of Section~\ref{sec:onesink}, identifying the direct incidences
with their set of tails when there are no repetitions.

\begin{proposition}\label{prop:midforest}
Suppose that the split is $3+2$, with one intermediate vertex $w$,
an internal arrow and connected $\Gamma$. If $D$ has no repetitions
and $B$ is componentwise Dynkin, there are at most seven members.
\end{proposition}
\begin{proof}
As in Proposition~\ref{prop:dynfive} record the supports of the
products through the endpoints. If they already cover $B$ then
the same calculation gives at most six. Indeed $Q$ has no
contribution at $w$ and all the support tests still hold. In
Lemma~\ref{lem:remove24} the pencil morphism also induces the
required map on the image at $w$ by functoriality. The lift
changing the splitting at $0$ leaves all maps to and from $w$
unchanged. The excluded isolated simple pencil would have all
products zero, so does not use $w$.

For the extra profiles keep the enumeration of
Proposition~\ref{prop:dynfive} but require that some edges of $B$
are missing from the support union. Include an arrow $i\to w$
for every such tail and one $w\to j$ for every such head before
applying the norm test. Further arrows are unnecessary for this
necessary test by monotonicity. The ranks at $w$ need never be
specified. The calculation in \texttt{midforest.py} uses the same
forms, support branching, subdivision and directional tests as
before, now with eight as the forbidden size. Of $2301$ profiles,
$1175$ yield a negative witness in the initial test (limit $200$,
with $429$ unfinished profiles forwarded). Of $2673$ supports
tested, $36$ give negative witnesses and eight give a total of
$857$ cliques of size eight. None passes the directional tests.
The final subdivision is required to finish, as in
Proposition~\ref{prop:dynfive}.
\end{proof}

\subsection*{Five endpoints and one intermediate vertex}

\begin{proposition}\label{prop:mid6}
In the basic faithful quotient of the nonsimple selection let
$|T|=3$, $|S|=2$, with a single intermediate vertex $w$ and
connected $\Gamma$. Suppose that $D$ has parallel arrows or that
$B$ has a Euclidean component. Then there are at most seven
nonsimple members.
\end{proposition}
\begin{proof}
We use Section~\ref{sec:comp4}. In particular the extra matrix of
products at $w$ adds no term to $Q$. It can change which labels
support rigid members. An arrow into $w$ must be detected by some
product through $w$, and likewise for outgoing arrows, by generation,
cogeneration and faithfulness.

\smallskip
\noindent\emph{Reduction of a square with simple direct arrows.}
Use the notation of Proposition~\ref{prop:square-five}, with
$u$ isolated in $B$. There is still a direct arrow out of $u$,
since no nonzero product can start there. With $d,e$ as in that
proof the total arrow count now gives
$3d+2e+2\le12$, including at least two arrows at $w$. Thus $d\le2$.
The exclusion of $d=1,2$ in that proof is unchanged. Indeed the
restricted kernel equations extend by zero exactly as before,
and products through $w$ do not enter $I_i,W_j$ or the detection
of internal arrows. Hence the only direct arrows start at $u$,
there are no internal socle arrows and the internal top arrows
all end at $u$.

\smallskip
\noindent\emph{The square calculation.}
We include here a second possibility needed below. In either case
the endpoint data consist of a representation $K$ of the alternating
square on sources $0,1$ and sinks $0,1$ (numbered separately),
and a vector space $U$ at the isolated source. All remaining
direct arrows start at that source. There are $e=1,2$ of them,
and they may have a common target when $e=2$. Write $j_a$ for
these targets. The internal arrows have tails $i_b$ in the square
and end at the isolated source. After changes of splitting there
is one free map
\[
 U\longrightarrow F(K)=\operatorname{coker}
 \left(\bigoplus_b K_{i_b}\xrightarrow{A(K)}
                         \bigoplus_a K_{j_a}\right),
\]
where the entries are scalar multiples of the corresponding
arrows of $K$. Here and below the side of a subscript is determined
by its position as source or sink. On a general thin homogeneous
quasi-simple the matrix has full row rank by Lemma~\ref{lem:full4}.
There are at most two columns by the column norm. For $e=1$
two columns must have distinct sources by detection. In that case
$F(K)$ sees just copies of the sink simple. Such a summand is
impossible since a map from it to a summand on which an incoming
arm is nonzero would be killed by $F$ and lift. Hence $F(K)=0$
throughout, contradicting the occurrence of the isolated source
in the top. For repeated targets in the application below the two
columns have distinct sources.

For the remaining matrices there is a square module $T_0$ with
$F(K)=D_k\Hom(K,T_0)$ naturally, where $D_k$ denotes vector-space
duality. Namely take the kernel of the corresponding map
$\bigoplus_a J_{j_a}\to\bigoplus_b J_{i_b}$ of indecomposable
injectives, obtained by dualizing the arrow evaluations. At each
source this takes the common kernel of the coefficient rows
corresponding to the columns from that source. At the sinks the
maps from these kernels are coordinate projections.

Write $R_{ij}$ for the thin representation on arm $ij$. These
are the four exceptional quasi-simples in the two rank-two tubes,
opposite arms lying in the same tube. Indeed they have defect zero
and no proper nonzero regular submodule, and opposite arms have
a one-dimensional first extension in each direction by the Euler
formula. Use the tube description of Lemma~\ref{lem:sharp-hereditary}.
Write $L_{ij}$ for the length-two regular with regular top $R_{ij}$.
Up to renumbering, the possibilities for $T_0$ are
\[
 H_0,\quad R_{00},\quad L_{00},\quad R_{00}\oplus R_{11},
 \quad R_{00}\oplus R_{10},\quad R_{00}\oplus R_{01},
\]
where $H_0$ is a homogeneous quasi-simple. In fact a single entry
gives an arm. With two distinct sources and targets, the two
source lines project along a support containing a perfect matching
by generic fullness. Four, three or two nonzero projections give
respectively a thin homogeneous module, a nonsplit extension of
opposite arms or their sum. For four projections every proper
nonzero submodule has negative defect, giving regular simplicity.
With a repeated target the two lines in the common plane are
independent by generic fullness. With a repeated source its two
coefficient rows are independent by detection and only the other
source remains. This gives the last two possibilities.

For any distinct indecomposables $X,Y$ in the square data a map
killed by $F$ would lift with zero map on $U$, even between
summands of one member. The same holds for a nilpotent endomorphism
of a summand. In particular, writing $T_0=\bigoplus_a T_a$ for
the above decomposition and $h(X,Y)=\dim\Hom(X,Y)$, require
\begin{equation}\label{eq:sqmid6}
 h(X,Y)\le\sum_a h(X,T_a)h(Y,T_a)\qquad(X\ne Y)
\end{equation}
in both directions. Regular summands have length at most two in
exceptional tubes and one in homogeneous tubes. Indeed beyond
these lengths the endomorphism shifting down by the tube rank is
nonzero, with image in the corresponding power of the regular
radical, so every map to $T_a$ kills it.

A homogeneous summand other than a possible $H_0$ in $T_0$ splits
off, as $F$ is zero on it. At most one such member is rigid.
Its $A$ is full rank, so varying the parameter gives a nonsplit
self-extension unless the matrix through $w$ drops rank, by the
constant-rank argument of Proposition~\ref{prop:simpledouble}.
For a thin homogeneous module, rescale all four spaces to put
three arrow scalars equal to one and the fourth equal to the
nonzero parameter. If a source or sink is absent at $w$, the
fourth arrow can be chosen outside its products, so there is no
drop. Otherwise both incoming and both outgoing arrows at $w$
are single by the norm, and every minor has degree at most one.
Remove this possible member.

For completeness we give the finite calculation of the remaining
bound, in \texttt{squaremid6.py}. Order the coordinates by sources
then sinks, and write $\delta=(1,1,1,1)$. The preprojectives at
levels $2n,2n+1$, $n\ge0$, have respective dimensions
\[
 n\delta+(0,0\,;\,e_j),\qquad n\delta+(e_j\,;\,1,1)
 \qquad(j=0,1),
\]
where $e_j$ ranges over the two coordinate vectors. Interchange
the halves for preinjectives. These lists follow by starting with
the projectives and applying successive simultaneous reflections at
the sources on the two alternating sides, and dually for injectives.
Equivalently the first two levels are the projectives and a full
inverse Coxeter step gives the next two levels up to interchanging
indices. When either argument is transjective, $h$ is the positive
part of the Euler pairing, by reflecting to a projective or
injective, stopping earlier if either argument reaches a reflecting
simple. For regulars use diagonal entries one. The only nonzero
off-diagonal entries are one from $L_{ij}$ to $R_{ij}$ and from
$R_{ij},L_{ij}$ to $L_{1-i,1-j}$, by seriality.

For preprojectives the right side of \eqref{eq:sqmid6} is at most
two, since each summand of $T_0$ has Hom dimension at most one
from each preprojective. A level gap at least five gives
at least three maps in the increasing direction by the displayed
dimensions. For preinjectives the right side is zero, so they all
have the same level. A preprojective and preinjective with sum
of levels at least two give a positive Euler entry in that order,
again impossible. Thus we may use preinjective levels zero and
one throughout, and either no preprojectives or levels $b$ to
$b+4$ with least level $b=0,1$. Indeed when only one series is
present one can translate all its levels down by a common even
integer, preserving the pairings within it and with regulars.

Take all nonempty subsets of these lists and the four $R_{ij}$,
four $L_{ij}$ and $H_0$ if present in $T_0$, subject to the stated
least level and \eqref{eq:sqmid6}. On the subset indexed by $X$
use the following matrix of Lemma~\ref{lem:qcomp}, with $\dim U$
first,
\[
       \begin{pmatrix}1&-(\sum_a h(X,T_a))_X\\
                         0&(h(X,Y))_{X,Y}\end{pmatrix}.
\]
Use the unit and polar test of Proposition~\ref{prop:doublefive}.
For each choice the table gives the number of subsets and the
maximum clique size. No negative witness occurs.
\[
\begin{array}{c|rr|rr|rr}
 &\multicolumn{2}{c|}{\text{none}}&
 \multicolumn{2}{c|}{b=0}&\multicolumn{2}{c}{b=1}\\\hline
 H_0&89&6&81&5&62&4\\
 R_{00}&59&5&45&5&27&4\\
 L_{00}&77&5&226&5&201&4\\
 R_{00}+R_{11}&65&5&67&5&44&4\\
 R_{00}+R_{10}&66&5&164&5&60&4\\
 R_{00}+R_{01}&66&5&92&5&141&5
\end{array}
\]
This gives at most six plus the one removed member.

\smallskip
\noindent\emph{Simple direct arrows and a double composite.}
Retain $t,x,p,q,y,P,m,L,c$ from Proposition~\ref{prop:doublefive}.
Its exclusions of a direct arrow $t\to x$, loops at $t,x$ and
internal arrows ending at $t$ apply without change. They use only
the direct arrow kernel, the norm and \eqref{eq:double-norm}.
Likewise an arrow $x\to y$ forces $m=2$ and both $B_{py},B_{qy}$
positive. We have $m+c>0$ by connectedness. If one of the forced
internal arrows $t\to i$ or $y\to x$ is repeated, saturation gives
$m+c=1$. The two independent products through the pair span the
double. The joint kernel or joint cokernel argument for $m+c=1$
in that proof splits off the Kronecker part, with no product
$t\to w\to x$ possible by saturation. The same bound of five
applies, using Theorem~\ref{thm:threeends} on the other part.
We may now take the forced arrows single.

If there is a second double, say $p\to y$, the old argument up
to the final saturation step still gives $c=0$, $P=\{q\}$ and
$q\in L$ (renumber here). Indeed $x\to y$ is impossible, and the
second double forces $p\notin P$ and $c=0$. Connectedness gives
the rest. Thus there are just the two direct arrows from $q$,
and just $t,p\to q$ internally by the same exclusions on both
doubles. The endpoint data are the two Kronecker parts and $U_q$,
with one map from $U_q$ into a cokernel on each part. On each
part only one nonzero form is marked. As in
Proposition~\ref{prop:simpledouble}, maps killed on the cokernel
lift. Hence one can have a single preprojective index and the
marked regular simple, or just regular simples, or a single
preinjective index on its own. The two opposite vertex simples
alone cannot detect the double, and a regular cannot accompany
the source simple. Unmarked regulars split off and cost at most
one per part, since the only additional form is through $w$,
with single arrows by saturation if a repetition were attempted.
For the rest a lower estimate for the quadratic form, with
nonnegative polar difference on this cone, is
\[
 s^2+\sum_{i=1}^2\big(a_i^2+a_ib_i+b_i^2-s(a_i+b_i)\big).
\]
Here $s=\dim U_q$, and $a_i,b_i$ count the preprojective and
the marked regular, placing an isolated preinjective in $a_i$
when necessary. The estimate follows from the one-dimensional
Hom from the preprojective to the regular and the cokernel
dimensions at most one. It is positive definite since the minimum
of each parenthesis for fixed $s$ is $-s^2/3$. By integrality
and the Gram argument of Lemma~\ref{lem:sharp-hereditary} in
nonnegative coordinates there are at most five, as required.

Assume now that all edges off the first double are simple.
The formulas for $E$ and Hom in Proposition~\ref{prop:doublefive}
are unchanged, since the products through $w$ enter only the
endpoint arrows. Make the following changes in its enumeration.
\begin{itemize}
\item Allow $m+c=1$ with single forced arrows. Allow $M$ to be
any superset in $\{p,q\}$ of the old union of tails, imposing
the same coverage and connectivity tests. Apply the norm test
to the five endpoint vertices, including $t\to i$ exactly for
$i\in P$ among the arrows from $t$ to $p,q$.
\item Allow a single label class. In this case the missing
independent form requires $t\to w\to x$, so also test the norm
after including these two arrows. For any partition an unmarked
regular simple can split off only at a rank drop at $w$, as
before. The arrows $t\to w$ and $w\to x$ are single if present,
since some arrow already leaves $t$ and some arrow enters $x$.
There is at most one such unmarked member, and it excludes both
transjective series by the lifting test.
\item Use the same three lists after removing an unmarked
member if present. In the single-label case $P_0,I_0$ together
would allow only regulars at the same label in addition, by
the cokernel and kernel tests. All marked forms would act by
zero, contradicting faithfulness. In the preprojective list take
$P_0,\ldots,P_{\max(1,s)-1}$ where $s$ counts the distinct
$A_i$ zeros, so a single index is allowed even when $m=0$.
All translations of indices preserve the forms as in that proof.
In particular for $\epsilon=1$ only $P_0,P_1$ are possible,
with $P_1$ excluded when the two $A_i$ are proportional.
\end{itemize}
The resulting table from \texttt{doublemid6.py} gives the maximum
over all three lists and counts cliques of size eight before
testing both directions. The regular-only lists have maximum
at most six throughout.
\[
\begin{array}{c|rrrrr}
 (m,c)&\text{profiles}&\text{forms}&\text{negative}&
          \text{maximum}&\text{eight-cliques}\\\hline
 (0,1)&39&93&43&6&0\\
 (1,0)&53&114&42&8&4\\
 (1,1)&22&105&51&5&0\\
 (2,0)&38&174&50&8&8\\
 (2,1)&13&168&81&6&0
\end{array}
\]
For each of the twelve cliques the subdivision gives a single
distinct null ray $r$. Among the eight listed units there is an
ordered pair $u,v$ with
\[
           Q(u,v)>0,\qquad Q(r,v)\ge0,\qquad Q(u,r)\ge0 .
\]
Checking these three entries for every ordered pair therefore
excludes every clique, even after adding arbitrary multiples of
$r$ to the candidates. This completes the double case.

\smallskip
\noindent\emph{Parallel direct arrows.}
Use the vertices $x,y,z,u,v$ and the ten digits
$a,b,i,j,k,l,m,n,g,h$ of Proposition~\ref{prop:parallel32}.
By saturation at $x,u$, the only arrows meeting $w$ are
$r$ from $y$, $s$ from $z$ and $t$ to $v$. Append $r,s,t$ and
then $\rho,\sigma$ in all cases, including $(h,0)$ when $bh=0$.
Here $t,r+s>0$. Use $(a,b)=(0,0),(1,0),(1,1)$ since $v$
already receives an arrow from $w$. If $a=b$ use
$(i,k,l,r)\ge(j,n,m,s)$ lexicographically. All counts range
from zero to two with
\[
 \left\|\begin{pmatrix}
 i&k&l&a&r\\ j&m&n&b&s\\0&0&0&g&0\\0&0&0&h&0\\0&0&0&t&0
 \end{pmatrix}\right\|_2\le2.
\]
In particular $k,l,n,g,h\le1$ after imposing detection
($l=n=0$ if $b=0$, also $k=m=h=0$ if $a=0$).
Require $i+k+l+a+r,j+m+n+b+s,i+j+g$ positive and use the
same kernel exclusions on $h,\rho,\sigma$ as in that proposition.

The supports at $xv,yu,zu,yv,zv$ in $B$ are given by positivity of
\[
             g,\quad i,\quad j,\quad k+l+\rho+r,\quad m+n+\sigma+s.
\]
Indeed each incoming arrow at $w$ must be detected on the way to
$v$. Denote the last two indicators by $Y,Z$. For connectivity
if $g=0$ require $i(a+Y)+j(b+Z)>0$. This gives $78$ profiles.
Discard $m=2$ as before, since deleting $w$ as well still leaves
the two independent products through $y$. Indeed the row at $z$
is saturated and there is no product from $z$ through $w$.

Here are the square tests, performed before forming the matrices.
If $i,j,Y,Z$ are all positive, $g$ must vanish and there can be
no direct arrow into $v$. Adding an edge to the connected
square would increase its norm strictly above two, forcing $g=0$.
The profiles with $g=0$ and $a>0$ have $b=0$. Fullness would
require $h>0$ and $k+m>0$ simultaneously on the isolated direct
edge, already excluded by the kernel test.
When $a=1$ and $b=k=m=h=0$, one can fold the inactive arrow
$y\to v$ into the endpoint data as in
Proposition~\ref{prop:simpledouble}. Thus $Y=1$ with
$i+g+Z>0$ is impossible by isolation of a double. If $ijZ>0$
after this test, the folded square requires $g=0$. The squares
remaining from either test are exactly
\[
          001100000011100,\quad 001100000011200,\quad
          101100000001100 .
\]
In each the only remaining direct arrows are the pair from $x$
and the columns come from $y,z$. This is precisely the repeated
target case of the square calculation. Where the folding test
neither excludes the profile nor gives a square, keep the original
unfolded data.

Use \eqref{eq:double-norm} as in Proposition~\ref{prop:parallel32}.
A double at $xv$ is impossible since $g\le1$. A double at $yu,zu$
requires $i=2,j=2$, respectively. Conversely the profiles left
with either digit two have $g=1$, so the path space there
must be two-dimensional. Otherwise the two independent columns
would give a doubled line and a forbidden injective in $R$
as in Proposition~\ref{prop:parallel-four}. Use the suffix
$\mathrm K$ for these cases. For a double at $yv$ require
$Y=1$, $g+i+Z=0$, $k\ge a,l\ge b,h\ge a$. For $zv$ require
$Z=1$, $g+j+Y=0$, $m\ge a,n\ge b,h\ge b$. Only the latter
occurs, in $101000100001100$. Include an additional case
$\mathrm Z$ for this double.

Use the form $Q_0$ of Proposition~\ref{prop:parallel32} on the
new supports. The unchanged image calculations apply because no
new path through $w$ contributes to $I_x,W_u,I_y,I_z,W_v$.
Use the distinct-line modification $\mathrm D$ as an additional
case whenever $i=j=1$, keeping the coincident case without suffix.
Omit $S_v$ also when $a=0$, by generation. In case $\mathrm K$
duplicate the nonsimple root on $yu$ for $i=2$ or $zu$ for $j=2$,
with Hom set to zero between the two copies. The same pencil
calculation and shift apply since the tail has no other outgoing
arrow, and the double has no product through $w$.

In case $\mathrm Z$ there is a Kronecker pair from $z$ to $v$
with one marked form, the product through $y$. The only residual
map involving this pair goes from $U_y$ to the cokernel of that
form. As in the double case use a single preprojective index and
the marked regular, removing at most one unmarked regular member
at the zero of the product through $w$. A preinjective alone,
if used instead, has zero cokernel and is isolated, so it
contributes at most one separately. For this alternative use the
restriction to the first two coordinates in the following $H$.
In order $S_y$, the thin arm $yu$, the preprojective and the
marked regular, the formula for $Q_0$ uses
\[
 s=(0,1,0,0)^{\mathsf t},\qquad
 H=\begin{pmatrix}
 1&0&-1&-1\\1&1&-1&-1\\0&0&1&1\\0&0&0&1
 \end{pmatrix}.
\]
Indeed each of the last two types has cokernel dimension one,
and the Hom from the preprojective to the regular has dimension
one.

Apply the same subdivision, unit and polar tests, with totals
in \texttt{parallelmid6.py}. Suffixes are counted separately.
\[
\begin{array}{c|rrrrrr}
 &\text{forms}&\text{negative}&\text{leaves}&\text{units}&
           \text{null rays}&\text{maximum}\\\hline
 00&9&0&20&136&0&5\\
 10&46&12&539&688&2&6\\
 11&2&2&0&0&0&0\\
 \mathrm D&5&0&28&89&0&5\\
 \mathrm K&3&0&12&42&0&4\\
 \mathrm Z&1&0&6&13&0&4
\end{array}
\]
All negative witnesses and null rays occur for exact forms.
For the lower estimates there are no null rays and zero reduced
coordinates give zero in the full form, by the same difference
formulas as before. Thus there are at most six members in the
table, with room for the separate member in case $\mathrm Z$.
This proves the proposition.
\end{proof}

\section{Five top vertices and one socle vertex}\label{sec:sink6}

\begin{theorem}\label{thm:sink6}
Select nonsimple rigid members of Loewy length at most three
in a semibrick over a tame algebra over an algebraically closed field.
Suppose that the joint top has support of size five, the joint socle
has support of size one and no intermediate vertex occurs.
Then the selection has at most eight members. The dual bound holds.
\end{theorem}

\begin{proof}
Work with a finite selection witnessing the supports and pass to
its basic faithful quotient. We use the endpoint construction and
notation of Section~\ref{sec:onesink}, now with $|T|=5$ and socle
vertex $s$. In particular the endpoint counts satisfy
$\sum h_i^2\le4$. The proof by arbitrary realization of the
quadratic products uses no restriction on $|T|$. We first treat
two cases by the same Kronecker calculation.

\subsection*{Four subspaces in cokernels}

Suppose first that there are parallel direct arrows $0\rightrightarrows s$.
Their row and column are saturated. The other four vertices must
each send an arrow to $0$, necessarily just one by the column norm.
Each has a nonzero quadratic product, so each has endpoint count
one. Denote the parallel maps by $B,C$. From each remaining vertex
$j$ there is an injection into the space at $0$, with image in
$\ker(c_jB+d_jC)$ for a fixed nonzero pair of coefficients. These
are all the relations, since the two products from each $j$ have
one-dimensional span. Dualize the module. Its Kronecker pair is
$X=(B^*,C^*)$, and the four further data are quotients of the
cokernels of $A_j=c_jB^*+d_jC^*$. Record their kernels as subspaces
\[
                      W_j\subseteq D_j(X)=\operatorname{coker} A_j .
\]

Next suppose there are no parallel direct arrows and $h_i=2$.
Each of the other four vertices $j$ has count zero, hence receives
an arrow and has a direct arrow. Only $i$ can start an internal
arrow. The row norm forces exactly the four arrows $i\to j$ there,
and the column at $s$ excludes a loop. The products on the four
arms span a Kronecker pair $X$, and each product is a fixed
nonzero linear form $A_j$ in the pair. The direct injections
identify the four arm spaces with subspaces containing $\im A_j$.
Modulo these images we again get $W_j\subseteq D_j(X)$.

In both descriptions morphisms are exactly the Kronecker
morphisms preserving the four subspaces on cokernels. Conversely
all pairs and all such subspaces give representations. In the
second case take the inverse images of the planes under the
quotient maps, and in the first use the quotients by the planes
in the dual description. Both constructions work in algebraic
charts of fixed ranks, also over the dual numbers when those
ranks are preserved. The pair is recovered intrinsically, from
the parallel arrows or from the quadratic products.

Write $w_j=\dim W_j$. For members with data $(X,W)$ and $(X',W')$
consider
\[
 L=\dim\Hom_{\rm Kron}(X,X')-
              \sum_j w_j(\dim D_j(X')-w'_j).
\]
The subtracted terms count the equations for preservation of the
planes. Thus $L\le0$ off the diagonal. On the diagonal $L=1$,
since the kernel is one-dimensional and arbitrary first-order
variations of the planes are absorbed by changes of basis by
rigidity. More explicitly the infinitesimal change induced on the
pair fixes it to first order, and hence belongs to $\End_{\rm Kron}X$.
For arbitrary data $L$ on the diagonal is nonnegative by tameness.
Indeed replace both the pair and the plane dimensions by $n$ copies
and vary the planes in the product of Grassmannians. Each isomorphism
class lies in a single orbit under automorphisms of the pair, and
the module dimensions grow only linearly in $n$.

Write $\lambda_j$ for the zero of the form $A_j$ on the projective
line of regular simples, and $m_l$ for the multiplicity of a
distinct label $l$. Let $P_n$ have dimensions $(n,n+1)$ and let
$N_l$ be the regular simple at $l$. No $m_l$ can exceed two.
Indeed for $X=P_0^2\oplus N_l^2$ the endomorphism dimension is
$12$. Half-dimensional planes at all four positions subtract
$4m_l+(4-m_l)$, impossible for $m_l\ge3$.

Here are the restrictions from the Kronecker decomposition, as
in Section~\ref{sec:onesink}. A summand on which all $D_j$ vanish
splits off the full data. In particular a preinjective would be
an entire member of dimensions $(n+1,n)$ with $n\ge1$, since the
case $n=0$ gives a vertex simple. Some member has a nonzero
cokernel by the four top vertices on the arms, in the first case
by their nonzero quotients and in the second by their nonzero
top spaces. It has no preinjective summand and maps nontrivially
to this preinjective by the Kronecker formulas. The map lifts,
a contradiction. A regular block of length greater than one is
excluded by its nonzero nilpotent endomorphism inducing zero on
all cokernels. A regular simple away from the four positions
splits off, and varying its parameter preserves all ranks and
lifts to a nontrivial first-order deformation. It cannot be rigid.

Thus $X=P\oplus\bigoplus_l N_l^{b_l}$ with $P$ preprojective.
Put $\dimv P=(a,a+p)$, so $p$ counts the preprojective summands.
We have $\Ext^1_{\rm Kron}(P,P)=0$. Indeed each $A_j$ on $P$
has full column rank, so an arbitrary first-order change of $P$,
keeping the regular part fixed, preserves the ranks. Lift the
planes using free bases of the cokernels. A splitting of the
resulting module deformation trivializes the pair deformation,
whose projection to the $P,P$ block therefore vanishes in
$\Ext^1$. This argument does not bound the preprojective indices.

Write $l_j=\lambda_j$ and $z_j=w_j-(p+b_{l_j})/2$. By the
Kronecker Euler form the directed value $L$ is
\begin{align*}
 pp'+pa'-ap' + \dim\Ext^1_{\rm Kron}(P,P')
   +p\sum_l b'_l +\sum_l b_l b'_l
     -\sum_j w_j(p'+b'_{l_j}-w'_j).
\end{align*}
On the diagonal this gives
\[
 1=\|z\|^2+\sum_l\left((1-m_l/4)b_l^2+(1-m_l/2)pb_l\right).
\]
All terms after the norm have nonnegative polar products, and the
two off-diagonal extension dimensions are nonnegative. Consequently
distinct members have $z\cdot z'\le0$. There are at most eight
nonzero vectors by the connected-block argument of
Proposition~\ref{smallpd}. In case of equality they form four
orthogonal pairs of opposite directions spanning $\mathbb R^4$.
Indeed every connected block then has size two and rank one.

If a zero vector occurs, the diagonal equation forces exactly two
labels, both doubled, with both $b_l=1$. In fact a multiplicity
$b_l\ge2$ costs at least two, and a single nonzero $b_l=1$ costs
either $1/2$ or $3/4+p/2$. Now $p$ is odd. The nonnegative polar
terms force every other member to be purely preprojective, so this
zero occurs only once. Suppose eight other members occur. For any
pure member put $s'=\sum_j z'_j$ and $\mu'=(a'+s'/2)/p'$.
Between two orthogonal pure members the two directed values vanish,
as do their preprojective extension terms. Substitution gives
$p'p''(\mu''-\mu')=0$. Hence all eight have the same $\mu$.
Between the zero and each pure member the same vanishing gives,
in the direction from the zero,
\[
       0=pa'-(a+1)p'+(p+1)s'/2
        =p'(p\mu-a-1)+s'/2 .
\]
For opposite unit vectors $s'$ has opposite values, so the two
equations imply $p\mu=a+1$ and then $s'=0$ throughout. This
contradicts spanning. The bound follows in both Kronecker cases.

\subsection*{Four nonzero thin endpoint arms}

We may now assume that the direct arrows are single and $h_i\le1$.
Use $D,F,R,Y,L,H,A_j$ as in Section~\ref{sec:onesink}, so $H$
is the set of nonzero endpoint arms and $L=R\cup Y$. In particular
$R$ consists of the targets of internal top arrows and $Y$ of the
sources of nonzero products through the socle loop. Every vertex
outside $D$ starts an internal arrow. There is at least one such
vertex by the column norm. If $|D|=4$ the column at $s$ is saturated,
but arrows starting outside $D$ are still possible here.

Suppose $|H|=4$ and let $q$ be the missing vertex. Then $q\in R$.
Apply the general four-line test of Theorem~\ref{thm:sinkfive},
including the isolated top $q$. For general distinct lines in
$V=k^2$ the conclusion is
\[
 I_j=V\quad(j\in L),\qquad
              \bigoplus_{j\in L}U_j\xrightarrow{\sim}B.
\]
In the first test the added source simples may lie at $q$, where
the original four-line data have zero source space. The dual test
uses the added centre simples, just as in Lemma~\ref{lem:full4}.
Thus $Y=L\cap H$, $R=L$, every $|A_j|\ge2$ for $j\in L$, and
$|Y|\le2$. A singleton $Y$ is excluded by restriction 2 of
Section~\ref{sec:onesink}. If $|Y|=2$, then $D$ contains $Y$ and
$q$, and the socle loop saturates the column at $s$ together
with these three direct arrows. Orthogonality to that column
forces every internal arrow to start in the two-element complement
of $D$. Thus the two $I_j$ for $j\in Y$ coincide on every member.
A nonzero map from some $B$ into this common nonzero image on
some member gives a forbidden morphism with zero endpoint map
in \eqref{eq:sinkshift}.

It follows that $Y$ is empty and $R=\{q\}$. Every vertex outside
$D$ sends just one arrow to $q$, and no other internal arrow
occurs. Indeed a vertex in $D\setminus R$ already has an endpoint
arrow given by its direct arrow. There is only one quadratic path
from each vertex outside $D$, and each product is nonzero.
The quotient is therefore hereditary and connected, giving at
most seven members by Lemma~\ref{lem:sharp-hereditary}.

\subsection*{At most three nonzero endpoint arms}

Here $2\le d=|D|\le4$ since $T\setminus D\subseteq H$.
Suppose first $d=4$. The saturated column at $s$ excludes the
socle loop and forces all internal arrows to start at the sole
vertex outside $D$. For $\nu=|R|$ there are $5-\nu$ nonzero endpoint
arms, so $2\le \nu\le4$. The $\nu$ quadratic products agree after
rescaling. Their common map into $V=M_s$ is injective, and so
are the four direct maps. Hence the data are a $p$-plane $P$
in the $v$-dimensional space $V$, $\nu$ planes of dimensions $w_j$ in
$V/P$ and $4-\nu$ planes of dimensions $u_i$ in $V$. All these
choices are free. The equations for preservation first of $P$,
then of the other planes, give the directed form
\[
 vv'-p(v'-p')-\sum_j w_j(v'-p'-w'_j)-\sum_i u_i(v'-u'_i).
\]
As before its diagonal is one by rigidity, since arbitrary
variations of the planes lift using the inverse images in $V$.
Its off-diagonal entries are nonpositive. The quadratic form is
\[
 \sum_j\big(w_j-(v-p)/2\big)^2+\sum_i(u_i-v/2)^2
                  +(\nu/2-1)pv+(1-\nu/4)p^2 .
\]
The four square coordinates thus have pairwise nonpositive
scalar products. If they all vanish for one member, the last
two terms must sum to one. For $\nu=2$ this would give $p^2=2$,
and for $\nu=3$ it would give $p(2v+p)=4$ with $v\ge p$, both
impossible. For $\nu=4$ it forces $p=v=1$, excluding every
other member by the polar product since $v'>0$. Otherwise the
bound eight follows from the nonzero vectors in $\mathbb R^4$.

For $d=2,3$ apply the subdivision of Section~\ref{sec:onesink}
with the following specifications. Take $D=\{0,\ldots,d-1\}$,
$T=\{0,\ldots,4\}$, and use the first three type restrictions
there. Enumerate $F\subseteq T\times D$ and $Y\subseteq D$.
For the set $P$ of first coordinates of $F$ require
\[
 T\setminus D\subseteq P,\qquad P\cap(D\setminus L)=\varnothing,
 \qquad H=P\cup(D\setminus L)\cup Y .
\]
The equality follows from the absence of intermediate vertices.
Require $Y\setminus\{j\}$ nonempty for every $j\in R$ when
$Y\ne\varnothing$, and apply the arrow norm test as before.
Minimize $(F,Y)$ lexicographically as sorted lists under
permutations preserving $D$. Exclude the single profile
\begin{equation}\label{eq:sink6exception}
 D=\{0,1,2\},\qquad F=\{(0,0)\}\cup(\{3,4\}\times\{1,2\}),
                  \qquad Y=\varnothing .
\end{equation}
Use indices $0,\ldots,4$ for $K_i$, $5+\sum_{j\in J}2^j$
for $P_J$ with $J\subseteq H$, and $37$ for the three-line
type on $H$ when $|H|=3$. Minimize
$(|x|+|y|,\beta(x,y),x,y)$ among negative pairs as in
Theorem~\ref{thm:sinkfive}. The resulting table is
\[
\begin{array}{c|rr|rrr}
d&\text{profiles}&\text{discarded}&\text{calls}&
                 \text{candidates}&\text{clique}\\\hline
2&3&0&49&20&5\\
3&25&14&2937&63&8
\end{array}
\]
The script \texttt{verify\_sink6.py} checks this table by exact
arithmetic. The subdivision and removal of null columns cover
arbitrary multiplicities, by the proof in Section~\ref{sec:onesink}.

\subsection*{The profile with a loop}

In \eqref{eq:sink6exception} the loop at $0$ has square zero.
The two paths from each of $3,4$ to $s$ are equal after rescaling
the arrows. These are all the relations, since the loop followed
by the direct arrow is nonzero. Write $M_0$ for the loop space
of dimension $m$. The direct map $M_0\to V=M_s$ is arbitrary.
The loop has only blocks of size two on a rigid member. Indeed
on a size-one block one could replace zero by $\varepsilon$ over
the dual numbers, without changing the other maps. This would
give a nontrivial deformation, since a commutator with the loop
has zero component from that block to itself.

The maps into $V$ from $1,2$ are injective. The two common
products from $3,4$ are also injective by the socle condition.
Consequently the remaining data in $V$ are two subspaces $X,Y$
whose sum $B$ lies in both subspaces $W_1,W_2$ from $1,2$.
Use lower-case $v,x,y,b,a_1,a_2$ for the respective dimensions
of $V,X,Y,B,W_1,W_2$. For this flag data and the direct map
from the loop space the directed form is
\begin{align*}
 &vv'+mm'/2-mv'-b(v'-b')\\
 &\qquad{}-x(b'-x')-y(b'-y')-\sum_{i=1}^2(a_i-b)(v'-a_i').
\end{align*}
Indeed the loop Hom has dimension $mm'/2$ and one first imposes
preservation of $B$, then of $X,Y$ inside $B$ and of $W_i/B$
inside $V/B$. This counts the equations by successive subspaces
of the linear map space, hence bounds Hom from below. On the
diagonal all subtracted dimensions are attained in the tangent
count. Vary $B$ first, then $X,Y$ in $B$ with the open condition
$X+Y=B$, then the planes $W_i/B$, and independently the direct
map. All these variations lift by the inclusions describing the
module. A splitting induces infinitesimal base changes on $V$
and $M_0$ commuting with the fixed loop, with one-dimensional
kernel by brickness. Thus the form has diagonal one and
nonpositive off-diagonal entries.

Twice its quadratic form is the squared Euclidean norm of
\[
 (m-v,\ x+y-b,\ x-y,\ a_1+a_2-v-b,\ a_1-a_2).
\]
These integral vectors are therefore roots $\pm e_i\pm e_j$ of
$D_5$, with pairwise nonpositive scalar products. At most eight
are possible. Indeed a family of nine would have at least four
singular connected Gram blocks by rank five. Each has at least
two members and nullity one. Four opposite pairs would use four
distinct mutually orthogonal directions, and the remaining
root would have to be orthogonal to all four. Five orthogonal
directions are impossible, since orthogonal roots have equal or
disjoint two-element supports, with at most two directions per
support. The only other possibility is three opposite pairs
and a singular connected triple. Such a triple contains two
nonopposite roots with scalar product $-1$. They use three
coordinates, and any root orthogonal to both must avoid all
three, leaving at most two orthogonal directions. This too is
impossible.
\end{proof}

\section{Six endpoints and integer unit vectors}\label{sec:sixforest}
We first give a finite procedure used several times below.
It addresses a possible obstruction to finite enumeration, namely
the presence of several independent null directions.

\begin{lemma}\label{lem:unitgen}
Let $Q$ be an integral bilinear form on a coordinate space,
$q(x)=Q(x,x)$ nonnegative on the nonnegative orthant, with
$q(e_i)\le1$ for the coordinate vectors. Write
$\beta(x,y)=Q(x,y)+Q(y,x)$. Order nonnegative integral vectors
coordinatewise. Let $Z$ be the minimal nonzero vectors of value
zero and let $L_0$ be the vectors of value one dominating no
member of $Z$. Both lists are finite. Put
\[
 L=L_0\ \cup\ \{z+w:z,w\in Z,\ \beta(z,w)=1\}.
\]
Every nonnegative integral vector of value one is $x+\sum n_z z$
for $x\in L$ and $n_z\in\mathbb N$ (zero allowed), with every
used $z$ polar-orthogonal to $x$ and to all other used directions.
\end{lemma}
\begin{proof}
At a nonnegative zero $z$, $\beta(z,e_i)\ge0$ for all $i$, with
equality on the support, by one-sided variation. Finiteness of $Z$
follows by Dickson's lemma. An unbounded sequence in $L_0$ would,
after normalization and passage to a subsequence, tend to a
nonnegative zero on the unit sphere. On its support the restricted
polar matrix kills this strictly positive vector. Its kernel is
rational, hence contains a strictly positive integral vector there.
Extended by zero, it is null and eventually dominated by the
original sequence, a contradiction.

If a unit dominates $z\in Z$, subtract it. The remainder has
value zero or one by the polar inequalities and integrality.
Repeat on a unit remainder. A null remainder splits into minimal
zeros by subtraction, all mutually orthogonal by nonnegativity.
If a unit was exhausted into zeros, exactly one pair of occurrences
contributes one to the sum of pairings and the rest contribute zero.
This proves the claimed description.
\end{proof}

Here is an explicit construction of the two lists. Start with the
coordinate vectors, processing entire layers of equal coordinate sum.
Record nulls and discard all vectors dominating a recorded null
from further expansion. From each remaining unit $x$ try $x+e_i$
when $\beta(x,e_i)<0$. This has value zero or one under the hypotheses.
Conversely, a noncoordinate member $x$ of $L_0$ has
$\beta(x,e_i)>0$ for some $i$ in its support, since
$\beta(x,x)=2$. Here $q(e_i)=1$ because $x$ dominates no null.
Thus $q(x-e_i)=2-\beta(x,e_i)$ is at most one. It must be one
since $x-e_i$ is nonzero and dominates no null. Hence
$\beta(x-e_i,e_i)=-1$. For a noncoordinate minimal null $z$
and any $i$ in its support, $q(e_i)=1$ by minimality and
$\beta(z,e_i)=0$. Thus $z-e_i$ is in $L_0$ and
$\beta(z-e_i,e_i)=-2$. These predecessors prove completeness.
Negative values or a negative polar entry at a null contradict
copositivity.
The list of nulls produced may also contain redundant nulls, which
do not affect the argument.

\subsection*{Testing several unit vectors}
Suppose $\kappa$ units have nonpositive off-diagonal $Q$ entries in
both directions. Their representatives $x_i$ in $L$ have to be
distinct and satisfy $\beta(x_i,x_j)\le0$, since all polar
corrections are nonnegative. For each $i$ allow the nulls orthogonal
to $x_i$. If $Q(x_i,x_j)>0$ and all individual corrections
$Q(z,x_j),Q(x_i,w),Q(z,w)$ for the allowed nulls are nonnegative,
delete the pair. Take all $\kappa$-cliques in the remaining graph.

On such a clique, bound a possible multiplicity of $z$ at $i$ by
\[
 \min_{j:\beta(z,x_j)>0}
 \left\lfloor\frac{-\beta(x_i,x_j)}{\beta(z,x_j)}\right\rfloor.
\]
Enumerate these bounded choices, retaining only units with
nonpositive polar entries off the diagonal. A null with no such
bound is orthogonal to the entire original clique. Repeat the
sign obstruction on the new vectors $v_i$, with the remaining
available directions. When needed, repeat the bound after an
addition. If two free directions $z,w$ have $\beta(z,w)>0$, then
either one is unused or they occur on disjoint nonempty sets of
indices. In the latter case the coefficient at $i$ is at most
$\max_{j\ne i}(-\beta(v_i,v_j))/\beta(z,w)$ by comparison with
an occurrence of the other direction. This gives another finite
branching.

The following test treats two unbounded directions $z,w$ orthogonal
for $\beta$ to each other and every $v_i$, with $a=Q(z,w)\ne0$.
Put $P_{ij}=Q(v_i,v_j)$, $p_i=Q(v_i,z)$, $q_i=Q(v_i,w)$ and
use $(p\wedge q)_{ij}=p_iq_j-p_jq_i$. Under the substitutions
$v_i'=v_i+m_i z+n_i w$ one has
\[
 p'=p-an,\qquad q'=q+am,\qquad
 C=aP-p\wedge q=aP'-p'\wedge q'.
\]
Indeed $P'-P=p\wedge m+q\wedge n+a\,m\wedge n$ and
$p'\wedge q'-p\wedge q=a(P'-P)$, for either sign of $a$.
For $i<j$ try every integer $P'_{ij}$ from $\beta(v_i,v_j)$ to
zero. The skew matrix determined above the diagonal by
$aP'_{ij}-C_{ij}$ must have rank at most two, so check all
four-index Pfaffians as entries become available. If nonzero, its
row span is generated by the two rows of any nonzero pivot pair
and contains both $ap'=ap-a^2n\le ap$ and
$-aq'=-aq-a^2m\le-aq$. Test these two
systems of inequalities separately by Fourier--Motzkin elimination
in two variables. This is a necessary test even over the reals.
A zero matrix or any untreated case is counted as a survivor.
All final exclusions in \texttt{forest6.py} require the survivor
list to be empty. The procedure need not settle arbitrary forms.

\begin{proposition}\label{prop:forest6}
Suppose there are six endpoints, no intermediate vertices,
connected $\Gamma$ and an internal arrow, with split $4+2$ or
$3+3$. If $B$ is componentwise Dynkin and $D$ is binary, there
are at most eight selected members.
\end{proposition}
\begin{proof}
We detail the calculation in \texttt{forest6.py}. Enumerate
nonempty $D,B$ of connected union as in
Proposition~\ref{prop:dynfive}, using $t=4,3$ sources and $6-t$
sinks, ordered sources first. Require $B$ to be a forest with
maximum degree three and at most one branching vertex per
component, exactly the Dynkin test at this size. At a given
internal arrow the possible continuation set has size at most
three. Take every nonempty support for a single arrow, and for
two parallel arrows take two pivot coordinates in the product
space. A third nonzero coordinate lies on one of these lines
or is independent of both individually. Thus the two singleton
supports, the three possible partitions of three positions into
two nonempty classes and the three-distinct-lines pattern exhaust
the choices for two arrows, allowing unused positions. Use the
reversed convention at the socle. Require all of $B$ to be
covered by the products. The norm test of
Proposition~\ref{fpnorm} is applied to the arrows together and
can be used on any partial list.

For $H$ take all positive roots, obtained from the coordinate
vectors by unit additions keeping Euler square one, by the
positive definite case of Lemma~\ref{lem:unitgen}. Hom dimensions
are the positive parts of the Euler entries. Indeed reflect at
successive sinks until one of the two indecomposables becomes
the reflecting simple, as is possible in Dynkin type. Until then
reflections preserve Hom and the Euler pairing. At the last step
either the source of the Hom is projective or the target is the
simple and there are no maps to it from the other indecomposable
by surjectivity of the incoming maps. The equal case is immediate.

Compute each image rank on generic matrices of the root dimensions,
since the indecomposable orbit is open. In a fixed rank calculation
with no repeated input, the nonzero blocks are independent generic
matrices up to nonzero scalar factors. Rank is maximum matching
size on individual coordinates, by the determinant expansion,
or equivalently minimum vertex cover size. A cover can be chosen
by whole blocks since coordinates in a block have identical
neighbors. This gives the minimum over subsets of input blocks
of the weight of their neighbors plus the weight of the omitted
inputs. The norm bound leaves no other input in the parallel
case. Let $d$ be the dimension at the repeated input. Group the
outputs by their coefficient lines. Each group of total dimension
$b_i$ contributes a generic row space of dimension $r_i=\min(d,b_i)$
tensored with its line. The rank is $\min(2d,\sum_i r_i)$.
For three distinct lines the kernel of the sum of these tensor
subspaces identifies with the triple intersection of the row spaces
by the unique dependence of the lines. This intersection has
dimension $\max(0,\sum_i r_i-2d)$. Two lines give the formula
directly. This reasoning is independent of the characteristic
and does not require simultaneous normalization in different
rank calculations.

Use Lemma~\ref{lem:qcomp} and the support tests of
Proposition~\ref{prop:thin4}. Join types with nonnegative $E$
in both orders, keeping only nonnegative diagonal $E$. Every
vertex and edge of $B$ must be covered by the dimensions on the
actual support. Delete a type if its closed neighborhood lacks
coverage, and a pair if the common closed neighborhood lacks
coverage or the required pullback or pushout witness for a
nonzero Hom. Iterate until stationary. An actual support remains
a clique. Take all maximal cliques with coverage by pivoted
clique enumeration. These may be larger than actual supports.
On each such set the diagonal of $Q$ is at most one and
copositivity is necessary on the whole set, even for unused types.

Negative diagonal entries discard a profile immediately. An optional
negative-witness search before processing the first clique uses
the indices with $Q_{ii}\le1$ and stops after $80$ primitive units,
forwarding unfinished cases. On the retained cliques use
Lemma~\ref{lem:unitgen} and the preceding tests with $\kappa=9$.
The safety limit of $1000$ primitive units would raise an error.
Here are the counts, with faces denoting maximal support cliques
processed before any negative witness stops that profile.
\[
\begin{array}{c|rrrrrr}
t&\text{profiles}&\text{faces}&\max |L|&
  \text{faces with nines}&\text{nines}&\text{survivors}\\\hline
4&10639&7991&274&11&1641&0\\
3&30443&19553&242&36&4992&0
\end{array}
\]
These are exact integer tests with no bound on module dimension.
\end{proof}

\subsection*{Repeated direct arrows with Dynkin composites on six endpoints}

\begin{proposition}\label{prop:extraP6}
Suppose that the basic faithful quotient of the nonsimple selection
has six endpoints and no intermediate vertices, $\Gamma$ is connected,
the split is $4+2$ or $3+3$, and the direct arrows have a repetition.
If $B$ is componentwise Dynkin, there are at most eight members.
\end{proposition}
\begin{proof}
Use the same test on the forms of Lemma~\ref{lem:qcomp} as for
simple direct arrows. We specify the changes in the enumeration
and the rank calculation. Write $t=|T|$, take sources $0,\ldots,t-1$
and sinks $t,\ldots,5$, and fix $D_{0t}=2$. By saturation of its
row and column the remaining direct counts, ranging from zero
to two, lie on the complementary rectangle.

List the internal top arrows by triples $(s,i,K)$, with
$K$ the nonempty set of targets of nonzero continuations of
$s\to i$ through direct arrows. For internal socle arrows use
the reversed convention. Every source must have an outgoing
arrow and every sink an incoming arrow. Use the norm bound on
all arrows together. Set $B$ equal to the union of the indicated
products, discarding disconnected $\Gamma$ and testing positive
definiteness of the symmetrized Euler matrix for $B$. Minimize the
sorted direct edge list under permutations fixing the two
distinguished vertices and preserving the sides. Then minimize
the two sorted lists of triples in order under its stabilizer.
The following are the precise choices at $i$, also used dually.

If all the direct arrows out of $i$ are single, a single internal
arrow from $s$ can use any nonempty subset of their targets.
A repeated internal arrow requires at least two distinct direct
targets by detection. In this case there are exactly two targets,
and we use one singleton for each arrow by a basis change. Indeed
three distinct targets could only arise in the reversed $4+2$
case at the other sink. A repeated internal arrow there is
impossible since both original sinks already have incoming arrows
and a repetition would saturate one column. For the image rank
use the generic matrix with the indicated nonzero blocks as in
the preceding Dynkin calculation. Explicitly on a root $d$
this gives the minimum over subsets $R$ of direct targets of
\[
           \sum_{j\in R}d_j+
            \sum_{(s,i,K):\,K\not\subseteq R}d_s .
\]
This is the minimum vertex cover size for the bipartite pattern
on the individual coordinates. The generic entries are independent
in this matrix since any repeated column source uses disjoint
blocks. The open orbit on the root makes the rank generic.

For a parallel pair $i\rightrightarrows j$ all triples at $i$
use $K=\{j\}$. The products for one such column are multiples
of a single arm, with coefficients defining a line in $k^2$.
Enumerate all partitions into coincident lines independently on
both sides. The lines of two columns with the same tail are
distinct by detection. For a partition $\mathcal P$ the rank is
\[
          \min\left(2d_j,\ \sum_{C\in\mathcal P}
                    \min\left(d_j,\sum_{s\in C}d_s\right)\right),
\]
with column tails counted in each class. Indeed the column norm
allows at most three distinct tails, and a repeated tail excludes
all others. For a repeated tail the two copies of the image are
independent. Otherwise the image in each line has the indicated
generic dimension, and the subspaces in $k^{d_j}$ for distinct
classes are in general position by the open orbit. With three
distinct lines the only loss is the dimension of the common
intersection of the three subspaces, since the coefficient
vectors have a single relation with all coefficients nonzero.
This proves the formula over every algebraically closed field.

Omit one profile for $t=3$. The direct arrows are the two
pairs $0\rightrightarrows3$, $1\rightrightarrows4$ and the
single arrow $2\to5$. The internal arrows are $2\to0,1$ and
$3,4\to5$. Fold the inactive arrow $2\to5$ into the endpoint
data as in Proposition~\ref{prop:simpledouble}. The resulting
$\widetilde D_5$ has null root $(1,1,2,1,1,2)$. Generic fullness
requires $\dim I_0=2$, but its sole block column consists of
proportional rows, giving rank at most one.

Generate the positive roots from the coordinate vectors by
simple reflections retaining nonnegative vectors. Use the Hom
matrix of the Dynkin calculation and the ranks above. For the
preliminary negative test run unit generation on the submatrix
of all diagonal entries at most one. Use the same support,
unit, clique and alternating matrix tests as for simple direct
arrows. When adjoining the bounded multiples of null vectors,
repeat the bounded step if a previously free ray now has positive
polar product with one of the augmented units. This removes at
least one further ray from the free set at each repetition.
Indeed, if $x,y$ are current units and $\beta(r,y)>0$ for a
remaining null ray $r$, the coefficient of $r$ added to $x$ is
at most $\lfloor-\beta(x,y)/\beta(r,y)\rfloor$, since all
other additions have nonnegative polar contributions. On the
diagonal a ray with $\beta(r,x)>0$ is excluded outright.

The counts in \texttt{extraparallelmid6.py}, using the common
tests from \texttt{forest6.py}, are as follows. Profiles omit
the folded case, and the two maxima are over the numbers of
types and of unit candidates on a tested face.
\[
\begin{array}{c|rrrrrrr}
 t&\text{profiles}&\text{forms}&\text{negative}&\text{faces}&
 \text{types}&\text{units}&\text{nine-cliques}\\\hline
 4&245&343&109&572&26&108&676\\
 3&1244&1427&416&1484&27&129&2080
\end{array}
\]
All the indicated cliques are excluded by the directed tests.
\end{proof}

\subsection*{Repeated direct arrows with Euclidean composites on six endpoints}

\begin{proposition}\label{prop:extraPA6}
The conclusion of Proposition~\ref{prop:extraP6} holds also when
$B$ has a Euclidean component.
\end{proposition}
\begin{proof}
We continue the same enumeration of direct arrows and triples.
In either part of the argument discard a profile if for some
single direct arrow $i\to j$ there is both a top triple
$(s,i,\{j\})$ and a reversed socle triple $(l,j,\{i\})$.
Indeed the former detects a subspace only on this arrow and
the latter gives a nonzero projection killing every other incoming
column, contradicting the kernel exclusion of
Lemma~\ref{lem:square4}.

\smallskip
\noindent\emph{Simple composite edges.}
Require $\|B\|_2\le2$ and failure of positive definiteness of the
symmetrized Euler matrix. For the primitive null root $d$ extended
by zero, apply the following count at each vertex $i$ and dually.
For every subset $R$ of its direct targets require
\[
       \sum_{j\in R}D_{ij}d_j
         \ \le\ \sum_{(s,i,K)}
                     \min\left(d_s,\sum_{j\in R\cap K} d_j\right).
\]
This follows by projecting generic fullness to the indicated
rows. If a direct edge is doubled, a single column contributes
at most $d_j$ since both products are multiples of the same arm.
The only possible simple Euclidean diagrams here are cycles,
$\widetilde D_4$ and $\widetilde D_5$, so the null root entries
are at most two. For $t=4,3$, respectively, the numbers of
profiles before the count, after it and after the kernel test
are $(14,3,2)$ and $(51,9,2)$.

All four surviving profiles have an alternating square of
composites. Use $0,1$ separately for its sources and sinks,
$K$ for its representation, and $A_{ij}:U_i\to V_j$ for its
arms. The other two vertices are isolated in $B$.
In the $4+2$ split both are sources, each with direct arrows
to one sink, the two sinks distinct. Both square sources send
a single internal arrow to each extra source. For sink $0$
the direct arrows are doubled. By generic fullness the two
coefficient lines in the pair are independent. Thus the remaining
map from the extra top goes into
\[
              F_0(K)=\bigoplus_i\operatorname{coker} A_{i0}.
\]
At sink $1$ there is either the analogous double with $F_1$,
or a single arrow with target space
$V_1/(\im A_{01}+\im A_{11})$ after changes of splitting.
The latter is impossible, since only the sink simple contributes
there. A map from this simple to a summand detecting one of the
two arms lifts by zero on the extra sources. Without such simples
the extra top for this arrow cannot occur.

The two $3+3$ profiles are dual. Take one extra source with
a direct double to sink $0$ as above and one extra sink receiving
a single direct arrow from each square source. The latter sink
has two arrows to sink $1$, with products diagonalized on the
two columns. Thus the remaining map into its socle is from
\[
                       G(K)=\bigoplus_i\ker A_{i1}.
\]
In the notation of Proposition~\ref{prop:mid6}, with
$T_j=R_{0j}\oplus R_{1j}$, these functors are
$F_j=D_k\Hom(-,T_j)$ and $G=\Hom(T_0,-)$.

Use the square lists and Hom rules of that proposition.
Specifically, put
\[
 a(X)=\big(h(X,R_{00}),h(X,R_{10})\big),
 \qquad
 b(X)=\begin{cases}
 (h(X,R_{01}),h(X,R_{11}))&t=4,\\
 (h(R_{00},X),h(R_{10},X))&t=3 .
 \end{cases}
\]
Require $h(X,Y)\le a(X)\cdot a(Y)+b(X)\cdot b(Y)$ in both
orders for distinct types. The same lifting argument applies
to all four summands of the functors. Homogeneous regulars are
excluded since they split off and all arm maps are invertible
under parameter variation. The exceptional regulars still have
length at most two by the nilpotent test. On either transjective
series the right hand side is at most two. Indeed on a preprojective
$P$ each $h(P,R_{ij})$ is zero or one and exactly two of the
four values are one, while $h(R_{ij},P)=0$. Use the dual rule
for a preinjective. Between the series the bound is zero.

Accordingly enumerate subsets of the eight exceptional regular
types together with the following possibilities. When
preprojectives occur take their least level $b=0,1$ with
levels up to $b+4$, and allow preinjectives at levels zero and
one. With only preinjectives among transjectives use the same
least level and span for them. The translation and gap arguments
are exactly those of Proposition~\ref{prop:mid6}.
Use the square Hom matrix and two more coordinates with identity
matrix on those coordinates. For the first extra coordinate put
$-\sum a_i(X)$ in its row at $X$. For the second put
$-\sum b_i(X)$ in its row at $X$ if $t=4$, in its column at $X$
if $t=3$. All other mixed entries are zero. This is the matrix
of Lemma~\ref{lem:qcomp}. Unit generation and the pair tests give
$1076,527$ forms and maxima of $34,23$ candidates, respectively,
without a nine-clique. The enumeration and checks are in
\texttt{affinemid6.py}.

\smallskip
\noindent\emph{Double composite edges.}
First list the support of $B$ by the same triples as before,
requiring norm at most two on the support. Additionally allow
a repeated internal arrow with both masks the same singleton.
When its direct continuation is single, this forces the associated
composite edge to be double by detection. There is no other
new mask. Indeed if a repeated internal arrow contributes to
a double composite, all products to different targets are zero
by isolation of the double. Otherwise the old basis change
applies. Choose a nonempty subset of isolated edges of this
support to be doubles, containing all forced doubles. For each
chosen $i\to j$ require at least two products counted with
multiplicity. For every $h$ require at least $D_{hj}$ triples
$(i,h,K)$ with $j\in K$, and at least $D_{ih}$ reversed triples
$(j,h,K)$ with $i\in K$, by generic fullness.

For each double record the list $A$ of the intermediate vertices
$h$ in the first test and $C$ in the second, with repetitions.
The following table classifies all resulting profiles after the
kernel test. A profile with a repeated vertex in $A$ or $C$
on a single direct edge is counted in the first column, even
if there is a second double composite. All other profiles have
exactly one double composite and the remaining graph is Dynkin.
The second and third columns mean a repeated vertex on a direct
double in $A$ or $C$, respectively. The last two give
$(|A|,|C|)$ for distinct intermediate vertices and single
direct edges.
\[
\begin{array}{c|r|rr|rr}
 t&\text{repetition on single}&
 \text{direct double in } A&\text{direct double in } C&
 (2,0)&(1,1)\\\hline
 4&1&10&1&2&0\\
 3&18&30&30&0&5
\end{array}
\]
In the first three columns there are exactly two occurrences
of the intermediate vertex and no other product through any
other vertex for the indicated composite edge.

For the first column use duality to take two arrows $i\to h$
followed by $h\to j$. Saturation leaves no other arrow from $i$
or into $h$, and generic fullness leaves no other direct arrow
into $j$. The kernel exclusion forces $W_j=0$. The entire
interaction with the Kronecker part is by the joint cokernel of
the two composites as in Proposition~\ref{prop:doublefive}.
Its sink simple is excluded by a map to a nonsimple summand,
so the parts split. At most two Kronecker members occur, since
a regular simple varies at constant joint rank and cannot be
rigid. The other members are supported off $i,j$, since
$I_i=W_j=0$. The four-vertex bound suffices.

For the two middle columns use the calculation of
Proposition~\ref{prop:parallel-four}. In the second column
write $h$ for the common vertex in $A$. The row at $i$ and
column at $h$ are saturated by $i\rightrightarrows h$, and
$h\rightrightarrows j$ saturates the next row and column.
Some arrow leaves $j$ by connectivity, so some $W_j$ is
nonzero. The exclusion of an injective summand in the image pair
therefore applies. Deleting the remaining vertices gives the
same pencil problem, since there are no other products for
this double. In the notation of that proof, use the four
multiplicities $e,s,b,c$ with columns
\[
 \begin{array}{c|rrrr}
    &e&s&b&c\\\hline
 \dim U_i&0&1&1&1\\
 \dim V_j&1&2&1&1\\
 \dim I_h&0&2&1&1
 \end{array}
 \qquad
 H_K=\begin{pmatrix}
 1&2&1&1\\0&1&1&1\\0&0&1&0\\0&0&0&1
 \end{pmatrix}.
\]
All other image dimensions contributed by these columns vanish.
For the third column interchange top and socle, replace $I_h$
by $W_h$ and transpose $H_K$. The formulas apply to both the
diagonal and triangular pencil. For the latter $b\ge c$,
but any negative witness on the larger cone can have $b,c$
interchanged to meet this requirement since the quadratic form
is symmetric in those coordinates. The directed formula uses
the same Hom matrix as in the cited proof.

For the last two columns the two products form a basis of the
Kronecker arrows. There is no arrow ending at $i$ or starting
at $j$ in the profiles. Thus maps killed on the cokernels of
the forms in $A$ and kernels of those in $C$ lift, as in
Proposition~\ref{prop:doublefive}. For $(2,0)$ use
$P_0,P_1,R_1,R_2$ with the same top and socle dimensions and
Hom matrix as above. The two rows of image dimensions at the
vertices in $A$ are now $(0,1,0,1)$ and $(0,1,1,0)$.
Also allow the singleton list $I_0$ with dimensions $(1,0)$
and both images zero, using local Kronecker notation.
For $(1,1)$ use the three lists
\[
         (P_0,R_A),\qquad (I_0,R_C),\qquad(R_A,R_C).
\]
The two image coordinates are the ranks of the respective forms,
zero for the vertex simples, and respectively $(0,1),(1,0)$
for the two marked regulars. The only nonzero off-diagonal Hom
entries are one from $P_0$ to $R_A$ or from $R_C$ to $I_0$.
These lists allow translation of indices since the interactions
use only the indicated cokernel and kernel dimensions. Unmarked
regulars cannot occur since there is no intermediate vertex
outside the endpoints.

Append to these lists all positive roots of the remaining Dynkin
components with the rank rules of Proposition~\ref{prop:extraP6}.
The Hom matrix is block diagonal. Form $Q$ directly by
Lemma~\ref{lem:qcomp}. Omit coordinates with diagonal greater
than one since they would have negative $E$ on the diagonal.
For the cumulative regular coordinates of a triangular pencil
both diagonal entries are one. A negative witness after the
omission still excludes the form by that lemma and the preceding
interchange of regular coordinates. The counts in
\texttt{doubleexmid6.py} are
\[
\begin{array}{c|rrrr}
 t&\text{forms}&\text{negative}&\text{maximum candidates}&
 \text{nine-cliques}\\\hline
 4&21&6&52&0\\
 3&85&12&62&0
\end{array}
\]
Here unit generation and the pair tests suffice on the full
remaining lists. This completes the proof.
\end{proof}

\section{Double composites on six endpoints}\label{sec:extraK6}

\begin{theorem}\label{thm:extraK6}
Suppose that the basic faithful quotient of the selected nonsimple
rigid members of Loewy length at most three has six endpoints,
no intermediate vertices and connected $\Gamma$. Suppose that
the split is $4+2$ or $3+3$ up to duality, the direct arrows
have no repetitions and some entry of $B$ is two. Then there
are at most eight such members.
\end{theorem}

\begin{proof}
Use the notation of Section~\ref{sec:comp4}. We give the details
of the reductions for the computation \texttt{extraK6.py}.
Each double is a Kronecker component of $B$. Denote one such
component by $K=(t,x)$ with $t$ a top and $x$ a socle vertex.

\subsection*{Incidences with a Kronecker component}

No direct arrow can join a Kronecker source to a Kronecker sink,
even of a different component. Indeed let $d:t\to x'$ be such
an arrow, with second component $(t',x')$. By
\eqref{eq:double-norm} there are internal arrows $f:t'\to t$
and $g:x'\to x$. The image of $f$ is detected only by $d$,
and the projection given by $g$ is fed only by $d$, since the
two doubles are isolated in $B$. Both are nonzero somewhere
by faithfulness. Taking a nonzero map from the image of the
projection in one member to the image of $f$ in another gives
a forbidden kernel element of the direct arrow complex.
Explicitly compose the map with $g$ on the $W_{x'}$ side and
with $L_d$ on the $U_t$ side, using $R_d$ on the output in
$V_{x'}$. This argument applies also if $K=(t',x')$.

Write $P=\{i:i\to x\}$ and $N=\{j:t\to j\}$ for the two sets of
direct neighbours. By \eqref{eq:double-norm} there is an internal
arrow $t\to i$ for every $i\in P$ and $j\to x$ for every $j\in N$.
Their products along these direct arrows are nonzero and detect
the internal arrow spaces injectively. They give all paths
supplying $K$. A further internal arrow entering $t$ must have
nonzero products along at least two direct arrows out of $t$.
Otherwise its image is detected only by a single $t\to j$,
while the projection to $x$ from $W_j$ is fed only there.
Dually every internal arrow leaving $x$ must have at least two
nonzero predecessors among the arrows $i\to x$.

If $|P|+|N|=1$, the argument of Proposition~\ref{prop:doublefive}
applies with four remaining endpoints. Indeed up to duality
there is just one direct arrow $i\to x$ and a parallel pair
$t\rightrightarrows i$. No internal arrow enters $t$ or leaves
$x$. The only coupling with the remaining data is a map from
$U_i$ to the joint cokernel of the pair. This cokernel comes
only from the sink simple. That simple cannot occur since a
nonzero map from it to a nonsimple Kronecker summand, present
by faithfulness, would induce zero on the joint cokernel and
lift. Thus the data split. There are at most two Kronecker
members by the hereditary bound, since varying any regular
simple preserves the joint ranks and lifts. The other members
vanish at $t,x$ and give at most four by Theorem~\ref{thm:four4}.
The case $P=N=\varnothing$ cannot supply the double.

Consequently for every double we may assume $|P|+|N|\ge2$.
All the prescribed internal arrows $t\to i$ and $j\to x$ are
single by the row at $t$ and the column at $x$. Write $A_i,C_j$
for their respective products as forms in the Kronecker pair.
Their zeros on the line of regular simples give label sets
$\mathcal A,\mathcal C$, with $|\mathcal A\cup\mathcal C|\ge2$.
Put $D_i=\operatorname{coker}A_i$ and $N_j=\ker C_j$.

\subsection*{Kronecker lists}

We recall the details ensuring that the lists are uniform in
dimension. A nonzero map between distinct summands on $K$
killed by every $D_i,N_j$ lifts, and is forbidden. The same
holds for a nonzero nilpotent endomorphism of a summand.
Indeed a vanishing induced map on $D_i$ allows the arrow
equation at $i\to x$ to be solved by the change into $I_i$
coming from $t\to i$, which is detected only there. Vanishing
on $N_j$ solves the equation at $t\to j$ by the projection
$W_j\to V_x$ fed only there. Other arrows see none of these
changes.

As in Proposition~\ref{prop:doublefive}, longer regulars are
excluded by their nilpotent endomorphism, and regular simples
away from all labels split off and vary with the parameter.
When preprojectives occur, all regulars are at labels of
$\mathcal A$, by maps from a preprojective to a regular.
A gap $h$ in the preprojective indices yields $h+1$ maps with
at most $|\mathcal A|$ conditions for vanishing on the
cokernels. The dual rules apply to preinjectives. The two
series can coexist only as $P_0,I_0$, the vertex simples,
since any map from a preprojective to a preinjective is
killed on all the functors. In this case all regulars are at
common labels, with at least two such labels by faithfulness.

If an arrow leaves $x$, then $\bigcap_{i\in P}\im A_i=0$ in
each member. Otherwise map a nonzero $W_x$ into that intersection
and lift on each direct arrow through the image of $t\to i$.
This again contradicts the kernel exclusion. Thus on any
preprojective $P_a$ of dimensions $(a,a+1)$ we have
$a+1\le|\mathcal A|$, since each image has codimension one.
Every preinjective is then $I_0$. Dually, if an arrow enters
$t$, every preprojective is $P_0$, and an occurring $I_a$
has $a+1\le|\mathcal C|$.

Use the following lists, allowing vanishing multiplicities.
\begin{enumerate}
\item Take $P_0,\ldots,P_{\max(0,|\mathcal A|-1)}$ with the
regular simples at $\mathcal A$. Use only index zero if an
arrow enters $t$.
\item Take the dual list with $I_a,\mathcal C$, using only
index zero if an arrow leaves $x$.
\item Take the regular simples at $\mathcal A\cup\mathcal C$.
\item If $|\mathcal A\cap\mathcal C|\ge2$, take $P_0,I_0$
and the regular simples at the intersection.
\end{enumerate}
When neither extra incidence occurs, indices within one series
may be translated down by their common minimum. Indeed the
Kronecker Hom dimensions depend only on the gaps in that list,
and its coupling below uses just the kernels and cokernels.
In the lists $\dim D_i$ equals one on every $P_a$ and the
regular at its own label and vanishes otherwise. Use the dual
rule for $\dim N_j$.

\subsection*{Remaining endpoint data}

Let $X$ be a type on the remaining vertices, outside all doubles.
The direct arrow complex gives
\begin{align*}
 E(X,K)&=\sum_{i\in P}\dim U_i(X)\dim D_i(K)
                 -\dim W_x(X)\dim V_x(K),\\
 E(K,X)&=\sum_{j\in N}\dim N_j(K)\dim V_j(X)
                 -\dim U_t(K)\dim I_t(X).
\end{align*}
There are no $E$ terms between Kronecker components or within
one. Indeed there are no direct arrows between their vertices,
and the images contributed by each double are detected on
its own incident direct arrows. Use $Q=\dim\Hom_H-E$ as in
Lemma~\ref{lem:qcomp}. Hom is block diagonal. For Kronecker
types its nonzero entries are the identity on the regular
simples, the entries $\max(0,1+b-a)$ from $P_a$ to $P_b$ or
$I_b$ to $I_a$, and one from a preprojective to a regular or
a regular to a preinjective.

There are at most two doubles, since three would leave no
direct arrows. With one double the remaining graph on four
vertices is Dynkin componentwise or a square. With two doubles
only two vertices remain. Here is the complete profile
enumeration, with all residual vertices labelled.
\begin{enumerate}
\item For $\ell=1,2$ place the $\ell$ doubles between the first $\ell$ top and the
first $\ell$ socle vertices in order. Enumerate the possible simple
direct arrows subject to the incidence rules above, adding
the specified internal arrows of the doubles. Enumerate the
simple residual edges of $B$ and require $\Gamma$ connected.
\item For a further top arrow $a\to h$, its possible nonzero
products have targets $j$ with $(a,j)$ a residual edge of $B$
and $h\to j$ direct. Choose any nonempty subset as its product
support. For two parallel arrows use the two-pivot choices of
Proposition~\ref{prop:forest6}, including the case of three
distinct coefficient lines on three positions. Use the reverse rule at the socle. Require
all residual edges to be supplied, apply the exclusion of
single products for arrows entering $t$ or leaving $x$, and
test the norm of the entire arrow matrix.
\item If the residual graph is a square, on its general thin
module count the columns feeding each $I_i$ and rows detecting
each $W_j$ as in Lemma~\ref{lem:full4}. Thus the number of
incoming top arrows from the square at any top vertex must be
at least its number of direct arrows to the square. Use also
the dual inequality. Exclude a single direct arrow internal
to the square. Indeed on the square summands alone its source
has a nonzero radical image detected only there, and its target
a nonzero quotient generated only there. These are nonzero
somewhere by generic fullness and faithfulness. Couplings to
the double vanish on these summands. This contradicts the
kernel exclusion.
\end{enumerate}

For Dynkin residual data use the positive roots and Hom
dimensions $\max(0,\chi(X,X'))$ as in
Proposition~\ref{prop:parallel32}. Compute $I_i,W_j$ by the
product matrices on each root. To be explicit, group their
columns by the incoming arrows, with the dual convention at
the socle. Use the minimum vertex cover rule of
Proposition~\ref{prop:forest6} for independent blocks. When two
columns use the same arrow variables, use instead the coefficient
lines and the triple intersection formula of that proposition.
These rules apply to each residual indecomposable since its
orbit is open.
Compute $E(X,X')$ by Lemma~\ref{lem:qcomp} on these data.

\subsection*{The square}

Exactly two dual profiles survive the square tests. In one
orientation the quiver is
\[
              1,2\longrightarrow t\longrightarrow 4,5
                    \longrightarrow x
\]
with both paths from $t$ to $x$ independent and all four
products from $1,2$ to $4,5$ nonzero. On every selected member
each projection of $I_t$ to $V_4,V_5$ is injective, since an
image detected by just one would contradict the projection to
$x$ fed only on that arrow. The spaces from $1,2$ inject into
$I_t$ and generate it. Splitting their intersection and taking
complements therefore leaves only five residual types. They
are $E_J$ for nonempty $J\subseteq\{1,2\}$ with one-dimensional
$I_t,V_4,V_5$ and active sources $J$, and the two sink simples.
Between the $E_J$ use inclusion for Hom. A sink simple maps
once to itself and to each $E_J$, and receives no map from
an $E_J$. The residual $E$ form is zero, and the two coupling
formulas above apply. In the first three Kronecker lists the
numbers of candidates are $6,21,9$, respectively, with no
nine-clique. The fourth list does not arise.

\subsection*{Finite calculation for Dynkin residual data}

The loop profiles described below are set aside. For every
other profile take independently all partitions of the products
on each double into at least two labels, and the indicated
Kronecker lists. Remove types with $Q_{ii}>1$, since they
would have $E_{ii}<0$. Here are details of the integer test
used by \texttt{generate} and \texttt{analyze} in
\texttt{forest6.py}. Write $\beta=Q+Q^{\mathsf t}$.
Starting with the coordinate vectors, process in order of total
multiplicity. Record each zero of the quadratic form and stop
that branch. Discard a form for a negative square or a zero
having a negative polar product with a coordinate. Ignore a
unit dominating a recorded zero. From every other unit $u$
record $u$ and generate $u+e_i$ for each $\beta(u,e_i)<0$.
Add to the candidate list the sums of two recorded zeros with
polar product one.

Indeed a minimal nonzero null vector or a unit dominating no
nonzero null vector is reached this way. For such a vector
$x$ of length greater than one, choose a coordinate of its
support with $\beta(x,e_i)>0$ for a unit or
$\beta(x,e_i)=0$ for a null vector. In both cases $x-e_i$
is a unit dominating no null vector, by the identity for its
square and minimality. Its polar product with $e_i$ is negative.
Thus induction applies. Any unit differs from some candidate
by a sum of recorded null vectors, by successively subtracting
minimal null vectors and using their nonnegative polar products.
If subtraction leaves a null vector, exactly one pair of the
null summands has polar product one.

Join distinct candidates $u,v$ only if $\beta(u,v)\le0$.
For $Q(u,v)>0$ require a negative term among $Q(z,v)$,
$Q(u,w)$ or $Q(z,w)$ with recorded zeros $z,w$ satisfying
$\beta(z,u)=\beta(w,v)=0$, using only the variables in each
term. Impose the reverse condition too. This is necessary by
expanding the directed values after restoring null summands.
Thus a family of nine would give a nine-clique. The table
counts profiles before setting aside the indicated loops,
then forms and discarded forms for the remaining profiles,
and the largest surviving candidate list.
\[
\begin{array}{cc|rrrrrr}
 |T|&\ell&\text{profiles}&\text{loops}&\text{forms}&
 \text{negative}&\text{largest}&\text{nine-cliques}\\\hline
 4&1&447&3&1902&420&132&0\\
 3&1&973&4&3776&864&160&0\\
 4&2&1&0&9&0&56&0\\
 3&2&1&0&9&0&14&0
\end{array}
\]

\subsection*{Arms with loops}

Up to duality the omitted profiles have a single double $(t,x)$
supplied by $m=2$ or $3$ arms $t\to i\to x$. At $4-m$ distinct
arms add one direct arrow $i\to y_i$ to a new sink with a loop.
The loop kills its own square, the path $t\to i\to y_i$ is
zero, and the loop after $i\to y_i$ is nonzero. There are no
other arrows. Thus the relations consist of the dependencies
among the products to $x$, the zero paths just indicated and
the loop squares.

Use the calculation of Theorem~\ref{thm:sink6} on a Kronecker
pair $X$ with the forms $A_i$. At arm $i$ there is now a space
$U_i$ of dimension $u_i$ with a map to $D_i(X)$ and, at a
marked arm, an arbitrary map to the loop space at $y_i$.
Indeed the radical at $i$ identifies with $\im A_i$, and
changing its splitting removes exactly the component in that
image. The loop space is free over $k[\varepsilon]/(\varepsilon^2)$
by the size-one block deformation of Theorem~\ref{thm:sink6}.
Write its dimension as $2b_i$. Put $b_i=0$ elsewhere.

The directed tangent form has Kronecker Hom term and arm terms
\[
       u_i u'_i-u_i\dim D_i(X')+2b_i b'_i-2u_i b'_i.
\]
Indeed the two maps from $U_i$ vary freely and an infinitesimal
splitting induces a Kronecker endomorphism, endomorphisms on
$U_i$, and maps commuting with the fixed loops. The changes
into $\im A_i$ are then determined uniquely. Conversely
arbitrary such data give modules, so the diagonal is nonnegative
on arbitrary dimensions by the same tame orbit count. At
a marked arm replace $u_i$ by two coordinates
$w_{i0}=b_i,\ w_{i1}=u_i-b_i$, both with the same label.
Elsewhere use $w_i=u_i$. The displayed terms become precisely
the four-plane terms of Theorem~\ref{thm:sink6}, plus the
alternating form
\[
 \omega(w,w')=\sum_{i\ {\rm marked}}
                    (w_{i0}w'_{i1}-w_{i1}w'_{i0}).
\]
Thus no effective label multiplicity exceeds two, using the
same test $P_0^2\oplus N_l^2$ with both coordinates at a
marked arm equal to half the cokernel dimension. The Kronecker
restrictions in that proof hold unchanged. All coupling uses
only the cokernels. If they all vanish, the Kronecker part
splits off and gives at most two members by the hereditary
bound, since a regular label can move at constant ranks.
With zero Kronecker part the arm formula gives
$\sum_i(b_i^2+(u_i-b_i)^2)=1$. At an unmarked arm this would
give a simple. At a marked arm the choice $u_i=1,b_i=0$ is
also simple, leaving just $u_i=b_i=1$, at most one member per
marked arm by the off-diagonal inequality. Thus this case is
settled. Otherwise some cokernel is nonzero. First-order
changes of the preprojective part still lift. The diagonal
identity and polar inequalities therefore give at most eight
members, except possibly a unique zero of the four square
coordinates $z$ together with eight purely preprojective
members in four orthogonal opposite pairs.

In this last situation take two different pairs. Between
their members in either order the directed value and the
preprojective extension term vanish by the zero polar product.
In each pair take
$p_-m_+-p_+m_-$ for the multiplicity vectors $m_\pm$ with
preprojective counts $p_\pm$. This has $p=0$ and $w$ equal
to $(p_-+p_+)z_+$ since $w=z+(p/2)\mathbf1$. The two counts
cannot both vanish. Otherwise opposite $w$ vectors would give
opposite nonnegative dimensions $u_i,b_i$, forcing both members
to vanish. On the two differences
the directed form without the extension term consequently
reduces to $w\cdot w'+\omega(w,w')=0$. Thus $\omega$ vanishes
on every two distinct basis directions and hence identically,
contrary to the presence of a marked arm. This completes the
proof.
\end{proof}

\section{A four-leaf Euclidean component and an isolated sink}
\label{sec:star6}

\begin{proposition}\label{prop:star6}
Suppose the basic faithful quotient of the nonsimple rigid
selection has six endpoints and no intermediate vertices.
Suppose its composite quiver has the four
arrows from $T$ to $x$ and an isolated sink $y$, with
$S=\{x,y\}$. Then there are at most eight members. The dual
assertion holds as well.
\end{proposition}
\begin{proof}
Let $d$ count the direct arrows to $x$. There is at least one
direct arrow to $y$ by generation. No internal socle arrow can
end at $y$, since such an arrow requires a nonzero quadratic
product ending there.

On the general four-line representation the two isomorphisms
of Lemma~\ref{lem:full4} apply. At $y$ they require an arrow
$y\to x$. If $d>0$, at $x$ they require a loop,
necessarily single by the column norm. Hence there cannot be
parallel direct arrows to $x$. Every radical image $I_i$ at a top
vertex is detected solely by its direct arrow to $x$, if present,
even if there are two direct arrows from $i$ to $y$. In particular
an internal top arrow $h\to i$ requires $i\to x$, and is single
since $B_{hx}=1$. At each $i$ with $i\to x$ the isomorphisms require
at least two internal arrows into $i$ because $\dim V_x=2$.
The column at $x$ now gives $d\le2$. For $d=1$ the only direct
arrow to $x$ both detects $I_i$ and generates $W_x$, each
nonzero somewhere by faithfulness and the required products.
This contradicts the kernel exclusion in Section~\ref{sec:comp4},
since a nonzero map from such a $W_x$ to such an $I_i$ supplies
a kernel element, even if $i\to y$ is present.

For $d=2$ the column at $x$ is saturated. Orthogonality to all
other columns forces the internal arrows to start at the two
vertices without direct arrows to $x$. Thus both vertices with
direct arrows to $x$ receive arrows from both remaining vertices.
Their two radical images inside $V_x$ coincide on every member,
since each is the sum of the same two composite images. A nonzero
map from some $W_x$ into this common nonzero image on some
member lifts on the two direct arrows simultaneously. This is
again a forbidden kernel element.

Hence $d=0$ and no internal top arrows or loop at $x$ occur.
Each of the four vertices must send a direct arrow to $y$, so
the column norm forces exactly one from each. The isomorphism at $y$
requires at least two arrows to $x$ since the four source
lines have total dimension four and $\dim V_x=2$. The norm
forces exactly two. The quiver and relations are precisely
those of the parallel case in Theorem~\ref{thm:sink6}, with
$y$ in place of $0$. Indeed the two paths from each leaf span
one dimension. Each map from a leaf into $M_y$ is injective
by the socle condition. Thus dualization gives the same four
quotients of cokernels of linear forms in the parallel pair.
The four-subspace proof there uses only these injections,
a nonzero quotient somewhere, nonsimplicity, rigidity and
tameness. In particular it does not require the parallel pair
to have zero common kernel. It gives the bound eight here.
\end{proof}

\section{The alternating square and the six-cycle}\label{sec:aff6}

\begin{proposition}\label{prop:aff6}
In the setting of Proposition~\ref{prop:forest6}, replace the
Dynkin assumption by the presence of a Euclidean component in
$B$, with all edges of $B$ simple. The bound eight still holds.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:full4} and the size of the graph, apart from
the star of Proposition~\ref{prop:star6} the Euclidean component
is a square, a six-cycle or $\widetilde D_5$. Write $\delta$ for
the primitive null root, extended by zero. In the direct kernel
equations we may restrict to the vertices of this component and
to the parts of $I,W$ coming from its summands. Indeed the
construction of both images is additive across components.
The omitted projections and columns for the restricted summands
are zero. A restricted solution extends by zero to the original
equations. Generic fullness and faithfulness ensure nonzero
images somewhere at each end of a restricted direct edge. Thus
an isolated restricted edge is impossible. The same argument as
in Proposition~\ref{prop:square-five} excludes one or two restricted
edges of a square. In that argument take only internal arrows with
both ends in the square. Their products on the other direct edges
are zero because $B$ has no edge leaving the component. All
detection and generation statements in the restricted argument
therefore hold.

For clarity the following is the small incidence calculation
in \texttt{affine6.py}. Use the enumeration from
Proposition~\ref{prop:forest6}, now minimizing $B$ first and $D$
under its stabilizer. Require $\|B\|_2\le2$, non-Dynkin type
and degree at most three. Find $\delta$ by minimizing the sum of
entries of a nonzero vector in $\{0,1,2\}^6$ killed by the
symmetrized Euler matrix. Discard any isolated edge of the full
$D$ with both ends in the component. At $i$ require
\[
 \sum_h F_{hi}\delta_h\ge \sum_j D_{ij}\delta_j
\]
and require each row with $\delta_j>0$ to receive a nonzero product
from such an $h$ with $\delta_h>0$. Use the dual conditions at
each sink. These are necessary by Lemma~\ref{lem:full4}.
For $t=3,4$ there are respectively $289,73$ square profiles,
all with at most two restricted edges. There is no
$\widetilde D_5$ profile. There are thirteen six-cycle profiles,
all with three direct arrows forming a path.

\subsection*{Eliminating the six-cycle}
Write the path as $i\to x,\ i\to j,\ p\to j$.
At $i$ a column detected only at $x$ is impossible. A nonzero
map from some $W_x$ to its image in some $I_i$ would supply a
kernel element since $W_x$ is generated solely from $i$.
Suppose now, for a contradiction, that some column is detected only at $j$. Then $U_p\to W_j$ must
be onto in each member. Otherwise map its cokernel nontrivially
to the image of this column, just as in
Proposition~\ref{prop:square-five}. Likewise $U_i\to W_j$ must
be onto since $I_p$ is nonzero somewhere and detected only at
$j$. Hence every nonzero arrow out of $j$ must be detected by
both direct arrows into $j$. The two sources have only one common
neighbor in the six-cycle. There can be at most one arrow from
$j$ to it since a linear combination of two would vanish after
the direct arrow from $p$. This contradicts generic fullness at
$j$, which requires at least two. This rules out the second kind of column as well. Consequently every nonzero
internal arrow into $i$ must use both targets $x,j$. They have
only one common neighbor and again there can be at most one
such arrow, contrary to fullness at $i$.

\subsection*{The two exterior vertices of the square}
No direct edge now lies in the square. Use the notation and
lists of Proposition~\ref{prop:mid6}. There are either two
exterior sources or an exterior source and sink. In the latter
case denote them by $p,q$. Besides the square $B$ can have the
edge $pq$. Write $O$ for an exterior indecomposable, either a
vertex simple or the thin edge when present. Record its two
dimensions and the rank of the edge as $(u,v,z)$. For two
exterior sources $z=0$. When $pq$ occurs in $B$, its thin type
has to occur somewhere by faithfulness. Otherwise both exterior
simples have to occur.

A group of direct arrows from an exterior source to the square
gives, on the square data $K$, the cokernel functor of
Proposition~\ref{prop:mid6}. Use its representing list $A$, so
its dimension at $X$ is $f(X)=\sum_{Y\in A}h(X,Y)$. Include the
empty list for no arrows and the single sink simple for one target
with two independent inputs. For two targets with one input at
each source, the source lines project on exactly the coordinates
complementary to any singleton coefficient support, or on both
coordinates when both coefficients occur. Thus if the missing
projection is $ij$, the regular top is $R_{1-i,j}$, since the
subobject is $R_{i,1-j}$. Two independent inputs at the same
source leave both arms at the other source. These are exactly
the rules in \texttt{square6.py}. Use the same convention for
the second exterior source with list $C$ and function $g$.
For an exterior sink dualize, so $g(X)=\sum_{Y\in C}h(Y,X)$.
The dual interchanges the two indices for arms, and also
interchanges regular top and socle for length two. If two
homogeneous labels occur, allow equality and inequality separately.

A morphism between square summands killed by every listed functor
lifts by zero on the exterior data. Indeed for arrows out of an
exterior source its effect on the residual matrices is zero modulo
the images $I$ of the square. A compensating change into this $I$
has zero projection on any exterior-to-exterior arrow. The dual
statement holds for the exterior sink, so these changes may be
made independently. For distinct square summands $X,Y$ we therefore
require
\[
 \max(h(X,Y),h(Y,X))\le t(X)\cdot t(Y)
\]
where $t(X)$ lists the individual Hom dimensions in $f,g$, with
multiplicities. The proof for regular lengths in
Proposition~\ref{prop:mid6} applies on both sides. The shift
down by the tube rank also kills the images of maps \emph{from}
the listed regulars, and the extra simple test objects have zero
relevant Hom on regulars. An unlisted homogeneous summand splits
off and varies with its label at constant image ranks, impossible
for a rigid member. There is no intermediate vertex in this case.

For two exterior sources $E(O,X)=u f(X)+v g(X)$, with all
other blocks zero. For opposite exterior vertices put $d=D_{pq}$,
$l=F_{pp}$, $m=G_{qq}$, $\alpha_i=F_{pi}$ on square sources and
$\gamma_j=G_{jq}$ on square sinks. Write $x^-,x^+$ for the two
halves of the square dimension vector. Direct substitution gives
\[
\begin{aligned}
 E(O,O')&=duv'-luz'-mzv',\\
 E(O,X)&=uf(X)-z\gamma\cdot x^+,&
 E(X,O)&=vg(X)-z\alpha\cdot x^-.
\end{aligned}
\]
The square-square block is zero. Indeed the extra internal inputs
from the exterior use only the edge $pq$ of $B$, if present, and
each nonzero product there has rank $z$. Repeated inputs using only
this edge are impossible by detection. Hom is block diagonal by
components of $B$.

Use the transjective levels in Proposition~\ref{prop:mid6}. For
each individual test object the relevant Hom dimension on any
transjective is at most one. Thus a gap of at least nine within
a series is impossible, since substitution gives at least five
maps in one direction and the lists have total length at most four.
Between a preprojective and a preinjective the right side of the
test is zero. They can coexist only at levels zero and one by
the Euler formula. In a single series with least level at least
six, both halves of each dimension vector have entries at least
three. If the thin exterior edge occurs, nonnegativity of $E$
then forces $\alpha=\gamma=0$ since $f,g\le2$ on this series.
Otherwise the correction terms already vanish. Translate down by
an even integer to least level six or seven. All Hom entries
within the series and with regulars, and the entries for the test
objects, remain unchanged by the displayed dimensions in
Proposition~\ref{prop:mid6}. The sink and source simple tests
vanish at all these levels. Thus the translation preserves the
necessary numerical conditions.

After identifying equal lists and equal coefficients in these
formulas, take the mixed window at levels zero and one and the
sixteen single-series windows $b,\ldots,b+8$ for $0\le b\le7$.
Include all four arms, four regulars of length two and listed
homogeneous types. Impose nonnegativity of $E$, the Hom test
above and the necessary condition that two distinct types with
nonzero Hom have a common positive entry in their two $E$ rows
or in their two columns. The latter follows from the pullback
and pushout test of Proposition~\ref{prop:thin4}. Take maximal
compatible sets containing the required exterior types. Apply
the unit and directional tests of Section~\ref{sec:sixforest}
to each set, dropping a window on any negative witness.
The following are the counts in \texttt{square6.py}, where
faces and nines are counted on windows without a negative witness.
\[
\begin{array}{c|rrrrrr}
 t&\text{lists}&\text{windows}&\text{negative}&\text{faces}&
     \text{nines}&\text{survivors}\\\hline
 3&160&2720&8&71866&780&0\\
 4&46&782&0&30582&85896&0
\end{array}
\]
This proves the proposition.
\end{proof}

\subsection*{The extremum at six simples}

\begin{theorem}\label{thm:six-final}
For tame finite-dimensional algebras over an algebraically closed
field with six simple modules up to isomorphism, the largest
possible number of rigid members of Loewy length at most three
in a semibrick is eight. In particular
\[
 F_3(6)=8.
\]
\end{theorem}
\begin{proof}
Discard the simple members for the endpoint reduction.
Theorem~\ref{thm:componentbound} applies unless a component with
internal arrows has at least five endpoints and is outside the
splits handled there. Such a component is the only one since
each component needs at least two endpoints. For five endpoints
only $3+2$ remains up to duality. Without an intermediate vertex
use Theorem~\ref{thm:five-final} and add at most one simple.
With one intermediate vertex Propositions~\ref{prop:midforest}
and~\ref{prop:mid6} give at most seven nonsimple members.
Again at most one simple can be added, since no endpoint simple
is orthogonal to the selection.

At six endpoints there are no intermediate vertices or extra
simples. Up to duality use Theorem~\ref{thm:sink6} for $5+1$.
For the other splits use Propositions~\ref{prop:extraP6}
and~\ref{prop:extraPA6} if a direct edge repeats. For binary
direct arrows apply Proposition~\ref{prop:forest6} in Dynkin
type, Theorem~\ref{thm:extraK6} for a double composite, and
Proposition~\ref{prop:aff6} otherwise. These alternatives exhaust
Lemma~\ref{lem:full4}. Example~\ref{ex:fourarms} attains eight.
\end{proof}

The proof also extends Theorem~\ref{thm:five-final}'s component
criterion to allow six-endpoint components whose own faithful
quotients have no intermediate vertices. Each has excess at
most two, paid for by its six distinct endpoints in the counting
argument of Theorem~\ref{thm:componentbound}. No exclusivity of
an intermediate vertex is needed for these components.

\section{Realization of the pentagon and arbitrary lower Euler entries}
\label{sec:penta}

The exceptional order in Proposition~\ref{mixed:ordered} can be
forced by actual higher extensions. In fact all the lower entries
can be prescribed, even over tame algebras with radical square zero.
The ambient rank is allowed to grow.

\begin{theorem}\label{thm:prescribe}
Let $Q$ be a disjoint union of simple cycles, with vertices
$1,\ldots,n$ and all edges oriented from smaller to larger index.
For $i>j$ and $q\ge3$ prescribe arbitrary nonnegative integers
$m^q_{ij}$, all but finitely many zero. There is a basic tame
algebra $A$ with $(\rad A)^2=0$ and a semibrick $M_1,\ldots,M_n$
of rigid modules such that
\[
 \dim\Ext_A^1(M_i,M_j)=\#\{i\to j\text{ in }Q\},\qquad
 \Ext_A^2(M_i,M_j)=0,
\]
\[
 \dim\Ext_A^q(M_i,M_j)=
 \begin{cases}
   m^q_{ij}&i>j,\\
   0&i\le j
 \end{cases}
 \qquad(q\ge3).
\]
The global dimension is the maximum of $1$ and the degrees with
nonzero prescribed multiplicity. Thus any integral strict lower
triangle of the Euler matrix can be realized using global dimension
at most four, by taking degree three for negative entries and
degree four for positive ones.
\end{theorem}
\begin{proof}
Expand each vertex $i$ in its cycle to a path $B_i$ with at least
two vertices. Join consecutive paths by a single edge with its
prescribed orientation. Orient each path alternately so that
every vertex in the expanded graph $H$ is a source or a sink.
This is possible since the two external edges specify the types
of the two endpoints, fixing only the parity of the number of
vertices of $B_i$. We may insert as many pairs of vertices as
needed. Thus $H$ is a union of bipartite Euclidean cycles.

For every prescribed unit at $(i,j,q)$ choose an interior sink
$s$ of $B_i$ and an interior source $t$ of $B_j$. Make all
choices distinct and ensure that no chosen source is adjacent
in $H$ to any chosen sink. Add a directed path from $s$ to $t$
of length $q-2$, with private new internal vertices. Write
$\Gamma$ for the resulting quiver and take $A$ to be its path
algebra modulo all paths of length two.

The separated quiver consists of $H$, one isolated edge for
each added arrow and isolated vertices. Indeed an added arrow
leaves an old sink or a private vertex, and enters an old source
or a private vertex, using copies unused by $H$. The separated
quiver criterion gives tameness \cite[Chapter X, \S2]{ARS}.
A directed path of $\Gamma$ can traverse at most one of the
added paths, with at most one old arrow at either end, by the
nonadjacency condition. The longest path therefore has the
asserted length. This equals global dimension since the syzygy
of a vertex simple is the sum of the simples at the heads of
its outgoing arrows, with multiplicities.

Take $M_i$ thin on $B_i$, with identity maps along its internal
arrows and zero elsewhere. These are bricks by connectedness,
and different supports are disjoint. Write $P_x=Ae_x$ and
$S_x$ for its simple top. The cover of $M_i$ is the sum of the
$P_x$ on sources of $H$ in $B_i$. Its kernel is a sum of simples
at sinks of $H$, with one copy at every interior sink of $B_i$
and one at each external target of an edge leaving $B_i$.
Indeed the two incoming maps at an interior sink add, a sink
endpoint has just one internal incoming map and an external
target receives zero in $M_i$.

The first two projective terms, evaluated by $\Hom_A(-,M_j)$,
give the same differential as over $kH$. The next differential
vanishes since all added arrows act by zero. Thus first
extensions agree with those over $kH$. The hereditary Euler
formula gives the first assertion, since each path has one more
vertex than internal edges and external arrows are precisely
the edges of $Q$.

Only the chosen sinks $s$ in $B_i$ contribute to projective
terms of degree two or higher, since external targets are
endpoints. Each added path from such an $s$ gives a separate
branch of the resolution. Starting with $P_s$ in degree one,
it runs through the projectives of the private vertices and
reaches $P_t$ in degree $q-1$. Its final term in degree $q$
is $P_y\oplus P_z$ for the two neighbours $y,z$ of $t$ in
$B_j$. These neighbours are still sinks of $\Gamma$.
After applying $\Hom_A(-,M_h)$ all private terms vanish.
The final differential is zero between zero spaces for $h\ne j$,
and is $k\to k^2$, $x\mapsto(x,x)$, for $h=j$. Its kernel
vanishes and its cokernel has dimension one for $h=j$.
This verifies every prescribed group.
\end{proof}

\begin{example}[A forced pentagon of Euler rank two]\label{ex:pentagon}
Use the arrows $13,14,24,25,35$, writing $ij$ for $i\to j$.
The following smaller version permits sharing a chosen sink
or source between added paths. The projective calculation is
unchanged, since every outgoing arrow at a chosen sink gives
its own summand of the next syzygy. Tameness will be checked
separately.

Join $B_1,B_3,B_5,B_2,B_4$ in this cyclic order, with types
alternating in the expanded cycle. In the table positions are
numbered from one along each block in that order.
\[
\begin{array}{c|c|c|c|c}
 &\text{size}&\text{first type}&
    \text{chosen sink}&\text{chosen sources}\\\hline
 B_1&7&\text{source}&-&t_{1a}=3,\ t_{1b}=5\\
 B_3&6&\text{sink}&s_3=5&t_3=2\\
 B_5&5&\text{sink}&s_5=3&-\\
 B_2&7&\text{source}&s_2=6&t_2=3\\
 B_4&7&\text{sink}&s_4=5&t_4=2
\end{array}
\]
Add the three arrows
\[
    s_4\to t_{1a},\qquad s_5\to t_{1b},\qquad s_5\to t_2
\]
and the four paths with private middle vertices
\[
 s_2\to u_{21}\to t_{1a},\quad
 s_3\to u_{32}\to t_2,\quad
 s_4\to u_{43}\to t_3,\quad
 s_5\to u_{54}\to t_4 .
\]
Again kill all paths of length two. The chosen sources are
nonadjacent to the chosen sinks. The separated quiver has
the alternating $32$-cycle, a path of type $A_4$ on
$u_{21}^+,t_{1a}^-,s_4^+,u_{43}^-$, a tree of type $D_5$
centred at $s_5^+$ with arms ending at $t_{1b}^-,u_{54}^-$
and $u_{32}^+$ (the last via $t_2^-$), four copies of $A_2$
and isolated vertices. Thus $A$ is tame, of rank $36$ and
global dimension four.

For the five path modules the Euler matrix is
\[
 \begin{pmatrix}
 1&0&-1&-1&0\\
 1&1&0&-1&-1\\
 0&1&1&0&-1\\
 -1&0&1&1&0\\
 -1&-1&0&1&1
 \end{pmatrix}.
\]
Its last three rows are respectively the difference of the
second and first, the negative of the first, and the negative
of the second. Its rank is two. The groups
$\Ext_A^4(M_{i+1},M_i)$ for $1\le i\le4$ all have dimension
one. They force the indicated order in
Proposition~\ref{mixed:ordered}. In particular a universal
estimate $\rk L\ge n/2$ for actual Euler matrices under that
proposition's hypotheses is false. The modules have disjoint
supports, hence their dimension vectors are independent.
The bound $n\le2r$ is unaffected.
\end{example}

\section{Eliminating exceptional cycles under faithfulness}
\label{sec:faithful-order}

The example in Section~\ref{sec:penta} has a nonzero common
annihilator. The following result shows that this is essential to
the failure of the Euler rank estimate. We use faithfulness only
over the algebra on which higher extensions are computed.

\begin{theorem}\label{thm:faithful-order}
In the setting of Proposition~\ref{mixed:ordered}, suppose
$M_1,\dots,M_n$ are contained in a faithful semibrick of $A$.
There is an admissible order with no exceptional components.
In particular the Euler matrix has rank at least $n/2$ and
$n\le2r$. The conclusion also holds with finite injective dimension
in place of finite projective dimension.
\end{theorem}

\begin{proof}
We treat a single exceptional component, allowing vertices of other
components between its vertices in the given order. Let $U$ be the
sum of its sources, $R$ its unique intermediate member and $V$ the
sum of its sinks. Its arrows are
\[
          A_*\longrightarrow R\longrightarrow B_*,
          \qquad A_i\longrightarrow B_j,
\]
where $A_i$ denotes a source and $B_j$ a sink, and $A_*, B_*$
are the two neighbours of $R$. There are at least two sources
and two sinks. In particular $A_*,B_*$ are not adjacent.

\smallskip
\noindent\emph{A family on the cycle.}
Use a nonsplit extension of $R$ by $B_*$ with middle term $E_*$.
Set $E=E_*\oplus\bigoplus_{j\ne *} B_j$, so that there is an
exact sequence $0\to V\to E\to R\to0$.
For a source $A_i$, the sequence
\[
 0\longrightarrow\Ext^1_A(A_i,V)
 \longrightarrow\Ext^1_A(A_i,E)
 \longrightarrow\Ext^1_A(A_i,R)\longrightarrow0
\]
is exact by the forward vanishing of second extensions and
Hom-orthogonality. Its middle term has dimension two. Each
arrow from $A_i$ to a sink gives a line via the first map, and
the arrow from $A_*$ to $R$ gives a line via
$\Ext^1_A(A_*,E_*)\simeq\Ext^1_A(A_*,R)$.
Choose a basis on each line. Take
\[
             0\longrightarrow E\longrightarrow X_\lambda
             \longrightarrow U\longrightarrow0
\]
with all coordinates one except for the coordinate on a fixed
source-to-sink arrow, which is $\lambda\in k^\times$.

Among the members $Z$ of the containing semibrick one has
\[
 \dim\Hom_A(X_\lambda,Z)=\mathbf{1}_{Z\text{ a source}},
 \qquad
 \dim\Hom_A(Z,X_\lambda)=\mathbf{1}_{Z\text{ a sink}},
\]
where sources and sinks refer to this component alone.
Indeed the nonzero extension coordinates exclude a map from any
source into $X_\lambda$, and $R$ cannot map into $E$ by the
nonsplit extension. For maps out of $X_\lambda$, the projection
$E\to R$ is obstructed by the coordinate on $A_*\to R$.
There is no nonzero map $E\to B_*$, and each projection to
$B_j$ for $j\ne *$ is obstructed by an incoming coordinate.
All other assertions follow from the two sequences.

Every morphism $X_\lambda\to X_\mu$ thus preserves the filtration
with subobjects $V$ and $E$. Indeed $V$ is generated by maps from
the sinks and $E$ is the common kernel of maps to the sources.
On $E$ the morphism acts by scalars on $E_*$ and the other
sink summands, since $E_*$ is a brick by the nonsplit extension
of Hom-orthogonal bricks and is Hom-orthogonal to the other
summands. It acts diagonally on $U$. These two induced maps
determine it since $\Hom_A(U,E)=0$. Compatibility of extension
classes equates the scalars along each arrow with coefficient
one, including the identification of the scalars at $R,B_*$.
Removing the varied edge leaves a connected path. Hence there
is just one scalar, which must vanish if $\lambda\ne\mu$ by
the remaining edge. This gives infinitely many pairwise
nonisomorphic bricks of a fixed dimension.

\smallskip
\noindent\emph{Using the ambient algebra.}
By the homogeneity theorem \cite[Theorem D]{CB} choose a member
$X=X_\lambda$ with $\tau_A X\simeq X$.
For each source $A_i$, the map
$\Ext^1_A(A_i,E)\to\Ext^1_A(A_i,X)$ has kernel of dimension at
most one since $\dim\Hom_A(A_i,U)=1$. Hence
$\dim\Ext^1_A(A_i,X)\ge1$. By Auslander--Reiten duality
\[
 D\Ext^1_A(A_i,X)\simeq
       \underline{\Hom}_A(\tau^{-1}X,A_i).
\]
As $\dim\Hom_A(X,A_i)=1$, all maps $X\to A_i$ through projectives
vanish. The same holds for all other members of the containing
semibrick by the Hom computation. Faithfulness embeds $A$ into a
finite sum of these members, by first choosing a finite faithful
sum and then evaluating on a basis. Thus $\Hom_A(X,A)=0$.
For every module $Y$ and $q\ge2$ we get
\[
 D\Ext^q_A(Y,X)\simeq
     \underline{\Hom}_A(X,\Omega^{q-1}Y)=0 ,
\]
since the syzygy embeds into a projective. Moreover
$\Ext^1_A(Y,X)=0$ if $Y=R$ or if $Y$ is a selected member
outside this component, by the same duality.

\smallskip
\noindent\emph{Changing the order.}
For $Y=R$ or any outside member preceding $R$, we have
$\Ext^q_A(Y,E)=0$ for $q\ge2$ because the factors of $E$ occur at
or after $R$. The sequence with middle term $X$ now gives
\[
                  \Ext_A^q(Y,U)=0\qquad(q\ge1).
\]
Move the sources as a block to just after $R$, preserving their
relative order and leaving all other relative orders unchanged.
The displayed vanishing applies to every reversed pair. Thus
the order is admissible and no new forward arrows appear.
The arrow $A_*\to R$ disappears, leaving a path. Other
components keep their internal orders. Repetition eliminates
every exceptional component. The rank computation of
Proposition~\ref{mixed:ordered} proves the result. For the
injective version use duality and reverse the order.
\end{proof}

\begin{remark}
The proof needs only the vanishing $\Hom_A(X,A)=0$ for one
homogeneous choice on each exceptional component at the point
where the order is changed. Faithfulness ensures this vanishing.
Passing to the common faithful quotient of an arbitrary selection
does not automatically preserve the higher-extension hypotheses.
\end{remark}

\subsection*{Further restrictions on the realization}

\begin{lemma}\label{lem:pointwise-euler}
For each module $M$ over a tame algebra,
\[
 \dim\End_A(M)-\dim\Ext^1_A(M,M)+\dim\Ext^2_A(M,M)\ge0 .
\]
Consequently the Euler matrix of any finite family of modules
of projective dimension at most two is copositive, meaning that
$x^{\mathsf t}Lx\ge0$ for every real $x\ge0$. The same holds
for injective dimension at most two.
\end{lemma}
\begin{proof}
Let $n=\dim M$ and use the normalized Hochschild cochains
$C^i$ of $A$ with coefficients in $\End_k(M)$ for the given
action, as in Lemma~\ref{der:smooth}. Write $d^i$ for their
differentials and $Z^i$ for their cocycles. Unital linear maps
$\rho:A\to\End_k(M)$ form an affine space modelled on $C^1$.
The representation scheme is cut out by the entries of
$f_\rho(a,b)=\rho(a)\rho(b)-\rho(ab)$ in $C^2$.
For every such map, associativity gives
\[
 \rho(a)f_\rho(b,c)-f_\rho(ab,c)+f_\rho(a,bc)
       -f_\rho(a,b)\rho(c)=0 .
\]
The linear operator on $C^2$ given by this expression with a
variable cochain in place of $f_\rho$ equals $d^2$ at $M$.
Choose a nonzero minor of order $\rk d^2$ there. Wherever it
is invertible the corresponding coordinates of $f_\rho$ can
be expressed in terms of the remaining $\dim Z^2$ coordinates.
Thus the local dimension at $M$ is at least
$\dim C^1-\dim Z^2$ by the height theorem. This number equals
$\dim Z^1-\dim\Ext^2_A(M,M)$, with
$\dim Z^1=n^2-\dim\End_A(M)+\dim\Ext^1_A(M,M)$.
Tameness bounds the dimension by $n^2$ as in
Lemma~\ref{der:smooth}, proving the inequality. Apply it to
direct sums with arbitrary multiplicities, then use homogeneity
and continuity.
\end{proof}

\begin{proposition}\label{prop:pent-necessary}
In the setting of Proposition~\ref{mixed:ordered}, a pentagon
with the exceptional order and Euler rank two has dimension
vectors of rank at least three, and $r\ge4$. If all five
members are simple, then $r\ge9$. Some ordered pair of the five members has nonzero
$\Ext^q$ for an odd $q\ge3$. In particular global dimension two
is impossible.
\end{proposition}
\begin{proof}
Label the pentagon as in Example~\ref{ex:pentagon}, regardless
of the order within the source pair $1,2$ or sink pair $4,5$.
The submatrix with rows $1,2$ and columns $4,5$ is
$\left(\begin{smallmatrix}-1&0\\-1&-1\end{smallmatrix}\right)$.
Thus if $\rk L=2$ these two rows form a basis, identified by
their last two entries. Write $R_i$ for the rows.
Then $R_3=R_2-R_1$.

If $5$ precedes $4$, then $R_5=-R_3$ by its entries in
columns $4,5$. Put $u=e_3+e_5$. We have $u^{\mathsf t}L=0$
and $(Lu)_1=-1$. Otherwise $R_4=-R_1$. Now $u=e_1+e_4$
has $u^{\mathsf t}L=0$. Put $x=L_{21}$ and $y=L_{54}$.
From $R_5=(1-y)R_1-R_2$ we obtain
$(Lu)_2=x-1$ and $(Lu)_5=1-x$.
If $L$ is copositive, testing $u+t e_j$ for small positive
$t$ shows that $Lu\ge0$. Thus $4$ precedes $5$ and $x=1$,
which also forces $1$ to precede $2$. Applying this argument
to the transpose with the order reversed gives $y=1$
(the relabelling interchanges $1,5$ and $2,4$). The displayed
row identities now force the matrix of
Example~\ref{ex:pentagon}. Its quadratic form is indeed
positive semidefinite, so the copositivity test alone leaves
this case. Suppose now that all odd extensions in degrees at least three
vanish on these five members. The test applies by
Lemma~\ref{lem:pointwise-euler} on sums with arbitrary
multiplicities, since the further Euler terms are nonnegative.
Construct $X$ as in Theorem~\ref{thm:faithful-order} with
$\tau X\simeq X$, using only the part of that construction before
faithfulness is invoked. Its filtration shows
$\Ext^q_A(X,M_1)=0$ in all odd degrees $q\ge3$. Also
$\dim\Hom_A(X,M_1)=1$ and $\Hom_A(M_1,X)=0$, so
$\Ext^1_A(X,M_1)=0$ by Auslander--Reiten duality.
Consequently $\chi(X,M_1)\ge1$. By the same filtration this is
the sum of the first column of the matrix in
Example~\ref{ex:pentagon}, which is zero. This contradiction
proves the assertion about odd degrees.

For the rank assertions write $\Delta$ for the matrix of
dimension vectors, $G$ for the columns of alternating projective
multiplicities in finite resolutions, and $K$ for the Cartan
matrix. We have $\Delta=KG$ and $L=G^{\mathsf t}\Delta$.
We have $\rk\Delta\ge3$. Indeed the same row calculation applied
to the reversed order and transposed matrix gives a nonzero
nonnegative vector $v$ with $Lv=0$, whereas $\Delta v\ne0$.
It follows that
\[
       2=\rk L\ \ge\ \rk G+\rk\Delta-r
                       \ \ge\ 2\rk\Delta-r .
\]
If all members are simple then $\Delta$ consists of five
coordinate columns. In that case $G$ is injective and
$G(\ker L^{\mathsf t})$ is a three-dimensional space supported
on the complementary vertices, by $\Delta^{\mathsf t}G=L^{\mathsf t}$.
Since $KG=\Delta$, the corresponding complementary principal
submatrix of $K$ kills this space. Its diagonal entries are
positive, so its order is at least four. This gives $r\ge9$.
\end{proof}

\section{Finite tests and scope}\label{sec:tests}

The script \texttt{pinned\_gpu.py} builds cochains on the original quiver with all eight arrows and all $25$ quadratic relations. For a pair $U,V$ use
\[
 D_0(h)_a=h_{t(a)}U_a-V_a h_{s(a)},\qquad
 (D_1 Z)_{ab}= Z_a U_b+V_a Z_b
\]
with the second formula extended linearly to the relations. The kernel of $D_0$ is Hom and $\ker D_1/\operatorname{im}D_0$ computes first extensions by the block description. At each prime $101,251,509,1009$ we checked the nine ordered pairs of $M_0,M_1,M_2$, their three self-pairs after deleting the pin, and five self-pairs of intervals missing the special edge. The last eight tests per prime all gave self-$\Ext^1$ of dimension one. Sparse CPU and dense CUDA elimination agreed on all $136$ ranks. These tests concern finite reductions, where orbits may close. The proofs of the two theorems do not extrapolate from them.

\subsection*{Adversarial checks on tame algebras}
The script \texttt{tame\_gpu.py} uses the same cochains to build a graph of bricks with an edge for mutual Hom vanishing. It enumerates maximal cliques on the rigid vertices by the Bron--Kerbosch procedure. For each prime $2\le p\le23$ we used the following lists over $\F_p$.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
List & Ordered pairs & Ranks & Largest rigid clique\\
\midrule
Kronecker & $7{,}557$ & $7{,}557$ & 2\\
Kronecker with two tails, $J^2=0$ & $9{,}725$ & $10{,}692$ & 4\\
Outward $\widetilde D_4$ & $17{,}172$ & $17{,}172$ & 6\\
\bottomrule
\end{tabular}
\end{center}

For Kronecker we used $P_i,I_i$ for $0\le i\le7$ and all rational regular simples. The second list inflates these and adds the two outer simples and the two thin outer-arrow modules from the example after Corollary~\ref{short}. The star list includes the leaf simples, all thin centre modules, and centre dimension two with three distinct kernel lines and a fourth arm of dimension zero or two, a repeated kernel line, or a fourth distinct rational line. The six-element witness in Theorem~\ref{thm:sharp-loewy} occurs in every field. CPU and GPU ranks agreed in all cases. These are checks on the stated lists, not searches over all tame algebras or over a full algebraic closure.

\subsection*{Testing the radical reduction}
For the extension star of Theorem~\ref{indec} we also put a square-zero loop at each of its six vertices and no further relations. Take for every end term the length-two regular module over the local dual numbers, supported on that vertex. For an incoming arrow choose the map from the leaf top to the centre socle. The two radicals kill that class. For free-algebra inputs of dimensions $n,m$, every vertex intertwiner has an unrestricted lower block. Their total dimension is $5nm+(2n)(2m)=9nm$, and the top blocks give precisely the free-algebra intertwiners. Thus the lifted Hom dimension should exceed the original by $9nm$. The script \texttt{socle\_gpu.py} tested this identity on $1{,}284$ ordered pairs over $\F_2,\F_3,\F_5$. All $2{,}568$ CPU and CUDA ranks agreed.

\subsection*{Testing the new bounds and the closing equation}
The script \texttt{tubular\_gpu.py} uses all $138$ pairs $(p,\lambda)$ with $3\le p\le31$ prime and $\lambda\in\F_p\setminus\{0,1\}$. On $8{,}832$ ordered pairs from Example~\ref{ex:fourarms} the Hom matrix was the identity. The only nonzero first extensions were one-dimensional, between each $X_i$ and the corresponding internal simple in both directions. The $7{,}728$ nonempty ranks agreed.

The script \texttt{cycle\_gpu.py} checks the folded interval and the reduced first-order equations for $3\le n\le38$ and $n=49,81,121,125$ over the eleven prime fields through $31$. In relative coordinates at $X_i$ and after applying $\alpha^{-1}$ at $Y_j$, the ordinary edge equations are
$K_j G-GH_i=\delta G$, where $\delta$ is zero on type 1 and the variation of $z$ divided by $z$ on type 2. The pin sets $H_0=K_n=0$. Among $440$ systems exactly the $58$ with $p\mid n$ had a one-dimensional defect. These are formal linear tests, including sizes not used in the construction. The interval itself had scalar endomorphisms and no first self-extension in all cases.

Finally \texttt{fibre\_gpu.py} builds the full inner cochain matrices with one extra column differentiating the two type 2 relations with respect to $z$. It tests $n=3$ in characteristics $19,37,73,109,163,181$ and $n=5$ in characteristics $101,151$, choosing a scalar $b_0$ separately for each finite support to ensure separation. This does not implement the infinite tower of fields. The augmented deformation quotient had dimension zero in every test and dimension two after removing the pin. All $1{,}344$ ranks of these last two scripts agreed between sparse CPU and dense CUDA elimination.

\subsection*{Finite searches for violations of the proposed bounds}
The script \texttt{strings\_gpu.py} considers connected quivers up
to vertex relabelling with at most two arrows entering or leaving
each vertex, loops allowed. At each vertex choose every partial
matching of incoming to outgoing arrows. Kill all unmatched
length-two paths and all paths of length $L$. These are tame
string algebras \cite{WWstring}. The counts below refer to
presentations, with possible repetitions under arrow relabelling.
We enumerate signed strings of length at most $b$, up to inversion,
excluding nonsimple strings with intersecting top and socle supports.
For each surviving candidate we compute the endomorphisms and
for each brick its first self-extensions by linearizing all the
relations. We filter pairs by the top and socle obstruction and
compute both Hom spaces as needed to decide mutual vanishing.
The last column gives the largest clique of rigid bricks by exact
branch and bound on the resulting finite lists.
\[
\begin{array}{@{}rrrrrrrr@{}}
\toprule
r&L&b&p&\text{presentations}&\text{candidates}&\text{ranks}&\text{max.}\\
\midrule
2&3&8 &2&142 &2432&7914&2\\
2&5&10&3&142 &7136&16108&2\\
3&3&6 &2&2973&86255&357368&3\\
3&4&6 &3&2973&100437&398780&3\\
\bottomrule
\end{array}
\]
The examples in Section~\ref{sec:mixed} were located by
testing projective covers over the common faithful quotient.
The script \texttt{check\_star.py} also reconstructs the six star
types of Theorem~\ref{prop:three-small} directly from their maps.
It checks the quadratic identities for multiplicities from zero
through three on the specified faces, and tests both directions
of the resulting bilinear inequalities.
Their proofs work in arbitrary characteristic.

For \texttt{arms\_gpu.py} take $2\le m\le5$ in
Example~\ref{ex:five} and each prime $p\le31$ with $m\le p+1$.
Take the first two forms $X,Y$ and then $X+jY$ in increasing
order of $j=1,\ldots,m-2$. Test the $m$ internal simples and the
lifts at all $p+1$ rational projective points. In the $19{,}944$
ordered pairs, the Hom matrix was the identity. First extensions
of dimension one occurred in both directions between a simple
and the lift at its zero, and on the diagonal at each unmarked
point, with all other entries zero. The $30{,}169$ ranks here
and $780{,}170$ in the string tests agreed between CPU and CUDA
over the stated prime fields. Ranks survive scalar extension.
The lists do not exhaust arbitrary dimensions, algebras or fields.

\subsection*{Four and five vertices and the higher-extension calculation}
The proofs of Theorems~\ref{thm:onesink} and~\ref{thm:four4} use
the integer calculations specified there. They are distinct from
the following finite searches. Theorem~\ref{thm:sinkfive} also
uses an integer verification.
The script \texttt{four\_gpu.py} tests $103$ connected monomial
string presentations in each of characteristics two and three.
Starting with the matching construction at $r=4,L=3$, the filter
retains presentations compatible with some disjoint top and
socle sets using at least three vertices and with an internal
arrow. Every allowed product must start in the top set and end
in the socle set. Every arrow starting outside the top set must
admit a predecessor and every arrow ending outside the socle
set a successor. Each top vertex must have an outgoing arrow
and each socle vertex an incoming arrow. These are necessary
conditions for a faithful nonsimple selection with these properties.
After inversion and top-socle filtering, strings of length at most
ten yielded $9343$ candidates per characteristic. No rigid
clique in the lists exceeded four.

The five-vertex test uses $195$ connected presentations with a
specified split, $194$ of type $3+2$ and one of type $4+1$.
Use up to twice the smaller side size in direct arrows. Attach
to each direct arrow at most one predecessor from the top side
and one successor into the socle side, with a separate new arrow
for each attachment. Require at least one attachment and at most
two incoming and two outgoing arrows at any vertex. Retain
the indicated quadratic products and kill all cubics. Normalize
the direct arrows and the marked tuples under permutations within
the two sides as in \texttt{filter5.py}. In characteristics two
and three the $12886$ candidates per characteristic of length at
most nine gave maxima three, four and five on $2,76,117$
presentations, respectively. This is a test within a monomial
class only. The hereditary four-leaf star giving six lies outside
the filter.

For the split $3+2$ alone we repeated the search through length
fourteen in characteristics two and five, using
\texttt{connected\_gpu.py}. Per characteristic there were $194$
presentations, $26699$ string candidates, $10434$ bricks and
$8968$ rigid candidates. The maxima three, four and five occurred
on $2,76,116$ presentations respectively. CPU and CUDA agreed
on the $565538$ ranks. The CPU replay
\texttt{verify\_connected.py} also reproduced the batch digests.
These finite searches are separate from the proof of
Theorem~\ref{thm:five-final}.

For Example~\ref{ex:pentagon}, the script
\texttt{pentagon\_gpu.py} uses the relative normalized bar resolution
over the separable vertex algebra. A degree-$q$ cochain has a
component from the initial to the final space of each quiver
walk of $q$ composable arrows. The tensor factors are radical
arrows, even though their products vanish. The differential uses
only the two end actions with relative sign $(-1)^{q+1}$, since
all internal products vanish. For all $25$ ordered pairs the sums
of the dimensions in degrees zero through four were
$(5,5,0,3,4)$ in each of the eleven prime characteristics through
31 and in characteristic 101. Each entry and the Euler rank were
checked separately. CPU and CUDA agreed on all $116664$ ranks
at four vertices, $250366$ at five and $240$ for the pentagon. These modular checks
are independent of the proof by projective covers.

\subsection*{Six vertices}
For an independent search, \texttt{filter6.py} assigns to each
direct arrow an optional preceding arrow and an optional following
arrow with nonzero product. Other quadratic paths and all cubics
vanish. Restrict to connected presentations with in- and out-degrees
at most two and at least one internal arrow, up to permutations
within the sides and of the direct arrows. The filter gives $1825$
presentations of split $3+3$ and $236$ of split $4+2$.
In each of characteristics two and five, \texttt{six\_gpu.py}
tested $138045$ strings of length at most seven, giving $99256$
bricks and $85465$ rigid candidates. Maximal sizes four, five
and six occurred on $39$, $826$ and $1196$ presentations,
respectively. CPU and CUDA agreed on $3493280$ ranks over both
characteristics together, also replayed by \texttt{verify\_six.py}.
This search cannot certify an upper bound. The sharp example
uses linear relations beyond these monomial presentations.
The proof of Theorem~\ref{thm:six-final} uses instead the exact
case checks specified in the preceding sections.

\subsection*{Provenance}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, literature searches, counterexample tests, programming and revision. The manuscript was drafted primarily with these tools. The author followed parts of the proofs. The proofs of several bounds for small numbers of simples use the exact finite checks in the supplement. The GPU experiments are separate tests.

\end{document}